\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.07in,top=1in,bottom=1in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{link}{rgb}{0.05,0.24,0.33}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,bookmarksnumbered=true,pdftitle={A declarative calculus for Lean and its interpretation in HOL Light}]{hyperref}
\usepackage{longtable}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{auxlemma}{Lemma}

\newtheorem{partlemma}[auxlemma]{Lemma}
\newtheorem{coding}[auxlemma]{Coherent coding theorem}
\newtheorem{setslemma}[auxlemma]{Membership lemma}
\newtheorem{replacement}[auxlemma]{Replacement lemma}
\newtheorem{arithmetic}[auxlemma]{Arithmetic lemma}
\newtheorem{extraction}[auxlemma]{Extraction lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{techdef}{Definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\sem}[1]{[\![#1]\!]}
\newcommand{\El}{\operatorname{El}}
\newcommand{\prp}{\mathsf{P}}
\newcommand{\Prop}{\mathsf{Prop}}
\newcommand{\Sort}{\mathsf{Sort}}
\newcommand{\Ty}{\mathsf{D}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\app}{\operatorname{ap}}
\newcommand{\Nat}{\mathsf{Nat}}
\newcommand{\List}{\mathsf{List}}
\newcommand{\Tree}{\mathsf{Tree}}
\newcommand{\nil}{\mathsf{nil}}
\newcommand{\cons}{\mathsf{cons}}
\newcommand{\imx}{\operatorname{imax}}
\newcommand{\cl}{\mathcal C}
\newcommand{\Sig}{\Sigma}
\newcommand{\NN}{\mathbb N}
\newcommand{\one}{\mathbf{1}}
\newcommand{\true}{\mathsf{true}}
\newcommand{\false}{\mathsf{false}}

\newcommand{\Step}{\Phi}
\newcommand{\set}[1]{\{\,#1\,\}}

\newcommand{\Id}{\mathsf{Eq}}
\newcommand{\Quot}{\mathsf{Quot}}

\usepackage{graphicx}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3.35em}}
\makeatother
\hypersetup{citecolor=link,
 pdfsubject={Dependent type theory, set models and the interpretation of declaration histories}}
\newenvironment{ruleditems}[1]{%
  \par\addvspace{.65\baselineskip}\noindent
  {\color{link}\small\sffamily #1}\par\nobreak
  \vspace{.1em}\hrule height.3pt\nobreak
  \begin{list}{}{\setlength{\leftmargin}{1.35em}\setlength{\itemindent}{-1.35em}%
  \setlength{\topsep}{4pt}\setlength{\partopsep}{0pt}%
  \setlength{\itemsep}{.4em}\setlength{\parsep}{.12em}}%
}{\end{list}\nobreak\hrule height.3pt\par\addvspace{.65\baselineskip}}
\newcommand{\frontsection}[1]{\section*{#1}\markboth{#1}{}\addcontentsline{toc}{section}{#1}}
\newcommand{\papersub}[1]{\subsection*{#1}\addcontentsline{toc}{subsection}{#1}}
\newcommand{\partheading}[2]{%
 \clearpage\phantomsection\addcontentsline{toc}{part}{\texorpdfstring{#1\quad #2}{#1. #2}}%
 \markboth{#2}{}\noindent{\color{link}\sffamily\large #1}\par
 \smallskip\noindent{\LARGE\bfseries #2\par}\bigskip}
\newcommand{\clc}{\textit{con-leche}}
\newcommand{\biblink}[2]{\href{#1}{\emph{#2}}}
\newcommand{\gitid}[1]{{\small\ttfamily #1}}

\begin{document}

\newtheorem*{illustration}{Example}
\newcommand{\Loop}{\mathsf{Loop}}
\newcommand{\roll}{\mathsf{roll}}
\newcommand{\shade}{\operatorname{view}}
\newcommand{\nodev}{\mathsf{Node}}
\newcommand{\K}{\mathcal K}
\newcommand{\fn}{\mathsf{Fn}}
\newcommand{\prodcode}{\mathsf{Prod}}
\newcommand{\qclass}{\mathsf{Class}}
\newcommand{\tagv}{\operatorname{tag}}
\setcounter{secnumdepth}{3}
\setcounter{tocdepth}{2}

\begin{center}
{\sffamily\small\color{link} PREPRINT\qquad\textperiodcentered\qquad DECEMBER 2026\par}
\vspace{1.1em}
{\fontsize{22}{26}\selectfont\bfseries A declarative calculus for Lean\\
and its interpretation in HOL Light\par}
\end{center}
\thispagestyle{plain}
\begin{abstract}
We give a proof-irrelevant interpretation of a bounded, declarative
calculus for elaborated Lean declarations in classical higher-order
logic. In full set semantics with choice, existence of a carrier
satisfying our size axiom is equivalent to existence of an
\(\omega\)-sequence of strictly increasing strongly inaccessible
cardinals. We construct the interpretation in declaration order and
prove that it preserves the meanings of earlier expressions. The
principal difficulty is nested mutual induction. Temporary copies
of an earlier family must have the original public meaning, even when
different copies support different induction motives. For predicates,
we retain the recursive occurrence needed by an induction without
distinguishing proofs in the model.

For fixed admitted records and witnesses, a single table works at
all caller assignments and ceilings on the issued instances. Finite
judgment trees coexist with universal conditions on admission.
HOL Light checks the implication from these formal premises, including
exclusion of a closed inhabitant of \(\Pi P:\Prop.\,P\). The model
separates numerical sorts and recovers the original semantic relation
of a positive quotient at fixed level and domain. It realizes
propositional extensionality, choice and quotient soundness. Further
axioms require witnesses. Designated arithmetic bodies require
compatibility. We compare the calculus with Lean 4.36.0 and
\clc{} and carry examples of arithmetic, nested recursion and
quotients through to native HOL theorems.
\end{abstract}

\frontsection{Introduction}

\par\medskip
Consider a theorem of Lean. We have its statement and a term proving it.
We want to use it in a different logic, HOL Light. What
should the translation produce? Consider the statement
\[
        P_0=\bigl(\forall n:\Nat,\quad \mathsf{add}\,0\,n=n\bigr).
\]
First we want a theorem of HOL saying that the translation of \(P_0\)
is true. If we also identify the translated natural numbers, addition
and equality with their familiar HOL counterparts, we obtain
\[
                   \vdash_{\mathrm H}\ \forall n:\NN.\ 0+n=n .
\]
Here \(\vdash_{\mathrm H}\) means derivability without local hypotheses in
HOL Light with the size axiom of Section~\ref{sizes}. Section~\ref{s:compile} carries out this example
starting with a proof by induction. The distinction between the two
conclusions matters. A new inductive family can have a perfectly good
interpretation before anyone has given it a second description in HOL.

\medskip

Even this small proof uses an environment. It needs a type of
natural numbers, its constructors, an induction principle, equality
and the defining computations of addition. In a longer development
the type of a definition can mention earlier \emph{values}.
For instance a vector of length \(0+n\) has a type which depends
on the operation whose law we wish to prove. Changing the meaning
of addition after interpreting the vectors could invalidate every
subsequent declaration.

We therefore interpret an entire ordered history. We extend the
interpretation once for each declaration, taking a mutual inductive
block with all its recursors as one declaration. The construction has
three tasks.
\begin{enumerate}
\item Give a meaning to the expressions of dependent type theory,
including terms in contexts with variables and local definitions.
\item Build the meanings of global declarations and prove their
equations. In particular, show why a single recursion theorem can
justify the induction principles of families that refer to one
another through older families.
\item Use the translated statement and the proof of its typing to
obtain a theorem in HOL. All true propositions in this model have
the same proof. The statement must be kept separately.
\end{enumerate}

\papersub{What the interpretation asserts}

In dependent type theory a type may depend on a term. In HOL a
variable's simple type cannot depend on a previously quantified natural
number. There is also no empty HOL type. For instance, the set of positions
of a vector of length \(n\) must vary with \(n\) and be empty
when \(n=0\).

We fix an ambient simple type \(V\). A source type denotes a
\emph{code} \(a\) in \(V\), with a set of inhabitants
\(\El(a)\subseteq V\). A variable of that type becomes a variable of
\(V\) subject to membership in this set. In particular a variable of
the type of positions in a vector of length zero has no admissible
value. A typing assertion about an open term quantifies over assignments
satisfying the preceding declarations. For a closed term the empty
assignment always exists. Types themselves have types, so the codes
must also be inhabitants of appropriate sets of codes. One size
assumption on \(V\) supports that construction at all finite levels.

Here is the result for a fixed history. Assume a size sequence \(k\)
as in Section~\ref{s:types}. Fix a list \(L\) of declaration records
admitted at a validation ceiling \(b\), including the published items
and the lists of assignments authorizing numerical instances. Let
\(E_L\) be its environment. Supply values \(a\) passing the postulate
tests. Put \(M=\mathsf{Table}(k,a,L)\). This one table realizes
\(E_L\). For every prefix \(H\) of \(L\), the table built from
\(k,a,H\) realizes \(E_H\) and agrees with \(M\) on its vocabulary.
For \emph{all} caller arities \(m\), assignments \(\rho\), ceilings
\(N\) and local assignments \(\gamma\) fitting \(\Gamma\),
\[
  E_L\mid\Gamma\vdash^m_{\rho,N} s\equiv t:A
    \quad\Longrightarrow\quad
    \sem{s}_{M,\rho,\gamma}=\sem{t}_{M,\rho,\gamma}
                 \in\El(\sem{A}_{M,\rho,\gamma}).
\]
The written levels in this judgment are part of the syntax.
The caller needs the corresponding issued instances. There is no
requirement \(N=b\). Neither ceiling nor the caller's assignment is
an argument of \(\mathsf{Table}\).
The premise is definitional equality, the judgment used in checking
types. Setting \(s=t\) gives preservation of typing. The common
classifier \(A\) matters even when the two values are equal. For
instance, a semantics identifying all proofs says very little about
the proposition proved until we know the classifier. It follows that
a closed proof of a proposition interpreted by the empty set cannot
occur in such a history. In particular, the relative consistency
theorem in Section~\ref{relative-consistency} excludes a closed
inhabitant of \(\Pi P:\Prop.\,P\) without requiring a particular
declaration named \texttt{False}. The same model distinguishes
sorts and, at a fixed positive level and domain, recovers a
quotient's original semantic relation.

Three qualifications determine the scope of the result.
\begin{enumerate}
\item The source is the calculus printed in Part~I with the
designation convention of Section~S5.3. Each ground term derivation
is finite. Admission also involves universal checks, including a
proof-field alternative tested at every assignment. The HOL statements
start at the formal representation. Appendix~\ref{sec:checked}
explains the correspondence rule by rule. A claim about a particular
executable or a serialized library requires an additional connection
to this representation.
\item An explicit axiom needs a value in its interpreted type. The
interpretation supplies witnesses for the recognized declarations of
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
An arbitrary further axiom could assert a false proposition.
\item Designating a binary numerical operation for primitive computation
and giving it a transparent body specifies the same value twice.
We prove agreement for all fourteen reference bodies. An alternative
body requires compatibility evidence. For example an ordinary function
\(\lambda x\,y.\,x\) on natural numbers is harmless. Installing it
as primitive addition would give both \(0\) and \(1\) at \((0,1)\).
The check concerns this second specification of the operation.
It imposes no extra test on ordinary definitions or on the
inductive declarations of natural numbers and Booleans.
\end{enumerate}
For a fixed polymorphic claim and fixed transactions, suppose that
at every finitely supported assignment the claim has admitting records
at every sufficiently high ceiling, possibly different records each
time. Then \(\forall\rho\,\exists L,B\,\forall N\ge B\) the same
\(L\) witnesses the claim at \(\rho,N\). For every choice of raw
values passing its tests, the table above proves the semantic
conclusion at \(\rho\). This allows records to vary with \(\rho\).
Sections~9 and~10 explain the separate steps from a source judgment
to truth and from truth to a statement in native HOL. The proof
does not depend on termination of full reduction. Indeed the example
in Section~\ref{s:relative} has no full \(\beta\)-normal form.

\papersub{Origins of the problem}

The Calculus of Constructions of Coquand and Huet~\cite{cc} put
dependent products and impredicative quantification in a common
language. Inductive definitions and indexed families supply
principles of reasoning whose types depend on the declaration
\cite{colog,paulin,dybjer}. For example, the length of a vector is an
\emph{index}. Its induction principle can express a property of
both the length and the vector. In Lean, a single declaration can
generate several such principles, referring to one another, with a
common collection of methods. The question for an interpretation is
why the principles exist together and satisfy the specified
computations.

Werner's comparison of sets and types~\cite{werner} is a central
precedent for interpreting universes by a hierarchy of large sets.
Here we need the direction from types to sets. We make no converse
strength claim. Miquel and Werner~\cite{miquel} explain a difficulty
in the apparently simple proposal to interpret every proof by one
point. A lambda abstraction does not announce whether it is a proof.
A product can quantify over a large domain while expressing a
proposition, and a function out of an empty domain reveals no
outputs. Lee and Werner~\cite{lee} study a proof-irrelevant model
with judgmental equality and predicative induction. Their use of
sets of rules, in the tradition of Aczel~\cite{aczel}, is especially
relevant to Sections~5 and~6. For mechanized models and the treatment
of universes and inductives in related calculi see
Barras~\cite{barras} and Timany and Sozeau~\cite{timany}. These
calculi differ in their conversion and universe rules. We prove
the needed closure and computation properties for the rules here.

Two more recent comparisons are particularly helpful. Abel and
Coquand~\cite{abel} give a failure of normalization in an
impredicative theory with proof-irrelevant propositional equality,
refuting a conjecture of Werner. Section~\ref{loop} concerns the
particular conversions available in our calculus. Felicissimo
et al.~\cite{felicissimo} study strict propositions and accessibility.
Their model records selected arguments of a type former alongside
its carrier. Our tags serve a related purpose. The data available
at a binder differ, with consequences for separation in Section~3.

There is also a long history of interpreting dependent types in
simple type theory. Jacobs and Melham~\cite{jacobs} studied translation
into higher-order logic. Bordg and Do\~na Mateo~\cite{bordg} give an
encoding of dependently typed constructions, including Lean examples,
in Isabelle/HOL. Gordon's HOL-ST work~\cite{gordon}
examines the combination of set theory and typed higher-order logic.
Our target, HOL Light~\cite{hol}, has a small
deductive kernel and an extensive mathematical library. The
distinction between a model of a logic and verification of the code
implementing it also arises in work on HOL itself
\cite{selfhol,kumar}. Here the simple type used for semantic values
is fixed before the first declaration. No dependent type constructor
is added to the target logic.

\papersub{Lean and its checkers}

Lean combines a dependent type theory with an elaborator, programming
language and proof environment~\cite{lean}. Carneiro's thesis
\cite{carneiro} describes Lean~3 and proposes a set-theoretic
model. We draw on its account of universe expressions, definitional
equality and inductive types. We do not rely on a soundness or
consistency result from the thesis. The difference between deriving a typed
equality and successfully running a comparison procedure is important
throughout this paper. Lean4Lean~\cite{lean4lean} gives a Lean
implementation of an external typechecker and studies its verification
against a specification. MetaCoq~\cite{metacoq} provides an important
precedent for verified checking against a formal calculus in another
prover. Such work asks how the decisions of a program follow from
the rules. Our starting question is what follows from the rules
themselves.

\emph{The con-leche project was an inspiration and a guiding
influence for this project.} The Lean FRO project \clc{}
\cite{con} proves a model theorem for accepted input and derives a
consistency consequence. Its account of values, its treatment of
nested inductives and its scrutiny of seemingly minor admission
checks influenced the construction here. We retain the names K.52,
N2, N3, U4 and Q1 to make the relationship inspectable. The guide
in Section~S6 links each condition to the relevant implementation
or identifies it as a choice of the present calculus. The mathematical
form of a guard can differ from a program's test.

There is a second, closely related starting point in the same
project. The whitepaper~\cite{conidea} gives an inductive presentation
of a fragment and a model theorem for that presentation.
Sutherland also proves its analogue in HOL4~\cite{suth}. Thus
declarative rules and a higher-order target each have direct
precedents. Our subject is the particular combination of rules in
Part~I and the construction that realizes them, including the
treatment of nested mutual declarations.

Sutherland's \textit{con-leche-hol}~\cite{suth} carries the checker
question into HOL4. Its definitions translate elaborated Lean
declarations and its proofs are carried out in HOL4. Under a
set-theoretic hypothesis it obtains model existence and exclusion
of a declaration of type \texttt{False} for accepted streams of
parsed declarations. HOL4 and HOL Light are distinct systems.
Appendix~\ref{app:con} compares the input to each theorem. In
particular, independent checking in higher-order logic and the
use of a declarative specification both have precedents.

\papersub{The contribution of this construction}

The following example isolates the issue that drives much of the
proof. A rose tree has a constructor taking a list of trees. One can
try to define trees and lists of trees simultaneously. The second
family then comes with constructors and induction hypotheses, just
as desired. But an existing function on lists, such as reversal,
must already accept the children. An abstract isomorphism between
the fresh lists and the old lists would leave us with a coercion
absent from the source program.

There is a second difficulty. Suppose one field asks for a list of
trees at index \(b\) and another at index \(\mathsf{id}(b)\).
The two indices are convertible. Expansion can still distinguish
the written occurrences, with one induction method for the first
list and another for the second. A single empty list may yield
different answers in the two positions. We must therefore identify
the \emph{values} and retain the \emph{positions}. The numerical
example at the end of Section~6 makes this distinction observable.

Our contribution is the combination of the following constructions
in a single interpretation.
\begin{itemize}
\item A signature separates the use of a global operation from the
work of constructing it. The proof for terms assumes precisely its
public laws. The proof for histories supplies those laws, including
their behavior at later declarations and universe instances.
\item Simultaneous recursion is proved once. Smallness is proved
locally at a family and index. For nested declarations a comparison
restores the old carriers and operations while keeping distinct
recursion positions. For predicates, where proof values cannot
distinguish the positions, we follow the actual recursive premise
through the computations that expose it.
\item The same construction supports a quantified HOL theorem about
finite histories and an application to a particular proved formula.
The example \(P_0\) shows exactly which additional correspondences
turn the latter into a theorem about HOL numbers.
\end{itemize}
The proofs below establish these properties for the stated calculus.
The contribution lies in how they work together.

\clearpage
\papersub{Reading order and principal results}
Part~I gives the syntax and judgments (S1--S2), declarations and
their checks (S3), conversion (S4), primitives (S5) and provenance
of the guards (S6). Part~II starts with a guide to the proof.
Its sections have ordinary numbers. Appendices~A and~B give proof
details and relate the written judgments to the HOL predicates.
Appendices~C and~D compare the source with Lean and \clc{}.
Appendix~E gives the formal conclusion and the scope of the
implementation audit. Appendix~F maps the numbered results to the
code, and Appendix~G prints the central definitions. The bibliography
links to publications and
to the two fixed source revisions used for the comparisons.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.54\linewidth}p{.34\linewidth}r@{}}
\hline
Question & Principal result & Page\\
\hline
What does a term proof need from a signature?
  & Theorem~\ref{relative}, relative soundness & \pageref{relative}\\
How do we define mutually dependent eliminators?
  & Theorem~\ref{fold}, recursion & \pageref{fold}\\
How small is one indexed carrier?
  & Proposition~\ref{direct}, direct families & \pageref{direct}\\
Why are the lists in the new induction the existing lists?
  & Theorem~\ref{restore}, data restoration & \pageref{restore}\\
What replaces constructor tags for proof-valued families?
  & Theorem~\ref{restore-pred}, predicate restoration & \pageref{restore-pred}\\
How does a checked history yield one model for every use?
  & Theorem~\ref{main} and Proposition~\ref{reduction} & \pageref{main}\\
Can one quantify over the level ceiling inside HOL?
  & Theorem~\ref{u-sound}, uniform soundness & \pageref{u-sound}\\
Can there be a closed proof of falsity?
  & Theorem~\ref{no-proof}, relative consistency & \pageref{no-proof}\\
What theorem does a proved formula give us?
  & Theorem~\ref{compile}, compilation & \pageref{compile}\\
How do several claims share a single validation?
  & Theorem~\ref{finite-claims}, joint finite claims & \pageref{finite-claims}\\
\hline
\end{tabular}
\end{center}

\paragraph{Injectivity and separation.}
The short proof for sort codes and decoded classes is
Corollary~\ref{sort-inj}. Corollary~\ref{src-sort} transfers it
to an equality in a realized context. Proposition~\ref{sep}
separates kinds of values and characterizes the product case.
Proposition~\ref{quot-relation} recovers a relation even when
taking its equivalence closure has lost information. The three
complete admission examples are in Section~\ref{tested-histories}.

\paragraph{Two ways to read the examples.}
To see why a soundness proof may have to reason about an impossible
context, follow the example of a predicate with a single recursive
constructor in Section~\ref{loop}. To see what the proof delivers in a
nonempty context, follow \(P_0\) to Section~\ref{walk}. The first
example tests a possible proof strategy. The second gives a complete
application, including the change of vocabulary at the end.

\clearpage
\begingroup
\normalsize\linespread{0.92}\selectfont
\tableofcontents
\endgroup
\clearpage

\partheading{Part I}{The bounded Lean source calculus}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{src.\arabic{section}}
\setcounter{section}{0}

\noindent
This specification defines the logical language of elaborated Lean declarations. Its
central judgment says that two expressions are definitionally equal \textbf{at a common
type}. Typing is the special case in which the expressions coincide. A declaration is
admitted by the rules below independently of any implementation of a checker, exporter
or model.

\paragraph{Reading the specification.}
We retain the rules and examples of the project source document.
Two conventions need precision when turning the prose into a
judgment. The word \emph{nonrecursive} below refers to the admitted
field classification of a particular member. Also, the word
\emph{designated} leaves a choice of primitive declarations.
We specify the instance to which the interpretation theorem applies
in Sections~S3--S5. In particular the theorem does not range over
arbitrary choices of transparent implementations. This distinction
matters even in the absence of axioms. We use \(N\) consistently
for the numerical ceiling.

The calculus is declarative. Definitional equality is transitive, universe equations
hold under every assignment, and a ground derivation has a fixed universe assignment
{\small\ttfamily \ensuremath{\rho}} and a finite ceiling {\small\ttfamily N}.

Three checks are especially important when interpreting a nested declaration.
\hyperlink{src-guard-k52}{\textbf{K.52}} checks the arguments fixed for an earlier
family before any index is supplied. \hyperlink{src-guard-u4}{\textbf{U4}} lets us
describe the shape of a constructor independently of its recursive values.
\hyperlink{src-guard-q1}{\textbf{Q1}} compares the result universes of the families
sharing an eliminator. The \hyperlink{src-guide-to-the-guards}{guide to the guards}
identifies the source of each special condition and the choices made in stating it
here.

\paragraph{Reading a block for the first time.}
A constructor builds a value. A recursor describes how to use it.
For instance, suppose a family \(\mathsf{Vec}\,A\,n\) has an empty
constructor at length zero and a constructor that attaches
\(x:A\) to \(v:\mathsf{Vec}\,A\,n\) to get a vector at length \(n+1\).
Throughout this definition \(A\) is a \emph{parameter} and \(n\)
is an \emph{index}. In an induction the desired answer type
\(M(n,v)\) is the \emph{motive}. The two cases are its
\emph{methods}. The second method gets the fields and an answer
of type \(M(n,v)\) for the tail. The vector on which we run the
induction is the \emph{major premise}. A \emph{row} gives the
computation when that vector is built by a particular constructor.

For a mutual family there is one such operation for each component.
These operations are called \emph{peers}. When trees use lists of
trees, expansion temporarily includes a list component taken from
an earlier declaration. This is an \emph{outside component}. The
fixed prefix of \(\mathsf{Vec}\,A\,n\) is \(\mathsf{Vec}\,A\).
A check on that prefix and a check on the varying argument \(n\)
answer different questions. Section~S3 follows this distinction
through the construction of the peers.

\paragraph{Status of the text and references.}
Sections~S1--S5 present the complete rules, commentary and examples
of the project's \texttt{lean-source-calculus.md} with typography
and internal references adapted to this paper. Part~I fixes the
specification used here. In particular the ground notation in the
archive is read with written levels intact, as made precise in S1.1.
We make the
interpretation of nonrecursiveness explicit in Sections~S3 and~S4
and specify the primitive instance in Section~S5. In particular
the designation certificates are a choice for this theorem. The
guide in S6 adds no premises. The markers
\textsf{L} and \textsf{C} next to a file and line range refer to
the pinned Lean kernel or Prelude~\cite{kernel} and the pinned
\clc{} sources~\cite{con}, respectively. Each links to the code.
The rule here determines its mathematical force.
In linear syntax a suffix after an underscore is a subscript.
The ceiling is \(N\). An overbar denotes a tuple.

\section[Expressions and judgments]{Expressions, levels and judgments}\label{src:1-expressions-levels-and-judgments}
\hypertarget{src-1-expressions-levels-and-judgments}{}\nopagebreak[4]

\[
\begin{aligned}
\ell &::= 0 \mid u \mid \mathsf{succ}\,\ell
 \mid \mathsf{max}\,\ell\,\ell \mid \mathsf{imax}\,\ell\,\ell\\
t &::= x \mid \Sort\,\ell \mid c.\{\ell_1,\ldots,\ell_k\}
 \mid f\,a \mid \lambda x:A,\,t \mid \Pi x:A,\,B\\
 &\phantom{{}::={}}{}\mid \mathsf{let}\ x:A:=v\ \mathsf{in}\ t
 \mid \mathsf{proj}[S,i]\,t \mid \mathsf{numeral}(k) \mid \mathsf{string}(\mathit{bytes})\\
\Gamma &::= \cdot \mid \Gamma,x:A \mid \Gamma,x:A:=v
\end{aligned}
\]

Here {\small\ttfamily u} ranges over scoped universe parameters, {\small\ttfamily x}
over local variables and {\small\ttfamily c} over declared constants. All names are
resolved. Binders are considered up to renaming, and substitution {\small\ttfamily
B[a/x]} avoids capture. A telescope is a sequence of binders in which each type may
refer to earlier binders. A bar denotes an ordered tuple. Application associates to the
left. Write {\small\ttfamily A \ensuremath{\to} B} for a nondependent product,
{\small\ttfamily Prop} for {\small\ttfamily Sort 0} and {\small\ttfamily Type u} for
{\small\ttfamily Sort (\allowbreak{}succ u)}. Write {\small\ttfamily Type} for
{\small\ttfamily Type 0}.

\subsection{Ground instantiation and fixed parameters}
\hypertarget{src-ground-instantiation-and-fixed-parameters}{}\nopagebreak[4]

An assignment {\small\ttfamily \ensuremath{\rho}} maps the universe parameters in scope
to natural numbers. Extend it to levels by interpreting zero, successor and maximum in
the natural numbers, with

\[
\imx(i,0)=0,\qquad \imx(i,j)=\max(i,j)\quad\text{when }j>0.
\]

Write {\small\ttfamily \ensuremath{\ell} \ensuremath{\approx}
\ensuremath{\ell}\ensuremath{{}^\prime}} when {\small\ttfamily
\ensuremath{\sigma}(\allowbreak{}\ensuremath{\ell}) =
\ensuremath{\sigma}(\allowbreak{}\ensuremath{\ell}\ensuremath{{}^\prime})} \textbf{for
every} assignment {\small\ttfamily \ensuremath{\sigma}} in the common scope, including
assignments containing zeros. Define {\small\ttfamily \ensuremath{\ell}
\ensuremath{\preccurlyeq} \ensuremath{\ell}\ensuremath{{}^\prime}} analogously with
{\small\ttfamily \ensuremath{\leq}}. Thus {\small\ttfamily imax u v
\ensuremath{\approx} imax (\allowbreak{}imax u v) v}. Agreement at one assignment alone
cannot establish a universe equation.

Let \(\Delta\) be the ordered history and \(E\) its environment.
The objects of judgment are \emph{written} expressions, with their
scoped level expressions intact. The arity \(m\) gives the number
of universe parameters in scope. Write
\[
  E\mid\Gamma\vdash^{m}_{\rho,N}s\equiv t:A
  \qquad
  (\rho:\{0,\ldots,m-1\}\longrightarrow\mathbb N,\quad N\in\mathbb N).
\]
A ground judgment has fixed side parameters. There is no operation
of replacing the levels in the judgment by their numerical values.
In HOL we extend assignments to total functions, with only the scoped
entries significant. Evaluation supplies bounds, keys of checked
instances and the values for explicitly numerical tests.

At \(c.\{\bar\ell\}\) substitute the caller's \emph{expressions}
\(\bar\ell\) for the declaration's formal parameters. Each argument
must evaluate to at most \(N\), and the numerical instance must be
available. The declaration has its own validation. For example,
at \(\rho(u)=\rho(v)=3\) and \(N\ge4\) one can compare each of
\(\Sort\,u,\Sort\,v,\Sort\,3\) with itself. To compare the first two
by the sort rule one needs \(u\approx v\), which fails at \(u=0,v=1\).
Keeping just the numerical annotations would change the rule.

\subsection{Ground judgment notation}
\hypertarget{src-ground-judgment-notation}{}\nopagebreak[4]

All premises of a ground term rule share \(m,\rho,N\).
We often omit these parameters and \(E\). Throughout Part~I
letters in sort annotations stand for level expressions. Any bound
on one of them refers to its evaluation. A literal numeral denotes
the corresponding closed level.

\begin{ruleditems}{Judgment\quad /\quad Meaning}
\item {\small\ttfamily \ensuremath{\Delta} \ensuremath{\Vdash}\ensuremath{{}_{N}}
E}\enspace The admitted history has environment {\small\ttfamily E}.
\item {\small\ttfamily E \ensuremath{\vdash}\ensuremath{{}_{N}} \ensuremath{\Gamma}
ctx}\enspace The local context is well formed over {\small\ttfamily E}.
\item {\small\ttfamily \ensuremath{\Gamma} \ensuremath{\vdash} s \ensuremath{\equiv} t
: A}\enspace The expressions are definitionally equal at type {\small\ttfamily A}.
\item {\small\ttfamily \ensuremath{\Gamma} \ensuremath{\vdash} t : A}\enspace
Abbreviation for {\small\ttfamily \ensuremath{\Gamma} \ensuremath{\vdash} t
\ensuremath{\equiv} t : A}.
\item \(\Gamma\vdash A\ \mathsf{type}\)\enspace There is a derivation
\(\Gamma\vdash A:\Sort\,\ell\) for some \(\ell\) with \(\rho(\ell)\le N\).
\item {\small\ttfamily field\ensuremath{{}_{i}}(\allowbreak{}t)
\ensuremath{\Rightarrow} T}\enspace The remaining constructor telescope for projection
from {\small\ttfamily t} at position {\small\ttfamily i} is {\small\ttfamily T}.
\end{ruleditems}

These are least judgments. Ground trees are finite. Admission of
their environment can involve universally quantified conditions. Term and
field rules require a valid context in an admitted environment or the explicitly scoped
temporary environment of a block. A term equality supplies the two endpoint typings by
symmetry and transitivity. Scope, order of binders and equality at a common classifier
are part of each premise.

\subsection{What the judgment A type means}
\hypertarget{src-what-the-judgment-a-type-means}{}\nopagebreak[4]

For a specified classifier {\small\ttfamily Sort \ensuremath{\ell}} the ground witness
in {\small\ttfamily A type} is {\small\ttfamily i =
\ensuremath{\rho}(\allowbreak{}\ensuremath{\ell}) \ensuremath{\leq} N}. The full
derivation must fit the same ceiling. In particular {\small\ttfamily Sort
(\allowbreak{}N\ensuremath{-}1) : Sort N} is available for positive {\small\ttfamily
N}. Taking {\small\ttfamily Sort N} itself as the subject of the sort rule requires a
larger ceiling. A classifier need not itself be typable at the same ceiling. At zero
the empty history and context are valid and the sort rule has no instance.

\subsection{Polymorphic claims and assignment-dependent ceilings}
\hypertarget{src-polymorphic-claims-and-assignment-dependent-ceilings}{}\nopagebreak[4]

For a fixed finite claim {\small\ttfamily J} including its declarations and
dependencies, number its scoped parameters {\small\ttfamily
u\ensuremath{{}_{0}},\allowbreak{}u\ensuremath{{}_{1}},\allowbreak{}\ensuremath{\ldots}}.
Let {\small\ttfamily FS} consist of assignments that are zero beyond some finite
position. The polymorphic claim means

\[
 \forall\rho\in\mathsf{FS}.\ \exists B\in\NN.\ \forall N\ge B.\
       J\ \text{holds at }(\rho,N).
\]

An arbitrary assignment agrees with one in {\small\ttfamily FS} on all parameters of
this claim. Their values are unbounded. For {\small\ttfamily Sort u : Sort
(\allowbreak{}succ u)} one may take {\small\ttfamily B =
\ensuremath{\rho}(\allowbreak{}u)+1}. Raising the ceiling leaves the level values and
the source witnesses unchanged. It relaxes only numerical bounds. All dependencies,
intermediate classifiers and local formation premises count towards the bound.

\section{Typing}\label{src:2-typing}
\hypertarget{src-2-typing}{}\nopagebreak[4]

\subsection{Contexts, variables, constants and sorts}
\hypertarget{src-contexts-variables-constants-and-sorts}{}\nopagebreak[4]

The empty context is valid over an admitted environment. To extend a valid
{\small\ttfamily \ensuremath{\Gamma}} by a fresh assumption {\small\ttfamily x : A}
require {\small\ttfamily \ensuremath{\Gamma} \ensuremath{\vdash} A type}. For a local
definition {\small\ttfamily x : A := v} also require {\small\ttfamily
\ensuremath{\Gamma} \ensuremath{\vdash} v : A}. When looking
up an earlier entry, lift its stored expressions across intervening
binders. This is local lookup. The list of rules includes no
general inference of weakening an arbitrary derivation. A local
definition supplies the equation \(x\equiv v:A\) there.

\begin{ruleditems}{Rule\quad /\quad Premises}
\item \textbf{Variable}\enspace An entry for {\small\ttfamily x} has weakened type
{\small\ttfamily A}.\par\nobreak\hspace*{1em}{\small\sffamily Conclusion in
{\small\ttfamily \ensuremath{\Gamma}}}\enspace {\small\ttfamily x : A}
\item \textbf{Sort}\enspace {\small\ttfamily \ensuremath{\ell} \ensuremath{\approx}
\ensuremath{\ell}\ensuremath{{}^\prime}} and {\small\ttfamily
\ensuremath{\rho}(\allowbreak{}\ensuremath{\ell}) <
N}.\par\nobreak\hspace*{1em}{\small\sffamily Conclusion in {\small\ttfamily
\ensuremath{\Gamma}}}\enspace {\small\ttfamily Sort \ensuremath{\ell}
\ensuremath{\equiv} Sort \ensuremath{\ell}\ensuremath{{}^\prime} : Sort
(\allowbreak{}succ \ensuremath{\ell})}
\item \textbf{Constant}\enspace {\small\ttfamily c.\allowbreak{}\{\ensuremath{\bar u}\}
: A} is declared, both level lists have the right arity and scope, their instances fit
{\small\ttfamily N} and {\small\ttfamily \ensuremath{\bar{\ell}} \ensuremath{\approx}
\ensuremath{\bar{\ell}}\ensuremath{{}^\prime}}
componentwise.\par\nobreak\hspace*{1em}{\small\sffamily Conclusion in {\small\ttfamily
\ensuremath{\Gamma}}}\enspace {\small\ttfamily
c.\allowbreak{}\{\ensuremath{\bar{\ell}}\} \ensuremath{\equiv}
c.\allowbreak{}\{\ensuremath{\bar{\ell}}\ensuremath{{}^\prime}\} :
A[\ensuremath{\bar{\ell}}/\ensuremath{\bar u}]}
\end{ruleditems}

Universes are noncumulative. An inequality of levels does not convert a term at one sort to a term at another.

\subsection{Products, functions and application}
\hypertarget{src-products-functions-and-application}{}\nopagebreak[4]

In these displays \(\rho(\ell),\rho(h)\le N\). The left domain
fixes the common context for the body comparison.

\[
\begin{gathered}
\frac{\Gamma\vdash A\equiv A':\Sort\,\ell\qquad
      \Gamma,x:A\vdash B\equiv B':\Sort\,h}
     {\Gamma\vdash(\Pi x:A,\,B)\equiv(\Pi x:A',\,B'):\Sort\,(\imx\,\ell\,h)}
   \quad\text{\textsc{Product}}\\[1.2em]
\frac{\Gamma\vdash A\equiv A':\Sort\,\ell\quad
      \Gamma,x:A\vdash B:\Sort\,h\quad\Gamma,x:A\vdash b\equiv b':B}
     {\Gamma\vdash(\lambda x:A,\,b)\equiv(\lambda x:A',\,b'):\Pi x:A,\,B}
   \quad\text{\textsc{Lambda}}\\[1.2em]
\frac{\begin{gathered}
 \Gamma\vdash A:\Sort\,\ell\qquad \Gamma,x:A\vdash B:\Sort\,h\\
 \Gamma\vdash f\equiv g:\Pi x:A,\,B\qquad\Gamma\vdash a\equiv a':A
 \end{gathered}}
 {\Gamma\vdash f\,a\equiv g\,a':B[a/x]}
   \quad\text{\textsc{Application}}
\end{gathered}
\]

An application uses the result type instantiated at the left argument. Retain both
formation premises even when the function type is exposed by conversion. More
generally, checking an argument list against a telescope means checking each successive
application at its current product, checking the argument at that domain, then
substituting it in the remaining type. Partial applications use the same rule.

Products into {\small\ttfamily Prop} remain in {\small\ttfamily Prop} for any admitted
domain. For example {\small\ttfamily \ensuremath{\lambda} P:Prop,\allowbreak{}
\ensuremath{\lambda} p:P,\allowbreak{} p} has type {\small\ttfamily \ensuremath{\Pi}
P:Prop,\allowbreak{} P \ensuremath{\to} P} at ceiling 1.

\subsection{Changing types and checking a let}
\hypertarget{src-changing-types-and-checking-a-let}{}\nopagebreak[4]

\[
\begin{gathered}
\frac{\Gamma\vdash s\equiv t:A\qquad\Gamma\vdash A\equiv B:\Sort\,\ell}
 {\Gamma\vdash s\equiv t:B}
 \quad\text{\textsc{Conversion}}\\[1.2em]
\frac{\Gamma\vdash A:\Sort\,\ell\qquad\Gamma\vdash v:A\qquad
      \Gamma,x:A:=v\vdash b:B}
 {\Gamma\vdash(\mathsf{let}\ x:A:=v\ \mathsf{in}\ b):B[v/x]}
 \quad\text{\textsc{Let}}
\end{gathered}
\]

The body may use the local unfolding. In {\small\ttfamily P : Prop,\allowbreak{} h :
P}, the expression {\small\ttfamily let X : Prop := P in
(\allowbreak{}\ensuremath{\lambda} y:X,\allowbreak{} y) h} has type {\small\ttfamily P}
because {\small\ttfamily X \ensuremath{\equiv} P : Prop} inside the let.

\section{Environments}\label{src:3-environments}
\hypertarget{src-3-environments}{}\nopagebreak[4]

An environment is an ordered sequence of declarations. The empty history admits the
empty environment. Each extension checks fresh, distinct names, scoped universe
parameters and closed expressions in the preceding environment. Earlier names keep
their meanings. The new public entries are either one ordinary declaration, one
complete inductive block or an instance of a primitive scheme in Section~S5. Equations
are available only for the declarations and universe instances that supply them.

\begin{ruleditems}{Ordinary declaration\quad /\quad Premises over the preceding environment}
\item Axiom {\small\ttfamily c : A}\enspace {\small\ttfamily A
type}\par\nobreak\hspace*{1em}{\small\sffamily Public operation}\enspace Lookup at
{\small\ttfamily A}.
\item Transparent definition {\small\ttfamily c : A := b}\enspace {\small\ttfamily A
type} and {\small\ttfamily b : A}\par\nobreak\hspace*{1em}{\small\sffamily Public
operation}\enspace Lookup and unfolding at {\small\ttfamily A}.
\item Opaque definition {\small\ttfamily c : A := b}\enspace {\small\ttfamily A type}
and {\small\ttfamily b : A}\par\nobreak\hspace*{1em}{\small\sffamily Public
operation}\enspace Lookup at {\small\ttfamily A} with a sealed body.
\item Theorem {\small\ttfamily c : P := p}\enspace {\small\ttfamily P : Prop} and
{\small\ttfamily p : P}\par\nobreak\hspace*{1em}{\small\sffamily Public
operation}\enspace Lookup at {\small\ttfamily P} with a sealed proof.
\end{ruleditems}

Primitive roles belong to declaration identities. A name or type
alone confers no computation equations. The designated inductives
are checked as blocks. A primitive scheme introduced with a fresh
name must have the stated type and an unused role. A transparent
body must also pass the ordinary declaration checks and the
designation test in Section~S5.3. Ordinary transparent definitions
are unaffected.

Axioms are explicit assumptions. No equality rule follows simply from declaring a constant of an identity type.

\subsection{Families and constructors}
\hypertarget{src-families-and-constructors}{}\nopagebreak[4]

One block declares a nonempty ordered list of families, their constructors and their
generated recursors. Its parameters {\small\ttfamily \ensuremath{\bar{p}} : P} form a
shared dependent telescope. Family {\small\ttfamily a} has its own index telescope
{\small\ttfamily I\ensuremath{{}_{a}}(\allowbreak{}\ensuremath{\bar{p}})}. In the
following schema {\small\ttfamily \ensuremath{\Pi}} over an empty telescope is the
identity.

\[
\begin{aligned}
F_a &:\Pi(\bar p:P)\,(\bar i:I_a(\bar p)),\,\Sort\,h\\
C &:\Pi(\bar p:P)\,(\bar x:D_C(\bar p)),\,F_a\,\bar p\,\bar r_C(\bar p,\bar x)
\end{aligned}
\]

\begin{enumerate}\setlength{\itemsep}{.3em}

\item \textbf{Header agreement.} Check the headers over the predecessor
{\small\ttfamily E}, including the formation of each binder. The families share
universe parameters and universally equal result levels. Compare corresponding
parameter domains by typed definitional equality under the preceding parameters. Index
telescopes can have different lengths, including zero.

\item \textbf{Constructor typing and size.} Temporarily assume the original headers at
their declared types. Call this environment {\small\ttfamily \ensuremath{E_{\rm sig}}}.
Check each constructor's parameter prefix against the shared one by typed comparison.
Check all fields in order, then the saturated result at its declared owner with the
common universe instance and the parameter variables unchanged. Result indices may
depend on fields. Require the tail after parameters to have type {\small\ttfamily Sort
h}. For a field whose type has sort {\small\ttfamily Sort d}, require {\small\ttfamily
d \ensuremath{\preccurlyeq} h} unless {\small\ttfamily h \ensuremath{\approx} 0}. This
size check excludes the shared parameters. A family may have no constructors.

\item \textbf{Expansion.} Apply the nested expansion and positivity rules below. Check
all expanded headers over {\small\ttfamily E} by the same header test. Write
{\small\ttfamily \ensuremath{E_{\rm exp}}} for {\small\ttfamily E} extended by these
headers, including the fresh copies. Check the expanded constructors over
{\small\ttfamily \ensuremath{E_{\rm exp}}} by the same constructor test, including
every successive family application. In both {\small\ttfamily \ensuremath{E_{\rm sig}}}
and {\small\ttfamily \ensuremath{E_{\rm exp}}} each temporary header provides only its
type.

\item \textbf{Public restoration.} Restore the original family and constructor
expressions and check the recursor groups in their public vocabulary. Admit the
original headers, constructors and complete groups together, in that order. Internal
checks expose no partially declared block to another transaction.

\end{enumerate}

The parameter count belongs to the declaration. It determines the split between fixed
arguments and indices, and between constructor parameters and fields. It cannot be
inferred from the final type alone.

The sort of the constructor tail follows from the field bounds. Starting with the
result in {\small\ttfamily Sort h}, each preceding field gives {\small\ttfamily imax d
h \ensuremath{\approx} h} by the product rule, either because {\small\ttfamily h
\ensuremath{\approx} 0} or because {\small\ttfamily d \ensuremath{\preccurlyeq} h}.

\subsection{Nested expansion}
\hypertarget{src-nested-expansion}{}\nopagebreak[4]

Start with the written constructor telescopes after the common parameters. Identify
nested applications \textbf{before} reducing field types for positivity. Use the
following closure, starting with just the declared families.

\begin{enumerate}\setlength{\itemsep}{.3em}

\item \textbf{Nested occurrence and scope.} Visit the declared families and their
constructors in declaration order. Visit applications from the outside in, reading
arguments from left to right. A nested instance is an application {\small\ttfamily J
\ensuremath{\bar{q}} \ensuremath{\bar{j}}} of an earlier inductive family whose full
parameter list {\small\ttfamily \ensuremath{\bar{q}}} contains a family being defined.
Here {\small\ttfamily \ensuremath{\bar{j}}} denotes the remaining arguments. The fixed
arguments {\small\ttfamily \ensuremath{\bar{q}}} may depend on the block parameters.
They must be independent of local constructor fields and of binders introduced inside a
field. The varying indices are checked separately.

\item \textbf{Instance identity.} Use the earlier declaration, its universe arguments
and the written fixed arguments in the common parameter context to identify the
instance. Share structurally identical instances after renaming binders. Keep the
member and the chosen position for each occurrence. Distinct specializations can
require distinct motives even if their carrier types are definitionally equal. Indices
select fibers of that instance.

\item \textbf{Whole-group specialization.} For a new instance, apply
\hyperlink{src-guard-k52}{K.52} to \textbf{every member} of the earlier mutual block.
Specialize all their constructors at the same universe and parameter arguments. Give
each copy the current block parameters followed by its own specialized indices. Check
the resulting header by \hyperlink{src-guard-n2}{N2} and \hyperlink{src-guard-n3}{N3}.
Replace the application by the selected copy at {\small\ttfamily \ensuremath{\bar{p}}}
and {\small\ttfamily \ensuremath{\bar{j}}}. Retain the inverse replacement for the
family, the corresponding constructors and their arguments.

\item \textbf{Finite closure.} Process the specialized constructor telescopes in turn,
including further nesting exposed by substitution. Reuse the registered copies on
recursive returns. Take the finite closure generated by these steps, with no unrelated
families, no omitted siblings and no fixed depth bound. Add groups in order of
discovery, preserving the earlier block's member and constructor order.

\end{enumerate}

An earlier type appearing without a recursive occurrence in its parameters does not by
itself create an auxiliary. In {\small\ttfamily List \ensuremath{\alpha}
\ensuremath{\to} List (\allowbreak{}Tree \ensuremath{\alpha}) \ensuremath{\to} Tree
\ensuremath{\alpha}} only the second field induces a list motive. In {\small\ttfamily
List (\allowbreak{}List T)} the outer and inner lists induce separate motives. An
occurrence of {\small\ttfamily T} solely in an earlier family's index does not license
a nested copy.

\hypertarget{src-guard-k52}{}\nopagebreak[4]

\subsection{K.52 --- Typing the fixed prefix in the common parameter context}
\hypertarget{src-k52--typing-the-fixed-prefix-in-the-common-parameter-context}{}\nopagebreak[4]

When we replace {\small\ttfamily J \ensuremath{\bar{q}} \ensuremath{\bar{j}}} by a copy
applied to {\small\ttfamily \ensuremath{\bar{p}}} and {\small\ttfamily
\ensuremath{\bar{j}}}, the arguments {\small\ttfamily \ensuremath{\bar{q}}} disappear
from that application. We need to know that {\small\ttfamily J \ensuremath{\bar{q}}}
itself is well typed, even if some parameter tuple admits no index tuple or no values
for the constructor fields.

Let {\small\ttfamily \ensuremath{\Gamma}\ensuremath{{}_{p}} =
(\allowbreak{}\ensuremath{\bar{p}} : P)} be the shared telescope from the first
original header. Use its variables in place of each constructor's parameter binders.
Write the fixed arguments in the original vocabulary, undoing any private replacements.
For each member {\small\ttfamily J}, instantiate its universe parameters at the
recorded levels {\small\ttfamily \ensuremath{\bar{\ell}}} and write its type as

\[
 J.\{\bar\ell\}:\Pi(z_1:A_1)\dots
 (z_m:A_m(z_1,\ldots,z_{m-1}))\,(\bar j:I(\bar z)),\,\Sort\,s .
\]

Supply the {\small\ttfamily m} fixed arguments. At position {\small\ttfamily r} let
{\small\ttfamily \ensuremath{\sigma}\ensuremath{{}_{r}}} substitute {\small\ttfamily
q\ensuremath{{}_{1}},\allowbreak{}\ensuremath{\ldots},\allowbreak{}q\ensuremath{{}_{r-1}}}
for the preceding binders {\small\ttfamily
z\ensuremath{{}_{1}},\allowbreak{}\ensuremath{\ldots},\allowbreak{}z\ensuremath{{}_{r-1}}}.
Require the first judgment below at every position, with the formation and application
premises of Section~S2. The second judgment is the result after {\small\ttfamily m}
applications.

\[
\begin{aligned}
 E_{\rm sig}\mid\Gamma_p&\vdash_N q_r:A_r[\sigma_r]
                      &&(1\le r\le m)\\
 E_{\rm sig}\mid\Gamma_p&\vdash_N J.\{\bar\ell\}\,\bar q:
        \Pi(\bar j:I(\bar q)),\,\Sort\,s
\end{aligned}
\]

\textbf{Available declarations.} Use only the predecessor and the original family
headers. No new constructor, projection, recursor or computation rule is available.
Keep the prefix judgment with the specialization. A repeated occurrence uses the same
judgment. Check the actual indices separately where the occurrence appears. Absence of
a free field variable settles scope alone.

\textbf{Example.} Let {\small\ttfamily Slot (\allowbreak{}A : Type) (\allowbreak{}a :
A) (\allowbreak{}X : Type) : Nat \ensuremath{\to} Type} be an earlier family. For
{\small\ttfamily T (\allowbreak{}n : Nat) : Type} consider a field {\small\ttfamily
Slot Nat n (\allowbreak{}T n) k} following a field {\small\ttfamily k : Nat}. In the
context {\small\ttfamily n : Nat} the prefix {\small\ttfamily Slot Nat n
(\allowbreak{}T n)} has type {\small\ttfamily Nat \ensuremath{\to} Type}. Substitution
of {\small\ttfamily Nat} for {\small\ttfamily A} makes the required type of
{\small\ttfamily a} be {\small\ttfamily Nat}. Using {\small\ttfamily false} for
{\small\ttfamily a} passes the scope test and fails K.52. Using {\small\ttfamily k} for
{\small\ttfamily a} fails the scope test even though {\small\ttfamily k} is a legal
index.

\textbf{Source.} Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1126-L1143}{opens
the first header\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1126--1143]}},
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1064-L1097}{records
the prefixes\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1064--1097]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1303-L1312}{checks
each prefix\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1303--1312]}} with {\small\ttfamily res.\allowbreak{}m\_params\_lctx}. Its
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L173-L187}{application
check\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, type\_checker.cpp 173--187]}}
substitutes each argument into the remaining type. Lean runs this check in the restored
global {\small\ttfamily new\_env}. The choice of {\small\ttfamily \ensuremath{E_{\rm
sig}}} here follows the staging of con-leche's
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/BlockTail.lean#L44-L62}{block
pass\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, BlockTail.lean 44--62]}}, which
uses family headers and
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L161-L172}{typed
variables for the families\nobreak\hspace{.25em}{\footnotesize\sffamily [C\,
Positivity.lean 161--172]}}. The name \textbf{K.52} comes from its
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L786-L803}{group
check\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, Positivity.lean 786--803]}}.
The
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L105-L143}{successive
argument checks\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, Positivity.lean
105--143]}} use each member's own telescope. The two global environments differ. No
general rule for dropping declarations from a derivation is assumed.

\subsection{Formation of a specialized header}
\hypertarget{src-formation-of-a-specialized-header}{}\nopagebreak[4]

Suppose K.52 gives the prefix {\small\ttfamily J \ensuremath{\bar{q}}} above. Its copy
will have header {\small\ttfamily \ensuremath{\Pi} (\allowbreak{}\ensuremath{\bar{p}} :
P) (\allowbreak{}\ensuremath{\bar{j}} :
I(\allowbreak{}\ensuremath{\bar{q}})),\allowbreak{} Sort s}. Apply the two parts of the
header test that matter for this specialization.

\hypertarget{src-guard-n2}{}\nopagebreak[4]

\textbf{N2 --- Index independence.} Require {\small\ttfamily E
\ensuremath{\vdash}\ensuremath{{}_{N}}
\ensuremath{\Gamma}\ensuremath{{}_{p}},\allowbreak{} \ensuremath{\bar{j}} :
I(\allowbreak{}\ensuremath{\bar{q}}) ctx}. Every index domain must form in the
predecessor over the common parameters and preceding indices. K.52 alone forms the
remaining telescope in the larger environment {\small\ttfamily \ensuremath{E_{\rm
sig}}}. For example, a family {\small\ttfamily AtValue (\allowbreak{}A : Type) : A
\ensuremath{\to} Type} gives a well-typed prefix {\small\ttfamily AtValue T} for a new
{\small\ttfamily T : Type}. Its copy would need an index binder of type
{\small\ttfamily T} before {\small\ttfamily T} was declared. That fails N2. By
contrast, the index domain of {\small\ttfamily Slot Nat n (\allowbreak{}T n)} is
{\small\ttfamily Nat}.

\hypertarget{src-guard-n3}{}\nopagebreak[4]

\textbf{N3 --- Result agreement.} Require {\small\ttfamily s \ensuremath{\approx} h}
after the recorded level substitution. Every copy joins the same mutual block, so this
is exactly the header comparison with the first original family. Its consequence for an
outside recursor is \hyperlink{src-guard-q1}{Q1}.

\textbf{Source.} Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1086-L1097}{forms
each copy\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp 1086--1097]}}
and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L856-L868}{checks
the headers before extending the
environment\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
856--868]}}. Con-leche calls the corresponding tests
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L591-L633}{N2
and N3\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, Positivity.lean 591--633]}}.
Its N2 tests for occurrences, and its N3 uses symbolic level comparison. The rules here
state formation and universal equality in the language of Sections~S1--S2.

\subsection{Weak-head computation}
\hypertarget{src-weak-head-computation}{}\nopagebreak[4]

A constructor field may be written as {\small\ttfamily choose T}. To decide whether
this field supplies an induction hypothesis we must know how {\small\ttfamily choose}
computes. The judgment below specifies which computations can expose a recursive
occurrence. It leaves the full \hyperlink{src-4-definitional-equality}{typed equality}
available for checking types.

\[
\begin{aligned}
 E\mid\Gamma\vdash_N t&\xrightarrow{\rm wh}u:A
       &&\text{one weak-head step}\\
 E\mid\Gamma\vdash_N t&\xrightarrow{\rm wh}{}^*u:A
       &&\text{a finite sequence, possibly empty}
\end{aligned}
\]

The one-step judgment is the least relation generated by the principal steps and
contexts below. Each step carries a derivation of {\small\ttfamily E \ensuremath{\mid}
\ensuremath{\Gamma} \ensuremath{\vdash}\ensuremath{{}_{N}} t \ensuremath{\equiv} u : A}
using the indicated law, its typing premises and the appropriate congruences. Align
dependent classifiers by typed conversion. Each prefix of an application must type
check. For a sequence keep a common classifier, using conversion where necessary. In
particular

\[
\frac{\Gamma\vdash t\xrightarrow{\rm wh}{}^*u:A}
     {\Gamma\vdash t\equiv u:A}\, .
\]

This implication follows by induction on the sequence using transitivity. An equality
proof alone gives no step. In a temporary environment the new headers have only their
types. The head rules for global operations use the predecessor.

\subsubsection{Principal steps}
\hypertarget{src-principal-steps}{}\nopagebreak[4]

\begin{itemize}\setlength{\itemsep}{.3em}

\item Contract a \ensuremath{\beta}-redex or a let by capture-avoiding substitution.
Unfold a local definition in its scope or a transparent declaration at the given
instance. Opaque names have no unfolding step.

\item On a fully supplied recursor with an exposed constructor, select the owner's
\hyperlink{src-constructor-computation}{generated row}. Use the parameters, motives and
methods from the recursor and the actual fields from the constructor. Check the two
lists of arguments, including the index comparisons. The right side is the generated
expression. The typed comparison that validates a stored row gives no choice of a
different right side here.

\item Select a legal field of an exposed constructor by the
\hyperlink{src-projection-typing-and-conversion}{projection rule}. Contract the two
primitive \hyperlink{src-quotients}{quotient equations} from left to right when the
major premise is an exposed quotient constructor.

\item Expose {\small\ttfamily numeral(\allowbreak{}0)} as {\small\ttfamily zero},
{\small\ttfamily numeral(\allowbreak{}k+1)} as {\small\ttfamily succ
(\allowbreak{}numeral(\allowbreak{}k))}, and a string literal by the expression in
\hyperlink{src-literals}{Section~S5}. A numeral and its finite constructor spelling can
be read as the same numeral for a numerical pattern. There is no reverse packing step.

\item Apply a \hyperlink{src-natural-number-computation}{numerical computation} on two
numerals or an open equation from left to right when its displayed constructor patterns
match. For an arithmetic name with a transparent body, unfolding is also available. The
primitive quotient operations have their own declarations. Constructors, recursors and
quotient primitives have no second, transparent body.

\item The following two rules also contract a recursor at its major premise. In both
cases use the very same row and typing checks as for \ensuremath{\iota}.

\end{itemize}

\textbf{K-like reduction.} The expanded block has one family, its result level is
universally zero, and it has a unique constructor with \textbf{no fields} after the
parameters. At the actual parameters the constructor must have the major's type,
including the indices, by typed conversion. For a major {\small\ttfamily h} at that
type the rule is

\[
 R\,\bar p\,M\,m\,\bar i\,h\xrightarrow{\rm wh} m .
\]

Proof irrelevance identifies {\small\ttfamily h} with the canonical constructor proof.
Application congruence and \ensuremath{\iota} give the displayed equality, with
conversion at the motive. A constructor with fields may qualify for elimination into
data and still have no K-like step.

\textbf{Structure contraction.} Suppose the major {\small\ttfamily z} belongs to a
nonrecursive, unindexed data family with one constructor, at a positive result level.
Require all the projections and the reconstruction judgment of
\hyperlink{src-projection-typing-and-conversion}{structure \ensuremath{\eta}}. Replace
the fields of the row, in order, by the projections of {\small\ttfamily z}. With one
motive and method and fields numbered from zero this reads

\[
 R\,\bar p\,M\,m\,z\xrightarrow{\rm wh} m\,z.0\,\ldots\,z.(k-1) .
\]

Here and in the reconstruction rule in Section~S4 the public test is
per original member of the block. In the expanded classification
every field of every constructor of that member must be ordinary.
Use the accepted exposures, including their permitted head steps.
The spelling of the field before reduction and the classifications
of other members do not decide this test. For contraction additionally
check that all fields of the \emph{selected expanded row} are ordinary.
Indeed a specialization may turn an ordinary parameter field into
a recursive field. The projection and typing evidence is still required.

For a group use the selected method with the full shared prefix. Check each projection
at its successively substituted type. There are no recursive fields in this row.
Structure \ensuremath{\eta}, congruence and \ensuremath{\iota} justify the step,
including the case of no fields.

\subsubsection{Where a step may occur}
\hypertarget{src-where-a-step-may-occur}{}\nopagebreak[4]

The one-hole contexts are generated by

\[
\begin{aligned}
 H &::= \square \mid H\,a \mid \mathsf{proj}[S,j]\,H
       \mid R_a\,\bar p\,\bar M\,\bar m\,\bar i\,H\\
 &\phantom{{}::={}}{}\mid\mathsf{Quot.lift}\,f\,h\,H
       \mid\mathsf{Quot.ind}\,P\,g\,H\\
 &\phantom{{}::={}}{}\mid\mathsf{op}\,(\mathsf{succ}^{k}\,H)\,t
       \mid\mathsf{op}\,t\,(\mathsf{succ}^{k}\,H)
\end{aligned}
\]

All suppressed parameters are fixed. The final two forms are for a designated numerical
operation inspecting a numerical argument. Here {\small\ttfamily k \ensuremath{\geq} 0}
and {\small\ttfamily succ\ensuremath{{}^{0}} H = H}. This permits recognition of a
numeral down its successor spine in that operand. In a recursor context the hole is
exactly the major premise. Extra arguments are left in place by {\small\ttfamily H a}.
Plug a principal contraction into a context only with the typed congruence and
conversion derivation for the entire step. For example, changing the major may change
the written result type.

There is no general argument context {\small\ttfamily f H}. A head step cannot enter a
binder, a branch awaiting selection or the parameters of a neutral family application.
Symmetry, transitivity, arbitrary proof replacement and \ensuremath{\eta}-expansion are
rules of equality. Only the directed contractions listed here are head computations. No
priority between applicable steps is required.

\subsubsection{Examples of recursive fields}
\hypertarget{src-examples-of-recursive-fields}{}\nopagebreak[4]

\begin{itemize}\setlength{\itemsep}{.3em}

\item Let {\small\ttfamily Flag : Prop} have a single constructor {\small\ttfamily yes
: Flag}. Take an opaque proof {\small\ttfamily f : Flag} and put {\small\ttfamily
choose P := Flag.\allowbreak{}rec (\allowbreak{}\ensuremath{\lambda} \_ => Prop) P f}.
K-like reduction exposes {\small\ttfamily P} without opening {\small\ttfamily f}. A
constructor {\small\ttfamily step : choose T \ensuremath{\to} T} therefore receives an
induction hypothesis for its argument. If this is the only constructor of
{\small\ttfamily T : Prop}, there is still no starting rule from which to derive
{\small\ttfamily T}.

\item Let {\small\ttfamily Pack} be a record with fields {\small\ttfamily a b : Prop}
and let {\small\ttfamily z : Pack} be opaque. The field type {\small\ttfamily
Pack.\allowbreak{}rec (\allowbreak{}\ensuremath{\lambda} \_ => Prop)
(\allowbreak{}\ensuremath{\lambda} a b => T) z} contracts to {\small\ttfamily
(\allowbreak{}\ensuremath{\lambda} a b => T) z.\allowbreak{}0 z.\allowbreak{}1} and
then to {\small\ttfamily T}. The method {\small\ttfamily \ensuremath{\lambda} a b => a}
instead leaves the projection {\small\ttfamily z.\allowbreak{}0}. On a constructor
{\small\ttfamily mk A B}, direct \ensuremath{\iota} and contraction through projections
both yield {\small\ttfamily A} when that projection is demanded.

\item Let {\small\ttfamily Tag : Prop \ensuremath{\to} Prop} have constructor
{\small\ttfamily mk : \ensuremath{\Pi} P:Prop,\allowbreak{} Tag P}, with
{\small\ttfamily P} an index. Let {\small\ttfamily wrap P : Tag P} be opaque and define
{\small\ttfamily read} by the recursor with {\small\ttfamily read P (\allowbreak{}mk P)
\ensuremath{\equiv} P}. Proof irrelevance and transitivity show {\small\ttfamily read P
(\allowbreak{}wrap P) \ensuremath{\equiv} P}. The constructor has a field. Thus
{\small\ttfamily read T (\allowbreak{}wrap T)} gets stuck with {\small\ttfamily T}
still inside the expression. It does not exhibit a positive recursive endpoint.

\end{itemize}

\subsection{Strict positivity}
\hypertarget{src-strict-positivity}{}\nopagebreak[4]

Let {\small\ttfamily S} contain all original and auxiliary families. For each
constructor field type {\small\ttfamily T} in the expanded block, give a finite typed
exposure {\small\ttfamily \ensuremath{\Gamma} \ensuremath{\vdash} T
\ensuremath{\xrightarrow{\rm wh}{}^*} U : Sort d} by the
\hyperlink{src-weak-head-computation}{head rules}. Apply the following test to the
exposed expression, written {\small\ttfamily T} again in the display. Stop at an
ordinary type as soon as it is free of {\small\ttfamily S}. In the product case start a
fresh exposure in the extended context. Use the selected occurrence from expansion when
the endpoint is a copy. The witness is one finite sequence at each step. No assertion
about termination of other paths is required.

\[
\begin{array}{@{}ll@{}}
\multicolumn{2}{@{}l}{\mathsf{positive}_S(T)}\\[2pt]
 T\text{ contains no occurrence of }S
     & \text{ordinary}\\
 T=\Pi x:B,\,D,\quad B\text{ contains no }S
     & \text{check }\mathsf{positive}_S(D)\text{ under }x:B\\
 T=F_a\,\bar p\,\bar i,\quad F_a\in S
     & \text{check the saturated endpoint}\\
 \text{otherwise} &\text{reject}
\end{array}
\]

An endpoint must use the block's universe arguments, the unchanged parameter variables
and well-typed indices free of occurrences of {\small\ttfamily S}. The same index
condition holds for a constructor result. Check occurrences against all members
together. Each field ending in a recursive endpoint has one target, including under any
telescope of function arguments. Reclassify fields after specializing an earlier
constructor. For example the head of a specialized list cons can itself become
recursive.

The choice of exposures fixes a field description in the
transaction, including its target and written index expressions.
Use that description consistently for compact comparison, method
types, recursor signatures and rows. Another valid description
can be submitted separately. No uniqueness of these data or
independence of all resulting signatures is assumed.
Thus {\small\ttfamily Nat \ensuremath{\to} T} is positive. Both {\small\ttfamily T
\ensuremath{\to} Nat} and {\small\ttfamily (\allowbreak{}T \ensuremath{\to} Nat)
\ensuremath{\to} Nat} fail the domain test. A parameter {\small\ttfamily G : Type
\ensuremath{\to} Type} supplies no inductive declaration justifying {\small\ttfamily G
T}. If {\small\ttfamily Contra \ensuremath{\alpha}} stores {\small\ttfamily
\ensuremath{\alpha} \ensuremath{\to} Nat}, expanding {\small\ttfamily Contra T}
exhibits the forbidden domain.

\hypertarget{src-guard-u4}{}\nopagebreak[4]

\subsection{U4 --- Compact constructor presentation}
\hypertarget{src-u4--compact-constructor-presentation}{}\nopagebreak[4]

Read each expanded constructor in two contexts. The full context contains the
parameters and all preceding fields. The compact context retains the parameters and the
ordinary fields, with their compact types. Under a recursive function field extend both
contexts with its current inputs. For each ordinary field domain, recursive input
domain and argument of a recursive or result family application, require a
representative {\small\ttfamily r} in the compact context using only earlier globals.
With {\small\ttfamily \ensuremath{\iota}} the weakening into the full context, require

\[
\begin{aligned}
 E\mid\Gamma_{\rm compact}&\vdash_N r:A_{\rm compact}\\
 E_{\rm exp}\mid\Gamma_{\rm full}&\vdash_N
               \mathit{original}\equiv\iota(r):A_{\rm full}.
\end{aligned}
\]

For domains the classifiers are the same sort. If the family level {\small\ttfamily
\ensuremath{\rho}(\allowbreak{}h)} is positive, the sort level of each ordinary field
domain and each recursive input domain must be at most {\small\ttfamily
\ensuremath{\rho}(\allowbreak{}h)}. For arguments, instantiate the classifiers in order
at their respective earlier arguments, using typed conversion in the full context. Thus
ordinary dependent fields such as {\small\ttfamily a : A,\allowbreak{} y : B a} are
allowed. A later type depending essentially on a recursive value fails the check. The
recursive value remains available to the constructor method and its induction
hypothesis.

Apply this rule to the expanded endpoint. The fixed arguments of the earlier family are
part of the specialization that created the copy. For example the endpoint for
{\small\ttfamily List (\allowbreak{}Tree \ensuremath{\alpha})} is the auxiliary applied
to {\small\ttfamily \ensuremath{\alpha}}. Requiring {\small\ttfamily Tree
\ensuremath{\alpha}} itself to be an earlier type would exclude the very occurrence
being expanded.

\textbf{Source.} Con-leche calls the
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L716-L724}{independence
test\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, Positivity.lean 716--724]}} U4
and applies it to
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L1026-L1055}{original
constructors as well as copies\nobreak\hspace{.25em}{\footnotesize\sffamily [C\,
Positivity.lean 1026--1055]}}. It looks for uses of a recursive field in the remaining
telescope after its positivity traversal. Here the witness is a typed comparison to a
representative in a smaller context. The size clause records the bounds on the domains
actually used, corresponding to con-leche's
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/BlockInstall.lean#L226-L247}{field
bounds after positivity\nobreak\hspace{.25em}{\footnotesize\sffamily [C\,
BlockInstall.lean 226--247]}}. Equivalence of these formulations is not assumed.

\hypertarget{src-guard-q1}{}\nopagebreak[4]

\subsection{Q1 --- Outside-component universe agreement}
\hypertarget{src-q1--outside-component-universe-agreement}{}\nopagebreak[4]

For each auxiliary whose original family belongs to an earlier block, instantiate that
family's result level at the selected universe arguments. Require its ground value to
equal the new block's result level {\small\ttfamily \ensuremath{\rho}(\allowbreak{}h)}.
This concerns the \textbf{family} universe. The motive has its own elimination level.
Q1 places no condition on an ordinary field such as {\small\ttfamily Nonempty Nat} in a
data constructor.

\textbf{Source and relation to N3.} Con-leche's
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/RecCheck.lean#L277-L290}{Q1
check\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, RecCheck.lean 277--290]}}
compares the instantiated family's result level with the block's when checking the
recursor's major premise. It uses a symbolic level comparison. Here Q1 records the
consequence needed at {\small\ttfamily \ensuremath{\rho}}. Indeed, if the copy's result
level is {\small\ttfamily s}, \hyperlink{src-guard-n3}{N3} gives {\small\ttfamily s
\ensuremath{\approx} h}, so {\small\ttfamily \ensuremath{\rho}(\allowbreak{}s) =
\ensuremath{\rho}(\allowbreak{}h)}. Every outside component in this calculus comes from
such a copy. Q1 therefore excludes no further blocks once expansion has passed.
Agreement at one assignment alone would not prove N3.

\subsection{Elimination into propositions and data}
\hypertarget{src-elimination-into-propositions-and-data}{}\nopagebreak[4]

Each group has one motive result level {\small\ttfamily v}. Every block permits small
elimination ({\small\ttfamily v = 0}). To permit arbitrary {\small\ttfamily v}, test
the original universe templates of the expanded declaration before choosing a ground
instance. Either of the following suffices.

\begin{itemize}\setlength{\itemsep}{.3em}

\item The common family level is positive under every assignment.

\item The expanded declaration has exactly one family. It is empty, or it has exactly
one constructor and \textbf{each} field after the parameters satisfies at least one of
the following tests in the constructor context.
\begin{itemize}
\item Its type is a proposition under every assignment. This is a typing judgment,
allowing constants, applications and dependent propositions.
\item The field variable itself is a whole argument in the list of result indices. A
proper subexpression of an index does not qualify.
\end{itemize}

\end{itemize}

Otherwise the only permitted motive result is {\small\ttfamily Prop}. Every
instantiated signature must fit the ceiling. In particular a motive ending in
{\small\ttfamily Sort v} requires {\small\ttfamily \ensuremath{\rho}(\allowbreak{}v) <
N}.

For example a field of type {\small\ttfamily True} is a proof. The constructor
{\small\ttfamily mk (\allowbreak{}n : Nat) : Token n} exposes {\small\ttfamily n} as an
index. Both singleton predicates permit large elimination. The constructor
{\small\ttfamily mk (\allowbreak{}n : Nat) : Hidden (\allowbreak{}n+1)} fails that
field test. The field of {\small\ttfamily Nonempty.\allowbreak{}\{u\}
\ensuremath{\alpha}} may hold data at some assignments, so specializing
{\small\ttfamily \ensuremath{\alpha}} to a proposition cannot grant it a large
eliminator.

\subsection{Recursors and primitive declarations}
\hypertarget{src-recursors-and-primitive-declarations}{}\nopagebreak[4]

A component is an original family or one of the selected copies. In public expressions
write {\small\ttfamily
X\ensuremath{{}_{a}}(\allowbreak{}\ensuremath{\bar{p}},\allowbreak{}\ensuremath{\bar{i}})
= F\ensuremath{{}_{a}} k\ensuremath{{}_{a}}(\allowbreak{}\ensuremath{\bar{p}})
\ensuremath{\bar{i}}} for its carrier. For an original member {\small\ttfamily
k\ensuremath{{}_{a}}(\allowbreak{}\ensuremath{\bar{p}}) = \ensuremath{\bar{p}}}. For a
copy {\small\ttfamily F\ensuremath{{}_{a}}} is the actual earlier family and
{\small\ttfamily k\ensuremath{{}_{a}}} supplies its fixed parameters in the common
context. Use the same replacement on its constructors. A peer is the recursor selecting
a particular component of this group.

Generate the following shared telescope, with one motive per component and one method
per component and constructor pair in that order. Preserve constructor order within
each component. Use the declaration's actual owner and constructor identity to
associate a method to a row in both directions. An empty component has a motive and a
peer but no methods.

\[
\begin{array}{@{}r@{\,}l@{}}
 M_a &:\Pi(\bar i:I_a(\bar p))\,(z:X_a(\bar p,\bar i)),\,\Sort\,v\\[4pt]
\multicolumn{2}{l}{\text{For a recursive field }x:\Pi(\bar y:B),\,X_b(\bar p,\bar j(\bar y))}\\
 \mathsf{IH}_x &:\Pi(\bar y:B),\,M_b\,\bar j(\bar y)\,(x\,\bar y)\\[4pt]
 m_{a,C} &:\Pi(\bar x:D_C)\,(\overline{\mathit{ih}}:\mathsf{IH}_C),\,
                 M_a\,\bar r_C\,(C\,k_a(\bar p)\,\bar x)\\[4pt]
 R_a &:\Pi(\bar p:P)\,(\bar M:\mathsf{Motives})\,(\bar m:\mathsf{Methods})\\
     &\phantom{{}:\Pi{}}(\bar i:I_a(\bar p))\,(z:X_a(\bar p,\bar i)),\,M_a\,\bar i\,z
\end{array}
\]

Here {\small\ttfamily D\_C} and {\small\ttfamily \ensuremath{\bar{r}}\_C} have the
indicated specialization, including substitution of the earlier fields. The method
receives all its fields first, then one hypothesis per recursive field in field order.
Ordinary fields contribute no hypothesis. A direct child uses an empty {\small\ttfamily
\ensuremath{\bar{y}}}. The occurrence determines {\small\ttfamily b} before any
conversion of its arguments.

Check the public signatures and every binder in its preceding context after the
constructors, before the group becomes available. Compare a stored signature with its
generated signature by typed definitional equality, including corresponding binder
domains and the whole type. Generate one computation row per constructor of the
selected component as in Section~S4. For this check give recursive calls the generated
peer signatures as local assumptions without computation rules. Check each argument in
order. A stored row must have the prescribed method, child selections, arguments and
arities. Require the generated body up to renaming and typed conversion at the
generated result type. Merely giving two bodies the same type cannot justify replacing
one with the other. No other recursive calls or fresh primitive equations are licensed.

Publish every peer with its group. Additional elimination-level instances use the same
scheme. A peer may occur partially applied in any later declaration. Only a complete
application through the major premise selects a computation row. Other primitive
declarations use the specific signatures and equations of Section~S5.

\section{Definitional equality}\label{src:4-definitional-equality}
\hypertarget{src-4-definitional-equality}{}\nopagebreak[4]

Definitional equality is the least typed equivalence closed under the congruences in
Section~S2, the projection rules below and the stated computation equations. In
particular, \textbf{transitivity is a rule}.

\[
\frac{\Gamma\vdash s\equiv t:A}{\Gamma\vdash t\equiv s:A}
\quad\text{\textsc{Symmetry}}
\qquad
\frac{\Gamma\vdash r\equiv s:A\qquad\Gamma\vdash s\equiv t:A}
     {\Gamma\vdash r\equiv t:A}
\quad\text{\textsc{Transitivity}}
\]

Reflexivity at {\small\ttfamily A} is exactly the typing judgment at {\small\ttfamily
A}. All three terms in transitivity share the same type, context, history, assignment
and ceiling. Use conversion explicitly to align classifiers. A proof of
{\small\ttfamily Eq A s t} can be eliminated by its recursor. It gives no rule of
equality reflection.

\begin{ruleditems}{Rule\quad /\quad Premises}
\item \textbf{\ensuremath{\beta}}\enspace Both product formation premises,
{\small\ttfamily \ensuremath{\Gamma},\allowbreak{}x:A \ensuremath{\vdash} b : B} and
{\small\ttfamily \ensuremath{\Gamma} \ensuremath{\vdash} a :
A}\par\nobreak\hspace*{1em}{\small\sffamily Equation}\enspace {\small\ttfamily
(\allowbreak{}\ensuremath{\lambda} x:A,\allowbreak{} b) a \ensuremath{\equiv} b[a/x] :
B[a/x]}
\item \textbf{\ensuremath{\zeta}}\enspace The let premises in
Section~S2\par\nobreak\hspace*{1em}{\small\sffamily Equation}\enspace {\small\ttfamily
(\allowbreak{}let x:A := v in b) \ensuremath{\equiv} b[v/x] : B[v/x]}
\item \textbf{\ensuremath{\delta}}\enspace A transparent declaration instantiated at
the specified levels, or a local definition lifted to the use
context\par\nobreak\hspace*{1em}{\small\sffamily Equation}\enspace {\small\ttfamily c
\ensuremath{\equiv} b : D} for the instantiated definition {\small\ttfamily c : D := b}
\item \textbf{Function \ensuremath{\eta}}\enspace Both product formation premises,
{\small\ttfamily f : \ensuremath{\Pi} x:A,\allowbreak{} B} and {\small\ttfamily x}
fresh for {\small\ttfamily f}\par\nobreak\hspace*{1em}{\small\sffamily
Equation}\enspace {\small\ttfamily f \ensuremath{\equiv}
(\allowbreak{}\ensuremath{\lambda} x:A,\allowbreak{} f x) : \ensuremath{\Pi}
x:A,\allowbreak{} B}
\item \textbf{Proof irrelevance}\enspace {\small\ttfamily P : Prop}, {\small\ttfamily p
: P} and {\small\ttfamily q : P}\par\nobreak\hspace*{1em}{\small\sffamily
Equation}\enspace {\small\ttfamily p \ensuremath{\equiv} q : P}
\end{ruleditems}

Proof irrelevance compares proofs of the same proposition. It gives no equality between
arbitrary propositions. If a recursor major is a proof and the constructor at the
required indices is available, proof irrelevance and application congruence can replace
that proof by the constructor before computation. This use of equality does not give a
general \hyperlink{src-weak-head-computation}{weak-head step} on an opaque proof.

\subsection{Constructor computation}
\hypertarget{src-constructor-computation}{}\nopagebreak[4]

Write {\small\ttfamily L} for the motives and methods in the common telescope of
Section~S3. Let {\small\ttfamily C} be a constructor at component {\small\ttfamily a}.
For each recursive field {\small\ttfamily x} with selected target {\small\ttfamily b},
form the corresponding recursive answer

\[
\mathsf{call}_x=\lambda(\bar y:B),\,R_b\,\bar p\,L\,\bar j(\bar y)\,(x\,\bar y).
\]

For a direct child this is just {\small\ttfamily R\_b \ensuremath{\bar{p}} L
\ensuremath{\bar{j}} x}. The row body, applied to the parameters, leading arguments and
fields, is

\[
\mathsf{rhs}_{a,C}\,\bar p\,L\,\bar x
 =m_{a,C}\,\bar x\,
    (\mathsf{call}_x\text{ for each recursive field }x\text{ in order}).
\]

Let {\small\ttfamily z = C k\ensuremath{{}_{a}}(\allowbreak{}\ensuremath{\bar{p}})
\ensuremath{\bar{x}}}. Check the two argument lists separately, against the actual
recursor and constructor signatures respectively. Check {\small\ttfamily
\ensuremath{\bar{i}}} against the constructor's result indices by typed comparisons at
the successively instantiated index types. The major must have the selected carrier at
those indices. Require the complete group and the exact constructor row in the current
environment.

\[
\frac{\Gamma\vdash R_a\,\bar p\,L\,\bar i\,z:T\qquad
      \Gamma\vdash\mathsf{rhs}_{a,C}\,\bar p\,L\,\bar x:T\qquad
      T=M_a\,\bar i\,z}
     {\Gamma\vdash R_a\,\bar p\,L\,\bar i\,(C\,k_a(\bar p)\,\bar x)
       \equiv\mathsf{rhs}_{a,C}\,\bar p\,L\,\bar x:T}
 \quad\iota
\]

Typed conversion can align actual arguments with their templates. It cannot change the
selected method. The indices and major determine the result type. They are not extra
arguments of the row body.

\textbf{Example.} Suppose {\small\ttfamily Tree \ensuremath{\alpha} n} and
{\small\ttfamily Forest \ensuremath{\alpha} n b} are declared together and a tree
constructor takes {\small\ttfamily n : Nat} and {\small\ttfamily xs : List
(\allowbreak{}Forest \ensuremath{\alpha} 0 true)}. The list is a third component. The
three peers share {\small\ttfamily \ensuremath{\alpha}}, motives and methods, followed
by two, three and one arguments respectively, counting each major. For {\small\ttfamily
h : Forest \ensuremath{\alpha} 0 true} and a list {\small\ttfamily t} of such forests,
the list peer computes by

\[
\begin{aligned}
 &R_{\rm list}\,\alpha\,L\,
       (\mathsf{List.cons}\,(\mathsf{Forest}\,\alpha\,0\,\true)\,h\,t)\\
 &\qquad\equiv m_{\rm cons}\,h\,t\,
       (R_{\rm forest}\,\alpha\,L\,0\,\true\,h)\,(R_{\rm list}\,\alpha\,L\,t).
\end{aligned}
\]

The List constructor fixes {\small\ttfamily Forest \ensuremath{\alpha} 0 true} while
the recursors take {\small\ttfamily \ensuremath{\alpha}}. Replacing the fixed
{\small\ttfamily 0} by a constructor-local {\small\ttfamily n} in the List parameter
would violate the scope condition on nested applications.

\subsection{Projection typing and conversion}
\hypertarget{src-projection-typing-and-conversion}{}\nopagebreak[4]

Suppose {\small\ttfamily t : F \ensuremath{\bar{p}} \ensuremath{\bar{i}}}, where
{\small\ttfamily F \ensuremath{\bar{p}} \ensuremath{\bar{i}}} is a saturated
application of a family with exactly one constructor {\small\ttfamily C}. The
projection name must identify {\small\ttfamily F}. Instantiate the constructor
telescope at {\small\ttfamily \ensuremath{\bar{p}}} using the declared parameter count.
Write {\small\ttfamily t.\allowbreak{}j} for {\small\ttfamily proj[F,\allowbreak{}j]
t}, with zero-based field indices.

\begin{itemize}\setlength{\itemsep}{.3em}

\item Start with {\small\ttfamily field\ensuremath{{}_{0}}(\allowbreak{}t)
\ensuremath{\Rightarrow} T} for this instantiated telescope.

\item Given {\small\ttfamily field\ensuremath{{}_{j}}(\allowbreak{}t)
\ensuremath{\Rightarrow} \ensuremath{\Pi} x:A,\allowbreak{} B}, advance to
{\small\ttfamily field\ensuremath{{}_{j+1}}(\allowbreak{}t) \ensuremath{\Rightarrow}
B[t.\allowbreak{}j/x]} using the legal projection {\small\ttfamily t.\allowbreak{}j :
A}. If {\small\ttfamily x} does not occur in {\small\ttfamily B}, skip that field
without projecting it.

\item At such a binder infer {\small\ttfamily t.\allowbreak{}j : A} when
{\small\ttfamily A type}. If the subject's type is a proposition, the selected field
type and every field type used in a dependent step must themselves be propositions.

\end{itemize}

Equal subjects give equal legal projections at a common field type, using typed
conversion of the induced field types. On a constructor, {\small\ttfamily
(\allowbreak{}C \ensuremath{\bar{p}} \ensuremath{\bar{x}}).\allowbreak{}j
\ensuremath{\equiv} x\ensuremath{{}_{j}}} at that type. Check both endpoints. For a
dependent pair with fields {\small\ttfamily a : A} and {\small\ttfamily b : B a}, the
second projection has type {\small\ttfamily B t.\allowbreak{}0}. A data witness of an
existential proposition cannot be projected out.

\textbf{Structure \ensuremath{\eta}.} For a nonrecursive, unindexed family with one
constructor, if every projection is legal and the rebuilt term has the same type, then
{\small\ttfamily t \ensuremath{\equiv} C \ensuremath{\bar{p}} t.\allowbreak{}0
\ensuremath{\ldots} t.\allowbreak{}(\allowbreak{}k\ensuremath{-}1) : F
\ensuremath{\bar{p}}}. For zero fields the projection list is empty. This
\ensuremath{\eta} rule has a narrower domain than projection typing.

In particular, a single-constructor member can pass the field
test even if a sibling is recursive. Conversely an unindexed
one-constructor member with a recursive field fails the test.
The formal predicates are \texttt{lh\_nonrec}, \texttt{lh\_rebuild}
and, for the additional contraction test, \texttt{lh\_major\_mode}.

\section[Primitive operations]{Quotients, literals and arithmetic}\label{src:5-quotients-literals-and-arithmetic}
\hypertarget{src-5-quotients-literals-and-arithmetic}{}\nopagebreak[4]

A primitive rule uses the designated declarations of the stated types, with all
dependencies and argument types checked in the same environment. Each role has a unique
declaration at the indicated instance. Spelling a name or supplying a term of the same
type cannot confer a primitive equation. All displayed equations require both endpoints
at the common type and are closed under the conversion rules of Section~S2 and
Section~S4.

\subsection{Quotients}
\hypertarget{src-quotients}{}\nopagebreak[4]

Use the identity family {\small\ttfamily Eq A a b} with constructor {\small\ttfamily
Eq.\allowbreak{}refl A a} at {\small\ttfamily Eq A a a}. For {\small\ttfamily
\ensuremath{\alpha} : Sort u}, {\small\ttfamily r : \ensuremath{\alpha}
\ensuremath{\to} \ensuremath{\alpha} \ensuremath{\to} Prop} and {\small\ttfamily
\ensuremath{\beta} : Sort v} the quotient declarations have the following signatures,
with shared parameters shown where needed.

\[
\begin{aligned}
 \Quot\,r &:\Sort\,u\\
 \mathsf{Quot.mk}\,r &:\alpha\to\Quot\,r\\
 \mathsf{Quot.lift} &:\Pi(f:\alpha\to\beta),\,
       (\forall x\,y,\,r\,x\,y\to\Id\,\beta\,(f\,x)\,(f\,y))
           \to\Quot\,r\to\beta\\
 \mathsf{Quot.ind} &:\Pi(P:\Quot\,r\to\Prop),\,
       (\forall x,\,P\,(\mathsf{Quot.mk}\,r\,x))\to\forall q,\,P\,q
\end{aligned}
\]

The constructor equations are

\[
\begin{aligned}
 \mathsf{Quot.lift}\,f\,h\,(\mathsf{Quot.mk}\,r\,x)&\equiv f\,x:\beta\\
 \mathsf{Quot.ind}\,P\,g\,(\mathsf{Quot.mk}\,r\,x)&\equiv g\,x:P\,(\mathsf{Quot.mk}\,r\,x).
\end{aligned}
\]

The first equation requires the proof {\small\ttfamily h} of respectfulness. The second
compares proofs. A principle asserting that related elements have equal images in the
quotient ({\small\ttfamily Quot.\allowbreak{}sound}) is an explicit source axiom when
used. It does not equate the two representatives by conversion.

\subsection{Literals}
\hypertarget{src-literals}{}\nopagebreak[4]

Use the designated {\small\ttfamily Nat : Type} with constructors {\small\ttfamily
zero} and {\small\ttfamily succ}, {\small\ttfamily Bool : Type} with constructors
{\small\ttfamily false} and {\small\ttfamily true}, and the list family with its
parameters, {\small\ttfamily nil} and {\small\ttfamily cons}. Their usual inductive
declarations and generated eliminators satisfy Section~S3. In particular the natural
constructors have types {\small\ttfamily Nat} and {\small\ttfamily Nat \ensuremath{\to}
Nat}.

\begin{itemize}\setlength{\itemsep}{.3em}

\item For each natural {\small\ttfamily k}, {\small\ttfamily numeral(\allowbreak{}k) :
Nat}. The equations are {\small\ttfamily zero \ensuremath{\equiv}
numeral(\allowbreak{}0)} and {\small\ttfamily succ
(\allowbreak{}numeral(\allowbreak{}k)) \ensuremath{\equiv} numeral(\allowbreak{}k+1)}
at {\small\ttfamily Nat}.

\item A string literal has type {\small\ttfamily String}. Decode its well-formed UTF-8
bytes to Unicode scalar values, excluding surrogate code points and values above
U+10FFFF. The literal equals {\small\ttfamily String.\allowbreak{}ofList chars} at
{\small\ttfamily String}, where {\small\ttfamily chars} is their ordered list built
with {\small\ttfamily Char.\allowbreak{}ofNat} and the list constructors. The
designated types {\small\ttfamily Char} and {\small\ttfamily String} are in
{\small\ttfamily Type}, with {\small\ttfamily Char.\allowbreak{}ofNat : Nat
\ensuremath{\to} Char} and {\small\ttfamily String.\allowbreak{}ofList : List Char
\ensuremath{\to} String}.

\end{itemize}

In this instance \texttt{Char}, \texttt{String}, \texttt{Char.ofNat}
and \texttt{String.ofList} are designated bodyless primitives. The
interpretation constructs their values. They require no arbitrary
axiom witnesses. Attaching these roles to ordinary structure
declarations or also requiring a transparent implementation to unfold
would be a different problem. Section~\ref{app:kernel} describes
the difference from the Lean library.

\subsection{Natural-number computation}
\hypertarget{src-natural-number-computation}{}\nopagebreak[4]

The designated binary operations take two natural numbers. On numerals they reduce at
{\small\ttfamily Nat} to the numeral for their mathematical result, or at
{\small\ttfamily Bool} to the designated truth value for the comparisons.

\paragraph{Which declarations are designated?}\label{src-catalog}
Fix the following convention for this paper. The specification of
the operations leaves open which declarations play these roles.
For an operation \(o\), the predecessor must already provide the
designated natural family and both constructors, and, for a comparison,
the Boolean family and both constructors. Require the indicated
monomorphic binary type. A fresh bodyless primitive is allowed.
For a transparent body \(t\) require, in addition to ordinary checking,
one of the following two certificates. All judgments in the
certificates are closed, with no formal universe parameters, and
are made in the predecessor. Neither the new unfolding nor the new
primitive rule is available.
\begin{enumerate}
\item The dependencies of the reference expression \(B_o\) in
Section~\ref{designation} are present and the designated natural
recursor has the required checked instance at motive level one.
Either \(t\) is that expression or, for every assignment \(\rho\),
there are a ceiling and a common type at which \(t\equiv B_o\).
\item For every assignment the body has the specified binary type
at some ceiling. For every assignment and every pair \(i,j\) of natural
numbers there are a ceiling and a common type at which
\(t\,\underline i\,\underline j\equiv R_o(i,j)\), where the right
side is the specified numeral or Boolean constructor.
\end{enumerate}
The second alternative is a universal mathematical obligation.
The ceiling can depend on the pair. A finite sample does not discharge
it. This convention is \texttt{lh\_catalog} in the whole-history
theorem. The two certificates are sufficient. We make no completeness
claim for this choice of evidence.

\paragraph{What unrestricted designation would imply.}
Suppose a system could designate the ordinary, well-typed
\(\lambda x\,y:\Nat.\,x\) as addition. Unfolding and the successor
equation would give, at \(\Nat\),
\[
  0\equiv\mathsf{add}\,0\,1
   \equiv\mathsf{succ}(\mathsf{add}\,0\,0)\equiv 1 .
\]
Use natural recursion into the universe of propositions to form
\(D:\Nat\to\Prop\) with \(D(0)=\mathsf{True}\) and
\(D(\mathsf{succ}\,n)=\mathsf{False}\). Take the usual one-point
and empty inductives. Congruence gives \(D(0)\equiv D(1)\) at
\(\Prop\). Conversion types the sole constructor of \(\mathsf{True}\)
at \(\mathsf{False}\). All steps fit a sufficiently large finite
ceiling. This counterexample to the unrestricted reading uses no
postulate. It explains why an interpretation theorem must identify
its designation policy.

\begin{ruleditems}{Operations\quad /\quad Value at {\small\ttfamily m,\allowbreak{}n}}
\item {\small\ttfamily add}, {\small\ttfamily sub}, {\small\ttfamily mul},
{\small\ttfamily pow}\enspace Sum, subtraction truncated at zero, product and power,
with {\small\ttfamily 0\ensuremath{{}^{0}} = 1}.
\item {\small\ttfamily div}, {\small\ttfamily mod}, {\small\ttfamily gcd}\enspace
Euclidean quotient and remainder, and greatest common divisor. At divisor zero the
quotient is zero and the remainder is {\small\ttfamily m}. The gcd of two zeros is
zero.
\item {\small\ttfamily land}, {\small\ttfamily lor}, {\small\ttfamily xor}\enspace
Bitwise conjunction, disjunction and exclusive disjunction on binary digits with
leading zeros.
\item {\small\ttfamily shiftLeft}, {\small\ttfamily shiftRight}\enspace Multiplication
and floor division by {\small\ttfamily 2\ensuremath{{}^{n}}} respectively.
\item {\small\ttfamily beq}, {\small\ttfamily ble}\enspace Boolean tests for
{\small\ttfamily m = n} and {\small\ttfamily m \ensuremath{\leq} n} respectively.
\end{ruleditems}

The following open equations also hold for {\small\ttfamily x,\allowbreak{}y : Nat}.
Write {\small\ttfamily s} for successor. The operations in a right-hand side refer to
the same designated declarations. Ordinary transparent definitions remain subject to
\ensuremath{\delta} reduction.

\begin{ruleditems}{Operation\quad /\quad Equations}
\item \textbf{Addition}\enspace {\small\ttfamily x + 0 \ensuremath{\equiv} x} and
{\small\ttfamily x + s y \ensuremath{\equiv} s (\allowbreak{}x + y)}
\item \textbf{Multiplication}\enspace {\small\ttfamily x * 0 \ensuremath{\equiv} 0} and
{\small\ttfamily x * s y \ensuremath{\equiv} x * y + x}
\item \textbf{Power}\enspace {\small\ttfamily x \textasciicircum{} 0
\ensuremath{\equiv} 1} and {\small\ttfamily x \textasciicircum{} s y
\ensuremath{\equiv} (\allowbreak{}x \textasciicircum{} y) * x}
\item \textbf{Subtraction}\enspace {\small\ttfamily x \ensuremath{-} 0 \ensuremath{\equiv} x}
\item \textbf{Boolean equality}\enspace {\small\ttfamily beq 0 (\allowbreak{}s y)
\ensuremath{\equiv} false}, {\small\ttfamily beq (\allowbreak{}s x) 0
\ensuremath{\equiv} false} and {\small\ttfamily beq (\allowbreak{}s x) (\allowbreak{}s
y) \ensuremath{\equiv} beq x y}
\item \textbf{Boolean order}\enspace {\small\ttfamily ble 0 y \ensuremath{\equiv}
true}, {\small\ttfamily ble (\allowbreak{}s x) 0 \ensuremath{\equiv} false} and
{\small\ttfamily ble (\allowbreak{}s x) (\allowbreak{}s y) \ensuremath{\equiv} ble x y}
\end{ruleditems}

\clearpage
\section{Guide to the guards}\label{src:guide-to-the-guards}
\hypertarget{src-guide-to-the-guards}{}\nopagebreak[4]

The names below locate the conditions in Sections~S3--S5. The references point to Lean
4.36.0 and con-leche at the commits in the links. K.52, N2, N3, U4 and Q1 are
con-leche's labels. The other names describe the checks in this specification. This
guide adds no admission premises.

\subsection{Admitting a block}
\hypertarget{src-admitting-a-block}{}\nopagebreak[4]

\begin{ruleditems}{Condition\quad /\quad Origin and scope}
\item \textbf{\hyperlink{src-families-and-constructors}{Header agreement}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L856-L868}{checks
all headers before installing them\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.cpp 856--868]}}. It
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L242-L292}{compares
corresponding parameter domains and result
levels\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp 242--292]}}.
Index telescopes may differ.
\item \textbf{\hyperlink{src-families-and-constructors}{Constructor typing and
size}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L444-L485}{checks
the expanded constructors\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.cpp 444--485]}}. Con-leche
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/BlockInstall.lean#L175-L208}{checks
the written constructors at the family
headers\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, BlockInstall.lean
175--208]}}, including
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/SumInstall.lean#L77-L108}{field
sizes and the result application\nobreak\hspace{.25em}{\footnotesize\sffamily [C\,
SumInstall.lean 77--108]}}. Here the two presentations are checked at their respective
headers.
\item \textbf{\hyperlink{src-nested-expansion}{Nested occurrence and scope}}\enspace
Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1006-L1043}{inspects
the fixed arguments\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1006--1043]}}. At least one contains a current family. None may use an enclosing binder
beyond the shared parameters. An occurrence solely in an index cannot trigger copying.
\item \textbf{\hyperlink{src-nested-expansion}{Instance identity and finite
closure}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1054-L1119}{compares
written prefixes and copies all siblings\nobreak\hspace{.25em}{\footnotesize\sffamily
[L\, inductive.cpp 1054--1119]}}, then
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1136-L1167}{visits
the added constructors\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1136--1167]}}. Finite completion witnesses this traversal. There is no numerical limit
on nesting depth.
\item \textbf{\hyperlink{src-guard-k52}{K.52 \ensuremath{\cdot} Fixed-prefix
typing}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1303-L1312}{checks
each removed application\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.cpp 1303--1312]}} in the common local context. Con-leche
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L792-L807}{checks
every member at the same arguments\nobreak\hspace{.25em}{\footnotesize\sffamily [C\,
Positivity.lean 792--807]}}. The rule above specifies which globals are available.
\item \textbf{\hyperlink{src-guard-n2}{N2 \ensuremath{\cdot} Index independence} and
\hyperlink{src-guard-n3}{N3 \ensuremath{\cdot} Result agreement}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1086-L1097}{forms
the specialized header\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1086--1097]}} and subjects it to header agreement. Con-leche's
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L591-L633}{N2
and N3\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, Positivity.lean 591--633]}}
check the specialized index telescope and result universe. N2 concerns the types of the
index binders.
\item \textbf{\hyperlink{src-strict-positivity}{Strict positivity and endpoint
uniformity}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L414-L441}{examines
the reduced field\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
414--441]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L369-L389}{checks
the family application\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
369--389]}}. At recursive endpoints and results, the indices themselves must be free of
the expanded families.
\item \textbf{\hyperlink{src-guard-u4}{U4 \ensuremath{\cdot} Compact
presentation}}\enspace Con-leche
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L716-L724}{checks
later uses of recursive fields\nobreak\hspace{.25em}{\footnotesize\sffamily [C\,
Positivity.lean 716--724]}}. The rule here asks for typed representatives and their
size bounds.
\item \textbf{\hyperlink{src-guard-q1}{Q1 \ensuremath{\cdot} Outside-component universe
agreement}}\enspace Con-leche
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/RecCheck.lean#L280-L288}{checks
the outside major\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, RecCheck.lean
280--288]}}. Here N3 supplies the ground equality.
\item \textbf{\hyperlink{src-elimination-into-propositions-and-data}{Subsingleton
elimination}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L509-L566}{tests
the entire expanded block\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.cpp 509--566]}} and checks each field of a sole constructor for proof status
or recovery as a whole index.
\item \textbf{\hyperlink{src-recursors-and-primitive-declarations}{Public restoration
and complete groups}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1245-L1302}{restores
the public operations\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1245--1302]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1313-L1338}{rechecks
their expressions\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1313--1338]}} within one declaration. Con-leche
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/BlockTail.lean#L147-L163}{installs
the checked block\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, BlockTail.lean
147--163]}} as a unit.
\item \textbf{\hyperlink{src-constructor-computation}{Generated signatures and
rows}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L736-L781}{generates
the rows\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp 736--781]}}
and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L810-L854}{checks
preservation of their result types\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.cpp 810--854]}}. Con-leche
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/GenRec.lean#L383-L440}{compares
generated signatures and checks rules with the peers' equations
unavailable\nobreak\hspace{.25em}{\footnotesize\sffamily [C\, GenRec.lean 383--440]}}.
The typed comparisons in Section~S3 retain the selected method and recursive calls.
\end{ruleditems}

\subsection{Using an admitted operation}
\hypertarget{src-using-an-admitted-operation}{}\nopagebreak[4]

\begin{ruleditems}{Condition\quad /\quad Origin and scope}
\item \textbf{\hyperlink{src-weak-head-computation}{Directed head exposure}}\enspace
Lean's
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L464-L547}{head
computation\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, type\_checker.cpp
464--547]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.h#L75-L119}{recursor
reduction\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.h 75--119]}}
motivate the allowed positions. Here an exposure is a finite typed path. Arbitrary
conversion cannot choose recursive fields.
\item \textbf{\hyperlink{src-principal-steps}{K-like reduction}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L582-L605}{marks
a fieldless singleton predicate\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.cpp 582--605]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.h#L29-L48}{checks
the constructor at the major's type\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
inductive.h 29--48]}}. K.52 is a separate check on nested applications.
\item \textbf{\hyperlink{src-projection-typing-and-conversion}{Structure contraction
and \ensuremath{\eta}}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L28-L33}{recognizes
a structure\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp 28--33]}}
using
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L295-L318}{recursiveness
of the block\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
295--318]}}. It uses projections for
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L852-L868}{\ensuremath{\eta}
comparison\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, type\_checker.cpp
852--868]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.h#L61-L72}{contraction
on a data major\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.h
61--72]}}.
\item \textbf{\hyperlink{src-projection-typing-and-conversion}{Projection from a
proof}}\enspace Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L247-L292}{checks
the owner, arity, intervening dependencies and selected
field\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, type\_checker.cpp 247--292]}}.
The proof restriction also applies when a projection is needed to type a later field.
\item \textbf{\hyperlink{src-quotients}{Quotient elimination}}\enspace Lean fixes
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/quot.cpp#L47-L104}{the
signatures\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, quot.cpp 47--104]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/quot.h#L39-L70}{the
constructor reductions\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, quot.h
39--70]}}. The signature of {\small\ttfamily lift} requires respectfulness. The motive
of {\small\ttfamily ind} is proposition-valued.
\item \textbf{\hyperlink{src-5-quotients-literals-and-arithmetic}{Literal and operation
identity}}\enspace Lean uses
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1347-L1392}{specific
literal operations\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, inductive.cpp
1347--1392]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L668-L699}{designated
numerical heads\nobreak\hspace{.25em}{\footnotesize\sffamily [L\, type\_checker.cpp
668--699]}}. The open equations in Section~S5 follow the Prelude definitions of
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Prelude.lean#L1896-L2023}{addition,
multiplication, power and comparison\nobreak\hspace{.25em}{\footnotesize\sffamily [L\,
Prelude.lean 1896--2023]}} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Prelude.lean#L2256-L2264}{subtraction\nobreak\hspace{.25em}{\footnotesize\sffamily
[L\, Prelude.lean 2256--2264]}}.
\end{ruleditems}

The predecessor requirement for a transparent implementation is
our specification choice. There is a related order of validation in
\clc{}~\cite{con}, discussed in Appendix~\ref{app:con}. The universal
numeral certificate and the precise reference terms belong to
the present construction.

\subsection{Choices of the calculus}
\hypertarget{src-choices-of-the-calculus}{}\nopagebreak[4]

The finite ceiling, equality of levels at all assignments, typed formation and
conversion witnesses, and transitivity are choices of this calculus. The rules specify
mathematical computation independently of search order and resource limits. The
designation of the primitive operations and the use of well-formed UTF-8 specify the
inputs of Section~S5. The \hyperref[app:kernel]{comparison} distinguishes these choices
from the behavior of either checker.

\setcounter{section}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{body.\arabic{section}}
\addtocontents{toc}{\protect\newpage}
\partheading{Part II}{The interpretation}
\noindent
The starting point is a finite derivation. Imagine putting a bookmark
after each declaration. A proof at a bookmark can use the earlier
declarations, with just the instances that have been checked. We
construct the meaning of the next declaration there and prove that
going forward preserves every meaning already available.

\paragraph{Three judgments to keep apart.}
For a type \(A\), the assertion \(x:A\) is a typing judgment.
The assertion \(x\equiv y:A\) is a conversion that can be used in
checking another type. The expression \(\Id\,A\,x\,y\) is a
proposition whose proof can be used by an eliminator. In the
running example \(n+0\equiv n\) is a computation. Proving \(0+n=n\)
requires induction. In the model both computations and proved
identities imply equality of values. Going back from equality of
values to a conversion would be unsound.

\paragraph{Two kinds of assignment.}
The letter \(\rho\) assigns natural numbers to universe parameters.
The number \(N\) bounds the levels in a particular derivation.
The letter \(\gamma\) supplies local values, one after another.
For example, under \(A:\Sort\,1,\ x:A\), first choose a code \(a\)
of level one, then an element of its carrier \(\El(a)\). If that
carrier is empty there is no such second choice. The interpretation
\(M\) supplies the globals. Neither a local assignment nor a proof
of a particular equation is an input to its construction.

\paragraph{Where the proof changes direction.}
Sections~2--4 show what follows \emph{if} the global operations
obey their laws. Sections~5--8 construct those operations. Read
Section~6 first for one family without nesting. In Section~7 a
temporary copy gives us a simultaneous induction, but we must
identify the copy with the earlier family. Constructor tags help
for data. For propositions every proof has the same value, so we
must also remember which recursive premise was used. Section~9
puts these arguments in declaration order. Section~10 applies the
result to the example in the introduction.

\paragraph{Reading the formal proof.}
Appendix~A expands the induction on declarations. Appendix~B gives
the translation to the HOL predicates, the finite-claim theorem
and a guide to the main checked results. Names in typewriter font
refer to the accompanying HOL development. Appendices~C and~D compare
the calculus with two checkers. Appendix~E prints the formal
statements. The mathematical argument can be read without
running the development.

\section{The interpretation problem}\label{s:problem}

\subsection{The assertion for a history}

We switch from the linear notation of Part~I to mathematical
notation. For an admitted environment \(E\) we often write its history
\(\Delta\) on the left of the turnstile. An overbar still denotes a
tuple. A \emph{type} is itself an
expression. A type \(A\) classified by \(\Sort\,0=\Prop\) is a
proposition. Write \(\mathsf{Type}\,u=\Sort\,(u+1)\).
The dependent product \(\Pi x:A.\,B(x)\) is the type of a function
giving a value in \(B(a)\) for every \(a:A\). We write \(A\to B\)
when \(x\) does not occur in \(B\). A product of propositions also
expresses universal quantification.

We write a judgment in the form
\[
             \Delta\mid\Gamma\vdash s\equiv t:A .
\]
The global history is \(\Delta\) and the local context \(\Gamma\)
is a list of assumptions and definitions in dependency order.
The judgment says that \(s,t\) are definitionally equal at their
common type. Definitional equality includes transitivity. It permits
changing the type of a term along an equality of types. An inhabitant
of the proposition \(\Id\,A\,s\,t\) is a different matter. In
particular the proof of \(P_0\) does not add a new conversion rule
for addition.

Our target is standard HOL Light with one new simple type \(V\)
and one size axiom, stated in Section~\ref{sizes}. It lets us
represent successively larger sets within that same type. All
ceilings use the same ordered pairs, functions and sets. A Lean type
will denote a \emph{code} in \(V\). A term of that type will denote
a member of the set decoded from it. This lets the type of the next
variable depend on the preceding values while keeping the HOL types
fixed. It also allows an empty set of inhabitants, although every
simple type of HOL has an element.

The local assignment \(\gamma\) gives a value to each variable
in order, respecting its type and any defining equation. Call such
an assignment \emph{fitting}. Here is the assertion we seek. Fix an assignment \(\rho\) of natural numbers
to universe parameters and a ceiling \(N\). Let \(\Delta\) be an admitted
history of declarations, and suppose given compatible realizations of its
explicit axioms. We seek \emph{one} interpretation \(M\) of \(\Delta\)
such that, for every judgment and every assignment \(\gamma\) satisfying
its local context,
\begin{equation}\label{goal}
  \Delta\mid\Gamma\vdash_{\rho,N}s\equiv t:A
  \quad\Longrightarrow\quad
  \sem{s}_{M,\gamma}=\sem{t}_{M,\gamma}
           \in\El\bigl(\sem{A}_{M,\gamma}\bigr).
\end{equation}
Here \(\El(A)\) is the set of inhabitants of the semantic type \(A\).
We use \(a=b\in S\) to mean \(a=b\) and \(a\in S\). Typing is the diagonal
case of \eqref{goal}. The interpretation should extend along the history,
so that a subsequent declaration leaves every earlier denotation unchanged.
An impossible context may have no satisfying assignment. The empty
context always has one. In particular, \eqref{goal} excludes a closed
proof of a proposition whose interpretation has no inhabitants.

The source is the bounded calculus of Part~I, including its designated primitive
schemes. Section~\ref{designation} explains when a designated
numerical operation may also unfold to a transparent definition.
Ordinary user definitions incur no such obligation.
The comparison with Lean 4.36.0 is mathematical. No
translation of a library dump is presumed. Proposition~\ref{reduction}
states the result for the recorded evidence.

Two conventions fix the scope. Here \emph{nonrecursive} refers
to the ordinary-field test below. \emph{Designated} fixes a
particular class of declarations, specified in
Section~\ref{designation}. The source document supplies the
primitive laws but does not enumerate transparent implementations.
Unrestricted assignment of a primitive role to a well-typed
function would make the assertion false.

\subsection{Which declarations are in scope?}

The ceiling bounds the numerical levels needed by a derivation,
including intermediate types. A declaration is admitted by the
source rules, with its checking derivations. In particular it is
not enough to hand us a collection of plausible recursion equations.
The source checks the constructor telescopes, a finite expansion
of nested occurrences, strict positivity, the permitted motive levels
and the generated signatures and rows. A \emph{telescope} is an
ordered sequence of binders. A \emph{motive} is the family of
answers sought by induction. A \emph{row} says how to compute the
answer on a particular constructor.

Two facts about expansion matter especially. U4 allows us to describe
the ordinary parts of a constructor and the positions of its
recursive calls before the recursive values exist. It supplies
typed comparisons justifying those descriptions. By N3 the result
level of each specialized family agrees with the block's under
every assignment. The source calls the consequence at the current
assignment Q1. It imposes no further restriction and says nothing
about the level of the answer to an induction. Section~\ref{s:small}
uses both facts. We allow parameters, varying indices,
recursive functions, empty fibers and shared nested occurrences.

\paragraph{Which structures can be reconstructed?}
The public information stored by \texttt{lh\_nonrec} tests each
original member separately. Every field of every constructor of
that member must be ordinary in the admitted expanded classification,
after the allowed exposures. For \texttt{lh\_rebuild} require in
addition no indices, a unique constructor, a typed subject, every
legal typed projection in order and the constructor spine back at
the original type. Recursor contraction by reconstruction in
\texttt{lh\_major\_mode} also requires a positive result level
and only ordinary fields in the selected expanded row. An ordinary
field of type \(p\) can become recursive at a new fixed argument.
A recursive sibling does not by itself invalidate this member.
These extra tests do not constrain ordinary projection typing.

An axiom asserting an empty proposition has no possible meaning
as a proof. Section~\ref{s:assembly} supplies witnesses for the usual
axioms of propositional extensionality, quotient soundness and
classical choice. Other axioms require witnesses in their respective
prefixes. The result concerns admitted derivations. It includes no
claim that a particular exporter produces such derivations.

\subsection{Evaluation of levels is a homomorphism}\label{levels}

The syntax of levels is the term algebra on the universe variables
with operations \(0,\mathsf{succ},\max,\imx\). The numerical algebra
has carrier \(\NN\), with zero, successor, maximum and the operation
given below. Assigning a number \(\rho(u)\) to each generator extends
uniquely to a homomorphism. Uniqueness follows by induction on level
expressions. Equality under all assignments is a congruence, so the
homomorphism also descends to the quotient by this equality.

For a level expression \(l\) let \(|l|_\rho\) be its usual value, with
\(\imx(i,0)=0\) and \(\imx(i,j)=\max(i,j)\) if \(j>0\).
If \(\theta\) replaces the formal level parameters of a declaration by
expressions in the caller's scope, then
\[
             |l\theta|_\rho=|l|_{\rho\theta},
    \qquad (\rho\theta)(u)=|\theta(u)|_\rho .
\]
Indeed this holds by definition for a parameter. Each of the other
clauses follows by applying the same numerical operation to the two
sides of the induction hypotheses. For \(\imx\) the second arguments
are equal, so the same branch is taken.

Consequently the sorts in a fixed derivation may be replaced by their
numerical levels. In doing so we retain the declaration instances and
the decisions already made by rules about the \emph{written} expressions.
For example, permission to eliminate into data may have depended on a
condition at every assignment. It cannot be inferred anew from the value
at \(\rho\). Likewise, two occurrences of a container may select different
induction hypotheses even when their levels have the same numerical
value. Evaluating the levels preserves each of these decisions. It does
not make them.

This reduces the semantic question to a family of ground questions.
For each finite polymorphic claim the quantifier order is
\(\forall\rho\,\exists B\,\forall N\geq B\), with \(\rho\) restricted,
if desired, to finite support. We do not interchange the first two
quantifiers. Both \(N\) and the values of \(\rho\) are HOL
natural numbers. Section~\ref{uniform} will put all the ground
conclusions under one quantifier, without choosing a new ambient
type or a new coding for each \(N\).

\subsection{How the construction works}

First, replace levels by numbers and organize the public declarations
as a \emph{signature} of constants, operations and laws. A proof then
uses only the entries it calls on. Second, prove once that every
such derivation is sound whenever the entries have the meanings
they promise. Sections~\ref{s:types} and~\ref{s:functions} construct
the semantic operations on types and functions.
Section~\ref{s:relative} proves the general soundness theorem.

The main existence question is now precise. How can we realize
all the entries of a signature simultaneously? For example, a tree
may have a list of trees as its children. We can form trees and
lists of trees together. But the lists so obtained must be the
lists provided by the old list declaration, since an arbitrary
old list operation may be used on the children.
Section~\ref{s:recursion} gives a single theorem for simultaneous
recursion, Section~\ref{s:small} puts its families in the required
universes, and Section~\ref{s:restoration} proves the identification
with earlier families. This last identification is the central
difficulty of nesting.

Section~\ref{s:extensions} verifies the public laws, including
projections, arithmetic and quotients. Section~\ref{s:assembly}
assembles the argument in declaration order. Finally we return
to \(P_0\) and the meaning of the HOL turnstile.

\section{Types and their inhabitants}\label{s:types}

It is tempting to identify a type with the set of its inhabitants.
Consider, however, an inductive family \(\mathsf{OnlyZero}:\Nat\to\Sort\,1\) with its
only constructor \(\mathsf{here}:\mathsf{OnlyZero}(0)\). At \(1\) and \(2\) there are no inhabitants.
If a type is its extension, we have already identified \(\mathsf{OnlyZero}(1)\) with
\(\mathsf{OnlyZero}(2)\), before asking what the family or its indices mean. Nor can
we remedy the difficulty by attaching a label to \emph{each element}
of the two sets. There is no element to which we could attach it.

We attach information to the type itself. On inhabitants we retain
the information needed by operations that can inspect them. In
particular a constructor value records its fields, and a function
can be applied without looking up its result type. This distinction
will allow us to build the elements of a recursive type before we
have its code.

\subsection{One carrier for every ceiling}\label{coding}

We need two quite different operations. We must be able to quantify
over arbitrary collections of values, for example when defining a
least closed collection by intersection. We must also be able to
\emph{give a collection a value}, for example when passing a type to
a polymorphic function. HOL gives us the first operation for free.
The second needs a bound. We now prove exactly which bound suffices.

\subsubsection{The size axiom}\label{sizes}

Add one fresh nullary type \(V\) to standard HOL Light. A subset of
\(V\) is a predicate of type \(V\to\mathsf{bool}\). Write
\(S\preceq T\) if a total HOL function on the source type restricts
to an injection of \(S\) into \(T\), and \(S\prec T\) if also
\(T\not\preceq S\). The ambient types may differ. Thus the powerset
\(\mathcal P(S)\) below has elements of predicate type.
In formulas comparing cardinalities, \(\NN\) means the entire HOL
type \(\mathsf{num}\).

For \(\mathbb{I}:\mathsf{num}\to V\to\mathsf{bool}\), write \(\mathbb{I}_i=\mathbb{I}(i)\) and
\[
       \mathcal B_i=\{S:V\to\mathsf{bool}\mid
                          S\subseteq \mathbb{I}_i,\ S\prec \mathbb{I}_i\}.
\]
Let \(\mathsf{Sizes}(\mathbb{I})\) say that \(\mathbb{I}_0=\varnothing\),
\(\mathbb{I}_i\subseteq \mathbb{I}_j\) for \(i\le j\), and, for every \(i>0\),
\begin{align*}
 &\NN\prec \mathbb{I}_i,\qquad \mathbb{I}_{i-1}\prec \mathbb{I}_i,\\
 &S\in\mathcal B_i\ \Longrightarrow\ \mathcal P(S)\prec \mathbb{I}_i,\\
 &J\in\mathcal B_i,\quad
        (\forall x\in J.\ F(x)\in\mathcal B_i)
       \ \Longrightarrow\ \bigcup_{x\in J}F(x)\prec \mathbb{I}_i
            \quad(F:V\to V\to\mathsf{bool}).
\end{align*}
The sole additional axiom is the closed sentence
\begin{equation}\label{ax}
       \boxed{\quad\exists \mathbb{I}:\mathsf{num}\to V\to\mathsf{bool}.
                                  \ \mathsf{Sizes}(\mathbb{I})\quad}
\end{equation}
The connection with Werner's hierarchy~\cite{werner} is through
cardinal bounds. The axiom specifies subsets and closure inequalities.
It does not put a primitive membership relation on all of \(V\).
The zero slot simplifies the indexing. There is no size axiom for
propositions. In full set semantics, take a strictly increasing
sequence of strongly inaccessible cardinals, let \(V\) be their
union and use their initial ordinals for the positive \(\mathbb{I}_i\).
Strong limit and regularity give the last two clauses. This gives
a relative model of the axiom. It neither derives it in ordinary
HOL nor requires a further inaccessible above the sequence.

Conversely work externally in set theory with choice and full function
spaces. For \(i>0\) put \(\kappa=|\mathbb I_i|\). This is uncountable.
For each \(\lambda<\kappa\) take a subset of that size. The power
clause gives \(2^\lambda<\kappa\). If \(\operatorname{cf}\kappa<\kappa\),
transport a cofinal chain of proper initial segments of the initial
ordinal \(\kappa\) along a bijection onto \(\mathbb I_i\). Index the
chain by a subset of size \(\operatorname{cf}\kappa\), extending its
enumerating function arbitrarily elsewhere. The union clause now
makes \(\mathbb I_i\) strictly smaller than itself. Thus \(\kappa\) is
regular. Strict growth gives an \(\omega\)-sequence of strongly
inaccessible cardinals. With the carrier free to be chosen this
characterizes the full set models of the size requirement in terms
of existence. The argument gives no corresponding lower bound for
Henkin semantics or for other ways to interpret a fixed ceiling.

The type in \eqref{ax} must be fixed. A free HOL type variable in
its place would permit instantiation at the two-element type.
Every implication below with \(\mathsf{Sizes}(\mathbb{I})\)
as an explicit premise can be proved polymorphically. To use
\eqref{ax}, instantiate at \(V\) and choose a witness once.
A separate finite list for each external numeral would not by
itself exhibit a single sequence for all ceilings.

The generic proof uses the three stock axioms of HOL Light
(eta, choice and infinity) and has the size condition in its
antecedent. In a separate application the fresh nullary type is
\texttt{lean\_carrier}. The fourth axiom is exactly \eqref{ax} at
that type. Choice selects one sequence. The generic theorem already
proves preservation by the history construction. Specialization
discharges the size premise and retains the admission and postulate
tests.
\subsubsection{One name for a set, however often it is used}

Fix \(\mathbb{I}\) satisfying these clauses. A set \(S\) has \emph{support}
if \(S\in\mathcal B_i\) for some positive \(i\). Giving it a fresh
name at each level would make even the ordered pair of two old
values depend on which level was doing the pairing.

\begin{coding}\label{code-thm}
There is a total \(c:(V\to\mathsf{bool})\to V\) injective on
the union of the \(\mathcal B_i\), with
\[
       S\in\mathcal B_i\quad\Longrightarrow\quad c(S)\in \mathbb{I}_i.
\]
It can be chosen so that for supported \(S\) the converse holds too.
\end{coding}
\begin{proof}
First fix \(D=\mathbb{I}_i\), \(i>0\). We show
\(\mathcal B_i\preceq D\). Well order \(D\) by \(\le_D\).
For \(a\in D\) let \(L_a\) be the closed initial segment ending at
\(a\) and put \(J=\{a\in D\mid L_a\prec D\}\).
Then \(D\preceq J\). Indeed, if \(J\prec D\), the first \(a\)
outside \(J\) would have \(L_a\subseteq J\cup\{a\}\prec D\),
a contradiction. This uses only infinitude and cardinal comparison.

Choose an injection \(h:D\to J\). For \(a\in J\) let
\(T_a=\{x\in D\mid h(x)\le_D a\}\). It injects into \(L_a\).
Every \(S\in\mathcal B_i\) lies in some \(T_a\). To see this, the
union of the \(L_{h(x)}\) for \(x\in S\) is small by the last size
clause. Choose \(a\in J\) outside that union. Then \(h(x)<_D a\)
for all \(x\in S\). Consequently
\[
             \mathcal B_i\ \subseteq\
               \bigcup_{a\in J}\mathcal P(T_a)
                        \ \preceq\ D .
\]
For the last bound, choose injections of the summands into \(D\)
by the power clause. Send a member to a chosen index and its image
at that index. Use \(J\subseteq D\) and \(D\times D\preceq D\)
for infinite \(D\). This argument works on predicates throughout.

Removing \(\mathbb{I}_{i-1}\) leaves a set equinumerous with \(\mathbb{I}_i\), since
the union of two sets strictly smaller than an infinite cardinal
is still strictly smaller. By HOL choice take, simultaneously,
injections \(d_i:\mathcal B_i\to \mathbb{I}_i\setminus \mathbb{I}_{i-1}\).
For supported \(S\) let \(r(S)\) be the least such level of support
and put \(c(S)=d_{r(S)}(S)\). Elsewhere put \(c(S)=d_1(\varnothing)\).
The disjoint ranges determine \(r(S)\), then injectivity determines
\(S\). The classes \(\mathcal B_i\) increase with \(i\), so membership
of the code in \(\mathbb{I}_i\) is equivalent on support to \(r(S)\le i\).
\end{proof}

\subsubsection{Which names really denote sets?}\label{validsets}

An injection by itself permits circular membership. We keep the
least collection built from previously available elements. For
\(i>0\) put
\[
  F_i(X)=\{c(S)\mid S\in\mathcal B_i,\ S\subseteq X\},\qquad
  W_i=\bigcap\{X\mid F_i(X)\subseteq X\}.
\]
All these collections are HOL predicates. Monotonicity gives
\(F_i(W_i)\subseteq W_i\), so \(F_i(W_i)\) is itself closed and
equality holds. Since \(\mathbb{I}_i\) is closed, \(W_i\subseteq \mathbb{I}_i\).
Since \(F_i(X)\subseteq F_j(X)\) for \(0<i\le j\), we also have
\(W_i\subseteq W_j\). Set \(W_0=\varnothing\) and
\(W=\bigcup_i W_i\). Call the members of \(W\) \emph{valid}. Define
\[
 x\mathrel{\mathsf E}y\quad\Longleftrightarrow\quad
 \exists i>0,\ S\in\mathcal B_i.\quad
 S\subseteq W_i,\quad y=c(S),\quad x\in S .
\]
Every valid \(y\) has exactly one such member set \(S\). In particular
no later stage can add members to \(y\). Invalid objects have no
members and are excluded from extensionality.

\begin{setslemma}\label{mem-thm}
Membership is well founded, and valid objects with the same members
are equal. For \(i>0\), \(W\cap \mathbb{I}_i=W_i\).
\end{setslemma}
\begin{proof}
Let a predicate \(P\) hold at each object whenever it holds at all
its members. For each \(i>0\), \(W_i\cap P\) is closed under \(F_i\).
Indeed, for a generating \(S\subseteq W_i\cap P\), injectivity says
that the members of \(c(S)\) are exactly \(S\). Leastness now gives
\(W_i\subseteq P\). Outside \(W\) progress applies vacuously.
Extensionality follows from the description \(y=c(S)\).

For the last equality induct on membership with \(i\) fixed.
If \(y=c(S)\) is valid and in \(\mathbb{I}_i\), then \(S\in\mathcal B_i\)
by the converse in the coding theorem. Its elements are valid and
in \(\mathbb{I}_i\), hence in \(W_i\) by induction. Thus \(y\in W_i\).
The reverse inclusion was proved above.
\end{proof}

\subsubsection{The precise rule for forming a set}\label{packing}

Write \(H_i=c(W_i)\) for \(i>0\). Since \(W_i\subseteq \mathbb{I}_i\prec
\mathbb{I}_{i+1}\) and \(W_i\subseteq W_{i+1}\), we have \(H_i\in W_{i+1}\)
and \(x\mathrel{\mathsf E}H_i\) exactly when \(x\in W_i\).
Henceforth \(x\in a\) for a coded set means \(x\mathrel{\mathsf E}a\).
In particular \(H_i\in H_{i+1}\). For an ordinary HOL predicate \(S\)
the rule for packing it at level \(i>0\) is
\begin{equation}\label{pack}
 S\subseteq W_i,\quad S\prec \mathbb{I}_i
    \quad\Longrightarrow\quad
 c(S)\in H_i,\qquad \{x\mid x\in c(S)\}=S .
\end{equation}
Conversely the members of any \(a\in H_i\) satisfy both bounds by
\(W_i=F_i(W_i)\). Thus \(H_i\) is transitive. We call \(a\) small
at \(i\) if \(a\in H_i\). In set notation we silently apply
\eqref{pack} when forming a coded set.

Here are the closure arguments. Finite sets of small objects satisfy
both bounds. A subset of the members of a small object inherits
them. An image under a HOL function with values in \(W_i\) on the
given small domain satisfies them by cardinal comparison. For union,
apply the last size clause to the function taking a member to its
member predicate. For powerset, first pack each subset, then use the
power clause to pack the image of all the subsets. Iterating singleton
from the empty set gives natural codes in \(W_1\), distinct by
extensionality and emptiness. Their collection packs there because
\(\NN\prec \mathbb{I}_1\). These proofs cover level one even when the source
ceiling is zero.

\begin{illustration}[A collection that must stay a predicate]
The sequence \(i\mapsto H_{i+1}\) has countable range. For each
\(j\geq 0\), its term \(H_{j+1}\) lies outside \(W_j\). Otherwise
it would belong to \(W_{j+1}\) and hence to itself, contradicting
well-foundedness. No valid set has exactly this range as its members.
This is why we quantify over levels in HOL and bound images at the
particular level where we use them.
\end{illustration}

For example, if \(E\in H_i\) and \(S_x\in H_i\) for \(x\in E\), then
the set of graphs
\[
 \prod_{x\in E}S_x
 =\set{\gr_E(f)\mid \forall x\in E,\ f(x)\in S_x},
 \qquad \gr_E(f)=\set{\langle x,f(x)\rangle\mid x\in E},
\]
belongs to \(H_i\). For the union \(B=\bigcup_{x\in E} S_x\) lies in
\(H_i\), and the displayed product is a subset of the powerset of
\(E\times B\). All claims that a set is in \(H_i\)
refer to the code for the set, with membership understood as above.
As usual \(X\subseteq E\) with \(E\in H_i\) implies \(X\in H_i\)
by powerset closure and transitivity. In particular all the finite
tuples used below are small when their entries are small.
For clarity, the coordinates of an ordered pair are themselves
small, and the pairs of \(E\times B\) form a small set by two
images and a union. The graph ignores all values of the total HOL function
\(f:V\to V\) outside \(E\). We write \(g[x]\) for evaluation of a
graph on its domain.

\subsection{A dictionary of codes and values}\label{tags}

We specify the encodings so that even the empty cases are
unambiguous. Use the natural codes \(\bar 0=\varnothing\),
\(\overline{n+1}=\{\bar n\}\), the ordered pair
\(\langle x,y\rangle=\{\{x\},\{x,y\}\}\), and the tuple
\([\,]=\varnothing,\ [x,\bar y]=\langle x,[\bar y]\rangle\).
Here \(\bar y\) denotes a list. The empty tuple is never a pair.
Write
\[
       \tagv_j(x_1,\ldots,x_m)=
             \langle\bar j,[x_1,\ldots,x_m]\rangle .
\]
In a tuple a numerical coordinate always uses its natural code.
Equality of tagged tuples implies equality of tags, lengths and
corresponding coordinates. Each coordinate of the tagged tuple is reached by a nonempty
chain of membership steps. We use the following definitions.
\[
\begin{array}{lll}
 \bot=\tagv_0() & \top=\tagv_1() & \star=\tagv_4()\\
 U_i=\tagv_2(i) & \Ty(i,k,d,S)=\tagv_3(i,k,d,S)\\
 \prodcode(A,G,S)=\tagv_5(A,G,S)&
 \fn(A,g)=\tagv_6(A,g)\\
 \nodev(\delta,\bar a)=\tagv_7(\delta,[\bar a])&
 \qclass(i,A,R,L)=\tagv_8(i,A,R,L).
\end{array}
\]
The first two are the false and true proposition codes. The proof
point \(\star\) is a value. \(U_i\) is the code of \(\Sort\,i\).
One coincidence is useful for checking the convention.
\(\bot=\langle\varnothing,\varnothing\rangle
=\{\{\varnothing\}\}=\bar 2\). A tag coordinate has a prescribed
position. Disjointness is claimed between differently tagged objects.
The auxiliary \(\bar 2\) does not stand for the source numeral two,
whose interpretation uses the constructors of \(\Nat\).
The code \(\Ty\) is for data, including quotients. It has a positive
level \(i\), a kind \(k\), a descriptor \(d\) and a carrier \(S\).
The product code has a domain \(A\), a graph \(G\) of codomain
\emph{codes} and a carrier \(S\). A function value has a domain and
a graph \(g\) of actual \emph{outputs}. A constructor node contains
its label and actual fields. A quotient value contains the level,
domain, original relation and one equivalence class.

The decoding operation is specified by
\[
\begin{aligned}
 &\El(\bot)=\varnothing,\quad \El(\top)=\{\star\},\quad
        \El(U_i)=\cl_i,\\
 &\El(\Ty(i,k,d,S))=S,\qquad\El(\prodcode(A,G,S))=S .
\end{aligned}
\]
Take the empty set off these forms. Write \(\prp(b)\) for \(\top\)
if the HOL formula \(b\) is true and \(\bot\) otherwise. Thus
\(\sem{\Prop}=U_0\), whereas a particular proposition has one of
the two codes in \(\cl_0=\{\bot,\top\}\).
The notation \(\one\) below denotes a singleton, with element
\(\diamond\), as distinguished from the proof point \(\star\).

\subsection{Which codes belong to a sort?}\label{classes}

One might allow an arbitrary small \(S\) in every code. Then a
data type could contain a function value simply by fiat. We impose
the following conditions on the \emph{sets in the model}. We shall
prove that the term and declaration rules preserve them.

Construct \(\cl_h\) in increasing order of \(h>0\). Start with
\(\top\), \(U_{h-1}\) and the following two forms of
\(\Ty(h,k,d,S)\), where \(k,d,S\in H_h\).
\begin{enumerate}
\item For an inductive family let \(b\) be a tuple consisting of
the declaration number, numerical universe instance, member number
and result level \(h\). Take \(k=\tagv_9(b,K)\). Here \(K\)
is the graph of a sequence on the natural codes. Require each
element of \(S\) to be a node with
\(\delta=[b,K,c]\) for some constructor number \(c\).
Section~\ref{profiles} defines the sequence from the constructor
types. For example, it distinguishes the empty list of naturals
from the empty list of Booleans.
\item For a quotient put \(k=k_Q=\tagv_{10}()\) and
\(d=\langle A,R\rangle\). Require every member to have the
form \(\qclass(h,A,R,L)\). Section~\ref{s:extensions} determines
the classes \(L\).
\end{enumerate}
These conditions include empty \(S\). The declaration coordinate of \(b\) refers to the original block even when that block is
used in an auxiliary construction.

Close under the following rule, taking the \emph{least} such class.
For \(0\le i,j\le h,\ j>0,\ \max(i,j)=h\), take
\(A\in\cl_i\) and \(B(x)\in\cl_j\) for \(x\in E=\El(A)\).
If some \(B(x)\) is outside \(\cl_0\), include
\[
 \prodcode\bigl(A,\gr_E(B),
     \set{\fn(A,g)\mid g\in\textstyle\prod_{x\in E}\El(B(x))}\bigr).
\]
Here \(\prod\) is the set of graphs defined above. The rule is
restricted to tuples of small entries in \(H_h\). We verify the
bound in Proposition~\ref{sections}.

To see that this defines a class, vary the candidates for
\(\cl_h\) among subsets of \(H_h\) consisting only of the displayed
forms. Decoding on these candidates is already fixed. Their only
sort code is \(U_{h-1}\), which decodes to the previously constructed
class. Thus increasing a candidate preserves every instance of
the rule. Intersect the closed candidates. The candidate containing
all allowed shapes with small entries and function values in the
product carriers is closed. The least closed one consists exactly
of the starting codes and rule outputs on that class, by the
monotonicity argument of Section~\ref{s:recursion}. This defines
\(\cl_h\) as a subset of a set even at the top level.

In HOL, recursion on \(h\) returns the table of classes constructed
so far. At step \(h\), decode sort tags only for entries already in
that table. On the other allowed tags decoding is a field selection.
Thus the intersection at \(h\) uses no future entry, even when
\(i=h\) or \(j=h\) in the product rule. Store the resulting predicate
and its code. For \(h>0\), the predicate is contained in \(W_h\),
so \eqref{pack} at \(h+1\) gives this code, including at \(h=N\).
For \(h=0\) the two finite codes suffice. The resulting decoder
agrees with each provisional one on the forms used there.

\begin{lemma}[Size and the proof point]\label{size}
For \(A\in\cl_i\) with \(i>0\), both \(A\) and \(\El(A)\)
belong to \(H_i\). At level zero they are hereditarily finite.
For every \(A\) in any \(\cl_i\),
\[
             \star\in\El(A)\quad\Longleftrightarrow\quad A=\top .
\]
In particular \(\star\) is never itself a type code.
\end{lemma}
\begin{proof}
The finite tags and pairs give the size assertion for the displayed
tuples. To treat \(U_{i-1}\), observe that \(\cl_0\) is finite and
\(\cl_j\subseteq H_j\) for \(j>0\). The latter inclusion uses only
the size of the codes. Thus \(\cl_{i-1}\in H_i\) by subset closure
when \(i>1\). The top class \(\cl_N\) is represented by a subset
of the ambient set \(H_N\) when \(N>0\). No class contains the
proof point, by the choice of tags. The displayed equivalence now
follows by inspecting all four forms of carrier.
\end{proof}

\begin{corollary}[Sort injectivity]\label{sort-inj}
\(U_i=U_j\) implies \(i=j\). Even \(\cl_i=\cl_j\) implies \(i=j\).
\end{corollary}
\begin{proof}
By the definition in Section~\ref{tags}, equality of the two
\(U\)'s is equality of pairs with common tag \(\bar 2\).
Cancel the pair and the one-entry tuple. The result is
\(\bar i=\bar j\). Zero is empty and a successor a singleton,
so repeated singleton cancellation gives \(i=j\). For the stronger
claim about decoding, the starting codes of \(\cl_0\) contain
no sort code. For \(i>0\) the only starting code with tag
\(\bar 2\) in \(\cl_i\) is \(U_{i-1}\). Closing under products
adds only tag \(\bar 5\). Equality of classes therefore forces
both indices to be zero or equality of the two predecessor
codes. Apply the first part. These are \texttt{LH\_SORT\_EQ}
and \texttt{LH\_CLASS\_EQ}.
\end{proof}

Distinct sorts can have common elements. In particular \(\top\)
belongs to every \(\cl_i\). This does not add a cumulativity rule to
the calculus. The distinction between equality of sorts and common
membership will be essential in the next section.

\section{Dependent functions}\label{s:functions}

What is the value of \(\lambda x:A.\,b\)? The domain is written in
the expression. We can evaluate \(b\) for each legal input. We have
no expression here for the type of \(b\). In particular if \(A\)
is empty we cannot even inspect one value of \(b\). A single answer
must serve both for the unique section of an empty family and for
the proof of a vacuously true universal proposition.
The use of a common point in this situation also occurs in the
\href{https://leanprover.github.io/con-leche/con-leche-proof-idea.html}
{value interpretation of con-leche}~\cite{conidea}.
For comparison, trace encodings in proof-irrelevant models
\cite{lee,timany} arrange that a function with only empty outputs
has empty trace. Here the exceptional value is an explicit point,
and the other case will record a domain code and a graph.

\subsection{The two operations on binders}

For orientation, forming a function type takes a domain and a
family of \emph{types}. Forming a function takes a domain and
a family of \emph{values}. To keep evaluation independent of the
derivation we cannot inspect the inferred type of a lambda body
when computing the lambda itself.

Write \(E=\El(A)\). A \emph{section} of a family of sets
\(S_x\) on \(E\) is a function with \(f(x)\in S_x\) at each
\(x\in E\). Functions are identified when equal on \(E\).
Given values \(f(x)\) on \(E\), put
\begin{equation}\label{lam}
 \Lambda(A,f)=
 \begin{cases}
 \star & \text{if } f(x)=\star\text{ for every }x\in E,\\
 \mathsf{Fn}(A,\gr_E(f)) & \text{otherwise}.
 \end{cases}
\end{equation}
Define \(\app(\star,x)=\star\), and
\(\app(\mathsf{Fn}(A,g),x)=g[x]\) on the graph domain.
In particular a function returning a proposition code returns
\(\top\) or \(\bot\) there. Neither is \(\star\).

Given a family \(B\) of types on \(E\), let
\(\mathcal S(A,B)\) be its sections, identified when equal on \(E\).
Define
\begin{equation}\label{pi}
 \Pi(A,B)=
 \begin{cases}
  \prp(\forall x\in E,\ B(x)=\top)
   &\text{if } B(x)\in\cl_0\text{ for all }x\in E,\\
  \mathsf{Prod}(A,\gr_E(B),S)&\text{otherwise},
 \end{cases}
\end{equation}
where \(S=\set{\Lambda(A,f)\mid f\in\mathcal S(A,B)}\).
The tests in \eqref{lam} and \eqref{pi} inspect different things.
The former inspects values, the latter types. Both depend only on
the given domain and the indicated function on that domain. Use
fixed total extensions of these operations in HOL wherever a graph,
code or application is undefined. The next proof verifies that the
required constructions exist on all typed inputs.

\begin{proposition}[Sections and formation]\label{sections}
Let \(A\in\cl_i\) and \(B(x)\in\cl_j\) for every \(x\in E\).
Then \(\Pi(A,B)\in\cl_{\imx(i,j)}\), and the maps
\[
 \mathcal S(A,B)\ \underset{z\mapsto(x\mapsto\app(z,x))}
                    {\overset{f\mapsto\Lambda(A,f)}{\rightleftarrows}}\
 \El(\Pi(A,B))
\]
are inverse.
\end{proposition}
\begin{proof}
Suppose all the fibers are propositions. If one is false, there
are no sections and the product is false. Otherwise there is
exactly one section. Every value of it is \(\star\), so its image
is \(\star\) and application recovers it. This includes \(E\)
empty. For \(j=0\) the product belongs to \(\cl_0\). For \(j>0\)
the only proposition code in \(\cl_j\) is \(\top\), so the product
is \(\top\) and belongs to \(\cl_{\max(i,j)}\).

Otherwise choose \(x_0\) with \(B(x_0)\notin\cl_0\). Necessarily
\(j>0\). Every section has \(f(x_0)\ne\star\) by
Lemma~\ref{size}. Thus every image is a tagged graph. Reading
the graph recovers the section, and rebuilding the graph recovers
each element of \(S\). This also proves \(\star\notin S\), even
if a different fiber is empty and there is no section.

Put \(h=\max(i,j)\). The domain code, its extension and each
fiber code and extension are small at \(h\) by Lemma~\ref{size}
and transitivity. The graph of \(B\) is small by replacement.
The set of section graphs is small by the graph construction in
Section~\ref{s:types}. Its image under the tagging operation is
small as well. This proves the remaining formation assertion.
\end{proof}

\subsection{Separation and its limits}\label{separation}

There are three questions. Does a code determine its data? Can
unequal codes have equal carriers? Can their carriers even have a
common element? The answers differ.

\begin{proposition}[Separation by kind]\label{sep}
An inhabited carrier of a legal type lies in just one of five
disjoint classes of values. These are the proof point, type codes,
function graphs with the function tag, constructor nodes and
quotient classes. More precisely the following statements hold.
\begin{enumerate}
\item Shared constructor values require the same original family,
numerical instance, member and sequence \(K\). Shared quotient
values require the same level, domain and original relation.
\item Equality of noncollapsed product codes recovers the domain
and all codomain codes. Two such products have a common value
exactly when their domains are equal and at each input the two
codomain carriers have a common element.
\item Different sorts can share only \(\top\) and product codes.
For a noncollapsed product, its possible positive levels are
exactly the values \(\max(i,j)\) within the ceiling for which its
domain is in \(\cl_i\) and all codomain codes are in the same
\(\cl_j\), \(j>0\).
\end{enumerate}
\end{proposition}
\begin{proof}
Inspect the decoding rules. The possible outer tags of a type
code are \(0,1,2,3,5\), disjoint from \(4,6,7,8\). The two
conditions on data carriers and injectivity of tagged tuples
give the first assertion. For products compare the first two
coordinates of the codes. For a shared function compare its
domain and evaluate its graph at every input. Conversely choose
one common output at each input by HOL choice. The tagged graph
belongs to both carriers by the formation rule. For sorts inspect
the starting codes and take cases on the last product rule.
The reverse inclusion for levels is Proposition~\ref{sections}.
\end{proof}

For comparison, the predicative product of Felicissimo et al.\
\cite[Section~5]{felicissimo} records the two level annotations,
domain and family as part of its label. Our binder takes only a
domain code and the body on its legal inputs. In particular there
is no independent result-level label to inspect on an empty domain.
The obstruction in Proposition~\ref{nosep} concerns precisely this restriction. It
does not rule out models with enriched binders.

\begin{illustration}[Two meanings of an empty product]
Let \(E_1,E_2\) be distinct empty data codes, for example the
fibers of \(\mathsf{OnlyZero}\) at \(1,2\) with their indices
retained. Over a one-element data type the products
\(\one\to E_1\) and \(\one\to E_2\) are distinct codes with
empty carriers. In contrast \(E_1\to\Nat\) and \(E_2\to\Nat\)
both denote \(\top\). Each has the one section \(\star\).
\end{illustration}

\begin{proposition}[An obstruction to a partition]\label{nosep}
Even allowing \(\top,\bot,\star\) to be shared, distinct type
codes cannot in general have disjoint carriers in a model with
these extensional binder conventions. The obstruction already
occurs in closed types.
\end{proposition}
\begin{proof}
Take a ceiling at least three and a closed empty proposition
\(Z\). For \(j=0,1,2\) form \(T_j=\Pi z:Z.\,B_j\) where
\(B_0=Z,\ B_1=\Nat,\ B_2=\Sort\,1\).
Their classifiers are respectively \(\Sort\,0,\Sort\,1,\Sort\,2\).
Any binder determined by its domain and the body on legal inputs
gives the same code in all three cases. The first is a true
proposition, so the code must be \(\top\).

The types \(T_1\to\Nat\) and \(T_2\to\Nat\) now have the same
code, classified respectively in \(U_1,U_2\). Its carrier has
one function for every natural number. It cannot be a truth code
or the proof point. Thus even the sort carriers have a further
common element.

There is also an overlap between ordinary function types. Consider
\(\Nat\to\Sort\,1\) and \(\Nat\to\Sort\,2\).
They are different products since their codomains differ. The
two constant abstractions with respective bodies \(T_1,T_2\)
give the very same tagged graph, with output \(\top\) everywhere.
Their carriers differ, since the constant graph with output \(U_0\)
belongs only to the first. This is an intersection without equality.
\end{proof}

This argument uses the fact that a binder sees its written domain
and the function on that domain, with no inferred sort supplied as
a third argument. It makes no assertion about all models of Lean.
Insisting on different codes for two empty-domain products according
to their inferred levels would require a different interpretation
and a new argument that the choice respects conversion.

\section{The small language and its signatures}\label{s:relative}

The previous sections gave operations on sets. A Lean proof, however,
is a tree of judgments about expressions. To connect the two we put
a signature between the history and its interpretation. The diagram
shows where the proof obligations go.
\[
\begin{array}{ccc}
 \text{admitted history }\Delta&\longrightarrow&
      \text{signature }\Sig\\
 \text{source derivation}&\longrightarrow&
      \text{derivation over }\Sig\\[2pt]
 &&\downarrow\ {\scriptstyle M\models\Sig}\\[-1pt]
 &&\text{equality and membership in }V
\end{array}
\]
The first line turns the public consequences of declaration checking
into entries. The constructor checks and the expansion which justify
these entries remain available to the proof that constructs \(M\).
The second line translates a use of a declaration to a use of its
entries. In particular the rules for applying a function have no case
distinction on whether the function is a recursor, a constructor or
a local variable. The last line is Theorem~\ref{relative}. It assumes
the entries have been realized, and works for \emph{every} such
realization. Constructing one is the subject of the rest of the paper.

\begin{illustration}[Using an entry]
What must the proof of soundness know about addition? To type
\(\mathsf{add}\,(s\,n)\,0\), we need the type of \(\Nat\), the declarations of \(\mathsf{add},s,0\) and the local assumption \(n:\Nat\).
To identify the result with \(s\,n\) we also need the law
\[
             u:\Nat\ \vdash\ \mathsf{add}\,u\,0\equiv u:\Nat .
\]
We use this law with \(s\,n\) in place of \(u\). The declaration of
addition need never mention \(n\), or anticipate this particular use.

\end{illustration}

This example separates three objects. The \emph{signature} \(\Sig\)
gives global names, their types and the laws available for reasoning
with them. The \emph{context} \(\Gamma\) gives the local variables
and definitions. A \emph{derivation} uses both to establish a judgment
\[
                         \Sig\mid\Gamma\vdash t\equiv u:A .
\]
It is the derivation that contains the intermediate typing judgments.
A signature entry records what later derivations may use. We shall write \(M\models\Sig\)
for the separate assertion that an interpretation of the names
satisfies these requirements. There is no choice of \(M\) in \(\Sig\).

\subsection{Expressions and contexts}

Fix \((\rho,N)\) and resolve the global instances as in
Section~\ref{s:problem}. Here is the entire grammar of the language
used in the relative soundness argument. We use names up to renaming
of bound variables and substitute without capture.
\[
\begin{aligned}
 t,u,A,B\ ::={}& x\mid c\mid\Sort\,\ell\mid t\,u\\
              &{}\mid \Pi x:A.\,B\mid\lambda x:A.\,t\\
              &{}\mid \mathsf{let}\ x:A:=u\ \mathsf{in}\ t
                    \mid \theta[t_1,\ldots,t_k],\\
 \Gamma\ ::={}& \cdot\mid\Gamma,x:A\mid\Gamma,x:A:=u .
\end{aligned}
\]
Types are expressions. Write \(\ell,h\) for scoped level
expressions, \(i=\rho(\ell),j=\rho(h)\) for their values.
A variable \(x\) refers to a local binder. A constant \(c\) here
abbreviates the declaration with its written universe arguments.
The numerical key is used for lookup. Both the declaration identity
and the written arguments remain available in judging an expression.

Application is binary and associates to the left. In \(f\,a\,b\) the
subexpression \(f\,a\) has a type and value of its own. In a let, \(x\)
is bound only in the body. The levels \(\ell,h\) of a product's
domain and codomain occur in the formation rule. The only domain
information written on an abstraction is its type expression \(A\).
The last expression form
\(\theta[t_1,\ldots,t_k]\) binds no variables. Its brackets distinguish a
single operation on a complete list of operands from repeated
application.

\subsection{What a signature contains}

Regard \(\Sig\) as an ordered collection of the following entries.
A telescope \(\Xi=(x_1:A_1,\ldots,x_k:A_k)\) has distinct variables,
and \(A_r\) may depend on \(x_1,\ldots,x_{r-1}\).
\[
\begin{array}{ll}
 c:T & \text{a constant with a closed type},\\[2pt]
 \theta:(\Xi\Rightarrow T) & \text{an operation with result type \(T\) in \(\Xi\)},\\[2pt]
 (\Xi\vdash l\equiv r:T) & \text{a law in the indicated telescope}.
\end{array}
\]
The arrow \(\Rightarrow\) in the middle line belongs to the
notation for declarations. It does not form a type of the language.
The entry introduces a term \(\theta[\bar t]\) on supplying the operands.
There is no term for a partially supplied \(\theta\). A constant is already a term.
It may have a product type and admit
any well-typed partial application.

Use fresh names. Check the type of a constant in the empty context,
the telescope of an operation successively and its result type over
that telescope. For a law check its telescope and both expressions
at the displayed common classifier. A classifier in a judgment
can itself be the top sort, even when it cannot be bound as the
type of a new variable. These checks use the names and
laws in scope before the entry under consideration. In a block, one
can introduce the types of all the peers before checking the sides
of their equations. No equation can be used to justify itself.
The scope checks internal to a block do not expose a partial block
to a later declaration.

The formation checks accompany the construction of a signature.
Establishing \(l:T\) and \(r:T\) makes it meaningful to state a law.
Its validity will be a further obligation on \(M\). In particular
two constants \(a,b:A\) do not give a law \(a\equiv b:A\).
Nor does the declaration of a proof of \(\Id\,A\,a\,b\) give such a
law. The distinction between a law and a term of an identity type is
preserved throughout.

A source axiom gives a constant whose meaning must be supplied.
A definition and a theorem have bodies to be checked in the preceding
signature. A transparent definition \(c:T:=v\) also publishes the
law \((\cdot\vdash c\equiv v:T)\). An opaque definition or theorem
publishes its type and keeps its body sealed for conversion.
Retain the derivation of a theorem's body for
Section~\ref{s:compile}.

\subsection{The fixed rules for terms}

Fix \(\Sig\) and omit it to the left of the turnstile. Take the least
judgments generated by the following rules. Write \(\Gamma\vdash t:A\)
for \(\Gamma\vdash t\equiv t:A\) and say \(A\) is a type in \(\Gamma\)
when \(\Gamma\vdash A:\Sort\,\ell\) for some \(\rho(\ell)\leq N\). Begin with
the empty context. Extend a well-formed context by a fresh \(x:A\)
when \(A\) is a type there, or by \(x:A:=v\) when also \(v:A\).
All term judgments require a well-formed context.

Every displayed classifier \(\Sort\,\ell\) or \(\Sort\,h\) in the
formation premises must meet its bound. In comparing \(\Sort\,u\) with
\(\Sort\,v\), require \(u\approx v\), equality at \emph{every}
assignment, and \(\rho(u)<N\). The common type is
\(\Sort\,(\mathsf{succ}\,u)\). For two occurrences of the same
constant require the prescribed number of scoped level arguments,
each at most \(N\) after evaluation, with componentwise universal
equality. Use the declared type instantiated at the left list and
the checked numerical key. For instance the coincidence of \(u\)
and \(0\) under one assignment would give neither comparison.

An entry for \(x\) gives \(x:A\), with its type weakened over later
entries. A definition additionally gives \(x\equiv v:A\) there.
A global entry \(c:T\) gives \(c:T\) in any context. The sort rule is
\[
       \frac{\rho(u)<N\quad u\approx v}
        {\Gamma\vdash\Sort\,u\equiv\Sort\,v:\Sort\,(\mathsf{succ}\,u)} .
\]
Thus \(\Sort\,N\) can occur as a classifier at this ceiling even
though we cannot apply the sort rule to it. No rule moves a term
to a higher sort merely because one number is smaller than another.

Products, abstractions and applications have the following rules.
The domain on the left fixes the context of a body comparison.
\[
\frac{\Gamma\vdash A\equiv A':\Sort\,\ell\qquad
      \Gamma,x:A\vdash B\equiv B':\Sort\,h}
     {\Gamma\vdash(\Pi x:A.\,B)\equiv(\Pi x:A'.\,B'):
                    \Sort\,\imx(\ell,h)}
\]
\[
\frac{\Gamma\vdash A\equiv A':\Sort\,\ell\qquad
      \Gamma,x:A\vdash B:\Sort\,h\qquad
      \Gamma,x:A\vdash b\equiv b':B}
     {\Gamma\vdash(\lambda x:A.\,b)\equiv(\lambda x:A'.\,b'):
                    \Pi x:A.\,B}
\]
\[
\frac{\begin{gathered}
      \Gamma\vdash A:\Sort\,\ell\qquad\Gamma,x:A\vdash B:\Sort\,h\\
      \Gamma\vdash f\equiv g:\Pi x:A.\,B\qquad
      \Gamma\vdash a\equiv a':A
      \end{gathered}}
     {\Gamma\vdash f\,a\equiv g\,a':B[a/x]} .
\]
Both formation premises are retained even when conversion exposes
the product. In a longer application the next argument is checked
against the newly instantiated type.

Local definition and conversion are given by
\[
\frac{\Gamma\vdash A:\Sort\,\ell\qquad\Gamma\vdash v:A\qquad
      \Gamma,x:A:=v\vdash b:B}
     {\Gamma\vdash(\mathsf{let}\ x:A:=v\ \mathsf{in}\ b):B[v/x]},
\qquad
\frac{\Gamma\vdash t\equiv u:A\qquad
      \Gamma\vdash A\equiv B:\Sort\,\ell}
     {\Gamma\vdash t\equiv u:B}.
\]
\begin{illustration}[Conversion in a local definition]
In \(P:\Prop,h:P\) consider
\[
   \mathsf{let}\ X:\Prop:=P\ \mathsf{in}\ (\lambda y:X.\,y)\,h .
\]
Inside the body the local equation \(X\equiv P:\Prop\) permits
\(h:X\). The application has type \(X\), so the entire let has type
\(P\). Its value is \(h\). No global entry was added.
\end{illustration}

Use symmetry and transitivity at a common classifier. Include
\(\beta\) and let unfolding at the substituted result type, and
\(\lambda x:A.\,f\,x\equiv f:\Pi x:A.\,B\) for \(x\) fresh for
\(f\) and the outer context. These equations require the respective
formation and typing premises above. For \(P:\Prop\) and \(p,q:P\)
include \(p\equiv q:P\). Lookup lifts a stored local type or
definition over the intervening binders. Substitutions displayed
in conclusions are operations on syntax. We assume no general
weakening or substitution rule on derivations. In particular the
semantic substitution equation below does not prove syntactic
admissibility of such a rule.

\subsection{Instantiating an operation or a law}

There are two remaining rules. Both are instances of the same
substitution principle. Write \(\Gamma\vdash\sigma:\Xi\) when
\(\sigma=(t_1,\ldots,t_k)\) and
\[
       \Gamma\vdash t_i:A_i[\sigma_{<i}]
                         \qquad(1\leq i\leq k).
\]
Here \(\sigma_{<i}\) replaces only the variables before \(x_i\).
To compare two such lists require that each is typed and that
\(\Gamma\vdash t_i\equiv t'_i:A_i[\sigma_{<i}]\) for every \(i\),
using typed conversion to align the domains. Write
\(\Gamma\vdash\sigma\equiv\sigma':\Xi\) for this comparison.
The two rules are
\[
 \frac{\theta:(\Xi\Rightarrow T)\ \text{in }\Sig
       \qquad\Gamma\vdash\sigma\equiv\sigma':\Xi}
      {\Gamma\vdash \theta[\sigma]\equiv \theta[\sigma']:T[\sigma]},
 \qquad
 \frac{(\Xi\vdash l\equiv r:T)\ \text{in }\Sig
       \qquad\Gamma\vdash\sigma:\Xi}
      {\Gamma\vdash l[\sigma]\equiv r[\sigma]:T[\sigma]} .
\]
In \(\theta[\sigma]\) the brackets display the operands of a new term.
In \(l[\sigma]\) they denote substitution in an existing expression.
The case \(\sigma'=\sigma\) gives the typing rule for an operation.
An empty telescope needs no arguments. In this sense a constant is
the nullary case of an operation.

\begin{illustration}[Natural numbers in the signature]
With \(N\geq 2\) the arithmetic example uses the entries
\[
\begin{aligned}
 &\Nat:\Sort\,1,\quad 0:\Nat,\quad s:\Nat\to\Nat,\quad
       \mathsf{add}:\Nat\to\Nat\to\Nat,\\
 &u:\Nat\ \vdash\ \mathsf{add}\,u\,0\equiv u:\Nat,\\
 &u:\Nat,v:\Nat\ \vdash\
        \mathsf{add}\,u\,(s\,v)\equiv s\,(\mathsf{add}\,u\,v):\Nat .
\end{aligned}
\]
Both arrows in the type of addition are ordinary products.
In \(n:\Nat\), application
gives \(\mathsf{add}\,(s\,n):\Nat\to\Nat\). A second application
gives \(\mathsf{add}\,(s\,n)\,0:\Nat\). Instantiating the first
law by \(\sigma=(s\,n)\) gives the equation with which we began.
The two application judgments are consequences of the signature.
Neither is an entry in it.

\end{illustration}

\begin{illustration}[A recursor is a constant in the signature]
For a permitted motive level \(v<N\) the natural number recursor has
the following type. Put \(\mathsf{Step}(C)=\Pi n:\Nat.\,C\,n\to C\,(s\,n)\).
\[
 R_v:\Pi C:(\Nat\to\Sort\,v).\
           C\,0\to \mathsf{Step}(C)\to\Pi n:\Nat.\,C\,n .
\]
In the telescope \(\Xi=(C:\Nat\to\Sort\,v,\ z:C\,0,\ d:\mathsf{Step}(C))\)
its two laws are
\[
\begin{aligned}
 \Xi&\vdash R_v\,C\,z\,d\,0\equiv z:C\,0,\\
 \Xi,n:\Nat&\vdash R_v\,C\,z\,d\,(s\,n)
       \equiv d\,n\,(R_v\,C\,z\,d\,n):C\,(s\,n).
\end{aligned}
\]
Thus \(R_v\,C\,z\) can be passed as an argument. No computation
law applies at this prefix. For mutual recursion there are more
constants and laws, with the prescribed motives and methods of the
whole group. The rule for using any one of them stays the same.
The work of proving them true occupies Sections~\ref{s:recursion}--\ref{s:extensions}.

\end{illustration}

\subsection{A dependent projection has one operand}

We allow an operation entry to distinguish the variables used in
checking it from the arguments supplied to the operation. Write
\(\theta:(\Xi\mid I\Rightarrow T)\), with \(I\) an ordered sublist of
the positions in \(\Xi\). The term in the operation rule is then
\(\theta[\sigma|_I]\). Its type is still \(T[\sigma]\), and checking the
rule still uses the \emph{whole} tuple. Ordinary operations take all
positions. The list \(I\) is fixed by the entry. For projections the
symbol records just the written family name and field number, and
\(I\) selects the subject alone. Different permitted instances of
a projection impose requirements on the same unary operation.

For clarity, the general congruence rule for such an operation
requires two legal instances at a common result type, using typed
conversion, and a typed equality for each \emph{written} operand.
The two checking tuples may come from different derivations. No
comparison of omitted entries is required. This includes the rule
for equal subjects with convertible induced field types.

\begin{illustration}[The second field of a dependent pair]
Consider a dependent pair family \(S\) with fields \(a:A\)
and \(b:B\,a\). To be definite let \(A:\Sort\,1\) and
\(B:A\to\Sort\,1\), at a ceiling of at least two. Write
\(\Theta=(A:\Sort\,1,\ B:A\to\Sort\,1)\) and use
\(\Pi\Theta\) to bind these two variables. The family and its
constructor are constants
\[
 S:\Pi\Theta.\,\Sort\,1,\qquad
 c:\Pi\Theta.\,\Pi a:A.\,B\,a\to S\,A\,B .
\]
Set \(\Xi=(\Theta,t:S\,A\,B)\). Write \(t.j\) for \(\theta_{S,j}[t]\).
The two entries, writing the selected variable in place of its
position, are
\[
 \theta_{S,0}:(\Xi\mid t\Rightarrow A),\qquad
 \theta_{S,1}:(\Xi\mid t\Rightarrow B\,(t.0)).
\]
With \(z:S\,D\,F\) the tuple \((D,F,z)\) justifies
\(z.1:F\,(z.0)\). Substitution acts on \(D,F,z\) in this
derivation. In the expression \(z.1\) it acts only on \(z\).
If two derivations supply different families \(F\), each must prove
membership of the very same value at its own resulting type.

Writing \(w=c\,A\,B\,a\,b\), the laws in
\(\Theta,a:A,b:B\,a\) give
\[
 w.0\equiv a:A,\qquad w.1\equiv b:B\,a .
\]
Before conversion the second projection has type \(B\,(w.0)\).
Congruence with the first law gives the desired type. Reconstruction
in \(\Xi\) gives
\[
                  t\equiv c\,A\,B\,(t.0)\,(t.1):S\,A\,B .
\]
The semantic obligation is to exhibit a single field selection
satisfying all these judgments. We shall do so in
Section~\ref{s:extensions} by storing the actual values of the
fields in the constructor.

\end{illustration}

\subsection{From a declaration to a particular use}

An \emph{instance} is what we obtain by filling the slots of a
general declaration. There are two different substitutions. First
choose the universe arguments, for example the motive level \(v\)
of \(R_v\). This selects a constant. Then supply expressions for the
variables of a telescope, in their stated order. This selects a
particular use of an operation or a law. A law can have infinitely
many uses while occupying just one line of a signature.

\begin{illustration}[The successor row at one argument]
Take the motive \(C=\lambda n:\Nat.\,\Nat\), the base \(z=0\)
and \(d=\lambda k:\Nat.\,\lambda r:\Nat.\,s\,r\). Here \(v=1\).
With \(n\) replaced by \(s\,0\), the successor row gives
\[
 R_1\,C\,0\,d\,(s(s\,0))\equiv
                 d\,(s\,0)\,(R_1\,C\,0\,d\,(s\,0)):\Nat .
\]
The type required of \(d\) was determined only after we chose
\(C\). The right side reduces further by two applications of
\(\beta\). Those steps belong to the derivation.
\end{illustration}

\subsubsection{Which entries can be published?}
The source checks the identity, arity and level expressions of each
instance, including the required all-assignment equalities, before
using its numerical representative. Inductive declarations must
satisfy the source conditions on expansion, positivity, compact
presentation (U4) and universal result agreement (N3). The permitted motive
levels come from the original elimination test. In particular, for
a potentially propositional block, elimination into data requires
a single family, either empty or with one constructor whose fields
are proofs or whole result indices as specified in the source.
A favorable choice of \(\rho\) cannot add an eliminator. These are
obligations of the producer of a signature.

\subsubsection{Which projections can be used?}\label{projectionlimit}
The subject must have the saturated type of the indicated family
with one constructor. Use the declared parameter count, include the
indices of an indexed subject, and check the requested field position.
The argument checks here are those of Section~S2. Check the family
spine through its indices and the constructor through its parameter
prefix, using the actual signatures. On a constructor computation
check the constructor spine through all its fields. A spine is just
the successive applications starting at a head. Its terminal type
is the result of the successive substitutions.
In the constructor telescope substitute each needed earlier legal
projection, skipping a field when its variable is absent from the
remaining telescope. The selected type must be well formed.
For a propositional subject the selected field and every earlier
field used in this way must be proof-valued. Thus a constructor
witnessing existence cannot make its hidden data available by
projection. Reconstruction requires additionally a nonrecursive,
unindexed family, legality of every projection and a rebuilt term
of the same type. Projection typing alone does not supply that law.

\paragraph{The projection test in the formalization.}
Let \(h\) be the family result level at the actual universe arguments.
When \(\rho(h)=0\), the rule \texttt{lh\_legal} requires a derivation
\(A:\Sort\,v\) for the selected field type, with \(\rho(v)=0\).
The evidence includes the classifier expression \(v\). Its numerical
value suffices here because the interpretation of \(\Sort\,v\) at
this assignment decodes to precisely class zero. Conversion of sorts
continues to require equality at every assignment.

For example take the one-constructor family
\[
 F.\{u\}:\Pi X:\Sort\,u.\,X\to\Sort\,u,\qquad
 C.\{u\}:\Pi(X:\Sort\,u)(x:X).\,F.\{u\}\,X\,x .
\]
In \(X:\Sort\,u,x:X\) put \(z=C.\{u\}\,X\,x\).
At \(\rho(u)=0\) both \(F.\{u\}\,X\,x\) and \(X\) are classified
at ground level zero. With that reading of Section~S4, the legal
projection \(z.0:X\) advances the telescope
\(\Pi y:X.\,F.\{u\}\,X\,y\) to \(F.\{u\}\,X\,(z.0)\).
The binder cannot be skipped. The variable rule supplies
\(X:\Sort\,u\) directly. No conversion \(u\approx 0\) is available
or needed. Appendix~\ref{sec:checked} describes the regression proof.

\subsubsection{Which computations are available?}
Only the designated declarations have the primitive laws. A recursor
equation uses its own constructor, method and selected recursive
calls. Its instantiated indices must agree by typed conversion, and
both the constructor and recursor argument lists must be checked.
For \(\Quot.\mathsf{lift}\), the proof that the function respects the
relation is an actual argument. Its type is checked even though its
value is \(\star\). Numerals and strings may be expanded as in
Section~\ref{s:extensions}. A family of closed equations on numerals
is a scheme indexed by the numerals. It supplies no equation on a
variable by replacing a numeral with a variable. Open equations
such as the two for addition are separately specified.

The source history is finite. A scheme is a finite description of
its instances, and any one derivation uses only finitely many of
them. The realization must justify every permitted instance. If a
proposed use has a further restriction, one must exhibit the
authorized template and the typed substitution into it, or justify
a more general template separately. It would defeat the argument
to put the desired conclusion into the signature at the point of use.

\subsubsection{When a check depends on the particular use}\label{uses}

There is a subtle point about presenting all these checks as
signature entries. A source rule can require a typing derivation
at the very subject of a projection. Merely having a type for
one particular subject does not prove that a uniform open derivation
exists with a new variable instead. We use the following precise
convention for a scheme.

Fix the syntactic pattern, its permitted substitutions and its
checking premises when the scheme is published. A use is a finite
rule tree with those premises as smaller derivations. A realization
must validate the conclusion at \emph{every} assignment at which
the checking premises hold semantically. It may use the already
proved laws of the prefix. The operations on written operands
are fixed once, uniformly in these uses. A telescope entry is
the special case in which the premises simply say that the tuple
fits. The new convention is a rule for supplying entries, never
permission to assume an arbitrary instance of the desired soundness
theorem.

For a projection the pattern is traversal of the specified
constructor telescope, recording for each binder either a skip
justified by absence or the already checked earlier projection.
Its semantic premises are membership of the subject at the named
family, the corresponding earlier memberships, the indicated sort
tests and formation of the selected type. For reconstruction include
the rebuilt term and its typing. For a computation row retain both
lists of arguments, their successive memberships, the selected
constructor and method, and the comparisons of indices and major.
Section~\ref{s:extensions} proves these implications for all legal
values. This formulation avoids assuming that specific projection
checks can be generalized to a field law with fewer premises.

Here is the precise division of work in \texttt{lh\_schemes}. Fix
the environment and side parameters. Let \(p\) be a collection of
premises, all true in the following sense. Context goals contribute
truth, equation and directed goals contribute equality and membership
at every fit, and a traversal goal contributes an invariant \(q\)
of its context, family, subject, head, position and residual telescope.
\begin{enumerate}
\item Every traversal from \(p\) preserves \(q\). Every legal selection
from \(p\) gives membership of the projected value in the selected type.
\item Each projection computation, structure reconstruction or
recursor computation from \(p\) gives equality and membership.
\item Literal equations hold in every context. A numerical or
quotient computation from \(p\) gives equality and membership when
both endpoint typings are among the premises.
\end{enumerate}
Stability requires that for \emph{each} table agreeing on the old
vocabulary there \emph{exists} an invariant \(q\) satisfying all three
conditions there. This order lets the operands contain new symbols.
The auxiliary account by entries and substitutions describes how to
prove these obligations. The actual induction uses the source rules
with their listed premises.

\subsection{Realizations and evaluation}

The signature can be written down before any of its types has been
interpreted as a set. To interpret it, choose a value \(M(c)\in V\)
for each constant and a HOL function \(M(\theta):V^k\to V\) for each
operation of arity \(k\). The power \(V^k\) here denotes tuples of
arguments in HOL. There is no requirement to collect every possible
tuple into a small set of the source theory.

Given these choices and a local assignment \(\gamma\), evaluate
expressions by the following recursion. We suppress \(M\) on the
brackets and write \(\gamma[x:=a]\) for extension by the value \(a\).
\[
\begin{aligned}
 \sem{x}_\gamma &= \gamma(x),&
 \sem{c}_\gamma &= M(c),&
 \sem{\Sort\,\ell}_\gamma &= U_{\rho(\ell)} .
\end{aligned}
\]
\[
\begin{aligned}
 \sem{f\,a}_\gamma
   &=\app(\sem f_\gamma,\sem a_\gamma),\\
 \sem{\Pi x:A.\,B}_\gamma
   &=\Pi(\sem A_\gamma,a\mapsto\sem B_{\gamma[x:=a]}),\\
 \sem{\lambda x:A.\,b}_\gamma
   &=\Lambda(\sem A_\gamma,a\mapsto\sem b_{\gamma[x:=a]}),\\
 \sem{\mathsf{let}\ x:A:=v\ \mathsf{in}\ b}_\gamma
   &=\sem b_{\gamma[x:=\sem v_\gamma]},\\
 \sem{\theta[t_1,\ldots,t_k]}_\gamma
   &=M(\theta)(\sem{t_1}_\gamma,\ldots,\sem{t_k}_\gamma).
\end{aligned}
\]
Use the same total operations as in Section~\ref{s:functions}. A binder depends
only on the body function on its legal domain, with a fixed default
for invalid input. No clause asks how a typing judgment was proved.

Write \(\gamma\models_M\Gamma\) when each entry \(x:A\) receives
an element of \(\El(\sem A)\) evaluated at the preceding entries.
For \(x:A:=v\) also require the assigned value to be the value of
\(v\) there. Thus the empty assignment fits the empty context.
An empty domain at a prefix prevents extending that assignment.

Now \(M\models\Sig\) means that the following conditions hold for
every entry of \(\Sig\). In the last three lines quantify over every
\(\xi\models_M\Xi\).
\[
\begin{array}{lll}
 c:T
     &\quad& M(c)\in\El(\sem T_M),\\[2pt]
 \theta:(\Xi\Rightarrow T)
     && M(\theta)(\xi)\in\El(\sem T_{M,\xi}),\\[2pt]
 \theta:(\Xi\mid I\Rightarrow T)
     && M(\theta)(\xi|_I)\in\El(\sem T_{M,\xi}),\\[2pt]
 (\Xi\vdash l\equiv r:T)
     && \sem l_{M,\xi}=\sem r_{M,\xi}\in\El(\sem T_{M,\xi}).
\end{array}
\]
There is no additional choice of a value for a law. Its truth is a
condition on the choices already made. For schemes include the
universal implications of Section~\ref{uses}.

\begin{illustration}[Two realizations]
Add a fresh
axiom \(k:\Nat\) to a signature with the usual natural numbers.
Giving \(k\) the value of zero or of its successor yields two
realizations of the same signature. Had we introduced \(k\) by a
transparent definition with body zero, the unfolding law would
exclude the second choice. A signature can also have no realization. An
axiom asserting a proposition with empty interpretation gives an
example.
\end{illustration}

Section~\ref{s:assembly} constructs a realization along a history,
preserving the earlier choices at each extension. The theorem below
uses only \(M\models\Sig\). Its proof consequently applies also to a
temporary signature in which the types of new names are available
but their computation equations have yet to be established.

\subsection{Substitution and relative soundness}

\begin{lemma}[Substitution]\label{substitution}
Let \(\sigma\) replace the variables of \(\Xi\) by terms in \(\Gamma\)
and put \(\sigma_\gamma=(\sem{\sigma_1}_\gamma,\ldots,
\sem{\sigma_n}_\gamma)\). For every term in the indicated variables,
\[
                        \sem{t[\sigma]}_\gamma=\sem t_{\sigma_\gamma}.
\]
If the entries of \(\sigma\) satisfy their successively substituted
domains at \(\gamma\), then \(\sigma_\gamma\) satisfies \(\Xi\).
For a target context with definitions require also that the entries
satisfy the substituted defining equations.
\end{lemma}
\begin{proof}
We first note by induction that the value of a term depends only on the
values of its free variables. For the substitution identity use structural
induction on \(t\). The variable case is the definition of
\(\sigma_\gamma\). The clauses for constants and sorts are independent
of the assignment. Application and operations apply the same function
to equal arguments. Under a binder, rename its variable fresh. Extending
the substitution by this variable and evaluating at \((\gamma,a)\)
gives precisely \((\sigma_\gamma,a)\), by the free-variable observation.
The two domain codes agree by induction. The body functions therefore
agree on that common domain. This proves both binder cases. For a let
the extra entry is the value of its defining expression, the same on
both sides by induction. Finally, at entry \(k\) of a typed substitution
the first identity changes its substituted classifier into
\(\sem{A_k}_{\sigma_\gamma|_{<k}}\). Induction on \(k\) now proves the
second assertion. The same argument checks a local defining equation.
\end{proof}

\begin{theorem}[Relative soundness]\label{relative}
For every signature \(\Sig\), every realization \(M\) and every
local assignment \(\gamma\), we have
\[
 \frac{\Sig\mid\Gamma\vdash t\equiv u:A
       \qquad M\models\Sig\qquad\gamma\models_M\Gamma}
      {\sem t_{M,\gamma}=\sem u_{M,\gamma}
                          \in\El(\sem A_{M,\gamma})}.
\]
In particular this argument uses no construction peculiar to a
particular inductive declaration.
\end{theorem}
\begin{proof}
Induct on the derivation, with arbitrary satisfying local assignments.
The variable case uses \(\gamma\models_M\Gamma\), and the constant
case uses \(M\models\Sig\). For lifted lookup restrict the assignment
to the earlier context and use the free-variable observation.
The sort case follows from \(U_i\in\cl_{i+1}\) when \(i<N\).
For product congruence the two domains have the same code. For each
element of its extension the induction hypothesis gives identical
codomain codes. This suffices both for equality in \eqref{pi} and for
equality of truth values in the propositional case. Product formation
was proved above.

For abstraction use the common domain in the same way. On it the two
bodies are equal sections of the family specified by the typing premise.
Equation~\eqref{lam} gives a common value and
Proposition~\ref{sections} proves its membership, also on an empty
domain.
For application take the common function and the common argument.
The inverse of the section bijection gives membership at that argument.
Lemma~\ref{substitution} identifies the resulting type with the required
substituted classifier. These same two results give the \(\beta\)-law.
The other inverse law gives function \(\eta\), using freshness to
keep the function fixed while extending the assignment.

For a let, the premise on its value gives a satisfying extended
assignment, including the local equation. The body premise applies there.
Substitution gives the stated result type and the unfolding equation.
Conversion replaces a code by an equal code. Proof irrelevance holds
since every inhabited proposition has the single member \(\star\).
Symmetry and transitivity are equality in \(V\). In transitivity
the two occurrences of the middle term have the same value because
the interpretation is a function of its written syntax and assignment.

Finally a signature law applies at \(\sigma_\gamma\) by the second
part of Lemma~\ref{substitution}, using the induction hypotheses for
the arguments. Apply its first part to both sides and to the classifier.
For an operation each checking tuple fits its telescope by the
argument premises. The realization gives membership at each
instantiated type by Lemma~\ref{substitution}. For congruence,
the induction hypotheses for the written operands identify the
arguments of \(M(\theta)\). Its outputs therefore agree. In particular
for a projection this last step needs just equality of the subjects.
Any conversion of result types uses the type comparison premise.
For a scheme apply the induction hypotheses to the
finite checking premises, including premises under extended
assignments where a binder occurs. This gives exactly the
antecedent of its semantic implication. Apply the implication.
This exhausts the rules.
\end{proof}

\begin{corollary}[Separation in a realized context]\label{src-sort}
If \(\Gamma\vdash\Sort\,i\equiv\Sort\,j:A\) holds over a realized
signature and \(\Gamma\) has a satisfying assignment, then \(i=j\).
\end{corollary}
\begin{proof}
Evaluate at the assignment. Theorem~\ref{relative} gives \(U_i=U_j\).
Apply Corollary~\ref{sort-inj}.
\end{proof}

Common membership of a value in two sorts would give no such
conclusion. The assertion concerns equality of the sorts themselves.
For symbolic levels \(l,m\) this proves
\(|l|_\rho=|m|_\rho\) at the assignment in question. To conclude
\(l\approx m\) by this argument we must obtain the result at every
assignment, each at a sufficient ceiling. In particular \(u\) and
\(v\) cannot be distinguished at \(\rho(u)=\rho(v)=0\).
There is also a different limitation. In a context containing a
variable of an empty type there may be no assignment at all. Semantic
sort injectivity is unconditional in the model. A syntactic
inversion theorem for all contexts does not follow from it alone.

In HOL Light \texttt{LH\_SORT\_SEPARATION} makes the fitting
assignment explicit. For an admitted history the same implication
is a conjunct of \texttt{lh\_interpretation}. Equality of sort
codes recovers the numerical levels. Equality of their entire
decoded sets also recovers the levels. A single common element
need not do so, by Proposition~\ref{sep}. None of these implications
inverts the syntax of a universe expression.

\paragraph{Coincidence at one assignment.}
At \(u=v=3\) separation alone is silent. A comparison valid uniformly
would also hold at \(u=0,v=1\) if we have a realized environment and
a fit there. It would give \(0=1\). There is an additional point for
a \emph{single} ground comparison in the empty global environment.
We give the following mathematical argument under the size premise.

Retain the written syntax of a finite derivation and change the
assignment arbitrarily. In the empty environment no constant,
registered block, primitive or literal rule is available. No
traversal can start, so the numerical zero test of a projection
cannot intervene. Induct simultaneously over the remaining context
and term trees. A local lookup, unfolding or syntactic substitution
uses the same entry or expression. All level equalities are universal.
For each numerical upper bound take the new evaluation, adding one
for a strict inequality. Take a maximum with the finitely many
thresholds from the premises. Each rule then applies at every
ceiling above this threshold, even under local definitions.

Thus even an indirect derivation comparing \(\Sort\,u\) and
\(\Sort\,v\) in the two empty contexts at the coincident assignment
would give the impossible comparison at the separating assignment.
Similarly \(P:\Sort\,u,p:P,q:P\) at \(u=0\) alone cannot give
\(p\equiv q:P\). Retake \(u=1\), set \(P=U_0\), and assign
\(p=\bot,\ q=\top\), distinct inhabitants of \(\El(U_0)\).
Soundness gives a contradiction. The proof-irrelevance rule requires
a derivation at \(\Prop\). The expression \(\imx\,u\,0\) is
universally zero and supports the sort comparison with zero.
Projection legality has its own explicitly numerical test. Neither
that test nor issued numerical grants can be transported by the
empty-environment argument.

\subsection{Extending a realization}

A signature and a realization are separate objects. Once the
interpretation has been constructed up to a certain point, it is
useful to carry \(\Sig\), \(M\) and a proof of \(M\models\Sig\)
together. What must be added when we extend the history?

\begin{proposition}[Extension]\label{model-extend}
Let \(\Sig'\) extend \(\Sig\) by new entries, with all old entries
unchanged. Suppose \(M\models\Sig\) and that the assignment \(M'\)
on the larger signature agrees with \(M\) on its old constants
and operations. Then \(M'\models\Sig'\) if and only if \(M'\)
satisfies the new entries.
\end{proposition}
\begin{proof}
Only sufficiency needs proof. By structural induction every old
expression has the same value in the two assignments at the same
local values. The only cases that consult the global assignment
are constant lookup and the application of a specified operation.
Agreement gives those cases, and the induction under binders is
as in Lemma~\ref{substitution}. Reading the domains of an old
telescope in order shows that a tuple fits it in \(M'\) exactly
when it fits in \(M\). In particular take \emph{any} such tuple in
\(M'\), even one obtained by evaluating arguments that mention new
constants. The old law holds at that tuple in \(M\). Its endpoints
and classifier have unchanged values, so it holds there in \(M'\).
The same reasoning gives the old typing conditions. For a scheme the implication
proved for all legal values in the old interpretation still holds.
A new term is one more way of supplying those values.
\end{proof}

\begin{illustration}[Adding a definition]
Let \(v:T\) be derivable in the empty context and add
a transparent definition \(c:T:=v\). Put \(M'(c)=\sem v_M\).
Theorem~\ref{relative} gives its membership, and agreement on the
earlier names gives \(M'(c)=\sem v_{M'}\). These are exactly the
two new obligations. For an opaque definition we can choose the
same value, although the public signature omits the unfolding law.
Thus a particular realization constructed from the history can have
properties beyond those required of an arbitrary realization.
\end{illustration}
A mutual block has many more entries, but the extension argument
is identical once we have constructed their meanings and proved
their laws. This explains why the rest of the proof can proceed
declaration by declaration.

\subsection{Why soundness quantifies over fitting assignments}\label{loop}

The proof of Theorem~\ref{relative} evaluated the middle expression
in a transitivity step without considering its derivations. Why
take such care to evaluate the written expression directly?
A tempting alternative would be to normalize types and recover
all the missing information from their normal forms. Here is the
problem with this suggestion. A variable may stand for a proof
that cannot exist. The rules still let us reason under its binder.

\subsubsection{Example. A loop with no starting point}

Declare
\[
          \Loop:\Prop,\qquad \roll:\Loop\to\Loop .
\]
Think of a purported proof as a chain of applications of \(\roll\).
There is no constructor with which to start. Induction with the
constantly false motive proves \(\neg\Loop\), since its only method
can return the induction hypothesis. Yet the assumption
\(h:\Loop\) is a well-formed context. The sole constructor field
is a proof. The singleton elimination rule therefore permits
a motive with constant value a data type \(A\). Given \(f:A\to A\),
ask induction to apply \(f\) once for each roll.
\[
 w(h)=\Loop.\mathsf{rec}\,(\lambda\_.\,A)\,
                         (\lambda\_\,r.\,f\,r)\,h .
\]
Proof irrelevance gives \(h\equiv\roll\,h:\Loop\).
Congruence and the constructor equation give
\[
                 w(h)\equiv w(\roll\,h)\equiv f(w(h)).
\]
With \(f\) successor this gives \(x\equiv s(x)\) for \(x=w(h)\).
Recall that \(\mathsf{Fin}(n)\) consists of a number \(k\)
and a proof of \(k<n\). Its last element at \(s(x)\) is the
pair formed from \(x\) and the proof of \(x<s(x)\).
Convert it through \(\mathsf{Fin}(w(\roll\,h))\) to \(\mathsf{Fin}(x)\).
The first projection still computes to \(x\), so the second proves
\(x<x\). Discharging \(h\) proves the very statement \(\neg\Loop\)
with which we began.

\subsubsection{Example. A closed function with an infinite reduction}
There is a stronger consequence. Choose a ceiling large enough to
take \(A=\Sort\,1\), and choose \(f(B)=B\to\Nat\). Write \(R(h)\)
for this instance of \(w(h)\). We have a conversion between
\emph{types},
\[
       R(h)\equiv R(\roll\,h)\equiv R(h)\to\Nat .
\]
In the context \(h:\Loop,\ x:R(h)\), the variable \(x\) can therefore
serve as a function with domain \(R(h)\) and also as its own argument.
Consequently
\[
     d_h=\lambda x:R(h).\,s(x\,x)
           \quad\text{has type } R(h)\to\Nat
           \quad\text{and by conversion has type }R(h).
\]
Here \(s\) denotes successor. Expand the abbreviation \(d_h\).
The following term is closed, has type \(\Loop\to\Nat\), and admits the
infinite sequence
\[
 \lambda h:\Loop.\,d_h\,d_h
 \ \longrightarrow_\beta\ \lambda h:\Loop.\,s(d_h\,d_h)
 \ \longrightarrow_\beta\ \lambda h:\Loop.\,s(s(d_h\,d_h))
 \ \longrightarrow_\beta\ \cdots .
\]
Each step contracts the indicated self-application under the binder,
and thereafter under the accumulated successors. Conversion was used
to \emph{type} the expression. Every step displayed here is ordinary
\(\beta\)-reduction. In fact the displayed self-application is
the only \(\beta\)-redex. In the annotation \(R(h)\) write the
method directly as \(\lambda\_\,B.\,B\to\Nat\), so that the
recursor application is \(\beta\)-normal. The successor and the
variable-headed application introduce no redex. Inductively every
finite full \(\beta\)-reduct retains exactly one self-application.
Thus even weak normalization for full \(\beta\) alone fails. Weak-head
computation need never enter the lambda. No closed input to this
function or proof of falsehood has been obtained.

\subsubsection{What the example proves}
The conversion used above relies on the same freedom to replace a
proof by a constructor proof that occurs in \href{https://github.com/digama0/lean-type-theory/blob/master/typesys.tex}
{Carneiro's discussion of undecidability}~\cite{carneiro}. There the assumption is
accessibility along an infinite chain. Each replacement makes another
step of a simulation available. Proving that a halting run gives a
conversion and excluding every possible conversion for a nonhalting
run are different tasks. We use neither implication. The point here
is that an argument which needs to invert conversion in \emph{every}
syntactic context has undertaken a task that \eqref{goal} does not
ask of it.

There is no assignment to \(h:\Loop\). A closed abstraction over
\(h\) nevertheless has a value. Its domain is empty, so the unique
section is represented by \(\star\).
This is exactly the case covered by Proposition~\ref{sections}.
In particular the proof needs neither strong normalization nor
a theorem asserting uniqueness of typing in all syntactic contexts.

\section{One theorem of dependent recursion}\label{s:recursion}

We turn to the existence of a realization. It is useful to begin with
the operation that will eventually interpret \emph{every} recursor.
Neither universes nor syntax will be needed in its proof.
We follow the rule-set approach to inductive definitions
\cite{aczel,dybjer,lee,timany}. We will keep track of individual
premises even when their conclusions coincide. This is essential
for recovering the arguments to a particular method.

\subsection{Rules and the set they generate}

Think first of the natural numbers. A rule for zero has no premises,
and the rule for successor has the preceding number as its one
premise. In a tree a node may have a whole family of children.
In a mutual definition we also have to remember which family each
child belongs to. An index will carry this information. A
representation will carry the actual value. We need both because
a single value can be used with different induction motives.

Let \(I\) be a type of indices and \(V\) the type of representations.
Write \(q=(i,z)\) for a pair consisting of an index and a representation.
We are given a collection of rules \(w\). Rule \(w\) has conclusion
\(q_w\), a set \(J_w\) of premise positions, and a premise \(q_{wp}\)
for each \(p\in J_w\). In particular two positions may have the same
premise. A direct recursive argument supplies one position. A function
returning recursive arguments supplies one position for each legal
input. All sets in this paragraph may be HOL predicates on fixed
simple types. For example \(J_w\) may be a predicate on a common type
of positions. Empty collections are allowed.

For a predicate \(X\) on pairs define
\[
  \Step(X)=\set{q_w\mid \forall p\in J_w,\ q_{wp}\in X},
  \qquad L=\bigcap\{X\mid\Step(X)\subseteq X\}.
\]
This is the least fixed point construction for a monotone operator
on a complete lattice~\cite{tarski}. The intersection means universal
quantification over predicates in HOL.
It does not require a code for the collection of all such predicates.
Monotonicity gives \(\Step(L)\subseteq L\), since
\(\Step(L)\subseteq\Step(X)\subseteq X\) for each closed \(X\).
Hence \(\Step(L)\) itself is closed and \(L=\Step(L)\).
Thus a member of \(L\) has a last rule. To prove a property of all
members it suffices to show that the property passes from the premises
of each rule to its conclusion. We may assume membership as well as
the property for each premise, by applying leastness to their conjunction.

\subsection{Methods and their compatibility}

Call \(w\) \emph{applicable} if all \(q_{wp}\) belong to \(L\). Suppose
that for every \(q\in L\) a set \(M(q)\) of possible answers has been
given. For each applicable rule suppose given a function
\[
           h_w:\prod_{p\in J_w}M(q_{wp})\longrightarrow M(q_w).
\]
This notation includes extensionality on \(J_w\). In HOL the function
can have a total representative whose values outside its displayed
domain are immaterial.

\begin{definition}\label{methods-def}
The methods \(h_w\) are \emph{compatible} if the following holds.
Let \(w,u\) be applicable and \(q_w=q_u\). If \(a,b\) are legal lists
of answers for the two rules and
\[
  q_{wp}=q_{ur}\quad\Longrightarrow\quad a_p=b_r
                  \qquad(p\in J_w,\ r\in J_u),
\]
then \(h_w(a)=h_u(b)\).
\end{definition}

This condition is local. It compares two ways of producing a single
value. It mentions neither a recursive function nor any particular
computation of the children's answers.

\subsection{Existence, equations and uniqueness}

\begin{theorem}[Dependent recursion]\label{fold}
For compatible methods there is a unique section
\(R\in\prod_{q\in L}M(q)\) satisfying, for every applicable \(w\),
\begin{equation}\label{foldlaw}
                 R(q_w)=h_w\bigl(p\mapsto R(q_{wp})\bigr).
\end{equation}
Uniqueness refers to legal inputs. The result holds with no finiteness
assumption on the individual \(J_w\).
\end{theorem}
\begin{proof}
Generate a relation \(G(q,y)\) by the following single rule, taking
its least closed interpretation as above.
\[
  \frac{w\text{ applicable}\qquad
        a\in\prod_{p\in J_w}M(q_{wp})\qquad
        G(q_{wp},a_p)\ \ (p\in J_w)}
       {G(q_w,h_w(a))}.
\]
By formation every pair in \(G\) has \(q\in L\) and \(y\in M(q)\).

First, each \(q\in L\) has an answer. Induct on membership in \(L\).
At the last rule choose, for each premise, an answer given by the
induction hypothesis. This is the only simultaneous choice needed
here. The chosen answers form a section \(a\). The displayed rule
now gives an answer at the conclusion. When there are no premises,
the empty section serves.

Next, a pair \(G(q,y)\) has the property that every \(y'\) with
\(G(q,y')\) equals \(y\). Induct on the first pair, keeping the second
arbitrary. Let the two last rules be \(w,u\), with answers \(a,b\).
Whenever \(q_{wp}=q_{ur}\), the induction hypothesis for the premise
at \(p\), applied to the second computation at \(r\), gives \(a_p=b_r\).
Compatibility gives \(h_w(a)=h_u(b)\), as required. This is the step
where we avoid making any choice of a preferred constructor for an
erased proof.

Define \(R(q)\) to be the unique answer. At \emph{any} applicable rule
the answers supplied by \(R\) satisfy the premises defining \(G\).
Functionality therefore gives \eqref{foldlaw} at that very rule.
Finally, if \(R'\) also satisfies the equations, induction on \(L\)
gives \(R=R'\) at the premises. Extensionality of \(h_w\) and the
two equations give equality at the conclusion.
\end{proof}

For data, a value at a fixed index will determine its constructor and
fields. Compatibility then reduces to extensionality. For proofs with
propositional answers it follows from uniqueness of a proof at the
common result type. These very different reasons for compatibility
lead to exactly the same recursion theorem.

\section{Constructing small indexed families}\label{s:small}

\subsection{Why the bound is on one fiber at a time}

The recursion theorem gives a relation in HOL. That suffices for
constructing answers. To interpret a declaration \(F:I\to\Sort\,h\)
with \(h>0\), we must further show that for every legal index \(i\)
the collection
\[
                  L_i=\set{z\in V\mid (i,z)\in L}
\]
is represented by a set in \(H_h\). This collection is the
\emph{fiber} at \(i\). It will be the carrier of \(F(i)\).
We continue to do the recursion in HOL. The smallness proof is
what lets us use its result as a type in the source universe.

\begin{illustration}[A large fiber in a still larger index space]
Consider a family with just one constructor
\[
 F:\Sort\,2\to\Sort\,1,\qquad
 \mathsf{put}:(\Nat\to\mathsf{Bool})\to F(\Sort\,1).
\]
Use a ceiling large enough to form the header. The index space
is \(\cl_2\), which does not belong to \(H_1\). For instance it
contains a data code with empty carrier and descriptor \(H_1\),
since \(H_1\in H_2\). That code cannot belong to \(H_1\) by
transitivity and well-foundedness. Yet the only inhabited fiber
has one node for each infinite Boolean sequence. It is uncountable
by the diagonal argument, and small at level one by closure under
graphs and images. All other fibers are empty. A bound requiring
the whole index space to be small at level one would lose this
example.
\end{illustration}

\subsection{A small set of witnesses}

We need a bound on how many values can be generated, even when
a node has infinitely many children. A tree can be described by
giving the label at each of its finite paths. We use these descriptions
as witnesses for values. The actual values can still be ordinary
constructor nodes and functions.

\begin{lemma}[A bound by labelled trees]\label{path}
Let \(H\) be one of the positive universes. Suppose that \(S\in H\)
is a set of shapes. For \(s\in S\) let \(B_s\in H\), \(\theta_s\in I\),
and \(t_s:B_s\to I\). For every assignment of child values \(r\)
let \(n_s(r)\) depend only on \(r|_{B_s}\). Suppose
\[
        (\forall b\in B_s,\ r_b\in H)\quad\Longrightarrow\quad
                            n_s(r)\in H .
\]
Use the rules
\begin{equation}\label{shaperule}
       \frac{(t_s(b),r_b)\in L\quad(b\in B_s)}
            {(\theta_s,n_s(r))\in L}.
\end{equation}
Then \(L_i\) is represented by a set in \(H\) for every \(i\).
\end{lemma}
\begin{proof}
By induction on \eqref{shaperule} every generated value lies in \(H\).
That assertion by itself does not give \(L_i\in H\). We must bound the
number of possible values as well.

Put \(D=\coprod_{s\in S}B_s\). Then \(D\in H\) by pairing, images and
union. The set \(D^{<\omega}\) of finite words belongs to \(H\), by
taking the union of the finite powers indexed by the natural number
set in \(H\). Encode a labelled tree by a subset of
\(D^{<\omega}\times S\). The root has the empty word as its address.
Given a shape \(s\) and child trees \(T_b\), form
\[
 T=\{(\epsilon,s)\}\ \cup\
     \set{((s,b)\mathbin{\smallfrown}u,a)
                  \mid b\in B_s,\ (u,a)\in T_b},
\]
where the first operation on a word prefixes the single letter \((s,b)\).
The tree determines its root label and all its immediate subtrees by
restriction and deletion of that letter.

Adjoin \(T\) to the conclusions of \eqref{shaperule}, using the displayed
operation on the trees in the premises, and again take the least relation.
By induction each generated pair has a witnessing tree, choosing trees
for the premises. Conversely every such witness gives a generated pair,
by forgetting it. A witnessing tree determines its pair uniquely. Indeed,
induct on one witness and take cases on a second witness with the same
tree. Its root shape is the same, so the output index agrees. Its child
trees agree separately at each \(b\). The induction hypotheses give the
same child values and the two \(n_s\)-values therefore agree.

For fixed \(i\), the witnessing trees with output index \(i\) form a
subset of \(\mathcal P(D^{<\omega}\times S)\), hence a set in \(H\).
Their uniquely determined values lie in \(H\). Replacement, in the
form of closure under HOL images, gives \(L_i\in H\).
\end{proof}

An infinitely branching tree need not have a uniform finite bound on
the lengths of its branches. The proof used only that each individual
node has a finite address. It neither assumes finite branching nor
replaces inductive generation by the collection of all labelled trees.
In particular no well-foundedness test on arbitrary tree codes is needed.

\subsection{The rules associated with a mutual declaration}

A parameter is fixed throughout one simultaneous induction.
An index may vary at every recursive call. Write \(h\) for the
common numerical result level. Evaluating N3 at the chosen assignment
gives this same \(h\) for every auxiliary family. Fix the parameters \(p\)
of the block. Write \(I_a(p)\) for the legal
tuples of indices of its \(a\)-th member. Use the single index space
\[
                      I=\coprod_a I_a(p).
\]
The label \(a\) selects an induction hypothesis. It is important that
this label need not form part of a value. If the member has no indices,
its contribution to \(I\) is a singleton. No translation of \(I\)
into a new source type is being proposed.

Call a constructor presentation \emph{direct} when each field is either
ordinary or ends, after a possibly empty telescope of arguments, in
a fully applied member at the same parameters. We use the compactness
condition U4 in the following precise form. The types of ordinary fields,
the types of the arguments of recursive fields, and the expressions for
all target and result indices have representatives using the parameters,
earlier ordinary fields and, where appropriate, the current arguments.
They have no dependence on recursive values or on the new headers.
They are accompanied by typed comparisons to the original expressions
in the full constructor context. We require the same typed justification
for exposures of field types used in the presentation.

Apply this condition \emph{after} determining the endpoint. Suppose
the exposure traverses a product and the new head computation erases
the last family occurrence. The field is ordinary. Its entire domain
needs a compact representative. The intervening binder is used in
the full typed exposure only. For example let \(T:\Sort\,1\) be a
temporary header and \(A:\Prop\) an earlier proposition. In
\[
              \Pi y:\Sort\,2.\,(\lambda Z:\Sort\,1.\,A)\,T
\]
the body reduces to \(A\). The whole type has sort \(\Prop\)
and has representative \(\Pi y:\Sort\,2.\,A\). At a sufficiently
large ceiling the intervening domain has classifier \(\Sort\,3\).
Bounding that classifier by \(1\) would demand \(3\leq 1\).
If the descent ends at a recursive target, every traversed input
does enter the premise telescope and must pass the compact check.
A shape \(s\) consists of the constructor number and the tuple of its
ordinary fields in their compact telescope. For every recursive field
\(e\), let \(Y_e(s)\) be the set of legal argument tuples in its compact
telescope. Put
\[
 B_s=\coprod_{e\ \mathrm{recursive}} Y_e(s),\qquad
 t_s(e,y)=(b_e,j_e(s,y)),\qquad \theta_s=(a,i_s).
\]
An empty telescope has the single empty tuple. A telescope starting
with an empty domain has \emph{no} tuple. Thus a direct child supplies
one premise and a function from an empty domain supplies none.
Both fields are still present in the constructor.

\subsection{How to label nodes before their types exist}\label{profiles}

A value of \(\List\,\Nat\) should be distinguishable from one of
\(\List\,\mathsf{Bool}\), even at \(\nil\). The constructor name
alone loses the distinction. But suppose we store the entire element
type in \(\nil\). If a tree can contain a list of trees, the code of
trees will then contain, by a chain of membership steps, the code
of trees itself. We instead record what the constructor types reveal
at each finite depth. This construction is for \(h>0\).

\subsubsection{Reading a type already available}

Define \(\shade_n(A)\) by recursion on the natural number \(n\).
The following clauses use disjoint tags.
\begin{enumerate}
\item For \(\bot,\top,U_j\), use the code itself. For a quotient
code use \(\tagv_{11}(h,A_0,R)\), recording its domain \(A_0\)
and the original relation \(R\).
\item For a data code of kind \(\tagv_9(b,K)\), use
\(\tagv_{12}(b,K[\bar n])\). The graph \(K\) is a sequence as
in Section~\ref{classes}. Its construction is given below.
\item For \(A=\prodcode(D,G,S)\) put
\[
\begin{aligned}
 \shade_0(A)&=\tagv_{13}(D),\\
 \shade_{n+1}(A)&=\tagv_{14}
   (D,\gr_{\El(D)}(x\mapsto\shade_n(G[x]))).
\end{aligned}
\]
\end{enumerate}
Each view of a code of level at most \(h\) belongs to \(H_h\).
Indeed the nonproduct clauses use only small entries.
In the product step use the last formation rule for that code,
Lemma~\ref{size}, the induction hypothesis on \(n\), and closure
under graphs. In particular the rule justifies reading the domain
and the actual family from the product code.

\subsubsection{Constructing the sequence for a new family}

For each position \(a\), at the fixed parameters and each legal
index tuple \(i\), let \(b_a\) be its original family label from
Section~\ref{classes}. Write \(\tau_h(i)\) for the tuple obtained
by keeping each entry \(x\in H_h\) as \(\tagv_{15}(x)\) and
replacing any other entry by \(\tagv_{16}()\). No bound on the
set of all \(i\)'s is needed. Define simultaneously
\[
\begin{aligned}
 K_{a,i}(0)&=[b_a,\tau_h(i)],\\
 K_{a,i}(n+1)&=[K_{a,i}(0),[\,V_{a,c}(n)\,]_{c}].
\end{aligned}
\]
The inner tuple lists the constructors of this member in their
original order. To compute \(V_{a,c}(n)\) inspect the \emph{first}
field after the fixed parameters. This field has no preceding
fields on which to depend. Use \(\tagv_{17}()\) if there is none.
For an ordinary field use \(\shade_n\) of its compact domain.
For a recursive field we want the same view of its domain, although
the type at its endpoint has yet to be constructed. Use these rules.
\begin{enumerate}
\item At a direct endpoint \((a',j)\) requested at depth \(m\)
use \(\tagv_{12}(b_{a'},K_{a',j}(m))\).
\item At an input binder with no complete legal tuple extending
the current prefix use \(\top\). Otherwise use the product clause
above with the compact domain \(D\). At depth zero it needs no
further arguments. At depth \(m+1\) continue at depth \(m\) for
each legal input separately.
\end{enumerate}
In computing stage \(n+1\), every endpoint query is at depth
at most \(n\). Use ordinary recursion retaining the preceding
stages, simultaneously over the indices as HOL arguments.
U4 supplies every domain and index used in the calculation.
Induction on the stage and the finite input telescope proves
smallness, by the same graph bound as above. Thus
\(K_{a,i}=\gr_{\NN}(n\mapsto K_{a,i}(n))\), using natural codes
in the graph, belongs to \(H_h\) by replacement on the natural
number set. No graph over the whole index space is formed.

\paragraph{What work does \(K\) do?}
Consider \(\mathsf{nil}\) at lists of naturals and at lists
of Booleans. There is no field of the empty constructor from
which to recover the element type. The first field of the other
constructor, \(\mathsf{cons}\), supplies its view to the sequence
on \emph{both} constructors. With distinct family labels the views
differ. One more layer of lists delays the distinction by one more
observation. Induction on the number of layers gives the separation
in \texttt{LH\_NESTED\_LISTS} under its hypotheses on the profiles.
No fixed finite cutoff handles every depth. A parameter absent from
all observations need not be recovered.

The same labels have to be reproduced in a temporary copy.
\texttt{LH\_SEQUENCE\_RESTORE} proves agreement at every depth,
used in the positive-copy argument \texttt{LH\_POSITIVE\_COPIES}.
The present proof of literal restoration and the stated separation
theorems depend on this choice. A coarser labeling might suffice for
a weaker preservation result, but no such variant is assumed here.
Which induction hypothesis to use is specified by a row position.
For propositions the provenance argument of Section~\ref{s:restoration}
does yet another job, since every actual proof has value \(\star\).

\subsubsection{Why the calculation reads the right type}\label{readback}

Give each endpoint any legal data code carrying its indicated
family label and sequence. For a recursive field with a nonempty
input telescope the product code at a prefix is \(\top\) exactly
when there is no complete tuple. Indeed the last endpoint is a
positive data code, even if its carrier is empty. Going backwards
one binder, all continuations give \(\top\) precisely when none
continues to a complete tuple. Otherwise one gives a nonpropositional
code and the product has the graph form. This proves the assertion
by induction, including a binder with no inputs. The same induction
now gives exactly the view above. More generally, to recover a
view at depth \(n\) it suffices that the endpoint sequences agree
through depth \(n\). We will use this stronger statement to compare
a copy with an earlier interpretation in Section~\ref{profileeq}.

\begin{illustration}[How far a list tag reaches]
The first field of \(\cons\) has the element type. At depth zero
the labels of \(\Nat\) and \(\mathsf{Bool}\) differ. At stage one
the two list sequences differ, and at stage two the corresponding
lists of lists differ. Induction gives the same result at every
finite nesting depth. Since even the node for \(\nil\) carries the
sequence, the two carriers at each depth are disjoint. Other
families may erase a parameter from every field. We make no
claim that these observations distinguish unused parameters.
For instance let \(J(A)\) have just a nullary constructor. The
sequences for \(J(\Nat)\) and \(J(\mathsf{Bool})\) agree by the
displayed recursion. The type descriptors in
Section~\ref{s:assembly} distinguish the small parameters,
but both types have the same single node. This limitation of
the particular labels is distinct from the impossibility in
Proposition~\ref{nosep}.
\end{illustration}

\subsection{Building the carriers and reading their constructors}

Suppose first that \(h>0\). Write \(a_e\) for the value stored
at field \(e\). For an ordinary field it is the value supplied by
the shape. For a direct child it is \(r_{e,()}\). For a function
field build it by \eqref{lam} from the inside out. For two arguments
with successive domain codes \(A,B(u)\) this means
\[
    a_e=\Lambda\bigl(A,u\mapsto
          \Lambda(B(u),v\mapsto r_{e,(u,v)})\bigr).
\]
For a rule of constructor \(c\) with output index \((a,i_s)\)
set
\[
  k_{a,i_s}=\tagv_9(b_a,K_{a,i_s}),\qquad
  \delta=[b_a,K_{a,i_s},c],\qquad
  n_s(r)=\nodev(\delta,(a_e)_e).
\]
Use field order in the tuple. A copy always uses the original
member and constructor numbers, with the numerical level instance
of that declaration. Its temporary number is absent from the node.
The sequence contains observations of domains and small indices.
It is constructed before any carrier of this block.

\begin{proposition}[The direct family]\label{direct}
For a finite direct presentation at level \(h>0\) satisfying the
compactness and size conditions above, the rules \eqref{shaperule}
give a family \(L_i\in H_h\). Fix small descriptors \(d_i\)
independently of the new carriers and let
\[
                         A_i=\Ty(h,k_i,d_i,L_i).
\]
In the interpretation of these headers, the applicable instances of
\eqref{shaperule} correspond to the legal constructor instances.
The constructor returns \(n_s(r)\).
At fixed parameters and output index, this value determines its
constructor and all of its fields.
\end{proposition}
\begin{proof}
The set of ordinary tuples belongs to \(H_h\). Indeed at one more
binder it is a dependent sum over the previous tuples of sets in
\(H_h\), by U4 and the smallness of the domain. Use pairing, image
and union, starting with the empty tuple. A finite disjoint union
over constructors gives \(S\in H_h\). The same proof gives
 \(B_s\in H_h\). Ordinary field values belong to \(H_h\) by
Lemma~\ref{size} and transitivity. When all child values are in
\(H_h\), successive use of \eqref{lam} stays in \(H_h\) by the
compact domain bounds, replacement and pairing. The node is small,
so Lemma~\ref{path} applies. Every generated value has the node tag, with the specified
\(b_a,K_{a,i_s}\), since each last rule has the stated output
index. Thus the whole carrier satisfies the data condition in
Section~\ref{classes}.

Now interpret the temporary headers by the codes just constructed.
Here the subscript \(i\) of \(A_i,k_i\) abbreviates the entire
index, including the component. Use \(k_i\) as just defined,
and curry the codes by Proposition~\ref{sections}.
This order of operations is essential. The compact expressions used
to construct the sets refer only to the predecessor. The comparisons
in the full context will be used only now, at genuine typed headers.
They are sound by Theorem~\ref{relative} with those headers as
additional constants.

Read the fields in order. At an ordinary field the comparison gives
the same domain as in the compact telescope once the earlier fields
have been read. At a recursive field it gives the same input domains
successively and, at each legal tuple, the same endpoint indices.
An applicable rule provides a child in the required fiber at every
complete input tuple. Apply Proposition~\ref{sections} backwards
through the telescope. The resulting section is precisely the stored
field, since \eqref{lam} uses only the successive domains and the
given child values. Conversely apply a legal field at every tuple
to recover the premises. The inverse laws, once per binder, give the
original field back, including at prefixes with no continuation.
The last compact comparison identifies the result indices.

Thus a legal constructor returns exactly \(n_s(r)\). Equality of
nodes identifies the constructor and the ordered tuple of actual
fields by injectivity of the encoding. At a fixed parameter tuple
these fields also determine the compact shape, the legal child
positions and, by application, every child.
\end{proof}

\subsubsection{Why there is no circularity}
The code of the new family contains its carrier. If each node
contained that code, membership would have a cycle. Even recording
the whole type of a function field could introduce the same cycle
through its codomain. In \eqref{lam} only the input code and the
actual graph are stored. The compact domains are available before
the least family is formed. The codomain is needed later to prove
membership, when the headers have already been constructed.

\subsubsection{The propositional case}

If \(h=0\), run the rules on the single possible value \(\star\).
A rule retains all ordinary witnesses in its shape but concludes
\((\theta_s,\star)\) and requires \((t_s(b),\star)\) at each position.
Define \(A_i=\prp((i,\star)\in L)\). No size estimate on the space
of witnesses is required. The same field argument works because a
function into propositions, when inhabited, is the proof point, and
its existence requires truth at every input. One must keep the
premises at \emph{all} those inputs, even though no graph of proofs
is stored. This proves the propositional counterpart of the
correspondence. The last assertion about recovering the constructor
is in general false for propositions.

\subsection{Supplying the methods}

For each member choose a legal motive \(M_a\), that is, a family of
answer types depending on its indices and on the major.
The set of answers in Theorem~\ref{fold} at \(q=((a,i),z)\) is
\[
                      \El\bigl(M_a(i,z)\bigr).
\]
At an applicable instance \(w\), take the fields just obtained. For each
recursive field \(e\) a list of child answers \(b_{e,y}\) gives the
hypothesis \(y\mapsto b_{e,y}\), interpreted by successive applications
of Proposition~\ref{sections}. With no arguments the hypothesis is just
the answer. Define \(h_w\) by applying the specified method to
\emph{all fields first}, then to the hypotheses in field order.
Its result has the required type by the method signature. It depends
only on the answers at the indicated positions, by extensionality.

In particular one must not recover the positions of an induction
hypothesis by inspecting its value. A method may receive \(\star\)
for a proof-valued hypothesis with infinitely many inputs. Its
typing has used an answer at \emph{every} such input. The positions
are determined by \(s\) and the recursive field telescope.

For positive data, Proposition~\ref{direct} proves compatibility.
At a fixed conclusion the actual fields coincide and corresponding
positions have the same child pairs. The hypothesis of compatibility
therefore identifies the two lists of hypotheses. If the answer is
a proof, compatibility instead follows at once from its type.

It remains to justify a data answer when the major is a proof.
The source permits this in the case at issue only for a single member
with no constructor or with one constructor meeting the field test.
The first case has no applicable rule. In the second, compare two
instances at the same index tuple. After equal earlier fields have
been recovered, a proof field has a common propositional type, hence
equal values. For any other field the variable itself occurs as a
whole result index. Its value is therefore the indicated coordinate
of the common tuple. This induction recovers every field, including
a proof field that is itself recursive. Compatibility follows as for
data. The proof uses no injectivity of an arbitrary index expression.
In particular it does not enlarge the uniform source test.

Theorem~\ref{fold} now gives all the recursors at once. With \(p\)
the parameters and \(m\) the collection of motives and methods, their
values on full applications are
\[
  R_a(p,m,i,x)=R\bigl((a,i),x\bigr).
\]
As \(p,m\) vary, uniqueness makes these values well defined on every
legal telescope. Form the curried values from the last binder back
to the first by Proposition~\ref{sections}. This proves typing even
at partial applications. The equation \eqref{foldlaw} gives the
required computation on each constructor. For a stored presentation,
the method identity and the argument order must be those of the
generated row. A typed comparison of the stored body with this row
in a context of peers assumed only at their types transfers the
equation by Theorem~\ref{relative}. No peer computation was assumed
in making this comparison.

\subsection{Example. The value does not select the motive}

Here is a reason for retaining the component index through the
entire recursion. Let \(S:\mathsf{Bool}\to\Sort\,1\) have a leaf
at \(\true\) and a constructor at \(\false\) with three list
fields. For the transparent identity \(j(b)=b\) the field types
in order are
\[
 \List(S(\true)),\quad \List(S(j(\true))),\quad \List(S(\true)).
\]
The expansion compares written arguments before reducing \(j\).
The two identical spellings use a common position \(Q\), and
the middle spelling uses a position \(R\). Conversion identifies
the three list types. We may supply the very same list three times.

Give every motive the constant answer type \(\Nat\). Take the
empty-list methods at \(Q,R\) to return \(1,2\) respectively
and their nonempty methods to return \(3,4\), ignoring the
arguments. Let the leaf method return zero. At the three-field
constructor take the three answers \(a,b,c\) to \(100a+10b+c\).
The lists \((\nil,\nil,\nil)\) give \(121\). Three copies of the
same nonempty list give \(343\). Both equations follow from
\eqref{foldlaw} at the indicated positions. A single function
of an unlabelled list could not supply both answers.

The labels on a \emph{value} serve a different purpose. They must
agree on these convertible list types. The next section proves
that they do, and proves that the whole earlier carrier is available
to the new recursion.

\clearpage
\addtocontents{toc}{\protect\newpage}
\section{Restoring nested families}\label{s:restoration}

The order of discovery in Section~S3 follows the nested pass of
Lean~\cite{kernel}. The need for checks on the fixed arguments and
on the specialized families was brought into focus by \clc{}
\cite{con}. Here we must prove equality with the families already
available at an earlier prefix.
The previous section supplied an induction principle for a
\emph{direct} block. Its inputs are the members generated by that
block. The public recursor for a nested declaration, in contrast,
must accept values of types that were interpreted earlier. If even
one such value were missed, the induction principle would have
been proved on too small a domain. If extra values were introduced,
the constructor need no longer have its declared type.

\subsection{Example. Why the new list must be the old list}

The preceding argument solves a direct mutual problem. There is a
logical gap between solving that problem and interpreting a nested
declaration. To see it in the smallest example, take
\[
               \Tree=\mathsf{leaf}\mid\mathsf{node}(\List\,\Tree).
\]
Introducing a second member for lists gives the simultaneous rules
\begin{align*}
 T&=\{\mathsf{leaf}\}\cup\set{\mathsf{node}(l)\mid l\in L},\\
 L&=\{\nil\}\cup\set{\cons(t,l)\mid t\in T,\ l\in L}.
\end{align*}
These are equations on value sets. In the last line \(\nil,\cons\)
denote the two operations of the expanded block. Our task includes
identifying them with the earlier list operations. Once the equations have
been solved, the public node constructor must accept an arbitrary
member of the previously interpreted \(\List\,\Tree\). The construction
so far accepts a member of the new \(L\). Why do these agree?

Write \(\mu\) for the least fixed point in the inclusion order.
In a product of powerset lattices compare tuples coordinate by
coordinate. The monotonicity argument of Section~\ref{s:recursion}
gives the least fixed point, also when the rule operator has
several outputs. We first isolate the part of the list calculation
which is independent of how the nodes are encoded.

\begin{lemma}[Holding coordinates fixed]\label{freeze}
Let \(F,G\) be monotone on a product of powerset lattices, and let
\((X_*,Y_*)\) be the least simultaneous solution of
\[
                   X=F(X,Y),\qquad Y=G(X,Y).
\]
Then \(Y_*\) is the least solution of \(Y=G(X_*,Y)\).
Either group of variables may itself be a vector of sets.
\end{lemma}
\begin{proof}
If \(G(X_*,B)\subseteq B\), put \(C=Y_*\cap B\). Monotonicity gives
\[
  F(X_*,C)\subseteq X_*,
  \qquad G(X_*,C)\subseteq G(X_*,Y_*)\cap G(X_*,B)\subseteq C.
\]
Thus \((X_*,C)\) is closed. By leastness \(Y_*\subseteq C\subseteq B\).
\end{proof}

For the tree example freeze \(T_*\). The lemma identifies \(L_*\)
with the least set closed under the two indicated list operations on
\(T_*\). Once those operations are identified with the earlier ones,
this gives the earlier list carrier at the constructed tree type.
The head of \(\cons\) was originally ordinary. Its value was
stored unchanged. In the joint rules the same value occurs as a
child. The equations agree precisely because this change in the
role of the head leaves the underlying field unchanged.

The first field of the old \(\cons\) has element type \(\Tree\).
The observation of this field in the new copy is computed by
following the endpoint for trees. We must verify that these two
calculations agree. Only then can we use literally the same node
operations in both equations. The full descriptor of the list
\emph{type} can subsequently include the tree code.

\subsection{The two comparisons}

For data we compare values, using the fact that a child reached
along a complete input tuple occurs strictly inside the node.
For predicates there is no such descent. Every proof has the
same value. We will instead use induction on the earlier generation
of a true predicate, keeping the precise recursive occurrence
selected by the constructor check. Theorems~\ref{restore}
and~\ref{restore-pred} give the two conclusions. They share the
replacement argument below. A reader interested first in the
assembly of the model can use their statements and continue at
Section~\ref{s:extensions}.

A single expansion can involve several older inductives, some of
them themselves nested. In the positive case we shall compare the
entire vector at once. A fiber of a positive family is a set of
data values, while a predicate fiber is represented by a truth
value. We begin with sets.

Write \(X\) for the original members of a finite expanded block and
\(Y\) for all copies. Include the index arguments in each coordinate.
Use \(F,G\) for the corresponding direct rule operators. Fix the
solution \(X_*\) of the original coordinates in the simultaneous
construction. Form the original header codes from \(X_*\) and their
fixed small descriptors. In the predecessor interpretation extended
by \emph{these headers only}, evaluate the public expressions for every
copy,
\[
    P_{a,i}=\El\bigl(J_a(k_a(p),i)\bigr).
\]
Here \(J_a\) is an actual earlier family. All fixed arguments are read
in the public vocabulary, expanding any private names back to their
recorded expressions. The tuple \(k_a(p)\) may use the new headers.
This evaluation uses no new constructor or recursor. If a header is
needed at several parameter tuples, first perform the carrier construction
at all legal tuples and curry the headers. The direct rules at each
tuple use only that tuple.

\subsection{What expansion preserves}\label{fixed}

A header is the type declaration of a family before we give
its constructors any interpretation. During expansion we temporarily
have fresh headers for specializations of earlier families. Call
these headers \emph{private}. The restored expression, in which
each has been replaced by its earlier family and fixed arguments,
is \emph{public}.

\subsubsection{From an occurrence to a position}

We recall the expansion from Section~S3. A declaration
\(J:\Pi q:\Xi_J.\,\Pi i:I(q).\,\Sort\,s_J\)
specifies how many arguments are parameters \(q\) and how many
are indices \(i\). Scan the written constructor telescopes from the
outside in, before head computation. On meeting \(J\,q\,i\) with
a current family in the fixed arguments \(q\), register the
specialization of the entire earlier mutual group. The arguments
\(q\) may use the shared parameters \(p\), but no local constructor
fields or local binders. A current family occurring only in \(i\)
is insufficient. Keep the occurrence and the selected member.

A new entry has one private header per earlier member with
parameters \(p\) followed by that member's specialized indices.
These index telescopes must form over the predecessor and \(p\) (N2).
Replace the occurrence by that header at \(p,i\), recording the
inverse. Specialize the earlier constructors and continue with
their telescopes. A return at the same declaration, written universe
arguments and fixed parameters up to renaming uses the existing
positions. Mere convertibility of parameters does not authorize
sharing. For example \(\List(\List\,\Tree)\) leads to both the
outer and the inner specialization. The admitted expansion is
finite, but no depth is fixed in advance.

Positivity is checked on these expanded telescopes. A field type
can be exposed by a finite chain of the directed steps described
in Section~\ref{wh}. An expression free of the expanded families
is ordinary. Otherwise descend through products with family-free
domains, exposing the next body in the extended context. A recursive
endpoint must be saturated, with the unchanged parameter variables,
the prescribed universe instance and family-free indices. A hidden
occurrence in an input domain or index is not a recursive endpoint.
U4 provides the compact representatives and comparisons used in
Section~\ref{s:small}. In particular an earlier ordinary field
can now be recursive.

\subsubsection{Checking a specialization}

The first question is whether we may give the private names of the
copies their proposed public meanings while checking a constructor.
We need this \emph{before} we know that the two inductive constructions
agree. A comparison only at the final result of a constructor would
come too late to justify the types of its intermediate fields.

A copy \(a\) has a written public prefix \(W_a(p)=J_a\,k_a(p)\).
It is important to distinguish three telescopes. The common parameters
are \(p:P\), the earlier parameters of \(J_a\) are \(q:\Xi_J\), and the
earlier member's own indices are \(i:I(q)\). A specialization checks
the argument list \(k_a\) against \(\Xi_J\) in the common parameter
context with the original headers available. In particular its
\(j\)-th check is
\[
             p:P\ \vdash\ k_{a,j}:(\Xi_J)_j[k_{a,<j}/q_{<j}] .
\]
This is the fixed-prefix check \textbf{K.52} of Section~S3.
Use the predecessor and the original headers, undoing any private
replacements, and check every member of the earlier mutual group.
The check matters even at parameters where the index telescope has
no instances. Absence of a local field from the text of an argument
would not justify strengthening a derivation that used that field.
The index telescope of the copy is the
specialized \(I(k_a)\) formed over the predecessor and \(p\).
The occurrence list retains the declaration, level substitution,
member and the written \(k_a\), even if two lists have equal values.

\paragraph{Why Q1 follows from N3.}
Let \(s_a\) be \(s_{J_a}\) after substituting the recorded universe
arguments, and let \(h\) be the first original header's result
level expression. N3 is the header comparison \(s_a\approx h\).
Thus
\[
  \underbrace{\forall\sigma.\ |s_a|_\sigma=|h|_\sigma}_{\text{N3}}
   \quad\Longrightarrow\quad
  \underbrace{|s_a|_\rho=|h|_\rho}_{\text{Q1 at }\rho}.
\]
Take \(\sigma=\rho\). This is all that the later uses of Q1 require.
N2 concerns the index domains and plays no part in this implication.
For example \(u\) and \(0\) agree when \(\rho(u)=0\), yet fail N3
at \(u=1\). One ground equality cannot replace the header comparison.
Neither comparison concerns the motive level.

\begin{replacement}\label{replace}
At any legal interpretation of the original headers, the copies
admit simultaneous temporary interpretations with the following
properties.
\begin{enumerate}
\item At every legal parameter tuple a copy has the same value as
its public prefix, including as a function of any remaining indices.
\item For each original or copied constructor, its expanded telescope
and the restored public telescope have equal successive domain codes
at fitting prefixes, and the same result indices at a complete tuple.
The correspondence preserves the selected member at a recorded
occurrence and the original constructor identity.
\end{enumerate}
We shall call these conclusions \emph{typed replacement}.
\end{replacement}
\begin{proof}
First undo replacement on paper. On the original declarations put
back exactly the prefix removed at each occurrence, leaving the
index arguments in place. For a new copy start with the earlier
public constructor, substitute \(k_a\) for its parameters and
continue the same process. Substituting inside a formerly nested
specialization is just composition of capture-avoiding substitutions.
In detail, upon passing a binder one weakens the preceding substitution
and maps the fresh variable to itself. The two composites still agree
on every variable, hence on every expression by structural induction.
The same identity holds for level lists by Section~\ref{s:problem}.

This argument may be formalized by induction on the finite expansion
list. When a new group is entered, record the public fixed arguments
at once. A later return to an existing position uses that stored
expression. It does not recursively expand the constructors of the
returned family. The sharing test identifies precisely the same
written arguments up to renaming. Thus undoing replacement recovers
the original telescope or the specialized earlier one, even when the
graph of recursive calls has cycles. This is a statement about the
expressions \emph{before} the computations that test positivity.

Now fix the original headers. At each legal \(p\), the successive
argument checks and Lemma~\ref{substitution} give a fitting tuple
\(\sem{k_a}_p\) for \(\Xi_J\). At index binder \(j\) we obtain
\[
 \sem{I_j[k_a/q]}_{p,i_{<j}}=
              \sem{I_j}_{\sem{k_a}_p,i_{<j}} .
\]
Where the declaration uses a typed comparison of domains, apply
Theorem~\ref{relative} to it at this prefix. Consequently the
earlier family applied through \(k_a\) has exactly the required
remaining type. For each \(a\) curry the function of \(p\) that
returns this partially applied earlier family. This interprets the
private header. Proposition~\ref{sections} gives the claimed value
at every legal \(p\), even when its index telescope has no complete
tuple. The consequence Q1 of N3 gives the required result sort.
All these definitions
refer only to the predecessor and the original headers.

At an occurrence the equation just proved replaces the entire
prefix. Application propagates equality to the remaining arguments.
A binder propagates it by equality at each legal input, and a let
by extending the assignment with the common value. A projection
applies the same unary operation. Thus replacement preserves the
value of every enclosing expression. For the original constructor
begin with the identical parameters. For a copy begin with the
specialized earlier parameters. At field \(j\) apply this observation
and Lemma~\ref{substitution} at the common preceding fields. Extend
by the same field value and continue. This proves in both directions
that a fitting prefix remains fitting. It gives the same conclusion
for each result index. The constructor and occurrence labels were
carried by the syntactic operation itself.

Finally, the expanded exposure and U4 comparisons can now be
interpreted in the realized temporary signature. At each exposed
product use its own domain and then extend by a legal input.
The conclusion compares the actual chosen telescopes. Nothing in
the argument inverts an equality of product codes or transports
a computation through an arbitrary definitional equality.
\end{proof}

For the moment each private header is simply a typed constant.
We have proved no assertion about its generated inhabitants. In
particular we shall have to prove \(Y_*=P\) before using this
interpretation as the solution of the expanded rules.

\subsection{Restoration for data}

\subsubsection{Agreement of the node labels}\label{profileeq}

We prove a further invariant of the construction in
Section~\ref{profiles}. For a public data member at any parameters
and indices, \(K(0)\) contains its original label and small index
entries. At \(n+1\), its constructor tuple consists of the actual
\(\shade_n\)'s of the first public field domains, with the prescribed
marker at nullary constructors. We retain this assertion for every
earlier declaration at all arguments.

\begin{proof}[Proof of the invariant and comparison]
Use the original headers constructed from \(X_*\) and interpret
every copy by its earlier public prefix as in the replacement lemma.
For an original the sequence in its code is by definition the new
sequence. For a copy we prove agreement with the earlier public
sequence by simultaneous induction on \(n\), at all legal index
tuples of all members. At zero the original declaration, level
instance and member agree by construction. The output levels agree
by N3 evaluated at this instance.
The index comparisons give identical tuples, hence identical
\(\tau_h\)'s.

Suppose agreement has been proved through \(n\). Consider the
first field of any corresponding constructor. For an ordinary
field its compact domain has the actual public code by U4 and
typed replacement. At a recursive field follow the successive
compact domains at legal inputs. Every endpoint is now either
an original with its constructed sequence or a public copy whose
sequence agrees through \(n\). The calculation in
Section~\ref{readback} proves that the new observation is precisely
the view of the public field domain. That calculation also covers
a field that used to be ordinary and a function with no complete
input. No comparison is performed under an unavailable input.

This proves the asserted formula for the new originals at stage
\(n+1\). For a copy use the retained formula for the earlier
declaration at its specialized parameters. Both calculations have
just read the same ordered public constructor domains. The two
stage \(n+1\) entries are therefore equal, with identical markers
for absent fields. Induction and graph extensionality give equality
of the whole sequences. The proof used the values of the original
headers but no identification of the two copy carriers.
\end{proof}

\subsubsection{The old carrier satisfies the new rules}

\begin{lemma}[One step of the earlier rules]\label{onestep}
Use typed replacement, the label comparison just proved, and the
public constructor introduction and cases laws for the earlier data families at all legal arguments.
Then
\[
                              G(X_*,P)=P .
\]
\end{lemma}
\begin{proof}
Interpret each temporary copy header by its actual earlier
specialization. We can do this before proving anything about \(Y_*\).
Its type is supplied by the earlier family and the comparison of
index telescopes. The original temporary headers have the legal codes
constructed from \(X_*\).

Fix one copied member and one tuple of indices. Begin with a witness
for a rule in \(G(X_*,P)\). The child premises say exactly that their
values belong to the indicated original or public copied types.
Read the constructor telescope as in Proposition~\ref{direct}. At each
ordinary field the compact comparison and typed replacement identify
the required domain. At each recursive function field the argument on its
input telescope identifies each successive domain. The outputs lie
in the required carriers by the child premises. Successive use of
Proposition~\ref{sections} therefore gives the public field.
The result comparison gives the selected indices. The earlier
constructor produces exactly the proposed node. In particular
the comparison of the result indices selects equal sequences by
Section~\ref{profileeq}.

Conversely, the earlier cases law presents a public value by its
constructor and legal fields. Choose the corresponding copied
constructor. Read the same comparisons in order to obtain the
compact ordinary tuple. Apply every newly recursive field at its
legal arguments to obtain the premises in \(X_*,P\).
Reassembling the field gives back its value by the inverse laws,
including when it was ordinary in the earlier declaration. Thus the
public value lies in \(G(X_*,P)\). Neither direction uses
membership in \(Y_*\).
\end{proof}

\subsubsection{Why satisfaction of the equations suffices for data}

\begin{lemma}[Uniqueness for data]\label{unique-data}
Fix \(X_*\). For the positive data nodes of
Proposition~\ref{direct}, any two solutions of \(Y=G(X_*,Y)\) on
valid values agree.
\end{lemma}
\begin{proof}
Write \(v\prec z\) when \(v\) is reached from \(z\) by a nonempty
finite chain of membership steps. This relation is well founded.
Any element of a solution is a node, since the equation is an equality
with the rule image. A node is distinct from \(\star\).
A direct child is a proper constituent of its parent. For a function
field fix one \emph{complete} legal input tuple. Its final result is
a child node. Work backwards along this tuple. The last abstraction
has a value different from \(\star\) at the chosen input. Hence it
stores a graph. Its own value is therefore different from \(\star\),
and the preceding abstraction stores a graph for the same reason.
Continue to the first input. At each step the selected output lies
strictly below the graph via the ordered pair occurring in it.
Thus every required child lies strictly below the node. A prefix
with no completion makes no demand on this argument.

Induct on \(z\) for all the indices simultaneously. A rule witnessing
membership of \(z\) in the first solution has the same shape, fields,
and result in the second. Ordinary tests do not consult either solution,
and each query to a copied child has the same truth value by the
induction hypothesis. Keep the identical rule witness to obtain
membership in the second solution. Interchanging the two proves the
reverse inclusion.
\end{proof}

\begin{theorem}[Restoration for positive data]\label{restore}
For a finite expanded positive block with compact direct rules,
the source expansion and the indicated earlier generation laws, the
computed copy fibers \(Y_*\) coincide with \(P\). On giving each
copy the original kind and descriptor evaluated at its actual public
arguments, the public and private types and constructor values agree.
\end{theorem}
\begin{proof}
The replacement lemma at \(X_*\) supplies the premise of
Lemma~\ref{onestep}. Thus \(Y_*\) and \(P\) solve the same equation. Apply Lemma~\ref{unique-data}. Equality of all
the entries of the type codes follows. At the same arguments
the constructors store identical fields under the same constructor
tag. Successive section extensionality proves agreement of their
curried values.
\end{proof}

In applying this theorem there is no need to have guessed the final
descriptor of a copy during generation. Only its values occurred
in the rules. After the comparison one can use its public code as
the temporary header and repeat the direct field argument. In particular
a descriptor carrying an actual element type for \(\List\) does not
require that element type inside its own set of nodes.

\subsubsection{Example. A function field with a missing branch}
Let \(B(\false)\) be empty and \(B(\true)=\one\). Give
\(\mathsf{Fan}(A)\) one constructor with field
\[
               f:\Pi b:\mathsf{Bool}.\,B(b)\to A ,
\]
and give \(\Tree\) a leaf and a branch taking
\(\mathsf{Fan}(\Tree)\). In the earlier constructor \(f\) was
ordinary. In the copy the false branch of \(f\) has value \(\star\)
and has no child. The true branch records its graph, with child
\(f(\true)(\diamond)\), where \(\diamond\) is the element of \(\one\).
The outer graph stores both branches. Reassembly gives the same
\(f\) in either role. If both domains were empty the whole field
would be \(\star\). The method would still receive the field and
its induction hypothesis, both determined on empty sets of complete
tuples.

The equality of carriers does \emph{not} identify the choices of
method. In the tree example a common list may be given to the old
list recursor or to the new list member of tree induction. Let \(R_T\)
and \(R_L\) abbreviate the restrictions of the function of
Theorem~\ref{fold} to the two indices. Its last equation is
\[
           R_L(\cons(t,l))=m_{\cons}(t,l,R_T(t),R_L(l)).
\]
The old list induction at a fixed element type supplies only the tail
answer. It is the same list, with a different induction principle.
Even two components of one new group may have equal carriers and
different methods. This is why the index of a recursive call cannot
be reconstructed by looking at a type tag.

\subsection{What must be proved for predicates}

Recall \(\Loop\) from Section~\ref{loop}. In general, suppose
the only constructor of a proposition \(J\) has type
\(J\to J\). Both truth values
satisfy \(j=j\). Only false is generated. Indeed, with the constantly
false motive the method need only return its induction hypothesis.
A recursor for a true \(J\) would therefore prove false. In the
interpretation a premise and its conclusion can both carry \(\star\).
There is no smaller proof value on which to invoke
Lemma~\ref{unique-data}.

\subsubsection{Example. When a parameter becomes recursive}

Consider the following earlier declarations. For \(p:\Prop\) and
\(f:\Prop\to\Prop\), their constructors are
\[
 \begin{aligned}
 \mathsf{Chain.base}&:p\to\mathsf{Chain}(p),\\
 \mathsf{Chain.step}&:\mathsf{Chain}(p)\to\mathsf{Chain}(p),\\
 \mathsf{Wrap.mk}&: f(p)\to\mathsf{Wrap}(f,p).
 \end{aligned}
\]
Give a new predicate \(T\) three constructors, with respective premises
\(b\), \(\mathsf{Wrap}(\mathsf{Chain},T)\) and
\(\mathsf{Chain}(T)\). Write \(a,l\) for the two copies. Expansion gives
\[
 t=b\lor a\lor l,\qquad a=l,\qquad l=t\lor l .
\]
The earlier interpretation of \(\mathsf{Chain}(t)\) is \(t\). Yet
at \(t=\false,\ l=\true\) the private rule for \(a\) fires while
\(\mathsf{Wrap}(\mathsf{Chain},t)\) is false. Substituting the
public meaning for a copy in an arbitrary tuple would be unsound.
We have to compare the \emph{least joint solution} for the two
copies at each fixed \(t\).

\subsubsection{Separating the two least fixed points}

Use the pointwise order of implication, written \(\leq\). Include
all legal parameter and index tuples in the coordinates. The header
telescopes of the expanded block are fixed before any of the new
predicates are chosen. Thus a vector of predicates is a point of a
product of powerset lattices. Every point supplies typed temporary
headers by currying the proposition codes. No set of all these
headers in a source universe is needed. Write \(X\) for the original
coordinates and \(Y\) for the copies. Write \(F,G\) for their direct
rule operators. They are jointly monotone by the description of the
premises in Section~\ref{s:small}. Use \(\mu\) for the least fixed
point, equivalently the least vector closed under the rules.

We use the following form of Beki\'c's decomposition of simultaneous
recursion~\cite{bekic}. We include the argument to make clear that the
original coordinates are held fixed during the inner induction.

\begin{lemma}[Beki\'c decomposition]\label{bekic}
Put \(Q(X)=\mu Y.\,G(X,Y)\). Then \(Q\) is monotone and
\[
 \mu(X,Y).\,\bigl(F(X,Y),G(X,Y)\bigr)
     =(X_*,Q(X_*)),\qquad X_*=\mu X.\,F(X,Q(X)).
\]
\end{lemma}
\begin{proof}
If \(X\leq X'\), every vector closed for \(G(X',-)\) is closed
for \(G(X,-)\). Taking the least proves monotonicity. The displayed
pair is a fixed point. If \((A,B)\) is closed, then \(Q(A)\leq B\),
so \(F(A,Q(A))\leq F(A,B)\leq A\). Thus \(X_*\leq A\) and
\(Q(X_*)\leq Q(A)\leq B\).
\end{proof}

For installation let \((X_*,Y_*)\) be the \emph{actual} joint
least pair. Hold \(X=X_*\) fixed for the comparison below. It
already includes every legal parameter tuple. Evaluate each
recorded public application of an earlier predicate with the
original headers set to \(X\), using the restored written public
arguments throughout. Write \(P\) for this vector of public truths.
The earlier simultaneous induction laws are available at those
arguments from the prefix of the history. Set \(L=\mu Y.G(X,Y)\).
By Lemma~\ref{bekic}, \(Y_*=L\). Thus it suffices to show \(P=L\)
at this one \(X\). At the end we state separately what would justify
a formula for all provisional \(X\).

\subsection{Four lemmas for the comparison}

The following lemmas establish the two inclusions. A public
constructor at \((X,P)\) will
give an instance of a compact rule. Lemma~\ref{transfer-pred}
explains how to use the rule at \((X,L)\). To justify its premises
we must distinguish two sources of a child. A step of
\(\mathsf{Chain}\) already had a recursive field in the earlier
declaration. The field \(f(p)\) of \(\mathsf{Wrap}\) was ordinary.
At \(f=\mathsf{Chain}\), \(p=T\) it calls for the chain copy.
Lemmas~\ref{observe-pred} and~\ref{origin-pred} identify the source
of each child. Lemma~\ref{good-app} handles the use of a supplied
function such as \(\mathsf{Chain}\).

\begin{auxlemma}[Transfer of a rule]\label{transfer-pred}
Take a constructor witness for a copied member at \((X,P)\).
If all of its copied child premises hold in \(L\), its conclusion
holds in \(L\).
\end{auxlemma}
\begin{proof}
Read the witness in the public interpretation. Write \(s\) for
its constructor number and compact ordinary tuple. The rule is
\[
 \frac{ Z_{b_e}(j_e(s,y))\quad(e\text{ recursive},\ y\in D_e(s))}
      { Z_a(i(s))} ,
 \qquad Z=(X,Y).
\]
Here and below parameters fixed by the rule are suppressed. The
compact representatives of U4 determine the legal shapes, \(D_e(s)\),
\(j_e(s,y)\) and \(i(s)\) independently of \(Y\) and of recursive
values. The occurrence selects \(b_e\). The same \(s\) therefore
works at \(Y=L\). Original premises still hold in \(X\), and the
other premises hold by assumption. Apply \(G(X,L)=L\).
\end{proof}

The timing of the replacement is important. Say the earlier telescope
has successive domains \(A_r(x_1,\ldots,x_{r-1})\) and the fixed
arguments are substituted by \(\sigma\). At a common fitting prefix
\(a_{<r}\), Lemma~\ref{substitution} gives, suppressing the ambient
parameters,
\[
 \sem{A_r[\sigma]}_{a_{<r}}
       =\sem{A_r}_{\sem{\sigma},a_{<r}} .
\]
The typed comparison in that prefix identifies the restored domain
with this one. Extend by the same \(a_r\) and repeat. Thus a legal
earlier tuple gives a witness at \((X,P)\). We do not retype this
dependent tuple with some of its parameters changed to private
predicates. Only the compact rule crosses to \((X,L)\).

\subsection{Which recursive premise survives computation?}

A recursive field is tested by \emph{weak-head computation}.
This is a directed relation on typed expressions. It exposes a
constructor, a product or a family head by computing only where
the next instruction needs to look. Its role in the proof is to
track a particular occurrence across specialization. Knowing that
two propositions have the same truth value would not tell us
which earlier induction hypothesis is available.

\subsubsection{The directed relation}\label{wh}

In the temporary constructor signature each new header has just
its type. Use the least one-step relation of Section~S3. Each step
has the typed equation and the application checks specified there.
Contract a beta redex, let or local definition, unfold a transparent
name, select a constructor projection, or take the generated
recursor or quotient row at an exposed constructor. Expand a
numeral or string, or use a specified numerical pattern in its
forward direction. A fieldless recursor can take its method at an arbitrary
proof when it belongs to a universally propositional one-member
block with a unique fieldless constructor that checks at the
actual indices. An unindexed nonrecursive single-constructor
data member at positive level can take its method on the legal
projections of the major when reconstruction is allowed. Both
instructions still require the corresponding row and typing
checks. These are the two additional recursor instructions
illustrated below.

Close a step under the function position of application, the
subject of a projection and the major of a recursor or quotient
eliminator with its other arguments fixed. For a numerical pattern
one may also compute an operand underneath a finite visible string
of successors. These are the allowed enclosing positions. A
finite sequence includes the possibility of no step. To analyze
a product field, start a new sequence for its codomain under a fresh
input binder. Do not turn an arbitrary typed equality into a step.

An occurrence may be followed through substitution by marking it
before computation. Copy a mark with the expression that carries it.
Discard it with that expression. Unfolding an earlier definition or
inserting a generated rule introduces no fresh mark. In particular
we never mark an application merely because it becomes equal to a
marked one.

In the new expansion we observe a family at the end of its fixed
arguments, leaving its indices outside. In the earlier field the
corresponding piece can instead be an application of a formal
parameter. Mark the \emph{whole chosen occurrence} in either case.
It is neutral in the earlier computation, since its head there is
an assumption or a temporary header. Marking its head alone would
also affect unrelated uses. Keep the map from occurrences to
components even where several occurrences share a component.

In following a marked expression we include the substitutions held
for its free variables. Thus a delayed substitution of a marked term
for \(z\) counts as a mark at each use of \(z\). Equivalently one
may perform these substitutions before testing absence of marks.
The fresh variables used to follow a product stand for actual inputs
and carry no written marks. Earlier global definitions are closed
over the predecessor. We never import an occurrence from a different
derivation by conversion.

\subsubsection{Examples. Proofs, records and the limits of head computation}
Let \(\mathsf{Flag}\) be a proposition with one fieldless constructor,
and \(h:\mathsf{Flag}\) an opaque proof. With the constant motive
returning \(\Prop\), the expression
\(\mathsf{Flag.rec}\,(\lambda\_.\,\Prop)\,T\,h\) exposes \(T\).
This is the K-like rule. Proof irrelevance replaces \(h\) by the
constructor proof at the required indices, and the method has no
arguments.

For a record \(S\) of two propositions and opaque \(z:S\), the
recursor with method \(\lambda a\,b.\,T\) exposes \(T\) by applying
the method to \(z.0,z.1\). With method \(\lambda a\,b.\,a\) it exposes
\(z.0\). On a constructed record the same field can be reached by
ordinary constructor computation. This is the overlap with
structure contraction.

In contrast take an indexed proposition \(\mathsf{Tag}\) with
\(\mathsf{mk}:\Pi A:\Prop.\,\mathsf{Tag}(A)\) and opaque
\(w(A):\mathsf{Tag}(A)\). Its recursor can return the index field
by the method \(\lambda A.\,A\). Call this operation \(\mathsf{read}\).
We have
\[
 \mathsf{read}\,A\,(w(A))
   \equiv\mathsf{read}\,A\,(\mathsf{mk}\,A)\equiv A:\Prop .
\]
The first comparison uses proof irrelevance and congruence.
The constructor has a field. On the opaque argument the recursor
has no K-like step. Using an arbitrary equality in the positivity
test would change which fields expose a recursive head.

\subsubsection{Example. Different paths to the same semantic index}
Write \(s\) for successor. The transparent addition body used
below is \(\lambda x\,y.\,D(y)\,x\), where \(D\) is the natural
recursor with constant motive \(\Nat\to\Nat\), base
\(\lambda a.\,a\) and step \(\lambda k\,r\,a.\,s(r\,a)\).
On \(x+s(y)\) the open law gives \(s(x+y)\). Unfolding instead,
then applying beta and the successor row, gives \(s(D(y)\,x)\).
A case distinction sending a successor of \(k\) to \(J(k)\)
can therefore stop at \(J(x+y)\) or \(J(D(y)\,x)\). There is
no head step inside the argument of the neutral family \(J\).
The indices have the same value by unfolding, although they are
different expressions. The comparison must allow both paths.
In this example the indices are even convertible by unfolding
and beta. A transaction fixes the field shapes, targets, index
expressions and peer data. A path justifies this choice. The table
never inspects the proof of a fixed predicate. The comparison below
concerns observations at complete legal inputs. In particular it
cannot force syntactic uniqueness below an empty domain. We claim
soundness for each admitted presentation and leave general
coherence between distinct presentations open.

\subsubsection{What the comparison must remember}
The equality proved by a head step does not suffice here. Two
occurrences of different predicates could both denote \(\top\).
We need to know \emph{which occurrence} was exposed. We shall give
each expression a second interpretation, used only in this proof.
It records finite observations. It need not distinguish every pair
of terms, and it need not terminate a computation.

\begin{techdef}[Placements and ports]\label{d-port}

Fix the earlier environment, its checked observations and the chosen
positive paths. A \emph{fixed prefix} is a family applied through
its parameters, stopping before the indices. A \emph{placement}
specifies an occurrence of a whole neutral application, its mark
\(b\) and the number of indices still expected. A \emph{cut}
replaces that application by a fresh symbol with the same ordinary
value. Its observation consumes the remaining indices and reports
the mark with their values. Substitution carries these placements.
The choice of which heads report a mark, which are inert and which
use predecessor instructions is held fixed for a comparison.
Appendix~\ref{sec:history-details} implements this choice by tables.
A \emph{port} of a rule witness is a selected recursive field
together with its complete legal list of inputs, in binder order.
It specifies a component and semantic indices. Only ports of the
given witness can carry its induction hypotheses.
\end{techdef}

We describe the observations, prove invariance for each permitted
step and then read off the assertion. A reader can follow the construction on
\(\mathsf{read}\,A\,(\mathsf{mk}\,A)\). It must return the mark
carried by the field \(A\), even though the surrounding constructor
is interpreted by \(\star\). The distinction between an
unavailable answer and the answer \(\star\) is essential.

\begin{techdef}[Records and complete observations]\label{d-follow}
Alongside a value \(a\in V\) keep a set \(S\) of finite records.
Call \((a,S)\) a decorated value. Its first coordinate is always
the ordinary interpretation. In particular this is a comparison
device in HOL, independent of the sequences on data nodes. The possible records are finite trees
of the following forms. A capital \(F\) in a record is a finite set
of strictly smaller records.
\begin{center}
\begin{tabular}{@{}ll@{}}
\(\mathsf{call}(a,F,t)\) & An input \(a\) with evidence \(F\) gives record \(t\).\\
\(\mathsf{dom}(A)\) & The exposed product has domain code \(A\).\\
\(\mathsf{body}(a,t)\) & At input \(a\) its body gives record \(t\).\\
\(\mathsf{end}(b,\bar i)\) & The marked member is \(b\) at indices \(\bar i\).\\
\(\mathsf{con}(c,((a_j,F_j))_j)\) & Constructor \(c\) has the indicated fields.
\end{tabular}
\end{center}
An end record contains the selected occurrence label, not merely
the truth value at the endpoint. A constructor record contains
all fields, including their first coordinates. In the quotient
case it contains the representative. Lists, finite subsets and trees with labels
in \(V\) can all be coded by finite sequences with natural number
tags and lengths, for example by a prefix traversal of the tree.
Sets of records are HOL predicates. They need no place in a source
universe. In HOL the tags in order are \texttt{lh\_request},
\texttt{lh\_domain}, \texttt{lh\_response}, \texttt{lh\_stop} and
\texttt{lh\_built}. Indexed finite sets are packed with
\texttt{lh\_blank} and \texttt{lh\_more}.

Define cleanliness by induction. An end is unclean, a domain is
clean, a body inherits cleanliness of its record, and a constructor
requires all its field records clean. A call is clean if cleanliness
of every record in its input set implies cleanliness of its output
record. A set is clean if all its elements are.

Write \(\mathcal O(S,\bar x,\bar A,b,\bar i)\) for the observation
at a term whose decorated evaluation gives record set \(S\).
With empty inputs it requires \(\bar A=[]\) and
\(\mathsf{end}(b,\bar i)\in S\). Recursively
\[
\begin{aligned}
 \mathcal O(S,x::\bar x,A::\bar A,b,\bar i)
 \ \Longleftrightarrow\ {}&
 \mathsf{dom}(A)\in S\ \land\ x\in\El(A)\\
 &{}\land\mathcal O(\{t\mid\mathsf{body}(x,t)\in S\},
                       \bar x,\bar A,b,\bar i).
\end{aligned}
\]
Unequal list lengths give false. Thus a complete input tuple is
tested at its successive domains. There is no demand for an
observation inside an empty domain. This relation is
\texttt{lh\_follow}.
\end{techdef}

\begin{techdef}[Mask and admissibility]\label{d-mask}
Fix one mask for the entire comparison. It consists of the actual
natural and Boolean constructor values for the designations used
in that comparison, including any made between the two blocks.
Use the original owner and constructor labels, since the data tag
alone would also erase unrelated families. These values determine
their constructor and, in the successor case, the predecessor.
Copies of a designated family use the same public nodes. Rebuild
the observations for the common predecessor with this same mask,
even for an entry preceding designation. This changes no ordinary
value. On \emph{every} output with a masked first coordinate replace
the record set by the empty set. Call pairs obeying this convention
admissible. A type code, a legal function and \(\star\) are unmasked.
In particular a constructed proof with value \(\star\) can carry
a field record.
\end{techdef}

\begin{auxlemma}[Stability of observations]\label{observe-pred}
Fix one initial decoration, including the placements on neutral
prefixes. Carry the placements by substitution. Free parameters may
have any clean admissible records. Give the actual
field assumptions and each new product input empty records. Expand
local definitions or give them their defining records.
At a fitting assignment, along a complete legal input tuple, an
exposure to a marked family determines the successive domain codes,
the mark and the values of the indices. Any second exposure from
the same decoration to a marked family agrees on these observations.
A mark-free ordinary suffix in a clean environment cannot compete
with such a continuation. No observation is required past an empty
domain. More generally the comparison works from two starts whose
records have already been shown equal.
\end{auxlemma}

\begin{partlemma}[Numerical masking]\label{masked}
Replacing the observations at all designated natural and Boolean
values by the empty set is compatible with reading their constructors
and does not erase an observation at a legal function, a type code
or a proof.
\end{partlemma}
\begin{proof}
The declaration and constructor coordinates identify the family
and the constructor. The successor node retains its actual predecessor,
also numerical, so its assigned record set is known. The three
other kinds have disjoint tags by Proposition~\ref{sep}. A copy
uses the same nodes as its public family. Taking the mask from the
whole comparison signature makes the test identical on both sides.
\end{proof}

\paragraph{Application and binders.}
The application of \((g,S)\) to \((a,T)\) has first coordinate
\(\app(g,a)\) and record set
\[
    \set{t\mid \exists F\subseteq T\text{ finite},\
                          \mathsf{call}(a,F,t)\in S}.
\]
For a lambda with domain \(A\) put in its table the record
\(\mathsf{call}(a,F,t)\) whenever \(a\in\El(A)\) and evaluation
of the body at \((a,F)\) gives \(t\). Use admissible input sets
only, so \(F=\varnothing\) for the numerical convention.
For a product record \(\mathsf{dom}(A)\) and exactly the
\(\mathsf{body}(a,t)\) obtained from the body at
\((a,\varnothing)\), for \(a\in\El(A)\). Use the full decorated
value for a let or a substituted argument. Free variables take
their assigned pairs. An unmarked rigid family, a sort or an opaque
constant starts with no records. These records are local to
the comparison. They are never stored in the ordinary value,
and they never enter a type code or a conversion test.

A marked neutral prefix with \(k\) remaining indices behaves as
a \(k\)-argument table returning just
\(\mathsf{end}(b,\bar i)\) at saturation. The arguments recorded
are their first coordinates. For \(k=0\) the record is present
already. Use unrestricted tables for this syntactic bookkeeping,
with the numerical convention at every stage. At a legal completion
all prefixes have nonnumerical values, since the intermediate
functions end in a proposition code. Thus the indicated record is
indeed returned. The prefix retains its ordinary first coordinate.

\begin{partlemma}[Finite dependence]\label{finite-dependence}
With first coordinates fixed and the constant tables fixed,
evaluation is monotone in the input record sets and commutes with
directed unions. The lambda and application clauses satisfy beta
at legal arguments.
\end{partlemma}
\begin{proof}
It suffices to show monotonicity and that each output record
requires only finitely much input evidence. A directed family
contains a common upper bound for those finitely many requirements.
For application,
take the witnessing call record and the finitely many records in
\(F\). For either binder, a single requested record uses just one
body evaluation at a fixed input. For a let, compose the finite
requirements, taking their finite union. These arguments give
structural induction, with the constant clauses justified below.
In particular applying the lambda table to \((a,T)\) at a legal
input gives exactly the records of its body there. Every body
record already occurs at some finite \(F\subseteq T\), and
monotonicity gives the converse. The first coordinates agree by
\eqref{lam}. This proves the decorated \(\beta\)-law. The same
table construction curries any operation with this finite dependence.
When defining a constant's tables one may tabulate all raw inputs,
with fixed defaults off the specified domain. We only need the
application law through prefixes whose intermediate function values
are nonnumerical. For a typed lambda this follows from membership
of the body in the required fiber at every legal input. The section
is represented by \(\star\) or a valid tagged function graph, both
disjoint from numerical data. The same separation holds at a legal
partial application of a curried operation by its residual type.
No assertion about a raw, possibly ill-typed graph is used.

\end{proof}

\begin{partlemma}[Tables for declarations]\label{decl-tables}
At a fixed mask one can extend the tables in declaration order.
Constructor observations are available to the projections and
recursors. Mutually recursive tables satisfy their simultaneous
row instructions and extension preserves earlier observations.
\end{partlemma}
\begin{proof}
Process the predecessor in order. Use the decorated body of a
transparent name, with the same formal level substitution as for
ordinary interpretation. For each constructor use a curried table
returning every \(\mathsf{con}\) record whose \(a_j\) are the
actual field values and whose \(F_j\) are finite subsets of their
record sets. A field projection reads the union of the selected
\(F_j\)'s from matching records. On a constructor this recovers
exactly the field records, since each individual record can be
chosen alone. For a quotient constructor use the representative as
its one field. The two quotient eliminators use the indicated
function on that representative.

Each peer has its own table, even if two peers operate on the
same earlier carrier. For an ordinary recursor read a matching
constructor record of the major. Supply the fields \((a_j,F_j)\) to the generated right
side, together with the actual decorated recursor prefix. Take the
union of the resulting records over the matches. Use the very
expressions of the generated row for the recursive calls, including
the lambdas of function fields. For a numerical major of a numerical
recursor use its actual constructor and the empty record set for
each field. For a fieldless K-like recursor always take the method.
For an eligible structure recursor always apply the method to
the projections of the subject. These last two instructions can
be used for the comparison without deciding whether a particular
source step passes its conversion tests. They agree with the row
on every constructor to which that row applies.

There is an apparent recursion in the definition of the peer
tables. Their first coordinates are already fixed in the predecessor.
Start their sets of records empty and iterate the simultaneous
table instructions just given. A request uses one finite constructor
record and finitely much evidence from the row expression, by
structural induction with the peer tables as variables. Thus the
instructions preserve directed unions. The union of their finite
iterates is a fixed point, because applying the instructions shifts
the sequence by one. This construction proves the asserted finite
dependence, with no assumption that a reduction strategy terminates.

For clarity, the verification of each instruction quantifies over
\emph{all admissible records on the legal first coordinates}. On a
constructor with fields \(x_j\), the finite tuples
\((F_j)_j\), \(F_j\subseteq S_j\), are directed by componentwise
union. The field list is finite even when a field is a function.
The major, indices, methods and fixed parameters occupy distinct
slots. Drop the major and indices to recover the stored prefix,
then supply the fields in constructor order. The recursive calls
use the peer and the two argument lists of that particular row.
For the direct structure instruction the field slots are filled
by projections. For the fieldless instruction there are no slots
to fill. On a masked major read the actual numerical fields from
the node and supply them directly, without using a literal operation
in a scope where it may be unavailable. The comparisons on
constructors below therefore concern the very same argument stack.

Construct these tables on the common public vocabulary before
installing any temporary mark. A closed earlier body reads only
that vocabulary at its own checked keys. The same holds at each
finite iterate of an earlier peer group, by induction on its row
expressions. Hence a later extension preserving those entries
retains the observations at the fixed mask. The cleanliness
argument of Lemma~\ref{read-clean} below applies to this
unmarked construction.
\end{proof}

\begin{partlemma}[Invariance under an instruction]\label{instruction}
One permitted directed step, in any of its admitted frames,
preserves the decorated value at the legal inputs of the comparison.
\end{partlemma}
\begin{proof}
Substitution commutes with the decorated interpretation by the
same structural induction as Lemma~\ref{substitution}. Under a
lambda use each finite input set in turn. Under a product use the
empty input set. A mark is carried with its whole prefix. Thus
\(\beta\), local unfolding, let contraction and transparent unfolding
preserve both coordinates. For a constructor row the union over
all finite \(F_j\) gives precisely evaluation of the row at the
full field records, by finite dependence. The first coordinate is
correct by the realized computation law. This also proves the
quotient equations. For projections use the singleton choice of
field records above. In the dependent case the first coordinates
of the earlier projections equal those of the actual earlier
fields, so the successive field types agree.

A fieldless constructor gives the same method by both instructions.
On an eligible constructed record, each projected field has exactly
its original decorated value. Hence the two structure instructions
agree even if a method ignores or duplicates a field. This argument
does not extend reconstruction to other families.

Every saturated arithmetic equation has equal numerical or Boolean
values by the laws of the realized predecessor, and both record
sets are empty. This includes an open equation that returns one
of its arguments. Unfolding the arithmetic name at any shorter
prefix uses its actual decorated body. A numerical primitive without
unfolding may use empty tables throughout. Thus the two possible
computations agree also when unfolding precedes saturation.
For a numerical recursor the first coordinate supplies exactly the
field data the constructor would have supplied. A numeral and its
constructor spelling therefore agree. Give a string literal the
decorated interpretation of its specified expansion. There is only
one such expansion.

Every allowed context of a step acts by a function on the pairs,
so the comparison persists in the entire context. This includes
a step inside an arithmetic operand and a step on the major before
structure contraction. There is no appeal to equality of the records
of arbitrary definitionally equal expressions. In particular proof
irrelevance, an arbitrary conversion to a stored row and function
\(\eta\) are not instructions of this computation.

\end{proof}

\begin{partlemma}[Clean inputs]\label{read-clean}
An expression without marks, evaluated in the unmarked predecessor
with clean inputs cannot return an end
record. This holds also at an ordinary suffix of an exposure.
\end{partlemma}
\begin{proof}
Application preserves cleanliness by the implication in the
call clause and cleanliness of the supplied finite subset. For
a lambda, test its body on a clean finite input. The product and
constructor clauses use clean subrecords. A projection or row
given clean records obtains only clean fields. Induction on the
finite peer iterates and then union prove cleanliness for the peer
tables. In this cleanliness argument a numerical output has empty
records, so erasure cannot invalidate it. Thus an unmarked
expression on clean arguments gives a
clean set. This is why an arbitrary hypothetical input to a table
cannot introduce a mark into a computation on clean inputs.

\end{proof}

\begin{proof}[Proof of Lemma~\ref{observe-pred}]
Use Lemmas~\ref{masked}--\ref{decl-tables} to form the two
observations, and iterate Lemma~\ref{instruction} on each finite
path. The two terminal observations at each comparison agree.
Lemma~\ref{read-clean} excludes a marked end on a clean suffix.
At an exposed product the unique domain record gives its domain.
For a common input the body records give exactly the records of
the next expression at that input with empty evidence. Iterate.
A saturated marked endpoint has its single end record, and no
unmarked ordinary suffix on clean inputs can yield it. A different
marked endpoint must give the same record, including its indices.
The comparison is needed only along legal tuples. It poses no
question inside an empty domain.
\end{proof}

\begin{illustration}[Following a field through a proof]
In the example of \(\mathsf{Tag}\), suppose \(A\)
is a marked predicate at its indices. Although
\(\mathsf{mk}\,A\) has value \(\star\), it carries a constructor
record with the end record of \(A\) in its field. The constructor
row of \(\mathsf{read}\) returns that record. The opaque \(w(A)\)
need not carry it. The ordinary equality of the two proofs is
therefore consistent with their different behavior in the head
test. This also explains why the comparison is a device for
directed steps alone.
\end{illustration}

\subsection{Specializing an earlier induction}

Let \(J\) be an earlier mutual block and \(\bar q\) a tuple of
written fixed arguments for a copy of that block. We shall use
the induction principle which generated \(J\), including \emph{its}
copies. If \(d\) is any component of that earlier expansion, write
\(W_d(\bar p)\) for its public family prefix in the earlier formal
parameters. For an original component this is \(J_d\,\bar p\).
For an auxiliary it is a recorded application of a still earlier
family. Substitute \(\bar q\) in this expression. If its prefix
occurs in the new catalogue, we have a corresponding new component.
Here the catalogue means exactly the finite list obtained by the
source expansion. The comparison uses the declaration, member,
level instance and written arguments up to renaming. Conversion can
subsequently compare the types at the selected positions.

Work with one applicable earlier rule witness \(w\), its full
list of field values and a matching new position. Write \(R_w\)
for its pairs of earlier input component and interpreted indices.
Instantiate the older universe expressions in the caller's formal
scope, preserving the resulting syntax. Write \(S\) for the ensuing
term substitution of \(\bar q\), lifted through intervening binders.
\begin{techdef}[Supplied prefix]\label{d-supplied}
A prefix \(B\) is \emph{supplied} if for some depth \(n\) and
template \(t\) using only globals preceding \(J\), the following
test succeeds. Substitute by \(S\) lifted \(n\) times in \(t\).
At a subterm under \(k\) more binders find exactly \(B\) weakened
by \(n+k\). Count intermediate application nodes. This includes
a hit inside the image of a variable. Free local indices in \(t\)
are allowed, but the match itself must respect the depth.
\end{techdef}

\begin{auxlemma}[Origin of a premise]\label{origin-pred}
Reconstruct the corresponding new rule at \((X,P)\) with
these written fields. Every legal sample of a new recursive field
with interpreted indices \(j\) is accounted for in one of three ways.
\begin{enumerate}
\item An original target already holds in \(X\), by applicability.
\item A copy has a supplied public fixed prefix \(B\).
\item For a remaining copy with prefix \(B\) there exists \(i\)
with \(B=S(W_i)\) and \((i,j)\in R_w\).
\end{enumerate}
The prefix equality is syntactic up to bound names. The indices
are values. The assertion applies separately at every matching
position of the earlier component.
\end{auxlemma}
\begin{partlemma}[The comparison assignment]\label{comparison-assignment}
For an unsupplied copy target we can mark the later target and
prepare a single fresh comparison symbol with the same value
and index behavior. The earlier actual parameter records are clean.
\end{partlemma}
\begin{proof}
Assume \(B\) is not supplied. In the later expansion mark just
the private headers whose public fixed prefix is \(B\), with one
common tag. Keep the individual target position for the induction.
All other temporary headers have empty records. Use the ordinary
public comparison values on both sides. In the earlier expansion
leave the original and private headers unmarked. Choose a symbol
\(g\) fresh for both finite signatures, the displayed terms, paths
and templates. In the comparison only, give \(g\) the value of
\(B\) at the current parameters, and the mark with exactly the
index arity of \(B\) left to receive. It stands for a whole fixed
prefix. It needs no type in the source.

Use the common unmarked predecessor tables of
Lemma~\ref{observe-pred} at one mask, then extend them with these
temporary entries. Distinguish the two private name spaces.
In the earlier assignment give the parameters the values
\emph{and records} of \(\bar q\) in the later public assignment,
before replacing any occurrences there. These records are clean
by scope and cleanliness of the predecessor and the unmarked new
originals. They need not be empty. For example a supplied identity
lambda can transmit a record from its argument. Give corresponding
actual fields and product inputs their common values with empty
records.

\end{proof}

\begin{partlemma}[The cuts in the written scans]\label{matched-cuts}
In the paired scans each surviving selected replacement can be
matched by a cut through a whole application in the earlier expansion.
The cut is a weakening of a parameter expression of the same
value as \(g\). On the function spine of an earlier endpoint it
identifies precisely a prefix \(W_i\) with \(B=S(W_i)\).
\end{partlemma}
\begin{proof}
Retain the written field and its expansion on each side. For an
earlier private row start with its owning constructor at its recorded
arguments. Substitution into these arguments followed by substitution
into the constructor equals substitution of the composite. Induct
over the telescope, lifting both maps at each new field. The new
variable is fixed and the old images are weakened once. Level maps
compose on the scoped variables. Thus even a copy of a copy gives
the required written starting field. Keep the inverse at each use
of a shared occurrence.

Flatten an application to its head and ordered arguments. Traverse
the paired scans, retaining the boundary of every fixed list.
At a surviving selected replacement put \(g\) for one whole
application in the earlier expanded expression, leaving subsequent
arguments outside. We call that replacement a cut. The following
cases justify the traversal. Here is the decision by position.
First test whether the hit is supplied. The last two columns concern
an unsupplied selected hit and the rest of the same spine.
\begin{center}\small
\begin{tabular}{@{}p{.24\linewidth}p{.34\linewidth}p{.32\linewidth}@{}}
Earlier head & At the fixed boundary & Inside or beyond it\\ \hline
Formal & Cut through the missing arguments if the actual is short.
 & Inside the actual is supplied. Visit the remaining arguments.\\
Original of \(J\) & Cut through the fixed list.
 & Inspect each surviving child.\\
Older public family & No new unsupplied boundary. An old hit was
already private. & Unchanged head cannot read a mark. Visit children.\\
Old private family & Cut the entire application on the old parameters.
 & A new outer replacement consumes inner rewrites. Resume with indices.\\
Other local, nonfamily symbol, binder or literal & No rigid family
hit at this head. & Descend into retained children, lifting at binders.
\end{tabular}
\end{center}
An operative projection or recursor has a previously registered owner.
It cannot be a temporary family head. A lambda or let would require a
computation to expose a different head, which this written scan never
performs. The details of the family cases follow.
\begin{enumerate}
\item A hit entirely inside an actual argument is supplied, by
taking its formal variable as template. The same applies to a
substituted template containing only preceding globals. Both
contradict the choice of \(B\).
\item A formal may supply a family head and \(r\) initial
arguments. If these reach its fixed arity, use the first case.
Otherwise take exactly the missing arguments from the template
spine. Cut the application of the formal through the last of
them. A lambda or let cannot supply a rigid head in this written
scan. For an unselected replacement of this form the supplied
family head already has empty records on application.
\item A rigid original of \(J\) can now be copied. Cut through
its fixed arguments. A rigid family preceding \(J\) with old
family content in its fixed arguments was already recognized by
the earlier scan, with that same registered arity. Without such
content use the first case. An empty fixed list cannot contain a
family occurrence.
\item An old private application restores an earlier family \(K\)
at its recorded arguments. At a selected outer boundary take the
whole old private application on the parameters of \(J\). If a
selected hit lies inside the restored fixed arguments, the outer
\(K\) itself qualifies for replacement, since those arguments
contain a current family. Its replacement discards the inner
rewrite. An unselected outer header has no record reading those
arguments. A rigid public family left in place also gives no such
record. Continue with arguments beyond the boundary. Retain
discarded visits in the discovery list.
\end{enumerate}
In all cases compare remaining children in order, increasing depth
at a binder. A projection label belongs to a registered predecessor
structure. A temporary header has no projecting instruction.
This argument uses actual registration and unique arities, never
equality of denotations to classify a head.

\emph{Justify each cut.}
At depth \(n\) the cut term is the weakening of an application
\(p'\) in the earlier parameter context. Indeed, an index for
one of the intervening entries survives lifted parameter
substitution literally, with the corresponding shift beneath
further binders. A restored private wrapper itself uses only
weakened parameters and parameter-scoped fixed terms. Thus any
surviving local index of the cut would occur in the later fixed
arguments, contrary to the scope check on this very hit. Subtract
\(n\) from the remaining free indices to recover \(p'\).
Every such \(p'\) contains an old temporary symbol. Otherwise it
would exhibit a supplied template. Its value equals the chosen
value of \(g\). To see this, undo earlier replacements by their
parameter application equations \emph{at this prefix}, evaluate
the composite substitution and use the later replacement equation.
The equalities persist under any pushed inputs by weakening.
Equality of the surrounding field values would not suffice.

Keep this finite set of allowed applications separately from the
chosen placements. If a cut lies on the function spine of a complete
earlier endpoint \(c\,\bar p\,\bar t\), its head cannot be a
formal variable. The rigid and private cases fix its arity at the
length of \(\bar p\). Being a prefix then forces its arguments
to be exactly \(\bar p\). Restoring this cut gives
\(B=S(W_i)\) for that coordinate \(i\). Its remaining index arity
is the one retained on expansion. This conclusion is needed only
on an endpoint with unchanged parameters.

\end{proof}

\begin{partlemma}[Initial agreement]\label{initial-agreement}
For the placements just chosen the earlier expression with cuts
replaced by \(g\) and the later expanded expression start with
equal decorated values.
\end{partlemma}
\begin{proof}
Induct along the paired traversal. At a selected hit the later
header has consumed its common parameters, so its records and
those of \(g\) are the same index table. These legal prefixes
are unmasked. Unselected family replacements have empty head
records on both sides and equal ordinary results. For discarded
arguments only the ordinary values needed by the comparison
matter. For retained nodes use the compositional clauses. A
substituted variable uses its actual records. In a lambda use
the induction at every admissible finite input, including marked
inputs. A product pushes empty records and a let pushes the
computed records. These cases explain why one must compare
whole applications and retain the local value equations.

\end{proof}

\begin{partlemma}[Residuals along the earlier path]\label{residuals}
Each step of the raw earlier exposure carries the chosen placements
to its reduct and preserves the comparison. No step on a new
term containing the fresh symbol is required in the source.
\end{partlemma}
\begin{proof}
Keep the raw earlier term together with its chosen replacements.
An active head cannot be inside a cut. Its head there would be an
assumption or inert temporary family, disjoint by freshness and
registration from every active instruction. A frame descending
through a function spine cannot pass through such a neutral head.
For descent into a tested operand, subject or major, the enclosing
operator is active and so cannot itself be the head of a cut.
Recurse on the designated substep. Untested arguments may contain
cuts. The residuals for the principal steps are as follows.
\begin{itemize}
\item For beta and let, plug corresponding arguments into the two
bodies. Induction on the body with lifted substitutions carries
placements through copying and erasure. A cut ignores the new
variable by its weakening equation. Local entries here are
assumptions. A local definition, when present, uses its lifted
defining pair. A transparent earlier body is inserted unchanged
at its actual levels.
\item Project the same field, or insert the same closed row with
the corresponding arguments and fields. For a row of arity \(r\)
at depth \(n\), extend the substitutions past their used slots by
sending \(r+i\) to variable \(n+i\). Scope makes the unused tail
irrelevant and the substitution induction applies. A fieldless
instruction keeps the method. An eligible structure instruction
uses projections of the replaced subject even when it is blocked.
\item Quotient computation uses the written representative.
At a masked result take the raw reduct itself. Both record sets
are empty. This covers a whole arithmetic frame. Use the same
string expansion and lift the other equalities through their frames.
\end{itemize}
At each residual the first coordinates agree by the local cut
equations and structural evaluation, also under binders. Legality
and separation from masking for a typed beta step come from the
raw derivation. Apply the instructions of Lemma~\ref{observe-pred}
at those ordinary inputs with the actual admissible records.
No typing derivation containing \(g\) is used. No new cut is made
at a syntactically coincident term produced by reduction.

\end{proof}

\begin{partlemma}[Simulation at a port]\label{read-sample}
Fix the same applicable earlier witness \(w\), reconstructed fields,
and corresponding later position as in Lemma~\ref{origin-pred}.
For an unsupplied selected copy \(B\), suppose its later path gives
\(\mathcal O(S,\bar x,\bar A,b,j)\) at a port, with \(b\) the
selected mark. Then the earlier path on the matched field admits
\(\bar x\) with the same successive domains \(\bar A\), and a
port of \(w\) at \((i,j)\) with \(S_{\rm sub}(W_i)=B\), where
\(S_{\rm sub}\) denotes the substitution called \(S\) above.
\end{partlemma}
\begin{proof}
The later sample gives a chain of product observations ending in
the selected tag and \(j\). Initial agreement and the residual
argument give the same chain on the earlier side. At an ordinary
suffix absence of all earlier temporary symbols excludes every
remaining cut. Freshness excludes \(g\) in the raw expression.
Cleanliness then precludes such a chain. At an exposed product
the next domain is given by its domain record. Feed the same
legal input with empty records into both bodies and repeat. No
choice is made beyond an empty domain. At the earlier endpoint
an unmarked rigid head cannot return the tag from an argument.
There must be a cut on its function spine. The endpoint calculation
above gives \(B=S(W_i)\). Indices are free of earlier headers,
so no cut changed them. Saturation gives precisely their values
\(j\) with no remaining inputs. The two compact comparisons at
these successive inputs identify the actual earlier sample,
hence \((i,j)\in R_w\) for this same witness.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{origin-pred}]
Test first for an original target and then for a supplied prefix.
In the remaining case apply Lemmas~\ref{comparison-assignment}
and~\ref{matched-cuts}. By Lemma~\ref{initial-agreement}
the two starts agree. Use Lemma~\ref{observe-pred} on the later
exposure and Lemma~\ref{residuals} on the original earlier path.
Lemma~\ref{read-sample} gives the third alternative. The witness
\(w\) was fixed before the sample and target were chosen.
\end{proof}

\paragraph{Tracing all three alternatives.}
In the example with \(\mathsf{Wrap}\) and \(\mathsf{Chain}\), write
\(T=T(b)\). The scan of \(T\)'s constructors finds
\(\mathsf{Wrap}(\mathsf{Chain},T)\) and \(\mathsf{Chain}(T)\).
Specializing the former exposes another use of the latter, and
the recursive chain constructor repeats it. There are four visits
but two copy keys. Follow the fields at those keys.
\begin{enumerate}
\item The old field \(p\) of \(\mathsf{Chain.base}\) is now \(T\).
This premise belongs to the originals and is read at \(t\).
\item The earlier field \(f(p)\) of \(\mathsf{Wrap.mk}\) was
ordinary. The template \(f(p)\) uses no globals. Its substitution
is exactly \(\mathsf{Chain}(T)\). Consequently this is a supplied
prefix even when \(\mathsf{Chain}\) was declared later than
\(\mathsf{Wrap}\). The good-argument lemma proved below handles it.
\item The field \(\mathsf{Chain}(p)\) of
\(\mathsf{Chain.step}\) was already recursive. In the earlier
chain declaration the head is its own temporary family. Here
\(W_i=\mathsf{Chain}(p)\) and \(S(p)=T\). Mark the chain copy.
The earlier complete prefix is the cut. There are no indices or
head steps, so the two end records agree at the empty tuple.
The witness of the step already contains the chain premise.
\end{enumerate}
For fixed \(t\), iteration of \((a,l)\mapsto(l,t\lor l)\) from
\((\false,\false)\) gives \((\false,t)\), then \((t,t)\),
which is fixed. This is exactly the public pair. With \(t=\false\)
the larger fixed point \((\true,\true)\) would justify a chain
solely by its own step. The origin argument is what lets us use
the earlier induction rather than assume the desired leastness.

\begin{illustration}[A mixed prefix can disappear]
Let \(H(A,B)\) have two fixed proposition parameters. Give
\(J(p)\), with \(p:\Prop\to\Prop\), a seed and a row with field
\[
             (\lambda X:\Prop.\,J(p))\,\bigl(p\,(J(p))\bigr).
\]
In a new predicate \(F\) using \(J(H\,F)\), the argument becomes
\(H\,F\,(J(H\,F))\). Its fixed prefix straddles the substitution
boundary. With the empty records of a rigid \(H\), applying the
formal to a marked argument gives no answer. A later mark on the
complete \(H\) prefix would answer immediately. Cutting the whole
earlier application resolves that discrepancy. Beta then discards
the entire argument. This discovery of \(H\) creates no demand for
an earlier \(H\) premise. Selecting \(J\) instead recovers the
earlier \(J\) premise of the row.
\end{illustration}

\subsection{Passing a predicate as an argument}

It is quite possible that \(\mathsf{Wrap}\) was declared before
\(\mathsf{Chain}\). Induction on declarations can deal with the
parameter \(f\) only if the induction statement says what is
required of a function that will be supplied later.

Fix the common parameter tuple of the new block. Say that a
registered \emph{member} \(a\) is good if
\[
                 \forall i\in I_a,\quad P_a(i)\ \Longrightarrow\ L_a(i).
\]
Here \(I_a\) is its legal index telescope at this tuple. With no
indices it has one element. With an empty index domain it can have
none. We make the test separately for each member, even when an
entire mutual group was registered at once.

A written expression \(e\) is \emph{good as an argument} if it
satisfies both of the following conditions.
\begin{enumerate}
\item Every occurrence in \(e\) of a complete registered prefix
(family symbol and all fixed arguments) selects a good member.
\item If \(e\) is a proper prefix, consider every registered completion
\(e\,u_1\cdots u_k\) through the last fixed parameter for which
the selected member has a legal index tuple. If each \(u_i\) is
good as an argument, the selected member is good.
\end{enumerate}
A complete prefix is tested also when it is the whole expression.
Matches under binders are by weakening and renaming in the common
parameter context. A local variable cannot become captured.
The second test ignores members without an index tuple because
their required inclusion is already true. In particular it never
requires a choice of an index for a different member of the group.

\begin{auxlemma}[Application of good arguments]\label{good-app}
The definition is well founded. Expression formation preserves
goodness as an argument if the immediate constituents and the bare
global symbols used are good as arguments.
\end{auxlemma}
\begin{proof}
Only the second clause makes a recursive call. Fix one completion
tested there and supply a legal index tuple after it. Interpret this
whole application in the public assignment. The result is a
proposition code, hence is different from \(\star\). All applications
are at legal inputs by the catalogue typing and the choice of indices.

If a legal application has result different from \(\star\), its
function must be a tagged graph by Proposition~\ref{sections} and
\eqref{lam}. Both the argument and the result lie strictly below
the function in the transitive closure of membership. Read the
application backwards from the proposition code. Every intermediate
function is a graph and the value of every \(u_i\) lies strictly
below the value of \(e\). Thus recursion on these values is well
founded. The expression remains a parameter of the recursion.
Two expressions with equal values need not pass the same occurrence
tests. Only expressions that are actual proper prefixes can initiate
a call, and those are typed in the common parameter context.
The first clause tests a fixed inclusion and makes no recursive call.

In \(e\,u\) the only new complete prefix can be the entire expression.
If its member has a legal index tuple, use the second clause for
\(e\) with \(u\). Otherwise the inclusion is vacuous. For a partial
application prepend \(u\) to the proposed further arguments and use
the same clause for \(e\). No other constructor with children can
head a registered completion. To justify the use under binders,
perform the formation induction at depth \(n\), comparing against
registered terms weakened \(n\) times. Pushing a fresh binder fixes
variable zero and shifts each old image by one. A shifted image
matches a weakened test exactly when the old image matched before
the shift. Prove this on subterms by lifting the shift under each
inner binder, where it fixes the inner indices and is injective
on the rest. The same argument applies to the function part of
a completion with its list of missing arguments. The fresh variable
cannot head a completion. This proves both tests for the lifted
substitution, and hence the first test for every supplied occurrence.
\end{proof}

\subsubsection{Example. Why the index test is local}
Suppose \(\mathsf{Live}(p)\) has no index and a sibling
\(\mathsf{Vac}(p,i)\) is indexed by \(i:\mathsf{Empty}\).
The value of \(\mathsf{Vac}(p)\) may be \(\star\). No graph
descent can be inferred from it. Its required inclusion is vacuous.
The completion at \(\mathsf{Live}\) ends in a proposition code
and gives the full descent for its own arguments. The simultaneous
induction will still include both members.

\subsection{Restoration for nested predicates}

\begin{theorem}[Restoration for nested predicates]\label{restore-pred}
For an admitted finite predicate expansion with the compact
presentations of Section~\ref{s:small}, retain the predecessor's
simultaneous induction laws at every legal parameter tuple. Let
\((X_*,Y_*)\) be its direct least solution. The vector \(P\) of
restored public specializations at \(X_*\) satisfies
\begin{equation}\label{predicate-comparison}
                    P=\mu Y.\,G(X_*,Y)=Y_* .
\end{equation}
The expanded induction principle holds with these public copies,
including shared specializations of previously nested mutual blocks.
\end{theorem}

\begin{proof}
Take \(X=X_*\) and write \(L=\mu Y.\,G(X,Y)\).
Apply the replacement lemma to the original headers given by \(X\).

\emph{First, \(L\le P\).}
Read a rule witness in \(G(X,P)\) in field order.
Typed replacement identifies the ordinary fields, successive input
domains and result indices. For a recursive field the premises supply
truth at every legal input, so Proposition~\ref{sections} supplies
the field. The earlier constructor at these public arguments gives
the conclusion in \(P\). Thus \(G(X,P)\le P\), and leastness gives \(L\le P\).

\emph{Second, \(P\le L\).}
Fix the common parameters of the new block. We prove by induction
on the earlier declarations that each bare symbol is good as an
argument in the sense of Lemma~\ref{good-app}. Only the symbols of
earlier predicate families can give obligations. A symbol with no
fixed arguments cannot contain a new family in such an argument
and hence cannot itself give a registered copy.

Consider a mutual block \(J\), assuming the assertion for all
preceding symbols. Take any tested completion of a member of \(J\)
by good arguments \(\bar q\). They may contain symbols declared
later than \(J\). Their goodness is available as a premise of the
completion test.

We now have two inductions in progress. The outer induction
supplies the assertion for earlier declarations. The inner one
will supply hypotheses for the recursive fields of \(J\), including
those of its auxiliary members.

Invoke the earlier simultaneous induction theorem at the actual
public values of \(\bar q\). Its range includes all the components
of the earlier expansion. For each such \(d\), let \(A_d\) consist
of the new positions corresponding to its written specialization
\(W_d(\bar q)\). For a generated truth at \(i\), take as induction
property the conjunction
\[
                   R_d(i)=\bigwedge_{a\in A_d} L_a(i).
\]
The empty conjunction is true. On the right, read \(i\) using the
index comparisons of typed replacement. If two routes reach the
same new position, its conjunct may be used twice. If two distinct
positions have the same denotation, keep both conjuncts. Neither
operation identifies their induction motives.

Take an earlier constructor witness and its induction hypotheses.
First recover its \emph{full written fields} in order. An earlier
ordinary value comes from the earlier compact tuple. For an earlier
recursive predicate field the premises supply truth at every
input. Currying the unique proofs gives that field, including
the empty function case. For each \(a\in A_d\) use the public
telescope comparison at the common prefix of these values, then
extend by the very same next value. Recompute the compact tuple
using the \emph{new} classification at \((X,P)\). For instance,
an earlier ordinary field of type \(p\) may become a recursive
field at \(p=H\,F\,A\) and disappear from this tuple. For each
new recursive field apply its recovered value at all legal inputs.
The compact comparisons now give the premises and result indices
of this new rule. Only this newly computed tuple is retained when
passing from \(P\) to \(L\) in Lemma~\ref{transfer-pred}.

Consider one such premise at an arbitrary legal input tuple. In the first
case of Lemma~\ref{origin-pred} it still holds in \(X\). In the
second case, build the indicated term from the supplied good
arguments and preceding symbols. Lemma~\ref{good-app} gives
goodness of its registered subterm. The public child truth
therefore belongs to \(L\). In the third case the earlier induction
hypothesis is \(R_{d'}\) at the required tuple of indices. Select
the conjunct for this very occurrence. This proves all child
premises, including those of function fields with infinitely many
legal inputs. Lemma~\ref{transfer-pred} gives \(L_a(i)\).

The earlier induction proves \(R_d\) for all its generated truths.
In particular this establishes the required inclusion for the
selected member at \(\bar q\). Since we took an arbitrary tested
completion, the bare symbols of \(J\) are good as arguments. This
finishes induction on declarations. The original temporary symbols
are also good as arguments, since none heads a copy. Apply
Lemma~\ref{good-app} by structural induction to each complete
registered application in the public vocabulary. Its first clause
gives the desired inclusion for that member. Varying the common
parameters proves \(P\le L\).

\emph{Return to the joint system.}
The two inclusions give \(P=L\). Directly, \(L\le Y_*\) by
leastness with the original coordinates frozen. Then
\(F(X_*,L)\le X_*\), so \((X_*,L)\) is closed. Joint leastness
gives \(Y_*\le L\). This proves \eqref{predicate-comparison}.
Substitution of equals in the simultaneous induction law preserves
every position. Retain that law for the next declaration.
\end{proof}

\paragraph{Exactly where the history enters.}
The first inclusion uses public closure. For the second the
catalogue identifies the earlier groups, the admissible completions
and their order. For each tested completion it retains the preceding
simultaneous induction and the replay of each constructor witness,
including the three ways of discharging a new port. This is the
content of \texttt{lh\_copy\_data}. The history proof supplies it
at the installed originals in \texttt{LH\_HISTORY\_COPY\_DATA}.
Together with closure, \texttt{LH\_FROZEN\_TRUTH} yields precisely
the installed equality and induction used here.

\begin{remark}[The conditional all-parameter comparison]
Suppose separately that for \emph{every} provisional vector \(Z\)
we have public closure \(G(Z,P(Z))\le P(Z)\) and the catalogue,
domain and replay hypotheses of \texttt{lh\_copy\_data} there.
Suppose also that the proposed public outer operator satisfies
\(H(Z)=F(Z,P(Z))\) everywhere. The two inclusions applied pointwise
then give \(P(Z)=Q(Z)\) everywhere, hence monotonicity of \(P\) and
the decomposition \((\mu H,P(\mu H))\) by Lemma~\ref{bekic}.
This is \texttt{LH\_RESTORE\_PREDICATES}. The history proof does
not supply those premises uniformly in \(Z\). Installation needs
no such strengthening or variance assumption on earlier parameters.
\end{remark}
\subsection{One earlier mutual group used three ways}

\begin{example}[One specialization, three uses]\label{shared-pred}
Fix a proposition \(u\). The following equations describe rules,
with one alternative per constructor. The first mutual declaration gives \(A,E\)
and the second gives \(C,D\).
\[
\begin{aligned}
 A(p)&=p\lor E(p), & E(p)&=u\land A(p),\\
 C(p)&=A(D(p)),    & D(p)&=p\lor C(p)\lor E(D(p)).
\end{aligned}
\]
The second declaration already needs the two copies at \(D(p)\).
Use \(\mathsf{Wrap}\) with rule from \(f(p)\). Give \(T(b)\) rules
from \(b\), \(C(T(b))\), \(A(D(T(b)))\) and
\(\mathsf{Wrap}(E,D(T(b)))\). Write \(t=T(b)\). The entire expansion is
\[
\begin{aligned}
 t&=b\lor c\lor a\lor z,& c&=a,& d&=t\lor c\lor e,\\
 a&=d\lor e,            & e&=u\land a,& z&=e .
\end{aligned}
\]
Here \(a,e\) stand for the one mutual specialization at \(D(t)\).
It occurs inside the earlier nested group, directly in a constructor
of \(T\), and through the functional parameter of \(\mathsf{Wrap}\).

Fix \(t\). The \(C,D\) induction has four properties, one each for
\(c,d,a,e\). For example the rule for \(c\) receives the hypothesis
for \(a\). The rule for \(a\) with premise \(D(t)\) receives that for
\(d\). Thus the cycle is handled by the earlier simultaneous induction.
The \(\mathsf{Wrap}\) rule uses the same \(e\), now by application of a supplied argument.
The least tuple is
\[
             (c,d,a,e,z)=(t,t,t,u\land t,u\land t).
\]
Indeed it is closed, and each indicated truth is forced in any closed
tuple, starting with \(t\Rightarrow d\Rightarrow a\Rightarrow c\).
The original equation reduces to \(t=b\lor t\), with least solution
\(b\). When \(b\) is false there is also a solution with \(t\) true.
The leastness comparison is doing essential work.
\end{example}

\section{Extending the signature}\label{s:extensions}

We now prove the remaining laws required by a realization.
The first group of laws brings the previous construction back to
the public names of a declaration. The second interprets literals
and calculates the designated numerical operations, including the
case where unfolding is available as well. The last group treats
quotients. Together these are the declaration cases used in
Theorem~\ref{main}.

\subsection{Public recursors and projections}

After restoration, write \(X_a(p,i)=J_a(k_a(p),i)\) for the member at
which a motive is to be applied. For an original member \(k_a(p)=p\).
For an earlier member \(k_a(p)\) gives its fixed parameters.
Let \(C\) have fields \(\bar x\), result indices \(i\), and recursive
fields \(x_e\) with targets \(b_e\) at indices \(j_e(y)\). The equation
supplied by Theorem~\ref{fold}, now on public values, is
\begin{align}
 R_a\bigl(p,m,i,C(k_a(p),\bar x)\bigr)
   &=m_{a,C}\bigl(\bar x,(\mathit{ih}_e)_e\bigr),\label{public}\\
 \mathit{ih}_e(y)&=R_{b_e}\bigl(p,m,j_e(y),x_e(y)\bigr).\notag
\end{align}
An empty tuple \(y\) means a direct answer. The type of the right
side is the motive at \(i\) and at the displayed constructor value.
There are two genuinely different substitutions in \eqref{public}.
For instance if the earlier member is
\(\List(\mathsf{Forest}\,\alpha\,0\,\true)\), the constructor takes
\(\mathsf{Forest}\,\alpha\,0\,\true\) as its element type.
The recursors take \(\alpha\). Lemma~\ref{substitution} applies
separately to the two argument telescopes. It does not require them
to have equal length. The stored comparison described in
Section~\ref{s:small} transfers the computation to the specified
body in the public language.

\paragraph{Applications from later environments.}
Suppose a stored telescope has \(r\) binders and a caller supplies
a prefix in a table agreeing on its stored vocabulary. The caller's
expressions may mention later names. Evaluate them in the caller's
table. At the empty prefix the two stored telescopes have equal
interpretations by agreement. At a prefix of length \(j<r\),
substitution evaluation identifies the next instantiated stored
domain with its evaluation at the \(j\) supplied values. Agreement
applies to this stored syntax at those values. Membership of the
next value therefore extends the fitting assignment. Conversely
a fitting extension gives precisely that membership. Induction
gives the residual comparison at every occupied prefix. For a
generated and a stored signature use the checked domain comparison
at each such prefix and the final comparison at the full list.
One cannot cancel the outer product code to get these equations.
For instance, two proposition-valued products over an empty domain
can both be true without giving any input to inspect.

For each common recursor prefix of parameters, motives and methods,
form one answer relation for the whole group. Curry its projections
at their generated types before evaluating any row containing a peer.
Use the same answer at every sibling and every major extending
this prefix. In each row the member and local constructor determine
the method's global position by adding the numbers of constructors
of the preceding members. Supply the full fields in declaration
order and the answers in the recorded order of recursive fields.
Equation~\eqref{public} then checks the generated computation. The
typed row comparison applies in the temporary table of peer types.
It requires no unfolding of the peers being installed.
\subsubsection{Selection and reconstruction}

We now give the promised unary function for field \(j\) of \(F\).
It sends \(\star\) to \(\star\), and a data node of the indicated
family to entry \(j\) of its field tuple. Use a fixed default
elsewhere. This function consults neither the parameters nor the
universe instance inferred by a derivation. For a legal data subject
the cases law gives a constructor witness, and
Proposition~\ref{direct} identifies the stored fields with its actual
arguments. Thus selection gives the constructor equation.

To prove membership, read the original field telescope in order.
At a field required for a later substitution, the preceding induction
hypotheses identify every needed projection with its actual value.
Lemma~\ref{substitution} then identifies its domain. A skipped field
is absent from the remaining expression, so its assignment makes no
difference. The induction reaches the selected field at exactly the
required type. For a propositional subject use any witness given by
the cases law. The selected field and each earlier projection used
for its type are proofs. Their common value \(\star\) gives the
same induction, however the unobserved fields were chosen.

\begin{illustration}[An unused large parameter]
Add a parameter \(Z:\Sort\,3\) to the pair of
Section~\ref{s:relative} without using it in either field type.
It need not be stored in a small code. The second projection still
returns \(b\), and the first still supplies the \(a\) in \(B(a)\).
\end{illustration}
If a subject has two legal typings, apply the membership proof twice
to the same selection. Congruence follows from equality of the
subjects. Finally, in the unindexed nonrecursive case admitted for
reconstruction, rebuilding the data node restores the constructor
and its entire tuple. In particular its label is the same,
since reconstruction fixes the parameters and there are no
indices. A rebuilt proof equals the original by proof
irrelevance. This verifies the projection entries and all their laws.

\subsection{Ordinary inductives, literals and arithmetic}

Apply the previous construction to zero and successor. Each natural
number in HOL gives a value \(e(n)\) by ordinary iteration of the
interpreted successor from zero. Theorem~\ref{fold} gives a map \(d\)
in the reverse direction by the methods \(0\) and \(n\mapsto n+1\),
using the HOL naturals as the set of answers. Induction on \(n\) gives
\(d(e(n))=n\). Induction on the generated natural-number fiber gives
\(e(d(x))=x\), since the assertion is preserved by successor. In
particular, this last identity holds for a variable \(x\), and not
merely for displayed numerals.

The same cases argument for the two nullary constructors of the
Booleans identifies their values with the two truth values, using
the distinct data constructors. For a binary numerical operation
\(f\) give the designated operation the value
\[
                       (x,y)\longmapsto e(f(d(x),d(y))),
\]
with the Boolean encoding for a comparison. Taking \(f\) to be the
specified HOL operation proves each closed computation by the first
inverse identity. The open equations reduce by the second identity
to their ordinary arithmetic counterparts. For example writing \(s\)
for the interpreted successor gives
\[
 \mathsf{add}(x,s(y))=e(d(x)+d(y)+1)=s(\mathsf{add}(x,y)).
\]
Multiplication and exponentiation use recursion on the second argument,
subtraction at zero uses truncated subtraction, and the Boolean tests
use the zero and successor laws for equality and order. For division
and remainder use the prescribed results \(0\) and the dividend at
divisor zero. The remaining closed operations use the specified gcd,
binary digit operations and shifts. A numeral denotes \(e(n)\).
Interpret a string by its specified expansion through scalar conversion,
list constructors and the designated string function.

\paragraph{Why a byte string has a unique expansion.}
The source supplies a list of scalar values whose canonical UTF-8
encodings concatenate to the bytes. The legal ranges are \(0\)
through \(\mathtt{10FFFF}\) in hexadecimal, omitting
\(\mathtt{D800}\) through \(\mathtt{DFFF}\). The shortest encoding
uses one, two, three or four bytes according as the value is below
\(2^7,2^{11},2^{16}\) or the final limit. The lead byte selects
exactly one length. Removing the prefix bits and reading the
continuation payloads as successive base-\(64\) digits recovers the
first scalar uniquely. Its encoding consumes at least one byte.
Induct on the remaining list to recover the complete sequence,
including the empty case. This proves uniqueness on valid inputs.
Apply \(\mathsf{Char.ofNat}\) to each numeral in order, form the
list at universe argument zero and apply \(\mathsf{String.ofList}\).
Using these same operations in the literal interpretation proves
the equation even if the character map identifies two scalars.

\subsection{When arithmetic also unfolds}

The preceding interpretation suffices when an arithmetic operation
is introduced directly by its primitive scheme. A designated operation
can also have a transparent body. It then has only one meaning.
We prove compatibility for the recursor expressions in the
formal catalogue, using only the earlier declarations. It helps
to compare the equations with the
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Prelude.lean}{arithmetic definitions},
the \href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Data/Nat/Gcd.lean}{Euclidean recursion}
and the \href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Data/Nat/Bitwise/Basic.lean}{binary operations}
of Lean 4.36.0. We write the equations in ordinary mathematical
notation. References below to pairs, decisions and proofs explain
the library presentation. The HOL calculation starts with the
inlined terms specified in Section~\ref{designation}.

\begin{arithmetic}\label{arithmetic}
For each of the fourteen designated operations, the corresponding
catalogue body gives the numerical function specified in Section~S5
on the entire interpreted domain. Consequently the constructor
equations on variables and the closed equations on numerals hold
simultaneously with unfolding.
\end{arithmetic}
\begin{proof}
Identify the two inductive carriers with \(\NN\) and the Booleans
by the bijections just proved. We evaluate the bodies with these
coordinates. Ordinary formation and the earlier computation laws
are available. The new operation's numerical equations are not.

\emph{Reading a recursive definition.}
A case distinction on a natural uses the recursor with the
recursive answer ignored, so that it takes the zero clause or
passes the predecessor to the successor clause. The two-argument
matchers below are successive instances of this operation. Pair
cases apply the method to the two fields. The numeral instance
returns its argument. The arithmetic instances project the stated
operation from its one-field record, and the corresponding binary
notation applies that operation to its two arguments. These facts
follow by the constructor and projection equations.

The library uses \(\mathsf{Nat.brecOn}\). For a family
\(C\) the definition of the previous answers is the recursion
\(B(0)=\one,\ B(n+1)=C(n)\times B(n)\), with the indicated
universe-polymorphic pair. For a step \(u(n,b):C(n)\) with
\(b:B(n)\), the helper in the definition is
\[
 g(0)=(u(0,\diamond),\diamond),\qquad
 g(n+1)=(u(n+1,g(n)),g(n)).
\]
The returned value is \(g(n).1\), numbering these pair projections
from one. Both equations follow immediately by applying the two
methods of \(\Nat.\mathsf{rec}\). In particular at a successor
the first field of the supplied previous answers is exactly the
preceding result. If \(C(n)\) is itself a function, this holds
at \emph{every} argument of that function. This last observation
is needed for subtraction, comparisons, division and shifts.

\emph{Elementary operations.}
Write \(A,S,M,P\) for the functions obtained by unfolding addition,
subtraction, multiplication and power. In that order the zero and
successor branches of the step functions give
\[
\begin{array}{c@{\qquad}l}
 A(x,0)=x & A(x,n+1)=s(A(x,n)),\\
 S(x,0)=x & S(x,n+1)=\mathsf{pred}(S(x,n)),\\
 M(x,0)=0 & M(x,n+1)=A(M(x,n),x),\\
 P(x,0)=1 & P(x,n+1)=M(P(x,n),x).
\end{array}
\]
For example the subtraction method on the previous table \(b\)
returns \(\mathsf{pred}(b.1(x))\). The predecessor case distinction
takes \(0\) to \(0\) and \(s(k)\) to \(k\). Induction on \(n\)
in the four lines proves, successively, addition, truncated
subtraction, multiplication and exponentiation including \(0^0=1\).

For the Boolean comparisons the table is on the first argument
and returns a function of the second. Equality gives true at
\((0,0)\) and false when exactly one argument is zero. Order gives
true at \((0,y)\) and false at \((s(x),0)\). At \((s(x),s(y))\)
both methods apply the preceding function to \(y\). Induction on
the first argument with the second arbitrary proves the claimed
Boolean tests.

\emph{Branches with proof arguments.}
The two constructors for \(x\le y\) give \(x\le x\) and pass from
\(x\le y\) to \(x\le s(y)\). Induction on generation gives the
ordinary inequality, and induction on the difference gives the
converse. Strict order uses \(s(x)\le y\). Identity is true exactly
at equal values by the constructor and cases argument below.
In the reference definitions a decision consists of a Boolean and
a proof of reflection. The reflection predicate at false is the
negation of the proposition and at true is the proposition.
Thus any legal decision has the correct Boolean. The dependent
conditional uses Boolean cases, supplying the corresponding proof.
The proof is unique in the interpretation. In particular this
argument works independently of which proof terms were used to
justify intermediate bounds.

\emph{Division and remainder.}
For \(y>0\) the two helpers in \(\mathsf{div}\) and
\(\mathsf{modCore}\) have an argument \(k\) and a proof \(x<k\).
There is no legal call at \(k=0\). At \(k+1\) their methods use the
previous table just computed. Writing their values together gives
\[
 (q_{k+1}(x),r_{k+1}(x))=
 \begin{cases}
 (0,x)& x<y,\\
 (q_k(x-y)+1,r_k(x-y))&y\le x .
 \end{cases}
\]
In the second line \(x-y<k\). By induction on \(k\) the returned
pair satisfies \(x=yq+r\) and \(r<y\), since subtracting one
divisor subtracts one from the quotient and leaves the remainder.
These conditions determine the pair uniquely. Both helpers start
at \(x+1\). For \(y=0\) the outer branches return \(0,x\).
The outer \(\mathsf{mod}\) returns zero at \(x=0\), returns \(x\)
at \(0<x<y\), and otherwise at positive \(x\) calls
\(\mathsf{modCore}\). Each shortcut has the same remainder.

\emph{Recursion on a measure.}
The remaining recursions on a pair use
\(\mathsf{WellFounded.Nat.fix}\) with measure \(h\) the first
projection. Its helper is ordinary natural recursion on \(k\)
with result at \(z\) requiring \(h(z)<k\). The zero method has no
legal input. The successor method applies the step at \(z\)
with recursive argument \(z'\mapsto g_k(z')\) on
\(h(z')<h(z)\). This is legal since \(h(z)<k+1\).
The starting bound is \(h(z)+1\), passed through a conditional
with identical branches. If a proposed answer \(b\) satisfies
the step equation, induction on \(k\) proves \(g_k(z)=b(z)\)
whenever \(h(z)<k\). At the successor use the induction hypothesis
on all the smaller arguments, then section extensionality. This
proves the evaluation principle directly from the helper, without
postulating a computation rule for well-founded recursion.

For gcd the step at \((0,y)\) gives \(y\). At \(x>0\) it uses
\((y\bmod x,x)\). The first coordinate decreases. The pairs
\((x,y)\) and \((y\bmod x,x)\) have the same common divisors by
the division identity, so the usual gcd satisfies the step,
including the initial value zero at \((0,0)\).

For each of conjunction, disjunction and exclusive disjunction
let \(f\) be the Boolean operation. Boolean cases give conjunction
and disjunction, and negating the decision of equality gives
exclusive disjunction. In particular \(f(0,0)=0\) in bit notation.
The binary helper returns \(y\) or zero when \(x=0\), according
as \(f(0,1)=1\) or \(0\). It treats \(y=0\) with \(f(1,0)\)
in the same way. Otherwise it returns
\[
 2b(\lfloor x/2\rfloor,\lfloor y/2\rfloor)
                         +f(x\bmod 2,y\bmod 2).
\]
Here the recursive argument decreases in its first coordinate.
The digitwise operation satisfies the base cases by \(f(0,0)=0\).
Separating the low bit gives exactly the displayed step.
The measure argument proves the three computations.

Finally the shift tables start with \(x\). The left step applies
the previous function to \(2x\). The right step divides the previous
answer at \(x\) by two. Induction gives \(2^n x\) and
\(\lfloor x/2^n\rfloor\), using the quotient and remainder identity
for successive division. The proof has used earlier operations
only at steps where they already have their meanings.

Each equality proved above holds for arbitrary natural arguments.
The two bijections and Proposition~\ref{sections} twice therefore
identify the curried values, including their partial applications.
The open laws follow at arbitrary inputs, and the closed laws follow
on the images of numerals.
\end{proof}

\subsubsection{The extent of the designation}\label{designation}
The arithmetic compatibility check applies only when \emph{the same
declaration} has both a transparent body and the primitive equations
of one of the fourteen numerical operations in Section~S5. All fourteen
take two natural numbers. Twelve return a natural number and the
comparisons \texttt{beq} and \texttt{ble} return a Boolean. A primitive
with no body has no unfolding to compare.

For example, a user may define \(\mathsf{myAdd}\) by recursion on
the first argument. Ordinary checking suffices, even if the user
intends it to compute addition. Only if this declaration is designated
as primitive addition must its unfolding agree with the primitive
equations. This check imposes no extra condition on \(\Nat\),
\(\mathsf{Bool}\), their constructors or recursors, the quotient
operations or the three usual axioms.

The order of validation has a close precedent in the arithmetic
checks of \clc{}~\cite{con}. Appendix~\ref{app:con} distinguishes
those checks from the following construction.

We first describe the reference expressions
\texttt{lh\_body\_tm}. Each uses a checked instance of the natural
recursor at motive level one, with the following dependencies.
At the two outer lambdas all arguments are
explicit. Iteration is the natural recursor, with a constant
motive at the appropriate result type. A case distinction ignores
its recursive answer. A reference to the preceding result in a
table becomes the preceding answer of this recursor. For a
function-valued answer, apply it to the indicated arguments.
For example addition iterates
\(f\mapsto(\lambda x.\,s(f(x)))\) from the identity on the second
input, then applies the result to the first.

In the bounded recursions the iterator starts with the displayed
fuel, uses the indicated step, and has a total default at zero.
Only inputs below the fuel bound matter. Comparisons in the helpers
can use truncated subtraction and a zero test. The earlier
numerical dependencies are addition for multiplication, multiplication
for power and left shift, subtraction for division and remainder,
remainder for gcd, division for right shift, and division, addition
and remainder for the bitwise operations. The other four bodies
use no earlier numerical operation. Induction on the iterations
gives the equations above. Thus each checked body works even in
a context using both unfolding and the primitive laws.

The link from these equations to the library's wrappers and helper
definitions is a mathematical comparison. There is no formal
translation theorem for a library dump, and propositional equality
of functions alone would not preserve their directed head steps.
The signatures in Section~S5 alone do not specify any other transparent
body. In fact a proposed generalization to \emph{arbitrary} bodies
of the right type is false. If one gave the constant-zero function
the addition laws as well as its unfolding, the two computations
of \(1+0\) would identify zero and successor. Their distinct node
tags exclude this. The source expressly denies a primitive role
on the strength of a name and type alone. An ordinary definition
of the same type receives only its own unfolding. A different
library's choice of designated bodies is a different mathematical
input to this comparison.

\paragraph{Other transparent bodies.}
Let \(t\) be the submitted body, \(B\) the reference expression,
and \(R\) the result type, either \(\Nat\) or \(\mathsf{Bool}\).
The predicate \texttt{lh\_catalog} retains \(t\) in the declaration.
The designation is supplied independently. We justify compatibility
in the predecessor, so no use of the fresh name, its unfolding or its
numerical reductions enters the argument.

First, with the reference dependencies present, use \(t=B\) literally
or exhibit a typed conversion \(t\equiv B\). By soundness in the
predecessor their interpretations agree. For instance put
\(D=\Nat\to\Nat\to\Nat\). The term \((\lambda f:D.\,f)\,B\)
computes by a typed beta step to the addition body. Unfolding the
new constant still exposes the application. Removing it in the
record would lose a directed step.

Second, one can dispense with the reference expression altogether.
Give the typing of \(t\) at \(\Nat\to\Nat\to R\) and, for every
\(i,j\in\NN\), a typed conversion of \(t\,\bar i\,\bar j\) to the
specified numeral or Boolean. The derivations are closed at universe
arity zero. Their ceilings may depend on the pair. In the formal
predicate the assignment is universally quantified. At arity zero
one assignment suffices by \texttt{LH\_BELOW\_DERIVES}.

Here is why this works on open arguments. Write \(E\) for the
bijection from \(\NN\) to the interpreted naturals, \(U\) for the
interpretation of \(t\) and \(V\) for the designated operation.
For two inhabitants of the indicated function type,
\[
 U=V \quad\Longleftrightarrow\quad
 \forall i,j\in\NN,\quad U(Ei)(Ej)=V(Ei)(Ej).
\]
The forward implication is substitution. For the converse take any
input, use surjectivity to write it as \(Ei\), then apply the same
argument to the second input. Extensionality first gives equality
of the two partial applications and then equality of the functions.
This is \texttt{LH\_NUMERAL\_EXT}. Predecessor soundness supplies the
right side. The open equations follow from the function already
verified for the operation. This argument proves semantic equality.
It supplies no new open conversion rule.

There is a corresponding exact installation theorem,
\texttt{LH\_INSTALL\_BY\_NUMERALS}. Suppose the body has been typed
in a realized predecessor. Its type, body and the old signature read
only supported keys. Choose a fresh key and put the designated
operation there. The extended signature with the submitted unfolding
holds if and only if the pairwise test above succeeds in the old table.
Indeed, if the signature holds, read the unfolding equation and move
the evaluation of the body back to the old table by agreement.
Conversely, by the equivalence the chosen value is the evaluated
body. Ordinary installation of that body then proves the signature.
This local theorem makes no restriction on the spelling of the term.

For the whole history, the reference bodies have already been
verified. For an alternative body the formalization requires either
a typed conversion to the reference body or the typed computations
on all numeral pairs described above. Both use only earlier declarations.
The underlying source document specifies the operations but gives no list of transparent
bodies. We have not proved that every extensionally correct alternative
admits either form of evidence. The two text types and their
conversions are presented separately as bodyless primitives.

More precisely, the designation is a parameter of the source
description. The instance used here is \texttt{lh\_catalog}.
The declaration has a fresh name and role and the monomorphic
binary scheme. The designated natural family and its constructors,
and the Boolean family and constructors for comparisons, must
already be present. A bodyless primitive receives the designated
value. A transparent one passes ordinary checking and one of
two further tests in the predecessor. With the listed dependencies
and the checked level-one natural recursor, use literal identity
with the reference expression or a typed equality to it at every
assignment. Alternatively give a typing at the binary scheme at
each assignment and typed computations on every pair of numerals
at each assignment. A ceiling and common type for an equality
may depend on the assignment and on the pair. No fresh equation
is available in these proofs. Thus the second test is a universal
condition, even though individual derivations are finite.
\texttt{LH\_CATALOG\_COMPATIBLE} supplies semantic compatibility.
In contrast the local installation criterion above is necessary
as well as sufficient at the chosen table.

To see why a convention is needed, designate
\(\lambda x\,y:\Nat.\,x\) as addition without the check.
Unfolding and the successor rule would give
\(0\equiv\mathsf{add}\,0\,1\equiv
 \mathsf{succ}(\mathsf{add}\,0\,0)\equiv1\).
By recursion into the universe of propositions define
\(D(0)=\mathsf{True}\) and \(D(\mathsf{succ}\,n)=\mathsf{False}\)
using the one-point and empty inductives. Congruence and conversion
would turn the constructor of the former into a proof of the latter.
A separate formal negative test, \texttt{LH\_BAD\_ADD\_TYPED}
and \texttt{LH\_REJECT\_ADD}, uses constant zero. The designated
\texttt{Char}, \texttt{String}, \texttt{Char.ofNat} and
\texttt{String.ofList} have no transparent alternative here.
Their values are constructed by the interpretation. The bodyless
marker of a primitive does not request a raw axiom witness.

\subsection{Identity and quotient}

Write \(x=_A y\) for the identity proposition
\(\Id\,A\,x\,y\). Its constructor is reflexivity.
The identity predicate with parameters \(A,a\) has only the constructor
at \(a\). Its introduction and cases laws give
\[
                 \sem{\Id\,A\,a\,b}=\prp(a=b)
\]
in semantic notation. This concerns equality of denotations. It
gives no rule reflecting an equality proof to a definitional equality.

\subsubsection{The quotient and its elements}

A binary relation on a type \(A\) is a function
\(r:A\to A\to\Prop\). The source provides a type
\(\Quot\,r\) at the same level as \(A\) and a map
\(\mathsf{mk}_r:A\to\Quot\,r\). It permits a function out of
the quotient whenever the proposed function on representatives
respects the relation. We must retain the original relation
even though the identification of representatives takes its
equivalence closure.

Let a relation \(r\) on \(E=\El(A)\) be given, and let \(\sim\) be
the intersection of all equivalence relations on \(E\) containing
the pairs where \(r\) is true. If \(A\in\cl_i\), \(i>0\), the set
of classes is small at \(i\), being a subset of the powerset of \(E\).
For clarity write \(R_r\) for the original relation as a set of
ordered pairs, and \(Q_r\) for the code. Our precise choice is
\begin{align*}
 R_r&=\set{\langle x,y\rangle\in E\times E\mid
                    r(x,y)=\prp(\true)},\\
  \mathsf{mk}_r(x)&=\mathsf{Class}(i,A,R_r,[x]_{\sim}),\\
  S_r&=\set{\mathsf{mk}_r(x)\mid x\in E},\\
  Q_r&=\Ty(i,k_Q,\langle A,R_r\rangle,S_r).
\end{align*}
Here \(r(x,y)\) denotes successive semantic applications.
In particular \(R_r\in H_i\) by subset closure applied to \(E\times E\).
We record the relation \emph{before} closing it.
The class tag differs from \(\star\), and replacement on \(E\)
gives \(S_r\in H_i\).

\begin{proposition}[The relation is recoverable]\label{quot-relation}
For a fixed \(A\in\cl_i\), \(i>0\), and relations \(r,r'\) on \(E\),
\[
       Q_r=Q_{r'}\quad\Longleftrightarrow\quad R_r=R_{r'}
            \quad\Longleftrightarrow\quad r=r'
                   \quad\text{as semantic relations}.
\]
In particular different semantic relations give disjoint quotient
carriers even when they generate the same equivalence relation.
\end{proposition}
\begin{proof}
Equality of codes implies equality of the second entries of their
descriptors by injectivity of pairing. Conversely equality of the
relations implies equality of the families of equivalence relations
being intersected, hence equality of the classes and of all entries of
the codes. Finally, on each pair of inputs there are exactly two
possible proposition codes. Hence equality of the sets of true pairs
is precisely pointwise equality of the proposition codes. By applying
Proposition~\ref{sections} twice this is equality of the interpretations
of the functions \(A\to A\to\Prop\). Every class value carries
\(R_r\) as an entry, so even a single shared value would force
the relations to agree.
\end{proof}

\paragraph{The scope of quotient injectivity.}
This is \texttt{LH\_QUOT\_RECOVER}. To use it on a declaration,
take a registered quotient former and a checked instance at \(i>0\).
Its application to a legal \(A\) and a well-typed relation is the
code just constructed. Agreement on the old vocabulary preserves
this application even in a later table. Thus equality of two such
applications at this fixed \(i,A\) recovers the original semantic
relation, and unequal relations give disjoint carriers.
This is \texttt{LH\_CHECKED\_QUOTIENT}. There is no requirement that
the input relation be an equivalence. There is also no inference of
a judgmental equality of source expressions from equality of their
values. At level zero the proof-irrelevant interpretation has
different behavior, so the positive-level hypothesis matters.

\begin{illustration}[Relations with the same equivalence closure]
On \(E=\{a,b\}\) with \(a\ne b\), take
\(R_r=\{\langle a,b\rangle\}\) and
\(R_{r'}=\{\langle b,a\rangle\}\). Both generate the universal
equivalence. Each carrier is a singleton, with respective members
\(\mathsf{Class}(i,A,R_r,E)\) and \(\mathsf{Class}(i,A,R_{r'},E)\).
The members differ even though the underlying class is \(E\)
in both. Two formulas having the same truth value at every pair already describe the same
semantic relation. The construction does not retain their spelling.
\end{illustration}

\subsubsection{The two eliminators}

For \(f:A\to B\) the premise of \(\Quot.\mathsf{lift}\) is a
proof of \(\forall x,y:A.\ r(x,y)\to f(x)=_B f(y)\).
Its required value at \(\mathsf{mk}_r(x)\) is \(f(x)\).
For \(P:\Quot\,r\to\Prop\), the premise of \(\Quot.\mathsf{ind}\)
is \(g:\Pi x:A.\,P(\mathsf{mk}_r(x))\). Its required value there
is \(g(x)\).

If \(f\) respects \(r\), the relation \(f(x)=f(y)\) is an equivalence
containing \(r\), by the interpretation of identity. It therefore
contains \(\sim\). There is a unique value \(f(x)\) attached to each
class, giving the lift and its computation on a constructor.
Every class has a representative \(x\), so \(g(x)\) witnesses
truth of \(P\) at that class. Giving the value \(\star\) there
proves both membership and computation, independently of the
representative. Curry these operations by Proposition~\ref{sections}. If \(i=0\), the quotient is the proposition
that \(E\) is inhabited. There is at most one representative, and
the same argument applies. Here \(A:\Prop\), as distinct from
\(A=\Prop\), which is itself a type in \(\Sort\,1\). In the former
case the quotient lives in
\(\Prop\) and collapses with the other propositions of its truth
value. For example the empty and the full relation on a true
proposition have the same true quotient. Distinguishing these two
quotient types would conflict with the chosen collapse.
The model also validates the usual quotient
soundness axiom when declared. Related representatives need not be
definitionally equal.

\section{The interpretation theorem}\label{s:assembly}

We now put the arguments together. The first step is syntactic.
It retains information that a subsequent computation might hide.
The second step constructs a single realization for all later
judgments. The last step returns to the written rules.

\begin{definition}[Presentation]\label{presentation}
A ground presentation records a finite history in the language of
Section~\ref{s:relative}, with the ground instances and formation
derivations of its entries. For a block retain the following data.
\begin{enumerate}
\item Keep the written finite expansion of Section~S3, including
the parameter and index telescopes, the checked fixed arguments,
the occurrence and inverse replacement lists, the two constructor
checks before and after expansion, the actual finite typed head
computations and the compact comparisons of U4. Keep N3 for every
specialized header and obtain Q1 by evaluation.
\item Keep the public constructor and recursor signatures, their
generated order and the stored comparisons, including the prescribed
child selections and both lists of arguments in each computation.
Retain the elimination test on the original templates. In the check
of a row the temporary peers have only their types.
\end{enumerate}
The other entries are ordinary declarations or the designated
schemes of Section~S5. We treat the primitive schemes directly
and justify any simultaneous unfolding by the predecessor evidence
in Section~\ref{designation}. Use the full checking telescope for
a projection and select the subject alone. Apply the ground test
of Section~\ref{projectionlimit} to every required field.
Keep each law in its specified scope.
\end{definition}

In particular neither a choice of semantic descriptors, a proof of
typed replacement, a comparison of fixed points, nor an equation
about the interpretation of a body is a field of this record.

\subsection{Extracting the presentation}

\begin{extraction}\label{extract}
Fix the designated declarations of Section~\ref{designation}.
At a fitting assignment and ceiling
the admission derivation of such a history gives a ground presentation.
The construction
preserves prefixes and commutes with term substitution. Every
source derivation, including a derivation in one of the temporary
scopes, gives the corresponding derivation over its presentation.
\end{extraction}
\begin{proof}
Use the declaration itself and the tuple of values of its own
formal level parameters for a ground name. Different members,
constructors and peers retain their original identities. Keep
the written level substitution alongside the name as evidence
for the tests which inspect it. Use precisely the validated
instances recorded by the history, with their checked dependencies.
A tuple whose entries are at most \(N\) is only a candidate.
For example, at \(N=1\) the argument \(u=1\) fits the numerical
bound for \(T.\{u\}:\Sort\,u\), but formation of the declared
type would require the unavailable sort step to level \(2\).
Independent validation is essential. A use consults the earlier
key at its own numerical tuple. No such use adds a key.

More precisely, record the public entries of each transaction once
and list the grant vectors obtained from its supporting assignments.
In a scheduled history these include the common assignment and
the listed further checks. Induction on the history appends the
same entries and the same concatenation of grants after each
prefix. In the forward direction keep the association with the
original schedule. Independent witnesses for a list of vectors
need not supply a common assignment in the reverse direction.

Here is a concrete distinction. At ceiling \(1\) validate the
declaration above at its own \(u=0\) and grant only this key. A
caller assigning \(1\) to its own first variable can use \(T.\{0\}\).
The one-grant record cannot be the archive of a schedule whose
first check uses this caller's assignment. Its first key would
have been \(1\). The check on a program of independent grant
vectors avoids this requirement. At each extension use the
verification attached to that vector and its actual predecessor.
The prefix induction needs precisely this local step. The common
schedule case then follows by extraction. This observation does
not authorize adding unvalidated keys. Appendix~\ref{sec:checked}
shows how to pass from the checks to the records, including those
for singleton elimination and stored rows.

The numerical substitution calculation of Section~\ref{s:problem}
shows that two routes to a fixed declaration at the same numerical
tuple instantiate every entry of its written body and every direct
dependency in the same way. Apply this argument successively to
earlier dependencies. The declaration's own expansion is the one
on its formal template. A later substitution transports its labels
and does not repeat its sharing test. Thus the ground name has one
type and one defining entry. Occurrence labels in a newly expanded
block are separate from these names. They can remain different
even when two applications have become literally equal after
evaluation of levels. For a peer its identity includes the
declared position and the motive level instance. A universal
level comparison gives equal numbers at the chosen assignment.
We have used no converse implication.

Write \(t^\circ\) for this map on expressions. It is homomorphic
on variables, application, binders and local definitions. A projection
keeps its written family name and field number and translates its
subject. Numerals and strings use their indicated nullary operations.
Induction on the expression gives
\[
             (t[\sigma])^\circ=t^\circ[\sigma^\circ].
\]
In the binder cases use the lifted substitution, which sends the
fresh variable to itself. In particular the equation for \(t.j\)
has just one operand on both sides. On a telescope use this
identity successively, including in the defining equation of a
local definition. The assignment induced by substitution is then
the one of Lemma~\ref{substitution}.

Proceed by induction on the history, translating the derivations
in each available scope by induction on their finite rule trees.
For an ordinary entry translate its type and, where present,
its body before extending the signature. For an axiom only its
type is checked. For a theorem or opaque definition the body
derivation is retained without adding an unfolding law. For a
transparent definition add exactly that law. In a primitive
declaration retain its designation and its dependency checks.

For clarity here are the steps for a block.
\begin{enumerate}
\item Translate the shared parameters, each index telescope and
the header checks in the predecessor. Introduce the headers as
typed constants. Translate the original constructors in order
through the last result argument. The translated parameter
comparisons take place under precisely the preceding binders.
\item Traverse the finite expansion witness in its recorded order.
An original position has its own declaration and the identity
parameter substitution. A discovery records the checked earlier
parameter list and creates one position per earlier member, using
that member's own specialized indices and all its constructors.
A return uses the recorded position. On each occurrence store the
inverse expression before moving on. Substitution composition
proved above gives the same restored public expression on a
return. The test for sharing is the written test, made before
numerical erasure. No termination assertion about searching for
an expansion is used. The admission proof already has a finite
expansion.
\item Translate the checks of the expanded headers and constructors
in their actual scopes. A directed step remains a directed step
with the same selected occurrence. For substitution steps this
follows from the substitution identity. For a row it follows by
applying that identity separately to the leading arguments and
the constructor fields. For selection and reconstruction keep
the legal projections. For a numerical, literal, quotient or
fieldless step keep the designation or constructor, the tested
pattern and the typed comparisons. The allowed enclosing
positions are preserved by the expression map. Induction on
the finite chain now transports the exposure, and induction
under its successive products transports the positive field test.
The compact weakening of U4 translates to the same variable
inclusion. For a target or result tuple its \(j\)-th comparison
is translated after the first \(j-1\) arguments, by the telescope
identity. The size bounds give the inequalities used in
Section~\ref{s:small}. Evaluating N3 gives the result level equalities.
\item Restore public expressions as prescribed by the expansion.
The public constructor checks are available before the recursor
checks. The ordered list of pairs (component, constructor within
that component) enumerates the method binders. Each pair occurs
once. Sending a pair to its place and reading the pair at a
place are inverse operations, including when some components
contribute no pair. A child uses its occurrence label, never a
search by type. The substitution identity therefore carries
the generated method type and its recursive answers to the
generated ground expressions. Translate the two lists in each
row independently, then its comparison with the stored body
in the scope of the typed peers. Publish the whole group.
\end{enumerate}

It remains to verify the rule induction used in these steps.
A context extension, variable or let uses its translated prefix.
The sort and constant rules use the level calculation and the
selected entry. Product, lambda, application, conversion, the
two equivalence rules, proof irrelevance and the three local
function and let equations use exactly the corresponding fixed
rules. In particular transitivity has the identical translated
middle term on both sides. Local and global unfolding use the
stored equation at the indicated substitution.

For the field judgment start with the translated constructor at
its parameters. On passing a binder substitute the legal projection
by the term identity above, or skip the binder if its variable is
absent. The translated sort checks justify the same proof-field
restrictions. This gives the operation instance, its congruence
at a common type, its equation on a constructor and, with the
additional source tests, reconstruction. For a constructor
computation use its selected pair and the two checked substitutions
of the block step. The argument comparisons align the indices and
major at the given motive. A stored comparison is instantiated
with the now available peers. Finally the quotient, literal and
numerical equations are instances of the designated schemes
with the translated arguments. A restricted scheme uses its
actual typing premises, never a generalization of a closed
equation to variables. Where the source checks a projection or a row only
at a specific argument, use the scheme of Section~\ref{uses}
with these translated premises. No open generalization of its
derivation is needed. This accounts for the recorded rules and
shows why later uses require no revision of an earlier prefix.
\end{proof}

\subsection{Constructing the realization}

There is a simple uniform choice of descriptors for original
positive families. At level \(h\) begin with the declaration number,
its numerical instance and the member number. For each parameter
and index retain its value \(a\) as a tagged present entry if
\(a\in H_h\), and use a fixed absent entry otherwise. All entries
are small by construction, and the tuple is small by finite
pairing. This choice depends only on the given arguments, and
equal arguments give equal descriptors. In particular small indices
can distinguish empty fibers. A restored copy always uses the
original family's descriptor at the public arguments. Its own
temporary number is never a descriptor.

\begin{theorem}[Interpretation of presented histories]\label{main}
Fix \(\mathbb{I}\) satisfying \(\mathsf{Sizes}(\mathbb{I})\). For every ceiling \(N\),
every ground presentation of Definition~\ref{presentation} with
compatible realizations of its explicit axioms has a realization
preserving each prefix. All its judgments satisfy \eqref{goal}.
The sort interpretation is injective, and each positive quotient
distinguishes the original semantic relation at a fixed domain and
level. The separation conclusions of
Proposition~\ref{sep} hold, with the sequences of
Section~\ref{profiles} on data values.
\end{theorem}
\begin{proof}
Induct on the history. In addition to the signature laws retain the
following assertions about the public families already interpreted,
at every legal parameter tuple. A positive fiber has precisely its
constructor presentations with the prescribed node operation.
Retain also the formula of Section~\ref{profileeq} for its
sequence at every stage and parameter tuple. A predicate block retains its entire simultaneous induction principle
on the expanded components, now interpreted at their public types.
Keep the occurrence map and constructor correspondence, including
those of auxiliary members. Retain the operation laws on semantic
inputs and support of the stored rows. Appendix~\ref{sec:history-details}
constructs the observations from this evidence at each later use.

The empty realization has no obligations. For a definition evaluate
the body in the preceding realization. Theorem~\ref{relative} proves
membership at the specified type. Use this value for the new constant
and, in the transparent case, the defining equation. A theorem or
opaque definition requires no new unfolding law. Use the given value
for an axiom. The constructions in Section~\ref{s:extensions} realize
the other designated schemes when their dependencies are present.
For a designated transparent arithmetic name evaluate the body
first, without its new laws. The \hyperref[arithmetic]{arithmetic lemma}
and Section~\ref{designation} prove the additional laws for that same value.

Consider an inductive block. Its parameters and header telescopes are
interpreted in the preceding realization. At each legal parameter tuple
apply the direct construction of Section~\ref{s:small} to the expanded
description. It gives small value fibers in the positive case and
truth values in the propositional case. Use the small descriptors above for the original data
fibers. The original headers can thus be interpreted simultaneously
and curried by Proposition~\ref{sections}.

The \hyperref[replace]{replacement lemma} now interprets the copies as temporary
headers and proves the field correspondence, without using a
recursor equation. For positive data apply Theorem~\ref{restore}, using the earlier cases
and introduction assertions retained by the induction hypothesis.
For predicates apply Theorem~\ref{restore-pred}. Its earlier
induction principles are exactly those retained from shorter
histories. The head comparisons there use the realized predecessor
and typed temporary headers. They require no law of the recursors
under construction. In either case we can interpret each copy by
its public specialization. For data the simultaneous comparison in
Section~\ref{profileeq} also establishes the retained formula for
the new original members. The constructor correspondence supplies
the original public values and cases and introduction laws. For
predicates transport the simultaneous rule induction of
Section~\ref{s:recursion} across the identification, keeping every
component, to establish the strengthened assertion for this block.

Interpret the recursors by Theorem~\ref{fold} as in
Section~\ref{s:small}. Their typed public equations are
\eqref{public}. In the temporary checks at this step we use only
Theorem~\ref{relative} for signatures already realized or extended
by values at their types. In particular a peer is supplied at its type
before comparing the stored body. Its equation is then a conclusion,
never an assumption. The projection argument verifies every permitted
projection and reconstruction. Thus the whole block can be added in
a single extension.

At no step did we change a previously assigned value. Proposition~\ref{model-extend}
therefore preserves the old laws at all legal assignments in the new
realization. Newly available
instances of an old family use its retained universal assertions.
This proves the induction. Apply Theorem~\ref{relative} once more to
the resulting signature. The remaining assertions follow from
Corollary~\ref{sort-inj} and Proposition~\ref{quot-relation}.
\end{proof}

\begin{corollary}[Reuse of an earlier induction]\label{reuse-cor}
At any subsequent stage of a presented history an earlier predicate
block admits simultaneous induction at every legal instance of its
parameters, including its previously nested components. Several
occurrences may ask for properties of one specialized predicate.
\end{corollary}
\begin{proof}
Use the strengthened conclusion of Theorem~\ref{main}. Agreement
on earlier expressions preserves their generation rules at the given
tuple. For several properties at a shared position use their
conjunction, as in the proof of Theorem~\ref{restore-pred}. This
operation on induction properties leaves the choice of method in
each public recursor unchanged.
\end{proof}

\subsection{The written source theorem}

\begin{proposition}[Interpretation of recorded source derivations]\label{reduction}
Fix \((\rho,N)\) and an admitted history of the bounded source with
the designated primitive schemes of Section~S5. For each designated
numerical operation with a transparent body require the predecessor
evidence of Section~\ref{designation}, including the stated dependency
checks when using a reference definition. Use the per-member test
of Section~\ref{s:problem} for nonrecursiveness. Read the fixed argument check of a
specialization as in Section~\ref{fixed}. Given compatible
values for its explicit axioms, there exists one prefix-preserving
interpretation \(M\) such that for all contexts, terms and fitting
assignments
\[
 \Delta\mid\Gamma\vdash_{\rho,N}s\equiv t:A
 \quad\Longrightarrow\quad
 \sem{s}_{M,\gamma}=\sem{t}_{M,\gamma}\in\El(\sem A_{M,\gamma}).
\]
The sort, separation and quotient conclusions of
Theorem~\ref{main} hold.
For an axiom-free history no semantic input from the source is
required. The same holds for the three usual axioms treated below.
\end{proposition}
\begin{proof}
Apply the \hyperref[extract]{extraction lemma} to the entire history, then
Theorem~\ref{main} once to the resulting presentation. Define
the value of a written expression to be the value of its image
under \((-)^\circ\). For an assumption, its domain translates
at the preceding assignment. For a local definition so does its
defining value. Induction on the context thus identifies the fitting
assignments. The rule assertion of the extraction lemma and
Theorem~\ref{relative} now give the displayed statement. The two
prefix assertions compose. Sorts, node labels and the designated quotient
instances are preserved literally. Apply the argument separately
at each fitting assignment and ceiling to obtain the polymorphic
form of Section~\ref{s:problem}. The last assertion for the three
axioms follows from the explicit witnesses below.
\end{proof}

\newpage
\subsubsection{Which hypotheses are left?}
The set constructions use \(\mathsf{Sizes}(\mathbb{I})\) through the coding
theorem and \eqref{pack}. Axiom~\eqref{ax} supplies such an \(\mathbb{I}\).
Two aspects of the source boundary deserve particular attention.
The replacement lemma uses the argument check displayed in
Section~\ref{fixed}. It makes no strengthening claim for checks
carried out under extra locals. The qualification in
Section~\ref{designation} concerns alternative implementations of
designated numerical operations. Ordinary definitions, including
arithmetic functions, need no proof of agreement with a primitive.
The source rules include the numerical bounds, K.52, N2, N3, U4
and finite records with the indicated universal conditions.
These specify the theorem's subject. No
normalization, decidability of conversion, syntactic uniqueness
of typing or confluence theorem has been used.

There is one genuine choice from outside the construction. When
the next declaration is an axiom \(c:A\), its chosen value must
belong to \(\El(\sem A)\) in the interpretation already built.
For several axioms the choices form a dependent tuple in declaration
order. Equivalently one may quantify over raw choices and conclude
soundness under the conjunction of these membership assertions,
each evaluated at its own prefix. This qualification is necessary.
An empty inductive proposition is interpreted by \(\bot\).
An axiom asserting it would require a member of \(\varnothing\).
No construction validating the preceding declarations could supply
one. Section~\ref{s:compile} explains how this distinction appears
in the conclusion of a compiled proof.

\subsubsection{Checks on the generality of the construction}

It is useful to locate three apparent restrictions in the proofs.
First, Lemma~\ref{path} requires a small set of shapes. Here a
shape fixes the ordinary fields of one constructor at \emph{fixed}
parameters. U4 proves precisely the successive size bounds used
in Proposition~\ref{direct}. The parameters, the full index space
and the collection of all functions occurring in all instances
were never bounded together.

Second, compatibility in Theorem~\ref{fold} is a hypothesis
on methods. Section~\ref{s:small} proves it for every legal
method tuple. A request for a data answer on a proof is the
delicate case. The source test permits recovery of a nonproof
field from a whole output index. The argument works for indexed
constructors and does not demand that every field be a proof.

Third, the induction hypothesis in Theorem~\ref{restore-pred}
concerns all legal specializations of earlier predicates. We
obtain this uniformity by retaining their rule inductions with
universally quantified arguments. It costs a stronger conclusion
at each stage of Theorem~\ref{main}. It costs no extra hypothesis
on a later use. In particular we do not ask that two convertible
occurrences select the same motive.

\clearpage
\subsection{Realizing the three usual axioms}\label{axioms}

For the usual Lean terminology and the role of these axioms in
computation see~\cite{leanaxioms}. The distinction between
proof irrelevance and equality of propositions is important in
comparing type theories~\cite{strength}. Here are the statements,
with their implicit parameters displayed.
Use the witnesses at the point where the corresponding declaration
is added. Universal quantification below denotes a dependent product
in the source and \(=_A\) denotes its identity family.

The automatic construction recognizes the following specific
signatures and their dependencies at the issued key. For
propositional extensionality it needs the checked constructors
of the two-field equivalence proposition and identity (at level
one). Choice uses the one-field nonemptiness proposition at the
given level. Quotient soundness uses identity, the quotient and its
constructor there. These tests inspect declarations and instances,
not the names of the postulates. Other presentations can always be
treated by the general membership test.

\subsubsection{Propositional extensionality}
\[
  \mathsf{propext}:
  \Pi P,Q:\Prop.\ (P\leftrightarrow Q)\to P=_{\Prop}Q .
\]
A witness of \(P\leftrightarrow Q\) supplies an implication
in each direction by the two fields of its constructor. A section
of a propositional implication sends every proof of its domain
to a proof of its codomain. Thus \(P,Q\) have the same truth
value and hence the same code. The identity predicate is true,
so \(\star\) supplies the required proof of \(P=Q\).

\subsubsection{Quotient soundness}
For \(A:\Sort\,u\) and \(r:A\to A\to\Prop\) the axiom states
\[
 \mathsf{Quot.sound}:
 \Pi x,y:A.\ r(x,y)\to
       \mathsf{mk}_r(x)=_{\Quot\,r}\mathsf{mk}_r(y).
\]
A proof of \(r(x,y)\) puts the pair in \(R_r\), hence in
the equivalence used to form the quotient. The two class values
are equal. At level zero they are both \(\star\).
Thus \(\star\) witnesses the required identity in either case.

\subsubsection{Classical choice}
\[
 \mathsf{Classical.choice}:
     \Pi A:\Sort\,u.\ \mathsf{Nonempty}(A)\to A .
\]
The only introduction rule for \(\mathsf{Nonempty}(A)\)
has a field in \(\El(A)\). By introduction and cases its truth
is exactly \(\exists x\in\El(A)\). Put
\(u(A)=\varepsilon x.\,x\in\El(A)\), using HOL choice.
For a legal proof of \(\mathsf{Nonempty}(A)\) this belongs to
\(\El(A)\). If the set is empty there is no legal proof and
the abstraction over proofs is defined by the empty-domain
clause of \eqref{lam}. No data projection from a proof has been
used.

In each case curry the answers over the full telescope by
Proposition~\ref{sections}. These verifications work at every
fitting level, including choice when \(A\) is a proposition.
It follows by induction on the history that if these are the
only axioms used, the source theorem needs no additional source
hypothesis.

The theorem concerns the specified judgments. The further assertion
that a particular exporter translates every accepted library into
these judgments is a separate comparison of languages.

\clearpage
\subsection{One soundness theorem for all ceilings}\label{uniform}

There is a difference between giving a proof for each input and
proving one statement about inputs. For example, a construction
that assigned a different HOL type to each arity would let us
write down each individual interpretation but would leave us
without a type for the variable \(M\) in a single sentence.
We give the representations and the order of definitions that
make the stronger statement possible.

\subsubsection{Fixed types for variable-length data}

The checked syntax uses HOL inductive types.
A level is built from zero, a parameter, successor, maximum and
\(\imx\). Terms use the constructors of Section~S1, including
separate cases for a projection, a numeral and a byte string.
Binders use de Bruijn distances~\cite{db}, with zero denoting
the nearest binder.
Contexts are lists from oldest to newest. For example, in
\(A:\Sort\,1,\ x:A\), the type in the second entry uses distance
zero for \(A\). In the body the distances of \(x,A\) are \(0,1\).
Global declarations use numerical names and explicit lists of
universe arguments. The number of a component of a mutual group
is independent of the value of its parameters.

A judgment has one of four forms, namely context validity, typed
equality, field traversal or directed head computation. For fixed
environment, arity, level assignment and ceiling, let \(D(X)\)
consist of the conclusions of rules whose premises occur on some
finite list of elements of \(X\). The rule sees membership in
that list. In particular, a step of computation must have the
required direction and a typed equality. Enlarging \(X\) preserves
the same list, so \(D\) is monotone. Its least fixed point is
\texttt{lh\_derives}. Every finite proof belongs to it by induction.
Conversely the conclusions of finite proofs are closed under \(D\). To see this,
take the finitely many premise proofs and add the root. Leastness
gives the reverse inclusion for these HOL rules.

A history is a list of transactions with validation data.
Write \(\mathsf{Adm}(b,L)\) for \texttt{lh\_wr\_history} with
the arithmetic catalogue, validation ceiling \(b\), empty starting
environment and record list \(L\). Transactions have their own
validation assignments. The caller's \(\rho\) need not be among them.

The finite list of transactions, finite expansion, nonempty finite
lists of validation assignments and finite premise lists of
\texttt{lh\_infer} do not imply finite certification of admission by
ground trees. At the proof-field alternative \texttt{lh\_wr\_status}
requires, for every assignment, suitable auxiliary grants and a
threshold above which the field type has sort \(\Prop\). At the
actual assignment those grants must already be available. A whole
result index is a separate recovery alternative.
The arithmetic catalogue permits literal reference bodies,
conversion to them at every assignment, or the specified typing
and agreement for every assignment and every pair of numerals.
A single HOL proof can establish a universal assertion. These
quantifiers are in admission. The term rule still has a finite
premise list. We infer no enumerability result either way.

The passage from the written rules to these records
is a forward argument. In particular the public equations use the
generated rows. A record sufficient for their soundness need not
certify every restriction on the spelling of a submitted row.

Let \(D\) now denote the HOL type of symbols, with cases for a
global instance, a family projection, a number and a byte string.
Write \(V^*\) for lists of elements of \(V\). The public functions have
types
\[
\begin{array}{ll}
 \rho:\mathsf{num}\to\mathsf{num}, & \gamma:\mathsf{num}\to V,\\
 a:D\to V, & M:D\to V^*\to V .
\end{array}
\]
The first \(k\) entries of \(\gamma\) represent a local assignment
of length \(k\), newest first. Evaluating a scoped expression uses
only those entries, by structural induction. The empty operand list
reads a constant or literal, a singleton reads a projection.
Curried application uses \(\app\) on the value already read.
Evaluation is structural recursion returning a function of
\(\gamma\). Under a binder push a new value at distance zero
and shift the older entries by one. Neither evaluation nor fitting
uses a typing proof.

For Section~\ref{s:recursion} use keys and argument lists for
indices, and pairs of an index and a value for conclusions.
A premise position can be a field number and a list of actual
arguments to a function field. A predicate selects the positions.
Assignments of children or answers are functions on this fixed
position type, compared only on selected positions. Whole rules
can be represented by a conclusion, this predicate and a function
giving its premises, together with the rule label and field list
used by the method. A method's dependence on the answer function
is an ordinary higher-order HOL function. The arity need never be
a type parameter. These representations cover infinitely many
positions even though each individual argument list is finite.

\subsubsection{The input at an axiom}

Fix the coding of Section~\ref{coding} by the indicated choices
as functions of \(\mathbb{I}\). Write \(B_j\) for the state after the first
\(j\) declarations. Start with empty tables. Given \(B_j\), apply
the particular constructions in Theorem~\ref{main} to the next
record, reading \(a(d)\) for an explicit axiom instance with key
\(d\). Extend the tables only at new keys. This defines a fold
\(\mathsf{Table}(\mathbb{I},a,L)\) with public values \(M\).
The actual \texttt{lh\_wr\_table} takes only the size sequence,
raw values and records. Keep the earlier family data
of Theorem~\ref{main} in the invariant on the prefix and its table.
Simultaneous induction for all predicates is a theorem about that
state. It is never supplied to the fold as an input.

For precision about the order of definition, evaluate closed
templates in the preceding tables or with provisional header
entries as specified in Sections~\ref{s:small}--\ref{s:restoration}.
Build the positive rules and their labels before reading their
least relation. Read methods only after the family and constructor
values are available. The induction property of an older group is
used to \emph{justify} restoration, never queried as an input to
this recursion. Simultaneous definitions inside a block use the
single intersection over the disjoint union of its positions.

The choices must be uniform in a prefix. For the implementation
with numerical grants fix the following selection before taking
the axiom table or the final judgment. For a predecessor environment
and a written transaction with its grants, choose a supporting
ceiling. For each issued numerical tuple choose one supporting
assignment by HOL choice on these data and the tuple alone.
For a peer tuple of length \(n\) extending
a block tuple of length \(m\), use the selected base solution
at its first \(m\) entries and the selected whole group at the
\(n\)-tuple. On the scoped base syntax this restriction preserves
evaluation by induction on levels and terms. It does not identify
proofs of positivity or reselect a row. Keep the written shapes
and prove the selected equations at every agreeing use by the
telescope argument of Section~\ref{s:extensions}. On malformed
data use defaults. Earlier presentation data can be retained in
the induction property of the actual prefix. A proof that some
other selection extends that prefix would not verify this fold.

The fold is total. Intersections, graph formation on supported
member predicates and choice of the unique legal answer all have
fixed HOL definitions. For example, select an answer satisfying
the generated answer relation when there is exactly one, and use
the empty-set code otherwise. Use a fixed default for malformed
requests, including a proposed graph that cannot be packed.
Test a graph only on its specified domain. In particular changing
a body away from that domain cannot change even this test. None
of these definitions needs a decision procedure or calls soundness.

Define \(\mathsf{Tests}(\mathbb I,a,L)\) to require, for each
explicit axiom instance \(d:A_d\) introduced at step \(j+1\),
\[
              a(d)\in\El(\sem{A_d}_{B_j,[]}) .
\]
The right side uses precisely the fold on the preceding prefix,
with the same choices. For example, if the first axiom is
\(T:\Sort\,1\) and the next is \(t:T\), the two tests are
\(a(T)\in\cl_1\) and \(a(t)\in\El(a(T))\). Quantifying over raw
tables followed by this test handles dependence without using a
dependent HOL type. It asks for no interpretation of a later block.

\subsubsection{The uniform assertion and proof}

Let \(E_L\) denote the environment obtained by running \(L\).
Write \(\mathsf{Real}(E_L,M)\) for interpretation of that
environment at the fixed sizes. For a prefix \(H\preceq L\)
put \(M_H=\mathsf{Table}(\mathbb I,a,H)\) and write
\(M_H\sim_H M_L\) for agreement on the vocabulary of \(E_H\).

\begin{theorem}[Uniform soundness]\label{u-sound}
For all \(\mathbb I\) satisfying \(\mathsf{Sizes}\), all raw tables
\(a\), validation ceilings \(b\) and record lists \(L\), suppose
\(\mathsf{Adm}(b,L)\land\mathsf{Tests}(\mathbb I,a,L)\).
Then with \(M=M_L\),
\[
  \mathsf{Real}(E_L,M)\quad\land\quad
  \forall H\preceq L.\ \bigl(\mathsf{Real}(E_H,M_H)\land M_H\sim_H M\bigr).
\]
For every \(m,\rho,N,\Gamma,s,t,A,\gamma\),
\[
\begin{aligned}
 & E_L\mid\Gamma\vdash^{m}_{\rho,N}s\equiv t:A
    \quad\land\quad\gamma\text{ fits }\Gamma\text{ at }M,\rho\\
 &\hspace{1.5em}\Longrightarrow\
 \sem{s}_{M,\rho,\gamma}=\sem{t}_{M,\rho,\gamma}
       \in\El(\sem{A}_{M,\rho,\gamma}).
\end{aligned}
\]
One size witness from \eqref{ax} suffices for all these assertions.
If no axioms are recorded the raw-value tests are vacuous.
\end{theorem}

\begin{proof}
Fix arbitrary \(\mathbb{I}\) satisfying the premise. Construct \(c,W_i,H_i\)
and the sort table before introducing \(N\). The recursion on \(h\)
in Section~\ref{classes} and the binder definitions give operations
independent of the history. The induction of
Theorem~\ref{relative} is on a finite derivation, universally in
the assignment and the meanings of the signature. Its binder
cases use the induction hypothesis at an extended list. Thus its
proof applies to the encoded judgments and all \(N\) at once.

Now fix the remaining inputs satisfying the two premises. Induct
on the prefix length \(j\), retaining \(\mathsf{Real}\) and the
family assertions of Theorem~\ref{main}. Extraction on a prefix
uses just that prefix's records. The induction starts with empty
tables. At an axiom, the test in \(\mathsf{Tests}\) is exactly the
membership goal for the current state. At an ordinary definition
use relative soundness at the preceding state. For a block the
intersections in Section~\ref{s:recursion} are over predicates on
the fixed conclusion and answer types above. Apply the labelled
tree bound of Lemma~\ref{path} at the requested positive fiber.
It gives both parts of \eqref{pack}. At a predicate fiber the
two proposition codes suffice. The sequence for a label uses
recursion on the natural stage, returning a table on \emph{all}
member and argument lists. Its individual entries and then its
graph are small at the indicated level. The full table stays
a HOL function.

In particular, the quantifiers over earlier specializations in
Section~\ref{s:restoration} range over keys and lists, including
the original occurrence positions. The well-founded inductions
there use membership on \(V\) and its strict transitive closure.
The finite records of Lemma~\ref{observe-pred} have a fixed HOL
type with semantic labels. Their sets and the simultaneous
induction tests are HOL predicates.
No step takes the code of all parameter tuples, of all answer
functions or of all levels. Thus the restoration and extension
proofs apply to exactly the new tables, including the computation
laws for each public position. Proposition~\ref{model-extend}
preserves the earlier laws. This completes the prefix induction.

At its last step use the extraction lemma on any judgment and
apply relative soundness in that same state, as in
Proposition~\ref{reduction}. The fold was fixed before choosing
the judgment. Generalize over its caller parameters. The recorded
prefix agreements give the first display by transitivity.
\end{proof}

This is the first conjunct of \texttt{LH\_UNIFORM\_SOUND}.
For the second fix the transactions, arity and claim
\(\Gamma\vdash s\equiv t:A\). Write \(C(\rho,N,L)\) for
\texttt{lh\_claim\_at}, which checks the transaction list, admission
and derivability. Write \(\mathrm{FS}\) for finite support
(zero off some finite initial segment), applied to a list to
require this of all its validation assignments. Then
\[
\begin{aligned}
 &\bigl(\forall\sigma\in\mathrm{FS}.\ \exists B.\ \forall N\ge B.\
                         \exists L.\ C(\sigma,N,L)\bigr)\\
 &\quad\Longrightarrow\quad
 \forall\rho.\ \exists L,B.\ \mathrm{FS}(L)\land
              (\forall N\ge B.\ C(\rho,N,L)).
\end{aligned}
\]
For each resulting \(L\) and every \(a\) passing its tests the
interpretation and the semantic conclusion at \(\rho\) follow
from the first conjunct. Indeed truncate the caller to its arity,
choose one witnessing ceiling and record list, replace the validation
assignments by finite ones and use persistence in the ceiling.
Appendix~\ref{sec:checked} gives details, including joint claims.
The third conjunct supplies the usual postulate values and an
interpretation for any admitted list if all postulates are usual
or the remaining tests are met by the supplied base table.

At fixed sizes and raw values identical projections
\(\mathsf{map}(\texttt{lh\_wr\_record},L)\) give identical tables
by definition. Finite-support replacement preserves table and tests
by \texttt{LH\_CLAIM\_FINITE}. The theorem permits a different
\(L\) at each \(\rho\). Agreement on common keys of arbitrarily
different records remains unproved. Independently chosen values
of an axiom need not agree.

\subsection{Relative consistency}\label{relative-consistency}

Fix a history admitted with the designation convention of
Section~\ref{designation}. Its ordinary postulates must have values
at all required instances. In particular one may take a history
without ordinary postulates. The usual three axioms can be treated
by the witnesses of this section. To avoid dependence on any library spelling
of falsity, put
\[
      \bot_{\rm syn}=\Pi P:\Prop.\,P .
\]
This is a closed source proposition. The binder ranges over
propositions since \(\Prop=\Sort\,0\), itself in \(\Sort\,1\).
The result level of the product is \(\imx(1,0)=0\).

\begin{theorem}[Exclusion of a proof of falsity]\label{no-proof}
Under the size hypothesis and the preceding conditions there is
no derivation
\[
       \Delta\mid []\vdash_{\rho,N} t\equiv t:\bot_{\rm syn}
\]
for any term \(t\), assignment \(\rho\) or finite ceiling \(N\)
in the interpreted history. More generally, no closed term can
have a type with empty decoded carrier at that instance.
\end{theorem}
\begin{proof}
The empty context fits every initial assignment. By the
interpretation theorem a proof would therefore supply an element
of the carrier of its type. This proves the general assertion,
\texttt{LH\_EMPTY\_FIBRE\_EXCLUSION}. For the displayed proposition
the domain is \(U_0\), with elements \(\bot,\top\).
Evaluation of the bound variable at \(P\) gives \(P\) itself.
Both fibers are propositions, so the product collapses. Its truth
condition is that every \(P\) in this two-element set equal \(\top\).
It fails at \(\bot\). Consequently
\[
  \sem{\bot_{\rm syn}}=\Pi^{\rm sem}(U_0,P\mapsto P)
           =\bot,\qquad \El(\bot)=\varnothing .
\]
This is the calculation in \texttt{LH\_IMPREDICATIVE\_FALSE}.
Use \texttt{LH\_FULL\_HISTORY} to obtain the interpretation.
Combining these statements gives \texttt{LH\_HISTORY\_CONSISTENCY}.
For an admitted empty inductive proposition the introduction
operator has no rules, hence its least fixed point is empty.
The general assertion excludes a proof of this version of
\(\mathsf{False}\) as well.
\end{proof}

\paragraph{Why the consistency implication is relative.}
Suppose HOL Light with the stated size axiom is consistent. A
concrete contradictory derivation would give finite evidence for
its ground judgment. Suppose the admission facts, including any
universal proof-field or arithmetic certificates used, and the
required postulate witnesses are provable in that target theory.
Instantiating the
theorem with this evidence and the supplied size structure would
produce a target proof of falsity. Hence no such derivation exists.
For a polymorphic derivation it suffices to choose a single
assignment and a sufficiently large ceiling with its witnessing
history. The formal theorem is the exclusion under the displayed
mathematical hypotheses. The inference about consistency of
proof systems is metamathematical. In particular an externally
asserted universal designation certificate cannot silently be
turned into a theorem of HOL. No claim about all files accepted
by an executable follows without a proof connecting that input
to these judgments.

\clearpage
\section{From a source proof to a HOL theorem}\label{s:compile}

Return to the promised theorem
\[
                 P_0=\bigl(\forall n:\Nat.\ \mathsf{add}\,0\,n=n\bigr).
\]
We give the calculation first. Then we explain why the
procedure works for any supplied derivation, and which part can
be reused when a new statement about numbers arrives.

\subsection{Example. Compiling a proof of zero plus a number}\label{walk}

The checked example uses ceiling \(4\) and no caller universe
parameters. There are five transactions. Declare the natural
family with its constructors and recursor, then designate the
three natural roles. Declare identity with reflexivity and its
small eliminator, then designate identity and reflexivity. Finally
install the transparent addition of Section~\ref{designation}.
The natural recursor is checked at motive levels zero and one.
The former proves a proposition by induction, the latter defines
a function returning naturals. Identity is instantiated at level
one. No step needs a postulate.

\subsubsection{The Lean proof}

Use the natural number recursor with motive
\(C(n)=(\mathsf{add}\,0\,n=_{\Nat}n)\).
The base is reflexivity at zero, since
\(\mathsf{add}\,0\,0\equiv0\).
For the step take \(k:\Nat\) and \(h:C(k)\).
Applying successor to the identity \(h\) gives
\[
       s(\mathsf{add}\,0\,k)=_{\Nat}s(k).
\]
Here application to an identity means identity elimination,
with reflexivity as the method. The defining equation
\(\mathsf{add}\,0\,(s\,k)\equiv s(\mathsf{add}\,0\,k)\)
converts the displayed type to \(C(s\,k)\). These two methods
give \(p_0=R_0\,C\,\mathsf{refl}\,(\lambda k\,h.\,
\mathsf{congrArg}\,s\,h)\) of type \(P_0\), suppressing the
implicit arguments. No law for addition with zero on the left
was supplied.

\subsubsection{The theorem about the interpreted statement}

Define the HOL formula \(\operatorname{Holds}(A)\) to mean
\(\star\in\El(A)\). Apply soundness to the formation of \(P_0\)
and to the typing of \(p_0\) in the empty context. The result is
\[
 \vdash_{\mathrm H}\ \sem{P_0}_M\in\cl_0,\qquad
 \vdash_{\mathrm H}\ \sem{p_0}_M\in\El(\sem{P_0}_M).
\]
The only inhabited proposition code is \(\top\), with inhabitant
\(\star\). We have obtained our first theorem
\[
        \boxed{\vdash_{\mathrm H}\ \operatorname{Holds}(\sem{P_0}_M).}
\]
Knowing the value of \(p_0\) alone could never have told us that
the theorem concerned addition. We kept \(P_0\) throughout.

\subsubsection{The theorem in ordinary HOL arithmetic}

Let \(e:\NN\to V\) be the bijection onto the interpreted naturals
\(E\) of Section~\ref{s:extensions}, and let \(a(x,y)\) denote the
two applications of interpreted addition. We proved
\(a(e(m),e(n))=e(m+n)\) there. Unfold the product, then identity,
and change variables along \(e\).
\begin{align*}
 \operatorname{Holds}(\sem{P_0}_M)
  &\longleftrightarrow \forall x\in E.\ a(e(0),x)=x\\
  &\longleftrightarrow \forall n:\NN.\ a(e(0),e(n))=e(n)\\
  &\longleftrightarrow \forall n:\NN.\ e(0+n)=e(n)\\
  &\longleftrightarrow \forall n:\NN.\ 0+n=n .
\end{align*}
Surjectivity justifies the second line and injectivity the last.
These equivalences use only the meanings of the symbols. Applying
the forward implication to the first theorem gives the second,
\[
                 \boxed{\vdash_{\mathrm H}\ \forall n:\NN.\ 0+n=n .}
\]
This is a derivation of the native conclusion from the translated
proof. There was no need to run another induction proving that
conclusion in HOL.

\subsection{What holds for every proof}

Write \(\vdash_{\mathrm H}\) for derivability in HOL Light with \eqref{ax} and
no undischarged hypotheses. Its conclusions are HOL formulas, of
type \(\mathsf{bool}\). A proposition code \(C\), on the other hand,
is an object of type \(V\). Define the HOL predicate
\[
          \operatorname{Holds}(C)\ \Longleftrightarrow\
                    \star\in\El(C).
\]
The definition of the two codes gives the following laws.
\begin{align}
 \vdash_{\mathrm H}\ &\forall b:\mathsf{bool}.\quad
    \operatorname{Holds}(\prp(b))\ \longleftrightarrow\ b ,
    \label{truth-code}\\
 \vdash_{\mathrm H}\ &\forall C\in\cl_0.\quad
   (\exists v.\ v\in\El(C))\ \longleftrightarrow\
                     \operatorname{Holds}(C).
    \label{truth-inhabited}
\end{align}
Indeed the true code has sole inhabitant \(\star\), and the false
code has none. The variable \(b\) in \eqref{truth-code} can be
instantiated by a formula of arbitrary complexity. We need no
decision procedure for that formula.

\begin{theorem}[Compilation of a proof]\label{compile}
Fix an admitted history as in Proposition~\ref{reduction}. Take
the constructed \(M\). Use the witnesses of Section~\ref{axioms}
for the three usual axioms. For any additional axiom supply a
HOL term and a HOL proof of its required membership at that prefix. Given derivations of \(\Gamma\vdash P:\Prop\)
and \(\Gamma\vdash p:P\), the construction gives a HOL proof of
\begin{equation}\label{open-compiled}
 \vdash_{\mathrm H}\ \forall\gamma.\quad
   \gamma\models_M\Gamma\ \Longrightarrow\
             \operatorname{Holds}(\sem P_{M,\gamma}),
\end{equation}
where fitting means satisfaction of the telescope of
Section~\ref{s:relative}. For a closed declaration this gives
\begin{equation}\label{closed-compiled}
            \vdash_{\mathrm H}\ \operatorname{Holds}(\sem P_M).
\end{equation}
\end{theorem}

\begin{proof}
Translate both derivations by the extraction lemma. Use the
realization laws constructed in Section~\ref{s:assembly},
whose expression as HOL proofs is detailed below. Take a fitting assignment.
Apply Theorem~\ref{relative} first to the
formation of \(P\), then to the typing of \(p\). This gives
\[
       \sem P_{M,\gamma}\in\cl_0,\qquad
       \sem p_{M,\gamma}\in\El(\sem P_{M,\gamma}).
\]
The first assertion permits use of \eqref{truth-inhabited}, and the
second supplies its witness. Discharge the assumption on \(\gamma\)
and generalize. For \eqref{closed-compiled} use the empty assignment,
which satisfies the empty telescope.
\end{proof}

For a new theorem declaration this argument is made in the
\emph{preceding} signature, with the supplied proof as \(p\).
Only then may the name of the theorem be used in later proofs.
Prefix agreement preserves the conclusion. In particular one cannot
justify a theorem by looking up its own name at the desired type.

It is worth distinguishing three conclusions. We can certify that
the given Lean proof has the declared type. We can prove the
interpreted statement \eqref{closed-compiled}. Finally, we can ask
to express the same mathematics in independently chosen HOL
vocabulary. We already have a HOL theorem at the second step.
\subsection{Obtaining the realization laws in HOL}

One route is to specialize Theorem~\ref{u-sound} at the concrete
records and discharge the admission, axiom and derivation premises
in HOL. Here is a second route that follows the finite proof
directly, using the same set operations and interpretation.

There is a distinction between proving an existential formula
about a model and producing the formulas to use in a compiled proof.
For each \emph{fixed finite} history the preceding argument supplies
the latter. We describe the specialization, since otherwise one
might have to assume a proof of every realization law again at this
point.

Use the representation of Section~\ref{uniform}. For a particular
context length one may display the in-scope entries of the local
assignment as separate HOL variables.
The length and telescope predicates guarantee the required entries. The operations on valid sets in
Section~\ref{s:types} are HOL terms. Use a fixed default outside
their specified domains. The graph constructions give the two
binder operations. At each of the finitely many levels use
predicate intersection for Section~\ref{classes}. For the sequences
in Section~\ref{profiles} use recursion on the HOL naturals with a
function of the member and index tuple as result, retaining all
previous stages. The proof in Section~\ref{profileeq} is induction
on that same natural argument. For an expression with free names generate a
term of type \(V\) by the recursion of Section~\ref{s:relative}.
Use a HOL function of a fresh value for each binder body.

For a definition substitute the previously obtained terms in its
body. For a block use the predicate intersections of
Section~\ref{s:recursion}, with its concrete finite list of rule
forms and the legal-input predicates for function fields. The
witnessing-tree proof supplies the bound for packing a positive
fiber. Use choice on the unique-answer relation to define its
recursor, with arbitrary values outside legal arguments. No source
recursor or proposition is passed to HOL as an additional axiom.

There is a small but important point about totality. In a
term containing the choice of a value off its legal domain one
can use the same HOL choice term everywhere. The guards in
the proof show that an unspecified answer is never used to
establish membership. Similarly, a body over an empty domain
has no legal evaluation to verify.

For precision about the proof method, induction on a fixed syntax
tree, list of declarations or finite derivation means composition
of finitely many HOL inferences, one for each case encountered.
An assertion for every legal parameter or child input keeps that
input universally quantified. The inductions on generated sets are
instances of leastness in HOL. The finite records of
Lemma~\ref{observe-pred} use predicates on finite trees, with
iteration indexed by the HOL natural numbers. In
Lemma~\ref{good-app} there are only finitely many tested proper
prefixes and completion arguments in the catalogue. Index them
by numbers, use well-founded induction on their values, and
instantiate expression formation on the finite templates in
the proof. No induction over future source programs is needed.
Each use of a primitive numerical scheme has the universal
calculation in Section~\ref{s:extensions} available to instantiate.
Thus the induction of Theorem~\ref{main} supplies HOL proofs of
the particular realization laws used in Theorem~\ref{compile}, with precisely the
axiom memberships as external premises. This describes a mathematical
proof transformation. It does not certify a particular program
for carrying it out.

\subsection{What the turnstile requires}

For each fixed \((\rho,N)\) the argument prescribes how to construct
a proof. One may follow the supplied derivation, applying the HOL
lemmas for its successive rules, or specialize a soundness theorem
to a proved judgment about the source expressions. Either way the
coding laws and the realization laws must themselves be derived.
For the written calculus Proposition~\ref{reduction} supplies
the passage to the presentation. A proof that
some model exists gives no license to use an arbitrary interpretation
of its constants.

If a source axiom still requires a hypothesis \(H\), the same
inferences give \(H\vdash_{\mathrm H}\operatorname{Holds}(\sem P_M)\).
One may discharge \(H\) to get a theorem of an implication.
Obtaining \eqref{closed-compiled} itself requires proving \(H\) or
otherwise removing the dependence on it. The distinction applies
also to the choice of a witness for a data axiom.

The intended result of compilation is a value of type \texttt{thm}
certifying the specified sequent by HOL inference.
The notation \texttt{|-} records the absence of local hypotheses.
Axiom~\eqref{ax} remains in force. To obtain a
closed formula as well, all parameters must be fixed by closed terms
or bound, as \(\gamma\) is in \eqref{open-compiled}.

For example, one may keep the whole construction conditional until
the last inference. Let
\(\mathbb{I}^{*}=\varepsilon J.\,\mathsf{Sizes}(J)\) at the fixed
carrier type. Choice applied to \eqref{ax} gives
\(\vdash_{\mathrm H}\mathsf{Sizes}(\mathbb{I}^{*})\).
Specialize Theorem~\ref{u-sound} at this term and apply modus ponens.
Specialize again to the supplied source records. A proof of admission
and the prefix membership proofs discharge the second antecedent.
The soundness conjunct now applies to the two source derivations
in Theorem~\ref{compile}. Thus the use of the additional axiom can
be isolated to one step. The application checks the exact
conclusion, empty hypothesis list and absence of free term and
type variables. It also checks the complete axiom list against
the three stock sentences and \eqref{ax}. These are distinct
checks. In the example the final inference is equality modus
ponens on the interpreted truth and the transport equivalence.
The arithmetic conclusion is never used to establish that truth.

\subsection{Transport to native HOL vocabulary}

Suppose the intended HOL formula is \(Q\). A separate mathematical
question is whether the chosen interpretations of the types and
operations occurring in \(P\) justify the correspondence
\begin{equation}\label{native-link}
       \vdash_{\mathrm H}\ \operatorname{Holds}(\sem P_M)
                                      \longleftrightarrow Q .
\end{equation}
For instance it suffices to prove \(\sem P_M=\prp(Q)\) and apply
\eqref{truth-code}. In general the correspondence should be proved
from the statement and the meanings of its symbols, independently
of the proof of \(P\). We then have the ordinary HOL inference
\[
 \frac{\vdash_{\mathrm H}\ \operatorname{Holds}(\sem P_M)
       \qquad
       \vdash_{\mathrm H}\ \operatorname{Holds}(\sem P_M)
                                      \longleftrightarrow Q}
      {\vdash_{\mathrm H}\ Q}.
\]

How much work must be repeated for each theorem? Consider a
quantifier over the natural numbers. We can prove once that every
interpreted natural number represents a HOL natural number. What
varies from one statement to the next is the predicate under the
quantifier. The following lemma separates these two facts.

\begin{lemma}[Transport of a universal quantifier]\label{native-quantifier}
Let \(A\) be a semantic type and put \(E=\El(A)\).
Suppose the image under \(e:\alpha\to V\) of the elements of a HOL
type \(\alpha\) satisfying \(R\) is exactly \(E\).
Let \(B(x)\in\cl_0\) for \(x\in E\), and suppose
\(\operatorname{Holds}(B(e(y)))\longleftrightarrow F(y)\)
whenever \(R(y)\). Then
\[
       \operatorname{Holds}(\Pi(A,B))
          \quad\longleftrightarrow\quad
       \forall y:\alpha.\ R(y)\Longrightarrow F(y).
\]
\end{lemma}
\begin{proof}
By Section~\ref{s:functions} and \eqref{truth-code}, the left side
says that \(B(x)\) is true for each \(x\in E\). In particular take
\(x=e(y)\) for any \(y\) satisfying \(R\). Conversely every \(x\in E\)
has such a representative. The assumed equivalence gives both
implications.
\end{proof}

The condition \(R\) matters for dependent types. For example, if a
fiber consists of the naturals less than \(k\), the translated
quantifier is restricted by \(y<k\). At \(k=0\) it holds vacuously.
Dropping the restriction would require a conclusion at every natural
number, even though the fiber has no elements.

\begin{example}[Reusing the arithmetic calculation]\label{addition-transport}
In Section~\ref{walk} take \(R\) everywhere true and
\(F(n)=(0+n=n)\). The map \(e\) and the law for \(a\) will
serve unchanged for a second statement, for instance
\(\forall m,n.\,\mathsf{add}\,m\,n=\mathsf{add}\,n\,m\).
Applying Lemma~\ref{native-quantifier} twice, the interpreted
matrix is equivalent to
\(e(m+n)=e(n+m)\), hence to \(m+n=n+m\).
It takes a proof of the second Lean statement to obtain the
second HOL theorem. The change of vocabulary does not itself
prove commutativity.
\end{example}

The proof of \eqref{closed-compiled} can be used as soon as the
interpretation is available. A later development may supply
\eqref{native-link} and use the native statement without revisiting
the Lean derivation. This is why it is useful to retain the interpreted
theorem and the correspondence as separate theorems.

\subsection*{Conclusion}
\addcontentsline{toc}{subsection}{Conclusion}

The central assertion is about one history at a time. Given the
validation records and the required axiom values, its interpretation
is fixed before we ask about a particular use. This order is the
reason an old list operation continues to work on the children of
a newly declared tree. It is also the reason a proof and the formula
it proves refer to the same natural numbers. The proofs of restoration
and the final compilation step use this same requirement at different
scales.

Two further tasks arise in applying the theorem to an external library.
On the input side one would have to recover the checked declarations,
the exact universe instances and the evidence of the rules from the
chosen representation. On the output side one can prove a correspondence
once per piece of mathematical vocabulary and reuse it. For \(P_0\) the
correspondence identifies the natural numbers and the selected
operations. Without such a correspondence the interpreted truth
statement remains available in HOL Light.

\subsection{Two further transports}\label{two-transports}

In \path{scripts/check-transports.ml} both examples begin with empty
histories, use validation ceiling 3 and require no arbitrary
postulate values. They illustrate two ways to specify the bridge to
HOL. In the first, the observable result is a truth value. In the
second, an input is itself a function.

\subsubsection{Alternating along a nested spine}

Install the single-constructor family
\(\mathsf{Box}(A):\Sort\,1\) for \(A:\Sort\,1\), with constructor
\(\mathsf{pack}_A:A\to\mathsf{Box}(A)\). Next install
\(T=\mathsf{Tree}:\Sort\,1\) with constructors
\(a=\mathsf{leaf}:T\) and \(n=\mathsf{node}:\mathsf{Box}(T)\to T\).
Put \(E=\mathsf{Box}(T)\) and \(m=\mathsf{pack}_T\).
The expansion has a private copy of the box. An ordinary field
of the original constructor is a child at the specialization.
This change is visible in the arguments to the last method.

Choose both motives constantly \(\Prop\). The recursively computed
\emph{values} are propositions, so the elimination level is 1,
since \(\Prop:\Sort\,1\). Write \(Z=\Pi P:\Prop.\,P\).
Take methods \(Z,\ \lambda b\,p.\,p\to Z,\ \lambda t\,p.\,p\),
with parentheses around \(p\to Z\) understood. Denote the mutually
defined public operations by \(R:T\to\Prop\) and \(S:E\to\Prop\).
The three judgments checked in \texttt{dt\_rows} are
\[
\begin{aligned}
       &\vdash R(a)\equiv Z:\Prop,\\
 b:E\ &\vdash R(n(b))\equiv(S(b)\to Z):\Prop,\\
 t:T\ &\vdash S(m(t))\equiv R(t):\Prop.
\end{aligned}
\]
In the last equation the method returns the recursive answer for
\(t\). The script builds the typed application lists and uses the
generated computation rows in the admitted environment. The
equations are consequences of those rows.

Interpret all three judgments in the same table. Reuse \(T,E\)
for the decoded carriers and \(a,n,m\) for the interpreted point
and operations. Let \(F,G\) test truth of the two results. Since
\(Z\) is false, the product into \(Z\) tests negation.
The conclusion \texttt{DT\_ACTION} exhibits \(a\in T\) with
\(\neg F(a)\) and
\[
\begin{aligned}
 x\in T&\ \Longrightarrow\ m(x)\in E\ \land\ (G(m(x))\iff F(x)),\\
 y\in E&\ \Longrightarrow\ n(y)\in T\ \land\ (F(n(y))\iff\neg G(y)).
\end{aligned}
\]
Consequently \(n\circ m\) preserves \(T\) and flips \(F\).
Induct on \(j\), keeping membership as well as the bit. The
fixed-carrier conclusion \texttt{DT\_PARITY\_NATIVE} is
\[
 \exists a:V,\ d:V\to V,\ f:V\to\mathsf{bool}.\
       \forall j:\mathsf{num}.\ f(\operatorname{ITER}\,j\,d\,a)
                                      \iff\operatorname{ODD}(j).
\]
The witnesses come from the equations. The existential conclusion
alone would also admit much simpler witnesses.

\subsubsection{Sixteen quotient carriers}

Install the designated \(\mathsf{Quot}\) and \(\mathsf{Quot.mk}\)
schemes with level 1 issued. No lift or induction principle is
required. The open source term gives the typing
\[
 r:\Prop\to\Prop\to\Prop\ \vdash\
 \mathsf{Quot.mk}\ \Prop\ r\ Z:\mathsf{Quot}\ \Prop\ r .
\]
Here the domain is \(\Prop\) itself. Write \(p\) for the encoding
of Booleans as proposition codes and \(h\) for the truth test.
For a HOL binary relation \(r\) on Booleans, curry
\((x,y)\mapsto p(r(h(x),h(y)))\) over \(U_0\) twice using the
model's abstraction. Application at \(p(i),p(j)\) gives
\(p(r(i,j))\). Hence the resulting relation values are well typed
and the assignment is injective (\texttt{QT\_COORDS}).

Take \(q(r)\) to be the decoded quotient at that value. The
interpreted constructor term supplies an inhabitant for each \(r\).
Separation for the checked quotient instance gives disjointness
for unequal inputs. The result \texttt{QT\_RELATIONS\_NATIVE} is
\[
\begin{gathered}
 \exists q:(\mathsf{bool}\to\mathsf{bool}\to\mathsf{bool})\to
          (V\to\mathsf{bool}).\\
 (\forall r.\ q(r)\ne\varnothing)\ \land\
 (\forall r,s.\ r\ne s\ \Longrightarrow\ q(r)\cap q(s)=\varnothing).
\end{gathered}
\]
The four argument pairs allow sixteen relations. Even the empty
relation and equality give distinct carriers although they generate
the same equivalence relation. The proof uses arbitrary semantic
inputs of one open judgment. It does not need sixteen definitions
in the source. In each example the final transport is specific to
the statement. We do not obtain a general translator from files.

\clearpage
\appendix
\addtocontents{toc}{\protect\newpage}
\section{The finite history construction}\label{sec:history-details}

This appendix gives the intermediate arguments for Section~\ref{s:assembly}
at the granularity of the finite history implementation.
It separates two inductions which it is easy to confuse. The first
constructs ordinary values. The second, needed inside the first, makes
a comparison on a \emph{finished, strictly earlier} part of the history.
Sections A.8--A.10 explain how to combine these inductions and
which facts have to survive each step. Appendix~\ref{sec:checked}
returns to the inputs and outputs of the checked construction.

\subsection*{A.1\quad What to keep after a step}
\addcontentsline{toc}{subsection}{\numberline {A.1}What to keep after a step}

Write \(H\) for the records processed so far, \(e_H\) for their public
environment and \(w_H\) for the result of the specified fold.
A key is a name with its numerical level tuple. Retain the following
facts about this very run.
\begin{enumerate}
\item Every step passed its checks, including the actual postulate test.
The ordinary extension laws hold at each nonordinary step. We have
agreement on the vocabulary at every cut of the list.
\item At each issued family tuple retain the selected expansion, the
compact rows with their input and output maps and the theorem relating
the expanded and public interpretations. Quantify over all legal
parameter walks, including walks with no possible complete index.
For data keep the first-field observations and the cases and node laws.
For predicates keep the written presentation, the generated set of
the entire expansion and its induction. Retain the earlier comparison
table locally, with its own private names.
\item Retain the interpretation of constructors, projections and whole
peer groups on semantic arguments and the laws for the designated
schemes. Retain the support of the generated expressions at their own
keys. All assertions about a stored expression persist at tables
agreeing on its support. Assertions about a caller first evaluate its
arguments in the calling table.
\end{enumerate}
These are proof facts indexed by positions in \(H\). Retain the joint
conclusion at its introducing step and specialize it at later uses.
The update of the ordinary table uses only the predecessor environment,
its values and the current record, with the separate raw input for an
ordinary postulate. In particular there is no parameter for a future
mask, an occurrence or a proof of induction.

Here and below support for an observed expression includes the
projection tag at each projection and the entry of each literal. To
prove restriction, compare two evaluations at equal local inputs.
For a symbol consult its entry, for application use the two equal
pairs, and for each binder use the same extended assignment on both
sides. For a lambda compare each finite test input, even one containing
a mark. A let extends by the computed pair. This proves restriction
by syntax induction, including on assignments outside the typing
domain. The same proof allows a change in level assignment agreeing
on the scoped variables. A checked declaration supplies support by
inverting its typing derivation. For a generated row use its check
with the generated signatures temporarily granted. These keys are
among the actual grants of that group. Thus restriction applies even
to the tests used to \emph{define} a table.

\subsection*{A.2\quad Constructing the common observation table}
\addcontentsline{toc}{subsection}{\numberline {A.2}Constructing the common observation table}

Fix the prefix just before the block under consideration. Use the
ordinary values at its end. Let \(N\) be the union of the carriers
of the designated natural numbers and Booleans present there, omitting
an absent designation. The cases theorem and the actual schemes
identify their elements with the indicated nodes. Injectivity of
the node tuple recovers the public family label, constructor and
fields. Freshness separates the owners, even for two otherwise
identical declarations. These nodes have tag 7. A type code, a
legal function, a quotient class and \(\star\) are outside \(N\).
A designated successor has its predecessor in \(N\). Both designated
families have zero parameters, hence cannot themselves be introduced
as nested copies by a visit requiring family content in the fixed list.
For a registered singleton put its public constructor number in
the projection tag table. Use fixed defaults elsewhere.

Here is a single simultaneous construction. It also gives a way to
avoid transporting a fixed point through a change of mask. Let \(G\)
range over tables of record sets, and define \(D(G)\) by the following
disjoint instructions. Evaluate each expression with its own
\emph{numerical key} supplying its formal levels. Two keys of one
polymorphic name can require different assignments.
\begin{itemize}
\item For a transparent name use the records of its checked closed body
in \(G\). For every byte list with the requisite roles use the records
of the total expansion in A.7. Valid decoding is unique. Other literals,
opaque names and family headers can start empty.
\item Curry a constructor over the parameters followed by all written
fields. Ignore the parameter records. For the field vector of values
\(V\) and record sets \(T_i\) form
\[
 U=\{(i,t)\mid i<|V|,\ t\in T_i\},\qquad
 C_c(V,U)=\{\mathsf{con}(c,V,F)\mid F\subseteq U,\ F\text{ finite}\}.
\]
Here \(F\) is the indexed encoding of the field evidence in
Lemma~\ref{observe-pred}. This includes \(F=\varnothing\), even for
a nullary constructor.
\item Curry quotient formation of a representative and the two
eliminators as described below, and each peer by A.3. Use the empty
set for all unspecified entries. A transparent numerical operation
uses the body clause, including at partial applications.
\end{itemize}
Curry by tabulating \emph{all} raw inputs with admissible finite
records. Mask each ordinary output in expression evaluation, including
a constant before its first argument. At an application only the
function value before the argument must be unmasked to use the
table equation. The result is then masked at its own value.

Every instruction preserves directed unions of the table variable and
is monotone. For \(C_c\), take the union of the requirements for the
finitely many elements of \(F\). To read a row one needs one constructor
record and finitely many requirements of its continuation. A projected
record likewise uses just one witness. Direct rows below branch on
fixed metadata and ordinary values. Currying tests one fixed finite
input at a time. These observations and syntax induction prove the
claim also jointly in the local record slots. With pure tables and pure
slots all these operations preserve cleanliness as defined in
Lemma~\ref{read-clean}. Thus
\[
           G_*=\bigcup_{n<\omega} D^n(\varnothing)
           \quad\text{satisfies}\quad G_*=D(G_*)
\]
and is pure. This argument uses no well-foundedness of a computation.

For the older block restrict this very solution to the public
vocabulary \emph{before} that block. Its equations still hold there
by A.1 and ordinary prefix agreement. Use the old original header
values from their installation and give those headers empty records.
For the later block use the whole solution. Extend each side separately
with its temporary entries. Only the later selected headers and the
older comparison symbol receive marks. A private number may have been
reused publicly on the other side. Restriction before extension is
essential. No fixed point is recomputed after marking and no uniqueness
of simultaneous solutions is used.

\subsection*{A.3\quad The response at a legal ordinary call}
\addcontentsline{toc}{subsection}{\numberline {A.3}The response at a legal ordinary call}

Fix a component and a checked tuple of a peer group. Let \(p\) count
parameters, \(a\) components, \(b\) all constructor rows, and \(h\)
the indices of this component. In declaration order the arguments are
\[
       P,\quad L=(\text{motives},\text{methods}),\quad I,\quad z
       \qquad (|P|=p,\ |L|=a+b,\ |I|=h).
\]
Number slots from zero, last supplied first. Write \(X,T\) for the
value and evidence stacks. At saturation slot zero is the major,
slots \(1,\ldots,h\) are indices and the shared prefix starts at
\(h+1\). The method of global row \(j\), numbered from zero, is at
\(h+1+(b-1-j)\). Only rows of this component participate.

For a row with \(d\) fields write \(R_j(V,U)\) for evaluation of
the \emph{generated} row in \(G\) with the following local assignments.
Here \(|V|=d\) and \(U_i=\{t\mid(i,t)\in U\}\).
\[
\begin{array}{c|cc}
\text{row variable}&\text{value}&\text{records}\\ \hline
i<d&V_{d-1-i}&U_{d-1-i}\\
d+i,\ 0\le i<p+a+b& X_{h+1+i}&T_{h+1+i}
\end{array}
\]
The formula follows by pushing fields in order after dropping the major
and indices. In particular the method variable of the row has index
\(d+b-1-j\). For totality one may use the actual length of a vector
read from an arbitrary record and defaults outside the stack. Only
constructor witnesses of the indicated length are used in the equation.
The following cases define the response before its final mask.
\begin{enumerate}
\item With the fieldless K test use \(R_j([], \varnothing)\), irrespective
of the major. The test requires one component, a universally
propositional height and a single fieldless constructor.
\item For a positive, unindexed singleton registered for reconstruction
with \emph{all fields plain in the selected row}, use \(R_j\) on the
projections of the decorated major. Each value is the ordinary
projection and each record set is the corresponding selector masked at
that value. These formulas make sense even for a blocked major.
\item For a designated numerical component decode the major into its
constructor and fields and use \(R_j(V,\varnothing)\). Use a fixed
default when decoding fails. The successor row retains its recursive
call. No numeral expression is needed in the row.
\item Otherwise take the union of \(R_j(V,F)\) for every matching
constructor record in \(T_0\), using its public constructor number.
\end{enumerate}
In the last case an explicit constructor with evidence \(U\) yields
exactly \(R_j(V,U)\). Only its own row can match within this component.
Every finite subset is available and finite dependence gives equality
in both directions. For a structure constructor the projection values
recover the fields. Each field record can be selected by a singleton
subset, and admissibility makes the field mask redundant. Thus the
direct instruction agrees with the explicit row. For a rebuilt major
the fields of the reduct are precisely those projections. For K there
are no fields. In the numerical case every field is masked, so the
empty evidence is forced. The legal major mode therefore always gives
the same response as opening the generated row on the appropriate
decorated arguments.

The proper application prefixes are unmasked by their residual product
types. The final output need not be. At a raw step its first coordinate
equals the value of the opened row by ordinary soundness. Substitution
in the two local assignments above identifies \(R_j\) with the records
of that opened row, also for a decorated copy with the same first
coordinates. Hence those records are admissible at the output and the
last mask leaves them unchanged. Without the ordinary equation retain
the mask on the response. This distinction also covers nullary heads.

For a quotient constructor the three inputs end with the representative.
Build the one-field record. For induction the five inputs end with
method and major. For lift the six inputs end with function, proof of
respectfulness and major. Read field zero and apply the functional slot
\(1\) or \(2\), respectively. The same finite-subset argument applies.
Only the constructor result and the proper eliminator prefixes require
clearance here. The representative comes from the constructor record,
never by a choice from the equivalence class.

In each calculation the ordinary call is fixed first. Quantify
independently over admissible records at each argument position,
subject to building the major with its indicated fields in an explicit
redex. Specialization to the actual records proves the usual typed
observer equation. The converse inference fails. For instance
substituting \(p\) for \(z\) in \(c\,(z\,t)\,(p\,t)\) gives two copies
of \(p\,t\). A mark on the second position alone can survive this
substitution. A function on the raw argument expressions cannot give
two different answers there.

\subsection*{A.4\quad Pairing whole fields and recovering the endpoint}
\addcontentsline{toc}{subsection}{\numberline {A.4}Pairing whole fields and recovering the endpoint}

Here are details of the two different inductions in
Lemma~\ref{origin-pred}. Let \(m\) now denote the number of term
parameters of the older group. For an earlier component \(i\), keep
its public head with the recorded fixed arguments as \(W_i\), after
the caller's level substitution. For an original these arguments
are the \(m\) parameter variables. A matching later component has
prefix \(S(W_i)\). Injectivity of the head and spine identifies
the public owner, levels and ordered fixed list. Match the same
constructor \emph{ordinal within that owner}. Two successive
specializations of its fields equal the composite one, since
extension under a binder fixes zero and sends every successor to
the weakening of the old image. On the original owner use identity
on its scoped variables. The same argument with all fields lifted
gives the result list. This proves the comparison of the written
rows before either scan. It applies to an earlier auxiliary as well.

Let \(t\) be an earlier written field or subterm at depth \(n\) above
its parameters, and \(S_n t\) its level instance followed by the
\(n\)-fold lift of the argument substitution. Use the two actual scans
at this depth. All visits of these subterms occur in the respective
scans of the closed field telescopes. Indeed a binder appends the
visits of its children, and a flattened application records the head
visit followed by every argument's visits, including discarded ones.
On a function prefix the visits needed are a sublist whenever the
fixed boundary is already reached. Below the boundary there is no
head visit. Thus the inverse and value laws apply locally.

Fix a nonsupplied target \(B\). For this pair of fields use one
finite set of allowable cuts. Enumerate the following sites by
recursion on the earlier syntax, classifying a whole application
before entering its children.
\begin{enumerate}
\item If the later head visit selects \(B\), write
\(S_n t=B^{+n}\,\bar y\), where \(+n\) denotes weakening.
A boundary entirely in an image is supplied. Otherwise split the
old spine as \(p\,\bar x\), with \(S_n p=B^{+n}\) and
\(S_n\bar x=\bar y\). For a formal head count only the missing
fixed arguments. For a rigid head use the registered arity. The
boundary cannot involve a newly bound variable, since that variable
would survive in the fixed list. Hence \(p=u^{+n}\). The earlier
scan at this prefix likewise gives a weakened application \(v^{+n}\).
Add \(v\) to the set, put the fresh \(g\) here and recurse on
\(\bar x\) only.
\item At an unselected later head replacement leave the earlier
expression untouched. Both results have empty records. Indeed its
old head is a family, a private wrapper, or a formal whose image
already has that public family head. None can transmit an argument
record. The same conclusion holds at an earlier head replacement
when the later head is left rigid. The ordinary values agree by
undoing each scan on the whole subterm and using substitution.
\item In the remaining case recurse on the head's genuine children
and its ordered argument list. For a formal variable use the
unscanned argument's pair. To justify this, scan the image alone.
No visit there can select \(B\), by the supplied test with that
variable. Every replacement in it preserves both the ordinary
value and empty head records. Structural induction gives agreement
on the image, also beneath binders. If the image already contains
a partial spine, adjoining old arguments can introduce a new outer
visit only in the first two cases. A previously completed visit
would persist with the same boundary.
\end{enumerate}

For precision, the induction measure is the size of the earlier
term. Flatten once and handle a nonapplication head by its defining
clause, without calling the induction hypothesis on that same term.
Use the same intervening values and admissible records on the two
sides. The earlier parameter entries are the pairs of the actual
arguments in the later original scope. Entries for matching prior
fields have empty records. The induction quantifies over arbitrary
further pushes. This gives the lambda test, the empty product test
and the computed let test. The choice of cuts is syntactic and works
for all these pushes. A field's starting ordinary value is obtained
by the hit equations in its own comparison table, then agreement
on the \emph{written} expression. For the cut itself apply the same
argument to the prefix alone. It gives \(E_0(v)=E_1(B)\) in the two
parameter assignments. At the later header the parameter part is
clear by its legal walk, even without an index completion. Its
remaining table is exactly the table assigned to \(g\). These
facts prove equality of the initial observations.

There is a further invariant on each stored \(v\) which does not
refer to its placement. Its head is a parameter or an inert earlier
temporary header. In fact, if the written head is rigid, support puts
it either in the older group or before it. In the first case the
boundary has exactly \(m\) arguments. In the second, absence of
the older group from the written prefix would give a supplied
template. So some fixed argument contains an older original.
Registration before and after the older group gives the same arity
for this public head. The old visit therefore fires and inserts its
private header on precisely the \(m\) parameters. With a formal head
there is no older outer visit. In all cases \(v\) contains an older
temporary name, by undoing the scan if necessary. Here \(m>0\)
because the copied group was discovered by a visit. Thus these cuts
are applications.

Suppose now that \(v^{+d}\) occurs on the head spine of an exposed
older endpoint at depth \(d\), possibly different from \(n\).
It is rigid and has exactly \(m\) arguments by the invariant.
The endpoint starts with the unchanged parameter variables, so
these are exactly its arguments. Cancel weakening at \(d\), then
weaken at \(n\) and use the inverse of the \emph{original visit}.
This gives the written prefix of that component on its formal
parameters. Substituting gives \(B=S(W_i)\). The remaining index
count is that of its public owner, preserved by both specializations.
Merely undoing an arbitrary application of a private function would
not justify this step.

\subsection*{A.5\quad Following a single earlier derivation}
\addcontentsline{toc}{subsection}{\numberline {A.5}Following a single earlier derivation}

Write \(x\sim_n x'\) when some allowed weakened applications in
\(x\) have been replaced by \(g\), with a separate choice at every
position. Extend the old ordinary table at a fresh key by \(E_1(B)\).
It still realizes the old signatures by agreement. Put the residual
index marker there in the observation table. The local cut equation
and structural induction give \(E(x)=E(x')\) under every extension
of the parameter assignment. For cleanliness exclude both the old
temporary names and \(g\) from the purity requirement. The unpainted
paths themselves avoid \(g\) by freshness and support.

Prove the following implication by induction on the evidence for
a directed step in an assumption context. Write \(O\) for the old
observation in the extended table.
\[
 x\longrightarrow y,\quad x\sim_n x'
 \quad\Longrightarrow\quad
 \exists y'.\quad y\sim_n y',\qquad O(x')=O(y').
\]
At a change of classifier reuse the smaller derivation. At an
application split its spine. A cut enclosing the active position
would have a parameter or temporary head. Such a spine has no head
step, by induction on a proposed step, since the head has no local
definition, unfolding, projection or registered instruction and a
function frame would shorten the same neutral spine. A frame testing
a major or operand already has a registered operator. This excludes
a cut on that operator. It permits cuts \emph{inside} the major.

\begin{itemize}
\item For beta or let plug the corresponding argument. In the
substitution induction an allowed cut ignores the removed binder by
weakening. The beta domain and function clearance follow from the
raw typing premises. A transparent unfolding inserts the original
closed instance. Local definitions cannot occur in these contexts.
\item For projection take the corresponding field. For an explicit
row open the generated template on the painted shared arguments and
painted fields. For a reconstructed major use projections of its
painted version. For K use the empty field vector. The scope bound
on the template permits extending its substitution past the used
slots by variable \(n+i\) at position \(r+i\), for arity \(r\).
Thus the openings are related. A.3 gives their records. A quotient
step uses the corresponding function and representative, even if
the repeated carrier or relation arguments carry different records.
\item For a string use the unchanged closed expansion. Whenever
the raw result belongs to \(N\), take \(y'=y\) directly. Ordinary
equality and admissibility make both sets empty. This proves the
numeral and arithmetic cases, including the entire operand frame.
It does not assert that an intermediate argument is a numeral.
\item For a function, projection or major frame keep the surrounding
painted terms and insert the residual from the subderivation.
Both coordinates agree there, by the ordinary step and the induction
hypothesis. The defining compositional equations give the result.
\end{itemize}

Iterate along the raw path. At a product the outer node cannot be a
cut. Its domain record determines the next code, and the given legal
sample supplies an input. Push it with empty evidence. The body
records give exactly the next observation. Continue on the full
earlier exposure, even when its final classification is plain.
A free suffix admits no cut and is pure, contradicting the requested
end record. At a recursive endpoint an uncut head would be empty.
Apply A.4 to the head cut. Its indices contain no temporary names,
hence no cuts. The remaining marker consumes exactly their values,
with no extra products. This proves equality of the two lists of
domain codes and the final index values on this sample.

To return to the rule system, pack these same inputs in the earlier
dependent tuple, ending with the terminal tuple. At each push use
the earlier full-to-compact domain equation. At the endpoint use
its argument equations. Pair this tuple with the \emph{earlier field
position} to obtain a port of the original witness. No equality of
the compact tuples of the two blocks is needed. An empty input
domain produces no port to compare. This gives exactly the
alternative of Lemma~\ref{origin-pred} for every matching later row.

\subsection*{A.6\quad From the comparison to new peer laws}
\addcontentsline{toc}{subsection}{\numberline {A.6}From the comparison to new peer laws}

At the actual parameters let \((X,Y)\) be the joint least solution
of the expanded predicates. If \(L=\mu Z.\,G(X,Z)\) then \(L\le Y\)
and \(F(X,L)\le F(X,Y)=X\). Joint leastness gives \(Y\le L\).
This permits a single comparison at the installed originals. Retain
their actual meanings at every other parameter tuple.

At each legal copy recover the earlier owner from the recorded
declaration and grant. Its legal parameter walk comes from the
checked fixed application in the new original scope. Its index walk
is transported one binder at a time. Use the earlier public
introductions to get \(G(X,P)\le P\) for the public copy truths \(P\).
For the reverse inclusion use the argument of
Theorem~\ref{restore-pred} at this \(X\). In detail, at one earlier
witness recover a written field list using the earlier presentation.
A.4 and the ordinary replacement equations transport each successive
field domain and the result indices to every matching position.
Repack there by retaining the plain slots of the \emph{new} row.
This gives a rule applicable at \((X,P)\). At a premise on an original
use \(X\). At a copied premise use goodness of supplied arguments or
A.5 and the simultaneous induction hypothesis on that earlier port.
Hence the new rule fires at \((X,L)\). The outer induction uses
declaration rank for the names preceding the owner, the inner one
uses its entire generated system. A shared written prefix requires
this implication at every matching position. Empty index domains
and indices outside the component list contribute no assertions.
Now \(P=L=Y\). Store the resulting whole presentation, even for a
block with no copies.

For publication use the following order.
\begin{enumerate}
\item Curry each original constructor over its own telescope.
The parameter alignment supplies the common assignment. At a
completed field walk its result is the public node with the written
fields in order, or \(\star\) by predicate introduction. At an empty
residual domain form the empty section. Cases give back a complete
field walk at the required indices. For a singleton with no indices
the label is fixed by the parameters and the constructor. Install
the selector on \emph{all} subjects at its projection key, then use
the dependent projection proof of Section~\ref{s:extensions}.
Extended with these operations and their grants the public
environment now suffices to check the group types.
\item Take one selected group tuple and the selected base at its
restriction. Use the same compact rows throughout. At fixed legal
parameters the system for data is the direct node system. For a
predicate use its value system with constant node \(\star\). Its
fiber contains \(\star\) exactly at the generated truths, by rule
induction in both directions. In either case the fiber is now the
public carrier. In the motive of component \(i\) first walk its
specialized indices and then that carrier. For a legal shared prefix
let the answer set at \(((i,\bar t),z)\) be the decoding of the
\(i\)-th motive applied to \(\bar t,z\).
\item At an applicable shape and legal child filling, recover the
written fields. For each recursive field in order curry the supplied
child answers over its own input telescope. Induct on that telescope.
At zero inputs use the answer at the terminal port. At a further
input the domain is the same by field alignment, and at each value
the shorter result belongs to the required fiber. Product introduction
gives the step, including the empty case. The terminal target indices
and child value are precisely those supplied by the compact port.
Thus these sections inhabit the hypothesis binders of the generated
method. Applying the method to the fields and then these sections
lands in the prescribed answer set. Agreement on ports implies
agreement of the sections and hence of the result.
\item For two presentations of the same output, data injectivity
fixes the row and written fields within the component. For a
propositional motive both answers are proofs. In the remaining
predicate case the large elimination test gives either no row or
a singleton. Each field occurs as a whole result index or is a proof
in the actual fitting context. Induction along the written fields
therefore recovers the same values. Equal fields give the same
compact choice, sample domains and child values, by evaluating each
recursive field on each legal sample. Compatibility of supplied
answers on equal children now gives equal hypothesis sections.
This proves the compatibility required by Theorem~\ref{fold}.
\item Use its one answer for all peers at this prefix. Curry over
indices, major and shared binders. This defines the peer values at
their generated types before any computation law. Grant the whole
group at those types temporarily. In a generated recursive call,
after the field and sample binders, the shared variables recover
the same prefix. Induction on the input telescope identifies the
lambda with the section of this answer on the corresponding ports.
The method slot is the one in A.3. Hence the generated row evaluates
to the method action, which equals the answer by its defining law.
Use the stored signature alignment and type equality in the public
predecessor to transfer membership. Submitted rows are compared
in the temporary environment. The public equations use the generated
templates, so no equality of records for arbitrary convertible
terms is needed.
\end{enumerate}
For a supplied call first recover a legal walk from its stored type
by the plugging equation. In the constructor clause of the group law
one may have only equality of the \emph{values} of fixed arguments
and result indices. Use the supplied constructor walk, the field
comparison in both directions and that equality to recover a shape
for this particular row. This argument does not require a new
derivation for a synthetically rearranged call. It also works under
any table agreeing on the installed vocabulary, by A.1.

\subsection*{A.7\quad Transactions that can intervene}
\addcontentsline{toc}{subsection}{\numberline {A.7}Transactions that can intervene}

A designation keeps the declared constants. For natural numbers
the cases and joint induction give closure, disjoint zero, injective
successor and induction for the actual operations. The two Boolean
constructors are distinct and exhaustive. The identity scheme gives
exactly equality by the result index of reflexivity. For a designated
natural recursor at level one take the constant motive at an arbitrary
level-one code, a base element and the curried step on that code.
The two generated equations in A.6 give the recursion laws at zero
and at every encoded successor. Here one needs the semantic peer
law on arbitrary legal inputs, since the step need not be denoted
by any source term. The arithmetic lemma can now be applied in the
predecessor to each allowed transparent body. A bodyless numerical
primitive uses the transported operation directly.

For clarity here is one concrete choice for the two text types.
It preserves distinct scalar sequences. For each use its own fresh
declaration number as family number at level one with no parameters.
Use a constant small profile (the constant natural zero on the coded
naturals), an empty description and constructor number zero.
For characters take the nodes with one field the code of a Unicode
scalar. For strings take nodes with the ordered list of such fields.
The natural codes form a small set, finite sequences over it are small,
and node formation preserves the stage. Packing these two images
therefore gives the required data codes. Their owner labels separate
them from all registered inductives. Define conversion from a natural
by decoding and using scalar zero outside the scalar range. For
conversion from a list, fold the public level-zero instance of the
list constructors at the character code over a scalar sequence.
This encoding is injective by induction, using the nil and cons
labels and injectivity on the ordered fields. Send a list in the
image to the corresponding string node and use the empty string
elsewhere. These total functions give legal sections of the required
types. When the text roles become available, assign \emph{every}
byte entry the value of the specified expansion on the chosen scalar
list for those bytes. Use the same total choice in A.2. On a valid
literal uniqueness of decoding identifies this list with the witness.
No equation on invalid bytes is added to the source.

For quotients at an issued key, the first two binders yield a code
and a relation at the indicated level. Evaluate the remaining stored
domains in order. For the constructor this gives an element of the
code. For induction it gives a predicate on the quotient, a section
over representatives and a quotient element. For lift it gives the
target code, a function, the proof of respectfulness and a quotient
element. The identity cases identify the proof's endpoints.
The quotient construction of Section~\ref{s:extensions} therefore
supplies the values and residual domains. In particular an introduction
of an eliminator can activate a new use of a previously installed
constructor. Repeat this domain argument on the supplied spines in
the extended environment.

The ordinary step requires only its earlier value, support and
postulate checks. At every transaction add newly enabled literal
entries as well as the issued names, leave all old vocabulary fixed,
and check old operations on new arguments by their semantic laws.
The support proof permits fresh observer equations at the next
comparison. The current block's observers have played no role in
its restoration. This closes the order of construction without
requiring an observer, a cut or a proof of restoration in a source
record.

\clearpage
\subsection*{A.8\quad An installation theorem before the copy argument}
\addcontentsline{toc}{subsection}{\numberline {A.8}An installation theorem before the copy argument}

The following is an order for proving the implications of A.1--A.7.
Fix the update function first. Write \(E_p,W_p\) for the environment
and value table after the list \(p\), and \(a\) for the next record.
Use \(I(p)\) for the facts in A.1 at every split of \(p\), including
the checks and agreement of the actual run. At a block distinguish
two conclusions.
\begin{itemize}
\item \(R(p,a)\) gives the restored headers at each issued base
tuple and each legal parameter walk. It includes equality of the
full public and descriptor codes at legal coordinates, local
introductions and cases, and the written presentation of the
generated predicate system with all its auxiliary components.
\item \(U(p,a)\) gives the ordinary constructor, projection and group
laws and the support facts at this installation. Keep the equations
on arbitrary semantic arguments, including inputs for which no
source expression has been given.
\end{itemize}
Suppress the size, validation and actual postulate premises. Prove
the following implications in the displayed order, with the same
tables and selections throughout.
\[
\begin{aligned}
 I(p)\land R(p,a)&\Longrightarrow U(p,a),\\
 I(p)&\Longrightarrow R(p,a),\\
 I(p)\land R(p,a)\land U(p,a)&\Longrightarrow I(p{+}{+}[a]).
\end{aligned}
\]
In the first proof, the antecedent \(R\) is a local hypothesis.
It can already be supplied for data and for predicates with no
private keys. Test these applications before attempting the second
proof for copied predicates. A block with several issued tuples
requires the appropriate case at each tuple.

For the copied case one presentation is available on each side
\emph{before} concluding the equality of truth sets. The earlier
presentation is at its generated truth. The later one is at the
mixture of the installed original part \(X\) and the legal public
copy truths \(P\). Keep the earlier witness and written fields
together while applying A.4--A.5. Repack the latter row by its own
plain positions. Assuming the later presentation at generated truth
with the desired public codes would already assume the disputed
comparison.

The induction uses a fact about an earlier record \(b\) only at a
split \(p=x{+}{+}[b]{+}{+}y\). Its installation is at \(x\), so the
record index strictly decreases. The observation table, in contrast,
is solved at \(p\). When restricting its uses to \(x\), keep the mask,
constructor selection and policy at \(p\). For example, a Boolean
designation after \(b\) may now erase all records on both majors.
Their ordinary values still select different methods. Recomputing
the earlier ordinary dispatch with the later mask loses that distinction.

\clearpage
\subsection*{A.9\quad The exact constructor equation}
\addcontentsline{toc}{subsection}{\numberline {A.9}The exact constructor equation}

There is a simple way of defining the constructor operation without
making its value depend on a witness of generation. Write
\(\operatorname{payload}\) for the list read by the inverse of the
tag encoding. At a completed constructor walk let \(A\) be the
\emph{result type} evaluated in the original header table. Write
\(h\) for the numerical family level, \(j\) for the constructor
ordinal within its owner and \(V\) for the ordered field values.
Counting list positions from zero, set
\[
 D(A)=\operatorname{payload}
       \bigl(\operatorname{payload}(A)[1]\bigr).
\]
Write \(\widehat n\) for the code of a natural number. For positive
\(h\) the data code \(A\) has the first form below. At \(h=0\)
take \(A\) to be the proposition code of the result fiber instead.
The second formula applies at both heights.
\[
\begin{aligned}
 A&=\operatorname{tag}_3
       [\widehat h,\operatorname{tag}_9[r,t],d,s],\\
 \operatorname{make}(h,A,j,V)&=
 \begin{cases}
 \star & h=0,\\
 \operatorname{node}(\operatorname{tuple}
        (D(A){+}{+}[\widehat j]),V)& h>0 .
 \end{cases}
\end{aligned}
\]
The first line concerns positive data. The stage bounds on the outer
entries and validity of the family label \(r\) and profile \(t\)
justify the two inversions. Thus \(D(A)=[r,t]\), even when the
carrier is empty. The local introduction for the written fields
puts the displayed value in the result type. At level zero use
predicate introduction. Curry the operation over the constructor's
own binders. To justify this for an arbitrary fitting terminal
assignment read the consumed values in order, push them on the fixed
initial stack and use scope on those coordinates. At an empty
remaining domain use uniqueness of the typed empty section.

For an applicable compact shape and filling, let \(q\) be the output
coordinate. Its legality and that of every port already follow from
the shape. The descriptor at \(q\) contains precisely the pair used
in the direct node. Substituting the full code equality at \(q\)
therefore identifies the displayed value with the \emph{entire}
output for the same local ordinal and stored fields. For a copy,
use the earlier equation at the actual fixed parameters. Reading only
the family name, ordinal and fields would lose the profile. Use that
weaker view only for observation. Retain the facts that the
compiled code gives the specified fiber on legal indices and that
the public family applied there returns that code. Transport these
facts at legal uses.

There is a separate environment between the headers and the peers.
It contains the new block and constructor declarations with their
grants. Its realization requires the new singleton, projection and
constructor laws as well as the transported old operations. An
argument preserving the set of blocks cannot establish it. Once this
environment is realized, check the peer types and form the common
answer as in A.6. Adding just the generated peer signatures for row
checking now leaves the block and group equations unchanged.

\clearpage
\subsection*{A.10\quad Preservation at every split}
\addcontentsline{toc}{subsection}{\numberline {A.10}Preservation at every split}

Let \(J(x,e,w)\) be the installation invariant. By the preceding
one-step result this invariant is preserved. At an
arbitrary split, start with \(J(x,e,w)\), a live indexed predecessor
and the program and postulate tests on a suffix \(y\). Induction on
\(y\) gives
\[
 J\bigl(x{+}{+}y,\operatorname{run}(e,y),
                    \operatorname{build}(e,w,y)\bigr).
\]
The empty case is the premise. In the successor case preservation
gives the next invariant. The ordinary step or the extension laws
supply liveness and indexing at that very step. The remaining tests
are at the new predecessor by their recursive definitions. Apply
the induction hypothesis. Restricting the input tests by the append
equations gives the assertion at every prefix. Project ordinary
soundness afterwards. Retain this stronger result for the following
uses.

\paragraph{Postulates.}
Agreement of two raw assignments on the issued postulate keys of
a prefix gives identical tables and equivalent postulate tests
through that prefix. Induct on the records. Only a postulate reads
a raw value, and then only at its issued keys. This permits filling
the three recognized schemes in order using their actual earlier
cases and operations. Later choices at fresh keys preserve the tests
already established. All other postulates still require their tests
against the resulting interpretation.

\paragraph{Compilation.}
The natural number recursion argument needs the same selected answer
family at every semantic base and step, including steps without
source names. Keep this law before projecting the equations at
supplied source calls. Retain the proposition, its formation and the
proof judgment at the same table until obtaining interpreted truth.
Use the identity and addition equations of that table in the
transport of Section~\ref{s:compile}.

\paragraph{Passing back to the written inputs.}
The induction just completed acts on public items and lists of
issued keys. To apply it we must recover those lists from actual
validations, justify the singleton test at the selected assignment,
and account for the stored signatures and bodies. We now give these
arguments and state the resulting interface.

\clearpage
\section{From source evidence to HOL}\label{sec:checked}

The source is a mathematical specification. Its first formal
judgments in this development are the HOL predicates themselves.
Consequently there are two different questions. Given an inference
in the specification, what data do we record? Given those data, what
has been proved about them in HOL? This appendix gives the forward
comparison and identifies the checked implications. None uses the
converse inference from a successful semantic test to a typing.

\subsection{From a written derivation to a record}

\paragraph{Local judgments.}
Number the free universe parameters and global names consistently
and replace bound names by distances. Use the four conclusions
of Section~\ref{uniform}. Induct from the premises to the root.
Keep the actual terms, their scopes and the witnesses to the rule.
For a variable take the entry lifted over the intervening suffix.
For a binder append the declaration with the left domain to the
context. The new variable has distance zero. For an application
keep both product formations and substitute the left argument.
For a let retain the equation in the extended context. For a change
of type supply the typed comparison. Symmetry and transitivity
refer to earlier nodes. They do not manufacture a directed step.
These are the alternatives in \texttt{lh\_core} and
\texttt{lh\_unfold}, with context and scope checked by
\texttt{lh\_rule}. A list containing the immediate premises
witnesses one application of \texttt{lh\_infer}. This construction
also works with the temporary signatures indicated in the source.

For a field judgment keep the universe expression of the family and
the actual remaining telescope. At a skip, dropping the unused
variable gives the same tail as substitution. A dependent advance
uses the previously typed projection. Keep the proof restriction
at each required field. For congruence compare the induced field
types. Reconstruction uses all the legal projections and the
checked rebuilt term. These alternatives are
\texttt{lh\_traverse}, \texttt{lh\_legal}, \texttt{lh\_project}
and \texttt{lh\_rebuild}. On a constructor check both
endpoints at the common type and use the specified field number
for the constructor equation.

\paragraph{The dependent projection at ground level zero.}
In Section~\ref{projectionlimit} the first prefix consumes \(X\)
and leaves the constructor field \(y:X\). The other consumes
\(X,x\) and shows that the family is fully applied. In the context
\(X:\Sort\,u,x:X\), take the field classifier to be \(u\) itself.
The proof of \texttt{LH\_LEGAL\_ZERO} interprets the corresponding
typing and evaluates \(u\) at the current assignment.
\texttt{LH\_LEGAL\_RESIDUAL} then supplies the class membership
used by the traversal induction. The assignment transport proof
\texttt{LH\_BELOW\_LEGAL} uses scope of this same typed witness.
There is no transfer to an assignment changing a parameter in scope.

The separate regression in \texttt{scripts/check-source-audit.ml}
builds the starting field judgment, projection typing and dependent
advance by the introduction rules over the signatures, block and
grants they read. It checks the final index literally. The same
script checks a complete history for the beta variant of addition
in Section~\ref{designation}, including the original application
in its stored unfolding.

For a head computation keep its typed equality and its principal
step or smaller directed step in a permitted frame. The
\texttt{lh\_iota} witness names both the peer position and the
constructor row. Check the two spines separately. The ordinary
case has the constructor major. The fieldless proof case uses a
canonical proof with the required indices. The structure case
uses a positive data level, reconstruction and a row without
recursive calls. The proof and structure contractions therefore
require different evidence. The quotient cases keep the actual
constructor, the relation, and, for a lift, the respectfulness
argument. Literal expansion and numerical patterns have their
specified direction. An arithmetic frame can look through a
successor chain in an operand. No frame allows an arbitrary
function argument. This gives \texttt{lh\_directed} and hence
\texttt{lh\_wh}. Induction over a chain gives its equality.

\paragraph{Declarations and their instances.}
A transaction \(t\) contains its ordinary declaration, inductive
block with supporting data, role designation, or primitive scheme.
A validation node is \((t,s,S)\), where \(s\) is one validation
assignment and \(S\) lists further ones. Include the admission
of each declaration and the checks used by the claim, including
those for intermediate types. At an ordinary declaration use its
type and body in the predecessor and retain its visibility. At a
primitive use the designated scheme of Section~8. A designation of
an existing inductive block records its roles without redeclaring it.

At a block retain the original and expanded checks. Scan before
reduction, recording the ordered hits including those inside a
fixed argument that replacement will erase. For the first use of a
key, its occurrence lies among the originals or the specialized
constructors of already discovered groups. This proves the prefix
condition in \texttt{lh\_discovery}. Scanning the full finite closure
gives exactly the ordered first occurrences. The fixed-argument
check applies to every sibling. Index formation takes place in the
predecessor (N2). The predicate \texttt{lh\_copy\_guards} records both
N3 and Q1. By \texttt{LH\_Q1\_FROM\_N3} their conjunction is equivalent
to N3 alone. This lets a proof about one instance use the numerical
equality directly without asking the source for another witness.
Keep the successive exposures under products and the two contexts
of U4. For a field ultimately classified as ordinary the compact
comparison is for the whole field domain. An intermediate binder
need not meet a size test for a recursive input in this case.
For an actual child retain all its input comparisons and its
endpoint, with the weakening updated at every binder.

\paragraph{A stored signature and a stored row play different roles.}
Compare the two signatures from left to right. Both domains form in
their own prefixes and their comparison is under the preceding
generated binders. Induction gives alignment. Keep the comparison
of the whole types and the literal stored signature, since a later
application can stop at any prefix. For a row give the peers their
generated signatures without equations. The source compares the
generated and submitted bodies at the prescribed result type.
The comparison yields the typing of the generated body by symmetry
and transitivity. The successive formations of the recursive
argument binders give self-alignment, including the empty list.
Those domains came from the classification before the peers were
available. Inserting binders cannot introduce a peer name.

Thus we can use the generated body for computation. The published
items are unchanged, and we keep the typed comparison of the
submitted body in the temporary environment. This is the content
of \texttt{LH\_SOURCE\_STORED} and the use of
\texttt{LH\_RETAIN\_ORIGINAL\_ROW}. The source independently requires
the prescribed selections and arguments of the submitted row.
The implication can forget details of its spelling after extracting
the comparison. Reversing the implication would be unjustified.

\paragraph{Which assignments are combined?}
Let \(I(t)\) be the public items. For each validation assignment
\(u\) and each published signature \(c\) of arity \(n\), issue
\[
             (c,[u(0),\ldots,u(n-1)]) .
\]
The list is empty inside the pair when \(n=0\). A declaration
issuing no signatures contributes no such pair. Each check of a
block includes its whole groups, with the peer's motive
coordinates in the same validation. A request for one peer is a
use of such a check. It does not publish a partial block. Different
declarations can have completely different lists of assignments.

For a given \(t\) each successful check with predecessor \(e\)
returns \(e\) followed by \(I(t)\). This follows by cases on the
transaction. Concatenate the key lists, keeping \(I(t)\) only
once. By induction on the declarations this gives the same
environment at each split, without adding a cross product of
unrelated checks. The initial assignment in one node has no
privilege at another. For example, a caller whose first coordinate
is one can use a declaration checked only at zero by supplying
the argument zero. A common first assignment would lose this
example. In HOL, \texttt{lh\_wr\_validations} asks only for a
successful output for each node's checks.
\texttt{LH\_WR\_EXTENSION}, \texttt{LH\_WR\_MERGE} and
\texttt{LH\_WR\_EXTRACT} give this construction. The resulting list
\(l\) is the list of \texttt{lh\_wr\_node} images. Its validity
predicate is \texttt{lh\_wr\_history}.
The equivalence proved by \texttt{LH\_WR\_EXTRACT} relates the two
HOL representations. The passage from written checks to these
inputs is the forward mathematical argument above. No converse
extracting a submitted file, its spelling or its complete record
of checks from a HOL witness is asserted.

\subsection{Two uses of conversion}

\paragraph{Proof fields in a singleton.}
The common parameters \(P\) come from the first header. Keep
the constructor's own prefix \(Q\) for its ordinary typing and
comparison with \(P\). For the expanded scan, start after the
common parameters as in Section~S3. The full context of U4 at
field \(i\) is \(P\) followed by the preceding fields. The
singleton test uses this expanded context. Expansion preserves the
first original header's parameter telescope and appends the copies.
It follows that the same \(P\) is used by the test on the expanded
list. This identification of contexts is important. An arbitrary
judgment made only after \(Q\) cannot simply be moved after \(P\).

For a whole result index keep its position. A field with \(j\)
later fields has distance \(j\) in the final vector. Equality
of the two vectors recovers that field directly. An occurrence
inside a function of the field would not suffice. For the other
alternative take the proposition typing at every assignment.
At the assignment actually being validated, take it with its
real dependencies in the admitted predecessor and temporary
expanded headers. Do this \emph{before} erasing any instance tests.

For another assignment the checked keys can be different. Keep the
same public syntax and supply the needed numerical keys for that
auxiliary derivation. After forgetting the numerical restriction,
induct on the derivation. The same signatures, transparent bodies,
blocks, roles and rows are present, and each lookup passes the
template test. This proves the auxiliary judgment. The permission
to use templates is private. It never becomes a published key.
A grant at zero alone, for example, would not justify a public use
at one. This distinction accounts for the two parts of
\texttt{lh\_wr\_status} and the actual-assignment clause in
\texttt{LH\_WR\_FAMILY}.

Keep the bound supplied at the actual assignment for each field.
Take a maximum over the finitely many checks, together with the
original ceiling. There is no maximum over all assignments.
Increasing the ceiling preserves derivations by induction on premise
lists. Scope, the substituted terms, universal comparisons and the
list of grants are fixed. Every numerical upper bound persists.
The same induction on argument lists, paths, scans and declarations
preserves all witnesses. The internal checks can now be used at
one larger ceiling. The table realizes judgments at \emph{every}
ceiling, so the original judgment can still be used at its original
bound. No lowering rule is needed.

\paragraph{An actual change of binder.}
A useful separate result concerns a transparent global type
\(C\) with checked instance and body \(A\). Suppose the declared
classifier is a sort within the bound, the instance, body and
classifier are scoped with no local variables, and \(G\) is a
valid context. Then for any identical suffix \(D\) the same HOL
source judgment is derivable in
\[
                   G,x:C,D \quad\text{and}\quad G,x:A,D
\]
in either direction, with the context argument changed as indicated.
This includes validity of the context itself, typed equality, head
steps and field traversal. For instance \(D\) can contain
\(h:P(x)\) when \(C\) abbreviates \(\Nat\).

To prove it, weaken the unfolding into each valid extension by
repeating the constant rule and unfolding there. The terms are
locally closed. Map the finite premise lists by induction. At the
changed variable use lookup at the new domain and convert back.
Every other variable and local defining equation uses its original
weakened expression. All the other rules retain their witnesses.
Repeat with the symmetric comparison for the converse. This is
\texttt{LH\_TRANSPARENT\_CONTEXT}. The general criterion needs
comparisons in all the relevant extensions. The history argument
uses no general syntactic context conversion assumption.

There is also a purely semantic fact. Given typed alignment of
\(P,Q\), evaluating successive domain comparisons takes a fitting
tuple for \(P\) to the same tuple and assignment for \(Q\).
Consequently field uniqueness can be proved using proof typings
there (\texttt{LH\_WR\_ALIGNED\_RECOVERY}). This does not yield a
new source derivation. For example two proposition constants may
both denote \(\top\) without being convertible. In contrast, the
conversion of a transparent alias above is justified syntactically.

\subsection{One interpretation for a finite claim}

Write \(E(l)\) for the public environment and \(W(k,a,l)\) for
the constructed table. Here \(k\) denotes the size sequence and
\(a\) the raw table for postulates. The test \(T(k,a,l)\) asks,
at every split before an ordinary postulate, for the value at each
issued key to belong to the interpreted type \emph{at that split}.
A bodyless designated primitive receives its constructed operation.
It does not make a demand on \(a\). The equivalence between these
original tests and the tests after translating records is
\texttt{LH\_WR\_POSTULATES}. It follows by matching each issued key
to its declaration and assignment, then using equality of the prefix
records. The test can depend on earlier postulate values.

\paragraph{Ground result.}
Assume \(\mathsf{Sizes}(k)\), validation at \(N\) and \(T(k,a,l)\).
Then \texttt{LH\_FULL\_HISTORY} proves
\[
 \mathsf{Interpretation}(k,E(l),W(k,a,l)).
\]
There is a bound \(B\geq N\) such that at every internal ceiling
at least \(B\), \emph{every} split has the installation invariant,
the interpretation of the prefix and agreement of the prefix
table with the final table on its vocabulary. To prove this,
canonicalize the rows, take the bound from the singleton argument,
and apply the induction of Appendix~A to the resulting records.
The equality of public prefixes transports its conclusions back.
The same table works at every such bound. The strengthened invariant
is used inside the proof. It is absent from its hypotheses.

Unpacking \texttt{lh\_interpretation} gives realization at every
caller arity, assignment and judgment ceiling, the separation laws
of Section~3, equality and membership at every fitting assignment,
and numerical equality for equal sorts there. For a checked positive
quotient at a fixed domain it gives the equivalence between equality
of codes and equality of typed relations, and disjointness for
unequal relations, also at agreeing extensions. Using
\texttt{LH\_WR\_EXTRACT} first gives the validation-node version
\texttt{LH\_VALIDATED\_HISTORY}.

\begin{theorem}[Joint finite claims]\label{finite-claims}
Fix a caller arity \(m\), a finite list \(G\) of source judgments
and a condition \(P\) on the written transactions. Equality to a
specified history is one possible \(P\). Let \(J(r,N,d)\) say that
the transactions of the validation nodes \(d\) satisfy \(P\),
all the nodes validate at \(N\), and every goal of \(G\) is
derivable in their common environment at \((m,r,N)\).
Let \(\mathrm{FS}\) consist of assignments eventually zero and
write \(d\in\mathrm{Fin}\) if every recorded assignment is in
\(\mathrm{FS}\). Then
\[
\begin{aligned}
 &\forall s\in\mathrm{FS}.\ \exists B.\ \forall N\ge B.\
                         \exists d.\ J(s,N,d)\\
 &\qquad\Longleftrightarrow\quad
   \forall r.\ \exists d\in\mathrm{Fin}.\ \exists B.\
                         \forall N\ge B.\ J(r,N,d).
\end{aligned}
\]
For these nodes, given sizes and the postulate tests, one public
table interprets all the judgments together.
\end{theorem}
\begin{proof}
Fix \(r\). Let \(s\) agree with \(r\) below \(m\) and be zero
afterwards. The two derivability predicates are equal, in every
environment at every ceiling. Induct on the premise lists in each
direction. A scoped level has the same value. At a declaration
the numerical key comes from the actual list of arguments.
For a substituted level, evaluate those arguments first.
Scope for an intermediate comparison comes from its premises.
A projection keeps the level of its traversal. Thus the very
same rule and support work at the other assignment.

Take the left side at \(s\) and use its witnesses at \(N=B\).
The change of caller just proved leaves their environment fixed.
Restrict each validation assignment separately to finite support.
Indeed, the transaction reads only finitely many coordinates, by
induction on its checks. Take a maximum with the arities of the
signatures issuing keys. For the universal proof-field test keep
the judgment at the chosen assignment by scope agreement and the
auxiliary tests at the other assignments by the template argument.
The declaration and grant vectors are unchanged. Induct on the
nodes to preserve the full sequence of records. It follows that
the environment, every raw table's interpretation, and the truth
of its postulate tests are unchanged. This is
\texttt{LH\_FINITE\_NODES}. Raising the ceiling with those same
witnesses proves the right side. Its restriction to finitely
supported callers gives the converse. This proves
\texttt{LH\_POLY\_VALIDATIONS}.

Apply the ground result to these nodes. At each fixed ceiling take
the field invariant supplied by realization at that very table.
The derivation induction of Section~4 then works for the whole
list with this invariant (\texttt{LH\_VALIDATED\_MEANINGS}).
Context validity promises no inhabitant. A field judgment gives
the invariant for its remaining telescope. An equation and a
directed step both give equality and membership on fitting
assignments. The table is chosen independently of the list of
uses once the nodes, sizes and raw values are fixed.
\end{proof}

For example take \(G\) to consist of \(P_0:\Prop\) and \(p_0:P_0\)
under the same context, or substitute any proposition and proof.
Formation places the statement in \(\cl_0\). Typing puts the proof
in its carrier, hence the carrier contains \(\star\).
\texttt{LH\_POLY\_COMPILE} retains all three conclusions. The
nodes and threshold come before the universal quantifier over
raw values. The test on the raw values remains inside that
quantifier. Two unrelated choices of a validating history for
the two judgments would not give this conclusion.

\subsection{How to locate the main results}

The following names identify entry points into the proofs.
A local theorem can have hypotheses that are established only
later in the argument. In particular, the two restoration theorems
are applied using evidence built in the induction on histories.
The checks of the actual conclusions are under
\texttt{proofs/checks/}. The separate application and its checks
are under \texttt{proofs/application/}.

\paragraph{Sections 1--3.}
\texttt{OC\_MODEL} is the starting cardinal construction.
\texttt{LH\_CODE\_INJ}, \texttt{LH\_MEM\_WF} and
\texttt{LH\_STAGE\_EXACT} give the common coding, membership
induction and its stages. Compare \texttt{LH\_SMALL\_PACK} and
\texttt{LH\_NO\_UNIVERSE\_SET} for the two bounds on a set.
\texttt{LH\_SECTIONS\_SMALL} supplies the graph bound.
\texttt{LH\_CLASS\_POS}, \texttt{LH\_SIZE} and
\texttt{LH\_PROOF\_POINT} describe the decoder.
\texttt{LH\_PI\_FORM}, \texttt{LH\_SECTION\_BIJ},
\texttt{LH\_BETA} and \texttt{LH\_ETA} handle the binders.
\texttt{LH\_CLOSED\_OVERLAP} exhibits the failure of disjointness.

\paragraph{Sections 4--6.}
Use \texttt{LH\_EVAL\_SUB}, \texttt{LH\_FITS\_SUB} and
\texttt{LH\_RELATIVE} for substitution and soundness.
\texttt{LH\_DEPENDENT\_RECURSION} combines existence, computation
and uniqueness. The tree and fiber estimates are
\texttt{LH\_TREE\_BOUND} and \texttt{LH\_COMPACT\_BOUND}.
\texttt{LH\_DIRECT\_REALIZE} and \texttt{LH\_PRED\_REALIZE}
supply the two forms of family. Compare
\texttt{LH\_SINGLETON\_RECOVER} for elimination into data and
\texttt{LH\_PROOF\_METHOD\_ROW} for proof-valued answers.

\paragraph{Section 7.}
\texttt{LH\_BEKIC\_EQ} splits the joint least solution.
\texttt{LH\_K52\_VALUE} and \texttt{LH\_WALK\_EVAL} give the
fixed prefix and replacement calculation.
\texttt{LH\_RESTORE\_DATA} and
\texttt{LH\_RESTORE\_CONSTRUCTOR} identify data and constructor
values. For predicates read \texttt{LH\_OBSERVATION\_STABILITY},
\texttt{LH\_ORIGIN} and \texttt{LH\_RESTORE\_PREDICATES} together.
In Appendix~A the construction of their inputs passes through
\texttt{LH\_WATCHED\_ORIGINS}, \texttt{LH\_MATCHED\_ORIGINS}
and \texttt{LH\_INSTALLED\_PREDICATES}.

\paragraph{Sections 8--9 and Appendix A.}
\texttt{LH\_HISTORY\_CONSTRUCTOR\_OUTPUT} retains the exact node.
\texttt{LH\_SEMANTIC\_PEERS} works on arbitrary legal arguments.
\texttt{LH\_HISTORY\_GROUP} establishes public group laws.
\texttt{LH\_COORDS\_BIJ}, \texttt{LH\_CATALOG\_COMPATIBLE},
\texttt{LH\_DECODE\_UNIQUE} and \texttt{LH\_PRIMITIVE\_EXTENSION}
give the local primitive calculations.
\texttt{LH\_CONCRETE\_PRESERVATION} proves the induction step,
including interleaved transactions. The three witnesses are
\texttt{LH\_PROPEXT\_FULL}, \texttt{LH\_QUOT\_SOUND\_FULL}
and \texttt{LH\_CHOICE\_FULL}. Their use in a history is proved
by \texttt{LH\_WR\_USUAL}.
\texttt{LH\_UNIFORM\_SOUND} groups ground, polymorphic
single-equation and usual-axiom results. The joint theorem above
uses the same construction. The closed size specialization of
the uniform theorem is \texttt{LH\_FIXED\_SOUND}.

\paragraph{Section 10.}
Compare \texttt{LH\_COMPILE\_HOLDS}, \texttt{LH\_COMPILE\_CLOSED}
and \texttt{LH\_COMPILE\_WRITTEN} for the three choices of input.
\texttt{LH\_ZERO\_ADD\_SOURCE} checks both judgments in the example,
and \texttt{LH\_ZA\_NO\_POST} discharges every raw test.
\texttt{LH\_ZERO\_ADD\_HOLDS} is the interpreted theorem.
\texttt{LH\_NATIVE\_TRANSPORT} converts it to
\texttt{LH\_ZERO\_ADD\_NATIVE}. The method of compiling to
interpreted truth applies to every recorded proof. A native
translation requires its own correspondence for the vocabulary
of the statement.

\clearpage
\section{Comparison with the Lean 4.36.0 kernel}\label{app:kernel}

The reference implementation is the C++ kernel shipped with Lean
4.36.0~\cite{kernel}. Three questions must be kept separate. What
will a particular kernel run accept? What does Part~I derive? Which
evidence makes the interpretation theorem applicable? The following
comparison uses the published implementation and the project's
small test files. It is especially useful to read a negative test
beside the positive example obtained by changing a single field.

\paragraph{Evidence for the comparisons.}
The original suite records inputs, commands and diagnostics
for 17 cases. Further files test weak-head computation and
fixed prefixes. Appendix~\ref{app:hol} gives the paths.
For example, \texttt{Ideal.lean} gives three recursors for a mutual
example with one index, two indices and no indices respectively.
Two instances of the same public list type can also have different
recursion positions, as in Section~6 and the test
\texttt{Discovery.lean}.
These tests concern the reference implementation. Applying the
HOL theorem still requires the evidence described in Appendix~B.

Of the 17 initial files, six passed and eleven were rejected at
the intended checks. The manifest records the inputs, output and
diagnostics. Lean implementation links in this appendix refer to the revision
in~\cite{kernel}.

\paragraph{Four comparisons with controls.}
The file \path{scripts/kernel-comparison.lean} checks the following
observations with Lean 4.36.0. They distinguish level comparison,
input syntax, directed reduction and reconstruction. None is a
test of the truth of the model theorem.

\begin{enumerate}
\item \textbf{Universe comparison.}
Put \(a=\imx(u,v)\) and \(b=\imx(a,v)\).
At \(v=0\) both are zero. Otherwise
\(\max(\max(u,v),v)=\max(u,v)\). Thus \(a\approx b\) in the
source calculus. On the two symbolic sorts the kernel call
\texttt{Kernel.isDefEq} returns false in both orders, and true on
the self-comparison. This is a difference in the comparison of
symbolic expressions, not an identification of distinct numerical
sorts by the model.

\item \textbf{Submission of a family.}
Define \(\mathsf{Fam}:=\Nat\to\mathsf{Type}\).
Submitting a family of declared type \(\mathsf{Fam}\) with a
constructor at zero by \texttt{addDecl} succeeds. The resulting
recursor has a natural index. The formal input here already
separates parameters, indices and final sort. To represent this
example one must expose the telescope. A theorem about these
records alone does not justify an importer performing that step.

\item \textbf{Theorem bodies.}
Let \(h:\mathsf{True}\land\mathsf{True}\) be a theorem proved
by pairing the two proofs. Let \(h'\) have the same type as
an axiom. Define \(\mathsf{pick}(z,P)\) by the recursor of the
conjunction, with constant motive \(\Prop\) and method returning
\(P\). The kernel reduces \(\mathsf{pick}(h,\mathsf{True})\)
to \(\mathsf{True}\). With \(h'\) the recursor remains.
The inductive predicate with constructor
\(\mathsf{pick}(h,Q)\to Q\) is accepted, while the axiom
version is rejected by the positivity check.
The \href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/declaration.h#L447-L449}{kernel has access to theorem bodies}.
Our \texttt{lh\_public\_body} seals a theorem after checking.
The directed exposure cannot unfold it. Proof irrelevance gives
a typed equality of proofs, but no such head instruction.
Consequently the same written positivity argument is unavailable.
Replacing the theorem by a transparent definition would change
the presentation.

\item \textbf{The recursion flag.}
Let \(\mathsf{erase}(X:\mathsf{Type}):=\Nat\) and declare
\(\mathsf{H.mk}:\mathsf{erase}(H)\to H\). The kernel sets
\texttt{isRec} to true although the generated method receives
no induction hypothesis. It does not identify the function
\(x\mapsto\mathsf{H.mk}(x.0)\) with the identity. With the
field written directly as \(\Nat\), the flag is false and the
comparison succeeds. Lean scans the expanded constructor domains
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L295-L318}{before head reduction}
and assigns the flag across the block. Here exposure of the
transparent application gives \(\Nat\), an ordinary field.
The per-member test can therefore allow reconstruction in both
presentations once the projections and constructor spine are typed.
\end{enumerate}

\paragraph{The primitive boundary.}
The pinned Prelude defines
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Prelude.lean#L2992-L3040}{\texttt{Char} and its conversion}
and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/Init/Prelude.lean#L3689-L3725}{\texttt{String} and its list conversion}
using structures and definitions. The four corresponding roles here
are bodyless. The expansion of a literal is represented, but those
library bodies, structure projections and their additional equations
do not come for free. Likewise the fourteen reference arithmetic
expressions have been verified as expressions in this calculus.
This is separate from establishing that the elaborated library
implementations, including their auxiliaries, realize these exact
roles. A comparison with a particular library must supply a
translation and prove any required compatibility.

\subsection{Judgment and conversion}
\hypertarget{src-judgment-and-conversion}{}\nopagebreak[4]

\begin{ruleditems}{Topic\quad /\quad Finding}
\item \textbf{\hyperlink{src-1-expressions-levels-and-judgments}{Levels and
typing}}\enspace Symbolic {\small\ttfamily Sort \ensuremath{\ell}} is legal. Ground
premises abbreviate its level by {\small\ttfamily i =
\ensuremath{\rho}(\allowbreak{}\ensuremath{\ell})}. The ceiling applies to all
derivations, including intermediate sorts. The kernel checks symbolic levels without
this bound.
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L62-L123}{Kernel
type formation}
\item \textbf{\hyperlink{src-2-typing}{Dependent products and lets}}\enspace Product
sorts use {\small\ttfamily imax}, application substitutes the argument into the
codomain, and a let supplies its value during body checking. The declarative rules
retain the domain and codomain formation judgments. This avoids assuming a global
inversion theorem.
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L125-L230}{Expression
checking}
\item \textbf{\hyperlink{src-4-definitional-equality}{Definitional equality}}\enspace
The rules give typed congruence, \ensuremath{\beta}, \ensuremath{\zeta},
\ensuremath{\delta}, function and structure \ensuremath{\eta}, \ensuremath{\iota} and
proof irrelevance. A transitive chain has to share the middle term, context and
classifier. Lean's operational comparison has no general transitivity guarantee. A
proof of a source equality gives no reflection rule.
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L837-L902}{Comparison}
\item \textbf{Level equality}\enspace All-assignment evaluation can identify more
levels than the
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/level.cpp#L478-L481}{kernel
normalization test}. Conversely a coincidental match at one assignment cannot identify
declaration templates or every occurrence of a dependency.
\item \textbf{\hyperlink{src-3-environments}{History}}\enspace The family and its
complete group of recursors are published together. Compare the
\href{https://lean-lang.org/doc/reference/latest/External-Kernels/#inductive-declaration}{exported
declaration boundary}. Translation of dependency selection from an export requires a
separate proof.
\end{ruleditems}

\newpage
\subsection{Inductive declarations}
\hypertarget{src-inductive-declarations}{}\nopagebreak[4]

Having different index telescopes for the original families affects
every use of the recursors, including calls on auxiliary components.
Sections~S3 and~S4 follow the telescope from each header to its public
equations. Expansion can involve several earlier mutual families.

\begin{ruleditems}{Check\quad /\quad Finding and consequence}
\item \textbf{Parameters and indices}\enspace
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L242-L293}{Headers}
share parameters and a result universe.
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L444-L485}{Constructor
checks} compare parameter types by conversion, check field sizes and require a
saturated result at the right member. Our calculus keeps the parameter cut, each
member's own indices and the original universe expressions.
\item \textbf{Nesting}\enspace The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1006-L1167}{nested
pass} uses the written fixed arguments in a common binder context, copies the whole
earlier mutual group and processes newly specialized constructors. It rejects a fixed
argument mentioning a constructor-local field. Varying an index of the container is a
different operation. There is no chosen depth bound.
\item \textbf{Strict positivity}\enspace After expansion,
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L369-L441}{check
all members together}. Reject a recursive occurrence in a function domain even under
two arrows, and reject an occurrence in an index. The reference tests also expose
negativity through a container. A finite set of names alone does not prove that
discovery terminates under specialization.
\item \textbf{Identity and restoration}\enspace The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1064-L1097}{structural
lookup} precedes typed comparison. In the two-motive example merging convertible List
instances changes the answer on identical inputs. Restore the
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L904-L963}{original
families and constructors} and keep the selected peer at each occurrence.
\item \textbf{Generation and computation}\enspace The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L620-L706}{shared
methods} take fields first and recursive answers in field order. Each
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L725-L809}{peer
and equation} uses its own indices. The constructor's fixed arguments can differ from
the recursor's common parameters. The combined example exercises all six equations of
three peers.
\item \textbf{Subsingleton elimination}\enspace The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L509-L566}{kernel
rule} inspects the unspecialized declaration. If it can be Prop-valued, large
elimination requires one family and either no constructors or a single constructor with
every field proof-valued or itself a whole index. {\small\ttfamily True} and
{\small\ttfamily P x} are valid proof types. Hidden distinguishes {\small\ttfamily n}
from {\small\ttfamily n+1}. The more restrictive
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L582-L605}{K-like
reduction test} is a separate operation.
\item \textbf{\hyperlink{src-guard-k52}{K.52}, \hyperlink{src-guard-u4}{U4} and
\hyperlink{src-guard-q1}{Q1}}\enspace These concern three different objects. K.52 types
a family prefix, U4 controls dependencies between fields, and Q1 compares family
universes. The following analysis distinguishes their origins.
\end{ruleditems}

\subsection{Which assumptions are available when a prefix is checked?}
\hypertarget{src-which-assumptions-are-available-when-a-prefix-is-checked}{}\nopagebreak[4]

In a field {\small\ttfamily J \ensuremath{\bar{q}} \ensuremath{\bar{j}}}, expansion
removes the earlier family's fixed arguments {\small\ttfamily \ensuremath{\bar{q}}}.
Checking the resulting constructor does not by itself type those arguments. The
\hyperlink{src-guard-k52}{K.52 rule} specifies both the local context and the global
environment of a separate judgment. These are independent questions.

\begin{itemize}\setlength{\itemsep}{.3em}

\item \textbf{Local context.} Lean
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1126-L1143}{opens
the first header},
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1064-L1097}{renames
and registers the prefix for each member} and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L875-L888}{associates
each private name with that prefix}. In
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1303-L1312}{{\small\ttfamily
environment::add\_inductive}} it calls {\small\ttfamily tc.\allowbreak{}check} at
{\small\ttfamily res.\allowbreak{}m\_params\_lctx}. This is
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L364-L367}{checking
mode}. At each
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L173-L187}{application}
the checker compares the argument type with the current domain and substitutes the
argument. Neither constructor fields nor the remaining indices are in scope.

\item \textbf{Global environment.} Lean performs that call after restoring public
declarations in {\small\ttfamily new\_env}. The calculus uses {\small\ttfamily
\ensuremath{E_{\rm sig}}}, with only the original headers added to the predecessor.
This allows us to interpret a prefix at arbitrary interpretations of those headers,
before justifying any new constructor or recursor. Con-leche provides the precedent for
that order. Its
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/BlockTail.lean#L44-L62}{block
pass} uses the
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/BlockInstall.lean#L175-L187}{environment
of the type formers}. The
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L786-L807}{K.52
call} checks the group
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L105-L143}{member
by member}, representing families by variables. Its
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L810-L838}{choice
of context} can also retain enclosing family variables for a nested specialization. Our
judgment uses the restored public expressions directly.

\end{itemize}

The common local context agrees with Lean's check. Derivability over {\small\ttfamily
\ensuremath{E_{\rm sig}}} is explicit in our rule. A derivation using only declarations
and laws already available there can be replayed there by induction on the derivation.
Free variables in the final expression alone cannot justify this argument. In
particular transitivity can use an intermediate term absent from both endpoints. We
have no general theorem that every successful check in Lean's restored environment
yields such a derivation.

In \texttt{Prefix.lean} the field is
\(\mathsf{Slot}\;\Nat\;a\;(T\,n)\;k\), with \(n\) a block
parameter and \(k\) a preceding field. Taking \(a=n\) succeeds.
Taking \(a=k\) puts a field in a fixed argument, whereas \(k\)
remains legal as the index. Taking \(a=\false\) satisfies the scope test but fails the type check at \(\Nat\).

\subsection{Distinctions that matter for guard coverage}
\hypertarget{src-distinctions-that-matter-for-guard-coverage}{}\nopagebreak[4]

\begin{itemize}\setlength{\itemsep}{.3em}

\item \textbf{Written occurrences and exposed endpoints.} Lean additionally
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L112-L152}{scans
all written occurrences}
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L1223-L1240}{before
expansion}. Even an occurrence erased by reduction must be applied to the block's own
universe parameters and term parameters. Con-leche has a corresponding
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L1005-L1024}{uniformity
scan}. The source calculus tests uniformity at constructor results and exposed
recursive endpoints. It omits the scan of all subexpressions. For example, in a
constructor of {\small\ttfamily T (\allowbreak{}A : Type)}, the domain {\small\ttfamily
(\allowbreak{}\ensuremath{\lambda} \_ : Type,\allowbreak{} Nat) (\allowbreak{}T Nat)}
can expose {\small\ttfamily Nat} here. Lean's scan sees {\small\ttfamily T Nat} before
that step. See the paired kernel inputs.

\item \textbf{Two index checks.} \hyperlink{src-guard-n2}{N2} concerns the formation of
a copy's index telescope over the predecessor and parameters.
\hyperlink{src-strict-positivity}{Endpoint validity} concerns the actual index terms in
an expanded constructor. A local field can occur in the latter. Neither check requires
an index to exist at every parameter tuple.

\item \textbf{Two universe checks.} Con-leche names
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L591-L633}{N3}
at the specialized header and
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/RecCheck.lean#L280-L288}{Q1}
at an outside recursor major. Both use a symbolic comparison. Here only N3 requires
universal agreement. Because every auxiliary comes from the checked expansion, its Q1
equation follows by evaluating N3 at {\small\ttfamily \ensuremath{\rho}}.

\item \textbf{U4 and size.} Con-leche's
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L716-L724}{U4}
looks for dependencies after a particular traversal. The calculus asks for typed
comparisons in the expanded environment and bounds each compact domain used for a label
or a recursive input. Those explicit witnesses are our formulation. Neither success nor
failure of Lean's local variable test decides whether they exist.

\end{itemize}

\subsection{Weak-head computation and positivity}
\hypertarget{src-weak-head-computation-and-positivity}{}\nopagebreak[4]

The \hyperlink{src-weak-head-computation}{weak-head judgment} records a finite
computation that exposes a field for the positivity test. Every step justifies a typed
equality. Transitivity and proof irrelevance can establish further equalities without
exposing a recursive occurrence.

The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.h#L75-L119}{recursor
reduction code} accounts for both the K-like case and the use of a structure's
projections. The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L582-L605}{test
for a K-like recursor} requires the constructor to have no fields. An indexed
proposition can therefore admit elimination into data while a recursor on an opaque
proof still fails to expose a field. The declarative rules permit a choice among
directed computations. They specify no kernel search order or general transitivity
procedure.

The additional tests of head exposure compare a fieldless proposition, an opaque record
and an indexed proposition with a field. They also exercise dependent input types and
one shared specialization of an earlier nested mutual group. Four files pass. In the
fifth the individual comparisons pass and the positivity check rejects the recursive
declaration.

\subsection{Other differences exposed by the review}
\hypertarget{src-other-differences-exposed-by-the-review}{}\nopagebreak[4]

\begin{itemize}\setlength{\itemsep}{.3em}

\item \textbf{Projection and structure \ensuremath{\eta} have different scopes.} The
kernel
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L247-L292}{projection
check} can accept an indexed family with a single constructor.
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L28-L33}{Structure
\ensuremath{\eta}} uses an unindexed, nonrecursive family. Lean determines
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L295-L318}{recursiveness}
from the binder domains of the expanded constructors before head reduction, and gives
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.cpp#L348-L363}{every
member the same flag}. The absence of an induction hypothesis in one method does not
establish eligibility for structure \ensuremath{\eta}. The positive and negative tests
use actual kernel projection expressions.

\item \textbf{Quotients.} The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/quot.cpp#L47-L104}{declarations}
and
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/quot.h#L39-L70}{computation}
include both {\small\ttfamily lift} and {\small\ttfamily ind}. The second constructor
equation also follows by proof irrelevance once both proofs are typed at the same
proposition. Neither equation assumes judgmental equality of related representatives.

\item \textbf{Natural numbers.} The
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L668-L699}{kernel}
computes {\small\ttfamily gcd}, {\small\ttfamily land}, {\small\ttfamily lor} and
{\small\ttfamily xor} among the fourteen operations. See Section~8 for the difference
between a primitive operation and a transparent definition with a computation rule.
Resource caps on arithmetic evaluation belong to the checker. Literal expansion is
specified via the designated constructors and functions, independently of runtime
representation.

\item \textbf{Scope of the review.} These checks cover declarative rules and selected
examples. They do not prove inclusion in either direction, complete exporter coverage,
normalization, type uniqueness, termination of general expansion or soundness by
themselves.

\end{itemize}

\subsection{Ground instances and universal equations}
\hypertarget{src-ground-instances-and-universal-equations}{}\nopagebreak[4]

The \hyperlink{src-polymorphic-claims-and-assignment-dependent-ceilings}{polymorphic
statement} quantifies over assignments first. A ceiling can then be chosen for the
entire derivation. There is no assumption of a common ceiling for unbounded
assignments.

An illustrative universal equation is {\small\ttfamily imax u v = imax
(\allowbreak{}imax u v) v}: both sides are zero when v=0 and {\small\ttfamily max u v}
otherwise. A coincidental equality at one assignment is weaker still. For instance
{\small\ttfamily u} and {\small\ttfamily v} may agree when both are zero even though
they name two independent parameters.

\subsection{Three experiments on Lean 4.36.0}\label{abc-tests}
The file \path{scripts/kernel-comparison-abc.lean} gives the
following controlled experiments. Run it with
\begin{verbatim}
lean +leanprover/lean4:v4.36.0 scripts/kernel-comparison-abc.lean
\end{verbatim}
The observations concern kernel acceptance and reduction. The
conclusions about the corresponding source rules follow by
examining their premises.

\paragraph{A. A transparent primitive with incompatible computation.}
The outer harness imports Lean to use its API. Within it start
a fresh \texttt{mkEmptyEnvironment 0} and use
\texttt{addDeclCore} with checking enabled. Install the ordinary
two-constructor natural numbers. Define the first projection
\(a=\lambda x\,y:\Nat.\,x\) under the name \texttt{Nat.add}.
Use natural recursion into propositions to set
\[
 D(0)=\Pi P:\Prop.\,P\to P,\qquad
 D(\mathsf{succ}\,n)=\Pi P:\Prop.\,P .
\]
The kernel accepts both declarations
\[
 f:\Pi y:\Nat.\,D(a\,0\,y),\quad f=\lambda y\,P\,p.\,p,
 \qquad c:\Pi P:\Prop.\,P,\quad c=f(1).
\]
With \(y\) open, unfolding gives zero. On the closed input the
numerical reducer recognizes the name and returns one. The test
also checks this weak-head result directly. Repeat from an empty
environment changing just the name to \texttt{Other.add}. The open
declaration still passes, the closed application reduces its index
to zero, and the kernel rejects \(c\). No appeal to transitivity
of a comparison algorithm is involved.

This gives an actual proof of the displayed contradiction in a
specially constructed environment. The primitive environment is
part of the trust boundary. The test does not challenge consistency
of the standard Prelude. In the calculus the ordinary definition
is allowed, but as designated addition its required agreement
already fails at \((0,1)\).

\paragraph{B. Reconstructing the major of a nested peer.}
Use the one-field structure \(\mathsf{Box}\) and the tree from
Section~\ref{two-transports}. For \(b:\mathsf{Box}(\mathsf{Tree})\)
and \(P:\mathsf{Type}\), let \(\mathsf{testB}(b,P)\) be
\(\mathsf{Tree.rec\_1}\) at \(b\), with motives constantly
\(\mathsf{Type}\), methods returning \(\Nat\) at leaf and node
and \(P\) at the box. The motive universe is 2. Submit a later
type \(L(b)\) with a base constructor and
\[
       \mathsf{recB}:\mathsf{testB}(b,L(b))\to L(b).
\]
Lean accepts it and the printed recursor has an induction hypothesis
for the field. The experiment disables automatic \texttt{SizeOf}
generation for this declaration because that separate elaboration
step failed. The major is a variable. Lean's
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/inductive.h#L61-L100}{major conversion}
can reconstruct the
one-field owner using its projection. In the calculus
\texttt{lh\_major\_mode} tests the selected specialized row.
Its box field has become recursive, so the all-ordinary-fields
test fails. There is no visible constructor or applicable K step.
A typed equality using structure eta and ordinary computation
cannot supply a directed step in the positivity check. Compare
\texttt{LH\_NO\_RECURSIVE\_CONTRACTION}.

\paragraph{C. Specializing after admission.}
Submit \(T^u(z):\mathsf{Type}\) for \(z:\mathsf{PUnit}^{u}\),
with a leaf and a field of type
\[
  \mathsf{PUnit.rec}^{\,2,u}\,(\lambda\_.\,\mathsf{Type})\,
                          (T^u(z))\,z .
\]
Lean admits this declaration, emits a recursive hypothesis and
accepts the instance \(T^0\). The negative control submits the same
shape with literal zero from the start. The kernel rejects the
recursive occurrence, as checked by \texttt{\#guard\_msgs}.
At declaration time the
\href{https://github.com/leanprover/lean4/blob/611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9/src/kernel/type_checker.cpp#L379-L385}{proposition test}
is negative because the symbolic level does not normalize to
zero. At the assignment \(u=0\) the calculus lacks the positive
level needed for structure contraction. The written \(u\) also
fails universal zero for K. Again the variable has no ordinary
constructor step. Hence the polymorphic presentation misses
admission here. Specializing and checking the declaration in the
opposite order yield different tests.

B and C separate directed checks of particular presentations.
Extending those steps would require revisiting projection legality,
the treatment of recursive children and preservation of observations.
The positive tests for universal level equations and structure eta
in the calculus also have comparisons rejected by Lean. These examples
establish no inclusion between whole-file languages, no equivalence
of the K.52 tests and no estimate of library coverage. In particular
a failed search for a compact representative is insufficient to
refute U4.

\paragraph{Direction of the comparisons.}
The following directions refer to the particular check in each
experiment, with the other premises held fixed.
\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.59\linewidth}@{}}
Check & Scope of the declarative rule relative to the test in Lean\\ \hline
Universal \(\imx\) identity & Wider. The sort comparison uses all numerical valuations.\\
Reducible header & Different input format. An importer has to exhibit the telescope.\\
Theorem used for exposure & Narrower. The sealed body supplies no directed step.\\
Hidden occurrence and eta & Wider for this reconstruction once the expanded field is ordinary.\\
A. Replacing addition & Narrower for designation. The primitive contract excludes this body.\\
B. Specialized box & Narrower for the selected peer's directed computation.\\
C. Symbolic singleton & Narrower for polymorphic admission. The zero assignment must pass.\\
\end{tabular}
\end{center}
For other checks such as K.52 and U4 the objects tested can
differ. We have no general comparison in either direction.

\subsection{The Lean Language Reference}
\hypertarget{src-the-lean-language-reference}{}\nopagebreak[4]

The manual~\cite{manual} gives a useful further comparison.
The \href{https://lean-lang.org/doc/reference/latest/The-Type-System/}{type system
chapter} describes a reflexive and symmetric comparison that need not be transitive.
Our calculus chooses a typed equivalence relation. The
\href{https://lean-lang.org/doc/reference/latest/The-Type-System/Universes/}{universe
chapter} describes symbolic universe parameters. The fixed ground assignment and finite
ceiling are part of our presentation.

The
\href{https://lean-lang.org/doc/reference/latest/The-Type-System/Inductive-Types/}{inductive
types chapter} allows mutual and nested declarations and explains proof-valued and
index-recoverable fields. Those principles govern the calculus. Elaboration policies
such as automatic promotion of indices, generated auxiliary definitions and the default
check on potentially Prop-valued declarations are distinct from admission of already
elaborated terms. The tests preserve the original index in the recovery examples by
disabling automatic promotion there.

The manual links point to a continuously updated edition. Version-specific
implementation claims above refer to the pinned sources. The specification does not
cover deriving handlers, tactics, module loading, unsafe runtime behavior or
compilation.

\subsection{A count on the stored Init declarations}\label{init-scan}

How often do the simplest shapes suffice? The script
\path{scripts/kernel-survey.lean} loads \texttt{Init} into a fresh
environment and counts its inductive constants, including generated
ones. On the pinned version it finds 606. Restrict to safe,
single-member declarations with no recorded nesting. This leaves
605, excluding \texttt{Lean.Syntax}. In this class K.52 has no
nested fixed prefix to check for the shapes below.

Strip the constructor parameters. On the remaining written fields
try a zero-step exposure. A field free of the family is ordinary.
Otherwise require the family's exact head, levels, arity, unchanged
parameters and family-free indices. Mark this field for omission
from the compact context. At every subsequent ordinary domain,
recursive argument or result argument, reject a reference to any
omitted binder. Thus a candidate compact representative is obtained
simply by reindexing the retained variables. The test also checks
the result head and the parameter prefix.

There are 601 such declarations, of which 54 are flagged recursive
by Lean. Allowing a telescope of family-free input domains at a
recursive field, with the same omitted-variable check under each
binder, adds the remaining four, \texttt{Acc}, \texttt{Acc.below},
\texttt{Lean.Order.iterates} and \texttt{Lean.Order.iterates.below}.
For example the induction hypotheses for accessibility are indexed
by a predecessor and a proof of the relation. Both binders remain
available while the endpoint is inspected.

This counts syntactic candidates for positivity and the compact
representatives of U4. It does not check their source typing,
universe bounds, predecessor imports or the other admission rules.
A smaller class has an immediate mathematical verification of
these three guards. Twenty of the 601 have no parameters, indices
or universe variables, a sort header, and constructor types built
solely by taking zero or more arguments of the family itself and
returning that family. Examples include \(\Nat\), \(\mathsf{Bool}\)
and \(\mathsf{Empty}\). Every field is a bare recursive endpoint
and there are no compact domains, arguments or nested prefixes to
check. These counts give neither a coverage rate for whole
libraries nor a counterexample to U4 in Mathlib.

\section[Comparison with con-leche]{Comparison with con-leche}\label{app:con}

\subsection{Which event implies the existence of a model?}

In \clc{}~\cite{con} one can start with a file and a successful
execution in a formal model of the driver. With the requisite set
theory and input hypotheses, \texttt{main\_json\_model} supplies
a successful parse and a model of the declared constants. The
statement \texttt{main\_no\_False} excludes the corresponding
forbidden input. The use of a modeled driver matters. Its formal
hypotheses delimit what can be inferred about the behavior of a
compiled program. The proof overview~\cite{conidea} explains how
semantic invariants are maintained through checking.

Sutherland's HOL4 development~\cite{suth} uses the same source
revision as the comparison below. Its \texttt{CL\_model\_exists}
takes a structure satisfying \texttt{CL\_SetTheory} and successful
cached checking of a list of parsed declarations in verified mode.
It produces a model for the constants of that list.
\texttt{CL\_no\_False} excludes a constant there with the designated
type \texttt{False}. The HOL4 translation starts after parsing.
Its statements retain the hypothesis on the set structure.

\paragraph{The declarative precedent.}
The whitepaper's
\href{https://github.com/leanprover/con-leche/blob/master/whitepaper/Fragment/Main.lean}{fragment theorem}
\texttt{model\_exists} concerns an environment justified by
inductive rules. Its analogue is the first tier of Sutherland's
development, which also excludes closed inhabitants of an empty
proposition. This input is closer to ours than a successful run.
Do not transfer the scope of the full checker to the fragment.
As the whitepaper explains~\cite{conidea}, its fragment omits
projections, mutual inductives, quotients, literals, opaque
declarations and arbitrary axioms. It allows one layer of
containment, outside binders. For example, the shared specialization of two successive mutual
groups in Example~\ref{shared-pred} calls for substantially more
than one occurrence of a container. The fragment theorem and
the full cached-checker theorem are separate results.

In this paper the initial object is a finite derivation over
an ordered environment. For example two comparisons \(a\equiv b:A\)
and \(b\equiv c:A\) under the same hypotheses suffice for a third.
No proof that a particular checker will discover either comparison
or choose \(b\) is required. Conversely, even if a checker accepts a
file, invoking our theorem requires its mathematical evidence. The
examples in Appendix~C cannot establish an implication between the
hypotheses of the two model theorems.

\subsection{Consequences for the rules}

The comparison uses \clc{} revision \gitid{4d3983423b57b7aa127118e1677517e5b40b959e}.
The Lean test runs in Appendix~C do not execute con-leche.

\begin{itemize}\setlength{\itemsep}{.3em}

\item \textbf{Declarative transitivity versus checker relations.} Its pinned
{\small\ttfamily DefEq} models the comparison's control flow and has no unrestricted
transitivity constructor. Its reduction relation does have transitivity. These are
different relations. Our typed equality explicitly has transitivity.
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Rules/Rel.lean#L16-L28}{Pinned
relations}.

\item \textbf{Universe procedure.} Con-leche uses normalization and a fueled recursive
ordering comparison, including parameter case splits. Exhausted fuel is distinguished
from a verdict. The bounded calculus uses equality under every valuation. The two
criteria have distinct definitions.
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Level.lean#L8-L26}{Pinned
level algorithm}.

\item \textbf{Foundations.} The one-carrier construction in Section~2 assumes an
increasing sequence of large predicates. Con-leche assumes an
\(\omega\)-chain of Grothendieck universes. In the usual set
interpretation both provide successive inaccessible bounds.
Here Section~\ref{s:types} proves the converse for full set
models of our precise size sentence. The comparison is external.
We give no translation between the two target axiom systems.
The interpretation allows explicit source axioms when their values are
supplied and proved to belong to their declared types.
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/README.md#design-of-the-checker-implementation}{Pinned
foundation and axiom policy}.

\item \textbf{Inductive coverage.} Our calculus retains the compact-presentation and
outside-universe conditions, expressed with typed representatives and ground family
universes. It also uses component-specific index telescopes and the general
proof-or-whole-index criterion.
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L716-L723}{U4},
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/RecCheck.lean#L280-L288}{Q1}.
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/SumInstall.lean#L42-L66}{Subsingleton
field check}.

\item \textbf{Order of checking.} Our calculus follows the kernel's recognition of
written nested instances before weak-head positivity checks. The con-leche walk can
find further containers after reduction.
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/Kernel/Inductives/Positivity.lean#L175-L242}{Reference's
stated difference}.

\item \textbf{Arithmetic validation.}
The \href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/OVERVIEW.md}{pinned overview, Section~6},
describes checking recurrence equations before enabling the
corresponding fast path for addition, subtraction, multiplication,
power, Boolean equality and Boolean order. Predecessor is an
auxiliary operation. For division, remainder, gcd, three bitwise
operations and the two shifts, the checker uses pinned definitions
and certificate proofs. We follow the principle that a primitive
must not certify itself. Our reference expressions and alternative
universal numeral test in Section~\ref{designation} use the
predecessor alone.

\item \textbf{Endpoints.} The
\href{https://github.com/leanprover/con-leche/blob/4d3983423b57b7aa127118e1677517e5b40b959e/ConLeche/MainTheorem.lean}{con-leche
theorem} concerns its checker model. Our theorem starts from a derivation in Part~I. A
proof connecting a particular importer to those derivations would have to account for
its own admission decisions.

\end{itemize}

Our model and the model used by \clc{} both employ extensional semantics and proof
irrelevance. Our additional tags distinguish some codes with identical carriers. They
do not give general syntactic inversion of dependent products.

\subsection{A shared semantic problem}

Consider a function whose domain has no inhabitants. Every such
section has the same empty graph for that domain. It would be
unjustified to inspect one output to decide whether the abstraction
is a proof. The common value for functions everywhere returning the
proof point in Section~3 implements the same guiding idea as in
\clc{}~\cite{conidea}. On an empty domain the condition holds
vacuously. The product \emph{code} is computed separately from
its domain and family of type codes. The separation result of
Section~3 is deliberately limited. It justifies the uses of codes
in the construction without introducing a rule recovering source
conversion from equal denotations.

\section{The HOL Light implementation}\label{app:hol}

\paragraph{Locating the comparisons.}
Under \path{Lean-HOL-Light/details/evidence/} the original
test cases are in \texttt{lean-source-calculus-20261218/}.
Additional evidence is in \texttt{weak-head-20261223/},
\texttt{fixed-prefix-20261224/} and
\texttt{mutual-restoration-20261212/}. The four comparisons
at the start of Appendix~\ref{app:kernel} can be reproduced with
\begin{verbatim}
lean +leanprover/lean4:v4.36.0 scripts/kernel-comparison.lean
\end{verbatim}

\subsection{Which theorem to inspect}

Appendix~B described how to represent a derivation. Here are the actual
HOL terms at the other end of that representation. In HOL Light
\texttt{!}, \texttt{?} and \texttt{@} denote universal quantification,
existential quantification and Hilbert choice. A backslash introduces
a lambda. The syntax \texttt{IN} is predicate application written as
set membership. The following is the entire conclusion of
\texttt{LH\_UNIFORM\_SOUND} in
\texttt{proofs/uniform/soundness.ml}, with the OCaml quotation marks
removed.
\begingroup\fontsize{8.95}{11.4}\selectfont
\begin{verbatim}
!k:num->A->bool. oc_sizes k ==>
    (!raw cap l. lh_wr_history lh_catalog cap [] l /\ lh_wr_tests k raw l ==>
       let w = lh_wr_table k raw l in
       lh_interpretation k (lh_wr_run [] l) w /\
       (!xs ys. l = APPEND xs ys ==>
          lh_interpretation k (lh_wr_run [] xs) (lh_wr_table k raw xs) /\
          lh_agrees (lh_vocab (lh_wr_run [] xs)) (lh_wr_table k raw xs) w) /\
       (!m r n g x y a d.
          lh_derives (lh_wr_run [] l) m r n (lh_eq g x y a) /\ lh_fits k w r g d
          ==> lh_eval k w r d x = lh_eval k w r d y /\
              lh_eval k w r d x IN lh_el k (lh_eval k w r d a))) /\
    (!txs m g x y a.
       (!s. lh_fs s ==> ?b. !cap. b <= cap ==> ?l. lh_claim_at txs m s g x y a cap l)
       ==> !r. ?l b. ALL (\d. ALL lh_fs (SND(SND d))) l /\
          (!cap. b <= cap ==> lh_claim_at txs m r g x y a cap l) /\
          (!raw. lh_wr_tests k raw l ==>
             let w = lh_wr_table k raw l in
             lh_interpretation k (lh_wr_run [] l) w /\
             !d. lh_fits k w r g d ==>
                 lh_eval k w r d x = lh_eval k w r d y /\
                 lh_eval k w r d x IN lh_el k (lh_eval k w r d a))) /\
    (!base cap l. lh_wr_history lh_catalog cap [] l /\
        (lh_only_usual (MAP lh_wr_record l) \/ lh_other_tests k base (MAP lh_wr_record l))
        ==> lh_interpretation k (lh_wr_run [] l)
              (lh_wr_table k (lh_usual_raw k base (MAP lh_wr_record l)) l))
\end{verbatim}
\endgroup

The three conjuncts do different work.
\begin{enumerate}
\item \texttt{l} records a history checked at \texttt{cap}.
\texttt{lh\_wr\_run} collects public entries and their grants, the
instances made available by validation. The table \texttt{w} is a
specified function of the size sequence \texttt{k}, candidate axiom
values \texttt{raw} and the history. Every split gives agreement on
the old vocabulary. In the last implication \(m\) is the caller's
universe arity, \(r\) its assignment, \(n\) the ceiling of the use,
\(g\) its context and \(d\) a fitting assignment. The term derivation
uses the grants of this history. The construction of \(w\) is independent
of these arguments.
\item The second conjunct fixes the written transactions and one
equation. The hypothesis ranges over finitely supported assignments
(\texttt{lh\_fs}). For \emph{each} assignment in the conclusion, a
single list of records works from some ceiling onwards, with finitely
supported checking assignments. The list can depend on the caller's
assignment. It precedes the quantifier over \texttt{raw}.
\item The last conjunct builds the axiom table for recognized usual
axioms, using any required tests on other axioms. It presupposes a
well-formed history. In particular \texttt{lh\_wr\_tests} concerns
postulated values. Compatibility of a designated arithmetic body is
handled in the admission evidence of Section~\ref{designation}. It
cannot be obtained by changing a raw axiom value.
\end{enumerate}

\subsection{Three checked histories and the consistency corollary}
\label{tested-histories}

There are two logically different questions about a rule with many
premises. Does the conclusion follow, and can the intended examples
satisfy all the premises at once? The file
\path{scripts/check-paper.ml} addresses the latter by proving
\texttt{lh\_wr\_history} from the empty environment on three
concrete lists. They are monomorphic, use the zero assignment,
have validation ceiling three and use recursors into \(\Prop\).
They make the following choices.

\begin{enumerate}
\item First declare \(\mathsf{List}:\mathsf{Type}\to\mathsf{Type}\),
with nil and cons. Then declare a data type with one constructor
\(\mathsf{node}:\mathsf{List}(\mathsf{Rose})\to\mathsf{Rose}\).
The peer for lists has the two methods of the earlier family.

\item Declare \(\mathsf{Wrap}\) before \(\mathsf{Chain}\).
The three constructors of \(T(b)\) give precisely the four
visits traced after Lemma~\ref{origin-pred}. The ordinary field
\(f(p)\) becomes a child at the chain position.

\item For Example~\ref{shared-pred} fix \(u\) by a predicate
with one nullary constructor. Declare \(\mathsf{Wrap}\) first,
then \(u\), then the two mutual groups and finally \(T(b)\).
This last transaction has three keys, for the \(C,D\) group,
the \(A,E\) group and \(\mathsf{Wrap}\), in that order. It
checks six components and twelve constructor rows. In particular
the three uses of \(E(D(T(b)))\) do not generate three copies
of the earlier mutual group.
\end{enumerate}

The OCaml program constructs witnesses for the scan, replacements,
field classifications, public signatures and rows. It proves each
installation by the source definitions, including typing of the
open recursive calls. The input is a concrete syntax tree, without
a premise saying that the checker succeeds. The list proof links
each predecessor to the actual contribution of the preceding
record. All transactions are inductive, so \texttt{NH\_NO\_POST}
discharges the raw tests. \texttt{NH\_RESULT} gives both the
interpretation under the size premise and the exclusion of a closed
proof of falsity. The three closed theorems are available in the
OCaml association list \texttt{!nh\_results}. This tests full
admission for these instances. It neither tests an exporter nor
claims polymorphic admission from one ground check.

For reference, the precise HOL conclusion of
\texttt{LH\_HISTORY\_CONSISTENCY} in the same file is
\begingroup\small
\begin{verbatim}
!k:num->A->bool raw cap l. oc_sizes k /\
     lh_wr_history lh_catalog cap [] l /\ lh_wr_tests k raw l
     ==> ~(?m r n t. lh_derives (lh_wr_run [] l) m r n
              (lh_eq [] t t (lh_pi_tm (lh_sort_tm lh_zero) (lh_var 0))))
\end{verbatim}
\endgroup
The innermost bound variable has index zero. The explicit size
structure ranges over any suitable carrier. Instantiating it by
the witness on the fixed carrier uses the one extra axiom, exactly
as for uniform soundness.

\subsection{Specialization and compilation}

In \texttt{proofs/application/size\_audit.ml} we introduce the nullary
type \texttt{lean\_carrier} and the one additional axiom
\begin{verbatim}
    LEAN_SIZES_AX      ?k:num->lean_carrier->bool. oc_sizes k
\end{verbatim}
The conclusion of \texttt{LH\_FIXED\_SOUND} is obtained from the
displayed uniform formula by replacing its first line by
\begin{verbatim}
let k = @k:num->lean_carrier->bool. oc_sizes k in
\end{verbatim}
The three conjuncts that follow are literally the same. There is no
universal quantification over simple types in this new axiom. In
particular the witness cannot be instantiated at an arbitrary finite
simple type.

For a proposition and its proof, two separate existential claims
about histories would be insufficient. Both judgments must refer
to the same interpretation. The conclusion of
\texttt{LH\_POLY\_COMPILE} in
\texttt{proofs/compile/validated\_claims.ml} is
\begingroup\fontsize{9.2}{11.7}\selectfont
\begin{verbatim}
!k:num->A->bool test m g p t.
    let gs = [lh_eq g p p (lh_sort_tm lh_zero); lh_eq g t t p] in
    oc_sizes k /\
    (!s. lh_fs s ==> ?b. !cap. b <= cap ==>
       ?ds. lh_validated_claim test m gs s cap ds)
    ==> !r. ?ds b.
       ALL (\d. lh_fs (FST (SND d)) /\ ALL lh_fs (SND (SND d))) ds /\
       (!cap. b <= cap ==> lh_validated_claim test m gs r cap ds) /\
       (!raw. let l = MAP lh_wr_node ds in
              let w = lh_wr_table k raw l in
         lh_wr_tests k raw l ==>
         !d. lh_fits k w r g d ==>
             lh_eval k w r d p IN lh_class k 0 /\
             lh_eval k w r d t IN lh_el k (lh_eval k w r d p) /\
             lh_code_holds k (lh_eval k w r d p))
\end{verbatim}
\endgroup
Here \texttt{test} is a predicate on the list of transactions. It
can fix the written data and leave auxiliary evidence existential.
\texttt{lh\_validated\_claim} also requires validation and derivability
of \emph{every} member of \texttt{gs} in the resulting environment.
Even an everywhere true \texttt{test} cannot waive these checks.
The conclusion gives, in order, a proposition code, an inhabitant
and truth. For the example in Section~10 the further correspondence
argument produces \texttt{LH\_ZERO\_ADD\_NATIVE}, whose conclusion is
\texttt{!n:num. 0 + n = n}.

\subsection{Size and reproducibility of the development}

We counted the files at revision
\gitid{25f08539f18ab55cedae61110022e8f198e3260a}.
We count physical lines containing code after dropping blank lines and
OCaml comments, including nested comments. Quoted HOL formulas count
as code. A line with code and a comment counts once. The generic
driver names 897 distinct project modules in addition to stock
library loads. Its files under \texttt{checks/} are counted separately
because they restate and check many conclusions. Source lines are
a measure of implementation size. A single tactic call can account
for many mathematical inferences.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\hline
Component & Files & All lines & Code lines\\
\hline
Generic development, including examples & 763 & 65,195 & 59,937\\
Statement and audit checks & 134 & 23,676 & 23,396\\
\texttt{proofs/replay.ml} & 1 & 1,378 & 1,238\\
Size application and native example & 2 & 136 & 123\\
\hline
Total in these four groups & 900 & 90,385 & 84,694\\
\hline
\end{tabular}
\end{center}

The count excludes the stock prover and libraries, launch and
maintenance scripts, the live application wrapper and three small
initialization and coherence files (273 further code lines under
\texttt{Lean-HOL-Light/details/hol-light/}). The application row
consists of \texttt{size\_audit.ml} and \texttt{zero\_add.ml} under
\texttt{proofs/application/}. The pinned HOL Light distribution
\cite{holcode} supplies, among other things, cardinal comparisons,
well-founded recursion, inductive definitions and libraries for
relation closure, iteration and binary arithmetic. The project proofs
must still show that their encodings are coherent when the level
bound increases.

\paragraph{What was checked.}
The generic replay checks the stock axiom list
\texttt{ETA\_AX}, \texttt{SELECT\_AX}, \texttt{INFINITY\_AX}.
The application runs separately and checks these three plus
\texttt{LEAN\_SIZES\_AX}. The obligation register compares selected
closed conclusions with expected terms up to bound-variable renaming.
The 690 entries in this register are reference points for the audit.
Counting these checks cannot certify that a mathematical specification was
faithfully transcribed.

The four groups above count the original driver and application.
The paper supplement adds four files, 1,000 physical and 926
code lines by the same convention. The three admission examples,
the two transports and their isolated specialization are checked by
the following command from the project root
\begin{verbatim}
bash scripts/replay.sh --with-application --paper
\end{verbatim}
The application and the additional native results use separate
children of the stock session. Each child checks the same four
axioms. The parent checks its stock list again after each return.
The script checks the four supplement digests separately from the
generic proof lock. The local reproduction instructions in
\path{docs/reproduction.md} give dependencies, log checks and
resource measurements. The text of the source calculus in
\texttt{Lean-HOL-Light/details/lean-source-calculus.md} has Git blob
\gitid{e1370abdc2cb9d95dc586aed75b135f9e1e49ef6}.

\clearpage
\section{Guide to the proofs}\label{proof-guide}

The following table covers every numbered statement, including
definitions and examples. Technical lemmas use one sequence T1,
T2, and so on. Local definitions in the comparison have labels D1 through D4. File names are relative to \path{proofs/}.
\textbf{K} indicates a checked result in the displayed mathematical
notation, sometimes assembled from several named conclusions.
\textbf{C} indicates a conditional form, a component or an
application of checked lemmas. \textbf{M} indicates a mathematical
argument in the text. In those rows the code reference locates a
related result and does not certify the additional argument.
\textbf{D} denotes a definition. The table identifies places to
inspect the hypotheses. An exact formal statement is given by
the HOL conclusion in its file.

\begingroup\small
\begin{longtable}{@{}p{.32\linewidth}@{\hspace{1em}}cp{.57\linewidth}@{}}
\hline
Statement & & HOL names, source files and scope\\\hline
\endhead
\ref{code-thm} Coherent coding & K & \texttt{LH\_CODE\_SPEC} \texttt{LH\_CODE\_INJ} \texttt{LH\_CODE\_LEVEL}\newline \path{sets/coding.ml}\newline Supported sets only.\\[.6em]
\ref{mem-thm} Membership & K & \texttt{LH\_MEM\_WF} \texttt{LH\_VALID\_EXT} \texttt{LH\_STAGE\_EXACT}\newline \path{sets/stages.ml}\newline Valid objects and positive stages.\\[.6em]
\ref{size} Size and proof point & K & \texttt{LH\_SIZE} \texttt{LH\_PROOF\_POINT}\newline \path{model/size.ml}\newline Size sequence assumed.\\[.6em]
\ref{sort-inj} Sort injectivity & K & \texttt{LH\_SORT\_EQ} \texttt{LH\_CLASS\_EQ}\newline \path{model/decode.ml} \path{model/sorts.ml}\newline Codes and decoded carriers.\\[.6em]
\ref{sections} Sections & C & \texttt{LH\_SECTION\_BIJ} \texttt{LH\_PI\_MEMBER}\newline \path{model/sections.ml}\newline Products via abstraction and application.\\[.6em]
\ref{sep} Kinds & C & \texttt{LH\_MODEL\_SEPARATION}\newline \path{history/separation.ml}\newline Recovery has kind and properness premises.\\[.6em]
\ref{nosep} Obstruction & M & \texttt{LH\_PI\_SHARED}\newline \path{model/products.ml}\newline The general argument about alternative conventions is external.\\[.6em]
\ref{substitution} Substitution & C & \texttt{LH\_EVAL\_SUB} \texttt{LH\_EVAL\_PLUG}\newline \path{semantics/eval.ml}\newline Semantic evaluation, with fitting by telescope induction.\\[.6em]
\ref{relative} Relative soundness & K & \texttt{LH\_SOURCE\_SOUND} \texttt{LH\_RELATIVE}\newline \path{semantics/relative.ml}\newline Given realization and fit.\\[.6em]
\ref{src-sort} Source sort separation & K & \texttt{LH\_SORT\_SEPARATION}\newline \path{semantics/relative.ml}\newline At the given valuation and fit.\\[.6em]
\ref{model-extend} Extension & C & \texttt{LH\_STABLE\_AGREE}\newline \path{semantics/schemes.ml}\newline Scheme stability and prefix agreement in the history induction.\\[.6em]
\ref{methods-def} Compatible methods & D & \texttt{LH\_DEPENDENT\_RECURSION}\newline \path{rules/answers.ml}\newline See the compatibility premise.\\[.6em]
\ref{fold} Dependent recursion & K & \texttt{LH\_DEPENDENT\_RECURSION}\newline \path{rules/answers.ml}\newline Abstract rule system.\\[.6em]
\ref{path} Labelled trees & K & \texttt{LH\_TREE\_BOUND}\newline \path{families/paths.ml}\newline The cardinal bound under the stated branching conditions.\\[.6em]
\ref{direct} Direct families & C & \texttt{LH\_DIRECT\_PACK} \texttt{LH\_DIRECT\_REALIZE}\newline \path{families/direct.ml}\newline Instantiated by the installed family construction.\\[.6em]
\ref{freeze} Freezing & K & \texttt{LH\_FREEZE\_RIGHT} \texttt{LH\_FREEZE\_LEFT}\newline \path{rules/coordinates.ml}\newline Least simultaneous solution.\\[.6em]
\ref{replace} Replacement & C & \texttt{LH\_UNWALK} \texttt{LH\_UNDO\_DISCOVERED}\newline \path{nested/replacement.ml}\newline Scan inversion and the typed evaluation comparison.\\[.6em]
\ref{onestep} Public data step & C & \texttt{LH\_PUBLIC\_STEP}\newline \path{nested/data.ml}\newline Earlier laws and restored labels required.\\[.6em]
\ref{unique-data} Data uniqueness & K & \texttt{LH\_UNIQUE\_DATA}\newline \path{nested/split.ml}\newline Under the descent hypotheses.\\[.6em]
\ref{restore} Data restoration & C & \texttt{LH\_RESTORE\_DATA} \texttt{LH\_HISTORY\_POSITIVE}\newline \path{nested/data.ml} \path{history/history_positive.ml}\newline Abstract restoration and use in histories.\\[.6em]
\ref{bekic} Least pair & K & \texttt{LH\_BEKIC}\newline \path{rules/coordinates.ml}\newline Monotone operators.\\[.6em]
\ref{transfer-pred} Rule transfer & K & \texttt{LH\_RULE\_TRANSFER}\newline \path{nested/transfer.ml}\newline Compact witnesses with given children.\\[.6em]
\ref{d-port} Placements and ports & D & \texttt{LH\_HISTORY\_CUT\_POLICY}\newline \path{history/cut_policy.ml}\newline Selection and positions in the proof.\\[.6em]
\ref{d-follow} Complete observations & D & \texttt{LH\_FOLLOW}\newline \path{nested/observations.ml}\newline The relation on records.\\[.6em]
\ref{d-mask} Admissibility & D & \texttt{LH\_ADMISSIBLE}\newline \path{nested/records.ml}\newline Condition at masked values.\\[.6em]
\ref{observe-pred} Observations & C & \texttt{LH\_OBSERVATION\_STABILITY} \texttt{LH\_COMPARE\_EXPOSURES}\newline \path{nested/exposure.ml}\newline Admissible starts and legal samples.\\[.6em]
\ref{masked} Mask & C & \texttt{LH\_MASK\_LAWS} \texttt{LH\_SECTION\_UNMASKED}\newline \path{nested/records.ml} \path{nested/mask.ml}\newline Numerical erasure and unmasked sections.\\[.6em]
\ref{finite-dependence} Finite dependence & C & \texttt{LH\_FLOW\_FINITE} \texttt{LH\_NOTES\_FLOW}\newline \path{nested/continuity.ml} \path{nested/decorated.ml}\newline Finite evidence for one output.\\[.6em]
\ref{decl-tables} Declaration tables & C & \texttt{LH\_TABLES\_FIXED} \texttt{LH\_TABLES\_INDUCT}\newline \path{nested/continuity.ml}\newline Least tables for a fixed mask.\\[.6em]
\ref{instruction} Instruction & C & \texttt{LH\_DIRECTED\_NOTES} \texttt{LH\_PATH\_NOTES}\newline \path{nested/head.ml}\newline Directed steps with their hypotheses.\\[.6em]
\ref{read-clean} Cleanliness & C & \texttt{LH\_CLEAN\_NOTES} \texttt{LH\_CLEAN\_SPECIAL}\newline \path{nested/decorated.ml} \path{nested/exposure.ml}\newline No marked end from a clean suffix.\\[.6em]
\ref{d-supplied} Supplied prefix & D & \texttt{LH\_SUPPLIED\_GOOD}\newline \path{nested/formation.ml}\newline Test used for the supplied case.\\[.6em]
\ref{origin-pred} Origin & C & \texttt{LH\_ORIGIN} \texttt{LH\_HISTORY\_ORIGIN}\newline \path{nested/origin.ml} \path{history/history_origin.ml}\newline Abstract alternatives and history instance.\\[.6em]
\ref{comparison-assignment} Comparison inputs & C & \texttt{LH\_HISTORY\_CUT\_POLICY}\newline \path{history/cut_policy.ml}\newline Assignment and choice of marked heads.\\[.6em]
\ref{matched-cuts} Written cuts & C & \texttt{LH\_CUT\_SPINE} \texttt{LH\_CUT\_ENDPOINT}\newline \path{history/rigid_visit.ml} \path{history/cut_endpoint.ml}\newline Positions and boundary conditions.\\[.6em]
\ref{initial-agreement} Initial agreement & C & \texttt{LH\_CUT\_EVAL} \texttt{LH\_CUT\_VALUE}\newline \path{history/cut_value.ml}\newline Paired evaluations and values.\\[.6em]
\ref{residuals} Residuals & C & \texttt{LH\_RESIDUAL\_PATH}\newline \path{history/residual_path.ml}\newline Transport through the earlier path.\\[.6em]
\ref{read-sample} Simulation & C & \texttt{LH\_PAST\_PREMISE} \texttt{LH\_ORIGIN}\newline \path{nested/origin.ml}\newline Same witness and semantic indices.\\[.6em]
\ref{good-app} Good arguments & C & \texttt{LH\_TEST\_APP} \texttt{LH\_SUPPLIED\_GOOD}\newline \path{nested/good.ml} \path{nested/formation.ml}\newline Tested completions.\\[.6em]
\ref{restore-pred} Installed predicates & C & \texttt{LH\_HISTORY\_COPY\_DATA} \texttt{LH\_FROZEN\_TRUTH}\newline \path{history/history_copy_data.ml} \path{history/frozen.ml}\newline Closure and witness replay at installed originals.\\[.6em]
\ref{shared-pred} Shared uses & C & \texttt{LH\_SHARED\_PREDICATE}\newline \path{nested/shared_predicates.ml}\newline Abstract example and separate Shared mutual installation.\\[.6em]
\ref{arithmetic} Arithmetic & C & \texttt{LH\_CATALOG\_COMPATIBLE}\newline \path{primitives/bodies.ml}\newline Reference bodies and the catalogue alternatives.\\[.6em]
\ref{quot-relation} Quotient relation & K & \texttt{LH\_QUOT\_RECOVER} \texttt{LH\_CHECKED\_QUOTIENT}\newline \path{primitives/recovery.ml} \path{history/separation.ml}\newline Positive level and fixed domain.\\[.6em]
\ref{presentation} Presentation & D & \texttt{LH\_WR\_HISTORY}\newline \path{history/written_grants.ml}\newline The input conventions are specified in prose.\\[.6em]
\ref{extract} Extraction & M & \texttt{LH\_WR\_EXTRACT}\newline \path{history/independent_nodes.ml}\newline Equivalence of two HOL representations only. The external correspondence is mathematical.\\[.6em]
\ref{main} Presented histories & C & \texttt{LH\_FULL\_HISTORY}\newline \path{history/full_history.ml}\newline Uses record extraction and postulate tests.\\[.6em]
\ref{reuse-cor} Earlier induction & C & \texttt{LH\_HISTORY\_PREDICATE\_LAWS}\newline \path{history/history_predicate.ml}\newline Retained predicate information at later stages.\\[.6em]
\ref{reduction} Source derivations & C & \texttt{LH\_ADMITTED\_INTERPRETATION} \texttt{LH\_SOURCE\_SOUND}\newline \path{history/interpretation.ml} \path{semantics/relative.ml}\newline Applies after representation.\\[.6em]
\ref{u-sound} Uniformity & K & \texttt{LH\_UNIFORM\_SOUND}\newline \path{uniform/soundness.ml}\newline First conjunct, followed by the other two in the text.\\[.6em]
\ref{no-proof} Exclusion & K & \texttt{LH\_HISTORY\_CONSISTENCY}\newline \path{../scripts/check-paper.ml}\newline The external consistency implication is metamathematical.\\[.6em]
\ref{compile} Compilation & C & \texttt{LH\_POLY\_COMPILE}\newline \path{compile/validated_claims.ml}\newline Provable inputs and common validations.\\[.6em]
\ref{native-quantifier} Universal transport & M & \texttt{LH\_CODE\_FORALL}\newline \path{compile/holds.ml}\newline Semantic product law followed by mathematical reindexing.\\[.6em]
\ref{addition-transport} Reuse of addition & M & \texttt{LH\_ZERO\_ADD\_NATIVE}\newline \path{application/zero_add.ml}\newline Zero plus is checked. The proposed second application requires its own proof.\\[.6em]
\ref{finite-claims} Joint claims & K & \texttt{LH\_POLY\_VALIDATIONS} \texttt{LH\_VALIDATED\_MEANINGS}\newline \path{compile/validated_claims.ml}\newline One validation for the whole goal list.\\[.6em]
\hline
\end{longtable}
\endgroup

Additional arguments in the text include the characterization of
full set models of the size premise, the change of valuation over
an empty environment and the normalization counterexample. They
are mathematical arguments. The conditional comparison for arbitrary
predicate vectors is \texttt{LH\_RESTORE\_PREDICATES} in
\path{proofs/nested/predicates.ml}. The two further transports use
\texttt{DT\_ACTION}, \texttt{DT\_PARITY} and \texttt{QT\_RELATIONS}
in \path{scripts/check-transports.ml}, then
\texttt{DT\_PARITY\_NATIVE} and \texttt{QT\_RELATIONS\_NATIVE}
in \path{scripts/check-native.ml}.

\clearpage
\section{Central HOL definitions}\label{definitions-hol}

Read these quotations with the variables \(e,m,r,\mathtt{cap}\)
for environment, arity, assignment and ceiling, \(p\) for the
available premises, \(g\) for context, \(k\) for sizes, \(w\) for
a table and \(d\) for a local assignment. HOL juxtaposition is
application. A list is written with its newest local entry first
in contexts. Quantifiers are \verb|!| and \verb|?|, conjunction
is \verb|/\| and implication is \verb|==>|. The type variable
\texttt{A} ranges over target carriers. Equations for constructors
come from datatype definitions. The remaining quotations give the
defining predicates and structural recursions, with line wrapping.
\path{scripts/paper_definitions.py} extracts them from the files
indicated. For auxiliary operations consult the same modules and
their predecessors in \path{proofs/replay.ml}. For example
\texttt{lh\_iota} follows the major test in
\path{proofs/source/recursors.ml}, the block checks are in
\path{proofs/source/blocks.ml} and the order of the table fold
is in \path{proofs/history/fold.ml}.

\subsection{Written syntax and finite inference}
\par\medskip\noindent\path{proofs/syntax/levels.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_level = lh_zero
           | lh_param num
           | lh_succ lh_level
           | lh_max lh_level lh_level
           | lh_imax_expr lh_level lh_level
(!r. lh_leval r lh_zero = 0) /\
  (!r i. lh_leval r (lh_param i) = r i) /\
  (!r u. lh_leval r (lh_succ u) = SUC (lh_leval r u)) /\
  (!r u v. lh_leval r (lh_max u v) = MAX (lh_leval r u) (lh_leval r v)) /\
  (!r u v. lh_leval r (lh_imax_expr u v) = lh_imax (lh_leval r u) (lh_leval r v))
lh_lequiv u v <=> !r. lh_leval r u = lh_leval r v
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/syntax/terms.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_term = lh_var num
          | lh_sort_tm lh_level
          | lh_const_tm num (lh_level list)
          | lh_apply lh_term lh_term
          | lh_lam_tm lh_term lh_term
          | lh_pi_tm lh_term lh_term
          | lh_let lh_term lh_term lh_term
          | lh_proj_tm num num lh_term
          | lh_numeral num
          | lh_string (num list)
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/syntax/entries.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_entry = lh_assume lh_term | lh_define lh_term lh_term
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/source/judgments.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_shape = lh_plain | lh_child num (lh_entry list) (lh_term list)
lh_view = lh_component lh_family (lh_level list) (lh_term list) lh_family ((lh_shape
      list)list)
lh_item = lh_sig num num lh_term | lh_delta num num lh_term | lh_block num (lh_family list)
      (num list) | lh_group num lh_level (lh_view list) (num list) (lh_term list) | lh_roleof
      lh_role num | lh_checked num (num list) | lh_templates
lh_goal = lh_ctx (lh_entry list) | lh_eq (lh_entry list) lh_term lh_term lh_term | lh_field
      (lh_entry list) num lh_term lh_level num lh_term | lh_wh (lh_entry list) lh_term lh_term
      lh_term
lh_context_rule r cap p z <=>
    z = lh_ctx [] \/
    (?g a. p (lh_ctx g) /\ lh_form r cap p g a /\ z = lh_ctx (lh_ext g a)) \/
    (?g a v. p (lh_ctx g) /\ lh_form r cap p g a /\ lh_has p g v a /\
             z = lh_ctx (APPEND g [lh_define a v]))
lh_core e m r cap p g x y t <=>
    (?i. x = lh_var i /\ y = x /\
          (lh_local g i (lh_assume t) \/ ?v. lh_local g i (lh_define t v))) \/
    (?u v. lh_sort_guard r cap u v /\ x = lh_sort_tm u /\
           y = lh_sort_tm v /\ t = lh_sort_tm (lh_succ u)) \/
    (?c us vs. x = lh_const_tm c us /\ y = lh_const_tm c vs /\
               lh_decl e m r cap c us t /\ ALL2 lh_lequiv us vs /\
               (?b. lh_decl e m r cap c vs b)) \/
    (?a a' b b' u v.
       lh_leval r u <= cap /\ lh_leval r v <= cap /\
       p (lh_eq g a a' (lh_sort_tm u)) /\
       p (lh_eq (lh_ext g a) b b' (lh_sort_tm v)) /\
       x = lh_pi_tm a b /\ y = lh_pi_tm a' b' /\
       t = lh_sort_tm (lh_imax_expr u v)) \/
    (?a a' b u u'. lh_type_eq r cap p g a a' /\
       lh_form r cap p (lh_ext g a) b /\ p (lh_eq (lh_ext g a) u u' b) /\
       x = lh_lam_tm a u /\ y = lh_lam_tm a' u' /\ t = lh_pi_tm a b) \/
    (?a b f h u v. lh_pi_prem r cap p g a b /\ p (lh_eq g f h (lh_pi_tm a b)) /\
       p (lh_eq g u v a) /\ x = lh_apply f u /\ y = lh_apply h v /\ t = lh_plug u b) \/
    (?a b v d. lh_let_prem r cap p g a v b d /\
       x = lh_let a v b /\ y = x /\ t = lh_plug v d) \/
    (?a. p (lh_eq g x y a) /\ lh_type_eq r cap p g a t) \/
    p (lh_eq g y x t) \/
    (?b. p (lh_eq g x b t) /\ p (lh_eq g b y t)) \/
    (?a b. lh_pi_prem r cap p g a b /\ t = lh_pi_tm a b /\ lh_has p g x t /\
           y = lh_lam_tm a (lh_apply (lh_weaken 1 x) (lh_var 0))) \/
    (lh_has p g t (lh_sort_tm lh_zero) /\ lh_has p g x t /\ lh_has p g y t)
lh_legal r cap p g f x h i a <=>
    (?b. p (lh_field g f x h i (lh_pi_tm a b))) /\
    lh_form r cap p g a /\
    (lh_leval r h = 0 ==> ?u. lh_leval r u = 0 /\ lh_has p g a (lh_sort_tm u))
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/source/recursors.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_major_mode e m r cap p g vs a c ss us qs xs z z' carrier <=>
    z = z' \/ lh_k_guard vs a c \/
    (0 < lh_leval r (lh_lsub (lh_actuals us) (lh_height (lh_owner a))) /\
     ALL (\sh. sh = lh_plain) ss /\
     lh_rebuild e m r cap p g (lh_name (lh_owner a)) us qs z xs carrier)
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/source/head.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_directed e m r cap p g x y t <=>
    p (lh_eq g x y t) /\
    (lh_principal e m r cap p g x y t \/
     (?a. p (lh_wh g x y a) /\ lh_type_eq r cap p g a t) \/
     (?u v a. p (lh_wh g u v a) /\ lh_frame e m r cap p g u v a x y t))
lh_equation e m r cap p g x y t <=>
    lh_core e m r cap p g x y t \/ lh_project r cap p g x y t \/
    lh_struct_eta e m r cap p g x y t \/ lh_principal e m r cap p g x y t \/
    (x = y /\ ?b. lh_literal e x b t)
lh_rule e m r cap p z <=>
    lh_context_rule r cap p z \/
    (?g f x h i a. z = lh_field g f x h i a /\ p (lh_ctx g) /\
         lh_scoped m g x /\ lh_scoped m g a /\ lh_lscope m h /\
         lh_traverse e m r cap p g f x h i a) \/
    (?g x y t. p (lh_ctx g) /\ ALL (lh_scoped m g) [x;y;t] /\
       ((z = lh_eq g x y t /\ lh_equation e m r cap p g x y t) \/
        (z = lh_wh g x y t /\ lh_directed e m r cap p g x y t)))
lh_infer e m r cap p z <=>
    ?ps. ALL p ps /\ lh_rule e m r cap (\x. MEM x ps) z
lh_derives e m r cap = lh_lfp (lh_infer e m r cap)
\end{verbatim}
\endgroup
\subsection{Transactions and validation}
\par\medskip\noindent\path{proofs/source/history.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_body = lh_postulate | lh_open_def lh_term | lh_opaque_def lh_term | lh_theorem lh_term
lh_tx = lh_ordinary num num lh_term lh_body | lh_inductives num (lh_family list) (lh_instance
      list) (lh_hit list) (lh_family list) (lh_view list) (lh_pack list) | lh_designation
      (lh_role list) (num list) | lh_builtin lh_role num num lh_term lh_body
(!catalog e r cap c n a b out.
    lh_transaction catalog e r cap (lh_ordinary c n a b) out <=>
      lh_ordinary_ok e r cap c n a b /\
      out = APPEND e (CONS (lh_sig c n a) (lh_public_body c n b))) /\
  (!catalog e r cap n fs ks hits wide vs packs out.
    lh_transaction catalog e r cap (lh_inductives n fs ks hits wide vs packs) out <=>
      lh_install e n r cap fs ks hits wide vs packs out) /\
  (!catalog e r cap ks cs out.
    lh_transaction catalog e r cap (lh_designation ks cs) out <=>
      lh_designate e ks cs out) /\
  (!catalog e r cap k c n a b out.
    lh_transaction catalog e r cap (lh_builtin k c n a b) out <=>
      lh_ordinary_ok e r cap c n a b /\ lh_prim_scheme e k n a /\
      (!i. ~MEM (lh_roleof k i) e) /\
      (b = lh_postulate \/ ?t. b = lh_open_def t /\ MEM k lh_ops /\ catalog e k c t) /\
      out = APPEND e (CONS (lh_sig c n a) (CONS (lh_roleof k c) (lh_public_body c n b))))
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/history/status_bound.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_wr_status exp m r g a <=>
    !s. ?xs b. (s = r ==> ALL (\i. MEM i exp) (lh_wr_keys xs)) /\
       !n. b <= n ==> lh_has (lh_derives (APPEND (lh_wr_keys xs) exp) m s n)
                                g a (lh_sort_tm lh_zero)
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/primitives/catalog.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_catalog e op (name:num) t <=>
    MEM op lh_ops /\ lh_present e lh_nat_roles /\
    (lh_compare op ==> lh_present e lh_bool_roles) /\
    ((lh_present e (lh_body_deps op) /\ ?c. lh_nat_peer e c /\
        (t = lh_body_tm e c op \/
         !r. ?b a. lh_derives e 0 r b (lh_eq [] t (lh_body_tm e c op) a))) \/
     ((!r. ?b. lh_derives e 0 r b (lh_eq [] t t
         (lh_arr_tm (lh_sym e lh_r_nat) (lh_arr_tm (lh_sym e lh_r_nat)
          (lh_sym e (if lh_compare op then lh_r_bool else lh_r_nat)))))) /\
      (!r i j. ?b a. lh_derives e 0 r b (lh_eq []
         (lh_apply (lh_apply t (lh_numeral i)) (lh_numeral j)) (lh_arith e op i j) a))))
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/history/written_grants.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_wr_step catalog cap e (a:lh_tx#lh_item list#(num->num)list) <=>
    ~(SND (SND a) = []) /\
    ALL (\s. lh_submitted_tx catalog e s cap (FST a) (APPEND e (FST (SND a))))
        (SND (SND a))
lh_wr_items (a:lh_tx#lh_item list#(num->num)list) =
    APPEND (FST (SND a)) (lh_concat_map (\s. lh_grants s (FST (SND a))) (SND (SND a)))
(!catalog cap e. lh_wr_history catalog cap e [] <=> T) /\
  (!catalog cap e a l. lh_wr_history catalog cap e (CONS a l) <=>
    lh_wr_step catalog cap e a /\ lh_wr_history catalog cap (APPEND e (lh_wr_items a)) l)
(!e. lh_wr_run e [] = e) /\
  (!e a l. lh_wr_run e (CONS a l) = lh_wr_run (APPEND e (lh_wr_items a)) l)
lh_wr_record (a:lh_tx#lh_item list#(num->num)list) =
    (lh_canonical_tx (FST a), FST (SND a),
     MAP (\s. lh_grants s (FST (SND a))) (SND (SND a)))
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/syntax/parameters.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_fs (r:num->num) <=> ?m. !i. m <= i ==> r i = 0
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/uniform/claims.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_claim_at txs m r g x y a cap l <=>
    MAP FST l = txs /\ lh_wr_history lh_catalog cap [] l /\
    lh_derives (lh_wr_run [] l) m r cap (lh_eq g x y a)
\end{verbatim}
\endgroup
\subsection{Sizes, evaluation and stability}
\par\medskip\noindent\path{Lean-HOL-Light/details/hol-light/coherence.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
oc_sizes (k:num->A->bool) <=>
   k 0 = {} /\
   (!i j. i <= j ==> k i SUBSET k j) /\
   (!n. (:num) <_c k (SUC n) /\ k n <_c k (SUC n) /\
        (!s:A->bool. s SUBSET k (SUC n) /\ s <_c k (SUC n)
                 ==> {t | t SUBSET s} <_c k (SUC n)) /\
        (!j:A->bool f:A->A->bool.
           j SUBSET k (SUC n) /\ j <_c k (SUC n) /\
           (!x. x IN j ==> f x SUBSET k (SUC n) /\ f x <_c k (SUC n))
           ==> UNIONS (IMAGE f j) <_c k (SUC n)))
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/semantics/eval.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_symbol = lh_global num (num list) | lh_projection num num | lh_number num | lh_bytes (num
      list) | lh_operation num
(!k:num->A->bool w r d i. lh_eval k w r d (lh_var i) = d i) /\
  (!k w r d u. lh_eval k w r d (lh_sort_tm u) = lh_sort k (lh_leval r u)) /\
  (!k w r d c us. lh_eval k w r d (lh_const_tm c us) =
     w (lh_global c (MAP (lh_leval r) us)) []) /\
  (!k w r d f x. lh_eval k w r d (lh_apply f x) =
     lh_app k (lh_eval k w r d f) (lh_eval k w r d x)) /\
  (!k w r d a b. lh_eval k w r d (lh_lam_tm a b) =
     lh_lam k (lh_eval k w r d a) (\x. lh_eval k w r (lh_push x d) b)) /\
  (!k w r d a b. lh_eval k w r d (lh_pi_tm a b) =
     lh_pi k (lh_eval k w r d a) (\x. lh_eval k w r (lh_push x d) b)) /\
  (!k w r d a v b. lh_eval k w r d (lh_let a v b) =
     lh_eval k w r (lh_push (lh_eval k w r d v) d) b) /\
  (!k w r d f i x. lh_eval k w r d (lh_proj_tm f i x) =
     w (lh_projection f i) [lh_eval k w r d x]) /\
  (!k w r d n. lh_eval k w r d (lh_numeral n) = w (lh_number n) []) /\
  (!k w r d bs. lh_eval k w r d (lh_string bs) = w (lh_bytes bs) [])
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/semantics/fitting.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_fits (k:num->A->bool) w r g d <=>
    !i e. lh_local g i e ==> lh_entry_sat k w r d (d i) e
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/semantics/schemes.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
(!k:num->A->bool w r q g. lh_meaning k w r q (lh_ctx g) <=> T) /\
  (!k w r q g x y a. lh_meaning k w r q (lh_eq g x y a) <=> lh_holds k w r g x y a) /\
  (!k w r q g f x h i t. lh_meaning k w r q (lh_field g f x h i t) <=> q g f x h i t) /\
  (!k w r q g x y a. lh_meaning k w r q (lh_wh g x y a) <=> lh_holds k w r g x y a)
lh_premises (k:num->A->bool) w r q p <=>
    !z. p z ==> lh_meaning k w r q z
lh_field_contract (k:num->A->bool) w e m r cap q <=>
    (!p g f x h i t. lh_premises k w r q p /\
       lh_traverse e m r cap p g f x h i t ==> q g f x h i t) /\
    (!p g f x h i t. lh_premises k w r q p /\ lh_legal r cap p g f x h i t
       ==> lh_holds k w r g (lh_proj_tm f i x) (lh_proj_tm f i x) t)
lh_block_laws (k:num->A->bool) w e m r cap q <=>
    !p g x y a. lh_premises k w r q p /\
      (lh_proj_beta e m r cap p g x y a \/ lh_struct_eta e m r cap p g x y a \/
       lh_iota e m r cap p g x y a)
      ==> lh_holds k w r g x y a
lh_primitive_laws (k:num->A->bool) w e m r cap q <=>
    (!g x y a. lh_literal e x y a ==> lh_holds k w r g x y a) /\
    (!p g x y a. lh_premises k w r q p /\ lh_has p g x a /\ lh_has p g y a /\
       (lh_numeric e p g x y a \/ lh_quot_beta e m r cap p g x y a)
       ==> lh_holds k w r g x y a)
lh_schemes (k:num->A->bool) w e m r cap q <=>
    lh_field_contract k w e m r cap q /\ lh_block_laws k w e m r cap q /\
    lh_primitive_laws k w e m r cap q
lh_stable (k:num->A->bool) w s e m r cap <=>
    !v. lh_agrees s w v ==> ?q. lh_schemes k v e m r cap q
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/semantics/signature.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_realization (k:num->A->bool) w e m r cap <=>
    lh_values k w r e /\ lh_meets k w r (lh_use_req (lh_vocab e) e m cap)
\end{verbatim}
\endgroup
\subsection{Observation and restoration}
\par\medskip\noindent\path{proofs/nested/records.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_note = lh_request A lh_note lh_note
          | lh_domain A
          | lh_response A lh_note
          | lh_stop num (A list)
          | lh_built num (A list) lh_note
          | lh_blank
          | lh_more num lh_note lh_note
(!x:A b t. lh_clean (lh_request x b t) <=> (lh_clean b ==> lh_clean t)) /\
  (!a:A. lh_clean (lh_domain a) <=> T) /\
  (!a:A t. lh_clean (lh_response a t) <=> lh_clean t) /\
  (!i xs:A list. lh_clean (lh_stop i xs) <=> F) /\
  (!i xs:A list b. lh_clean (lh_built i xs b) <=> lh_clean b) /\
  (lh_clean (lh_blank:A lh_note) <=> T) /\
  (!i x b:A lh_note. lh_clean (lh_more i x b) <=> lh_clean x /\ lh_clean b)
lh_admissible (N:A->bool) x (s:A lh_note->bool) <=> (N x ==> s = {})
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/nested/observations.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
(!k:num->A->bool s ds b js.
    lh_follow k s [] ds b js <=> ds = [] /\ lh_stop b js IN s) /\
  (!k s x xs ds b js. lh_follow k s (CONS x xs) ds b js <=>
     ?a rest. ds = CONS a rest /\ lh_domain a IN s /\ x IN lh_el k a /\
       lh_follow k {t | lh_response x t IN s} xs rest b js)
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/nested/transfer.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_public_closed (s:(num,A,A list,A)lh_system) c X P <=>
    !w. lh_enabled s w /\ c (FST (lh_out s w)) /\ lh_needs s w (lh_mix c X P)
        ==> lh_out s w IN P
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/nested/declarations.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_prior_blocks (sys:(num,A,A list,A)lh_system) c (D:num->A list->bool) X P prefix
      (rank:num->num) <=>
    !j us xs a. c a /\ lh_call j us xs = prefix a /\ ~(D a = {}) ==>
      ?names W old i.
        (!f. ~MEM f names ==> rank f < rank j) /\
        prefix a = lh_sub (lh_feed lh_var xs) (W i) /\
        (!js. js IN D a /\ (a,js) IN P ==> (i,js) IN lh_generated old) /\
        lh_replay_origins sys c X P prefix names (lh_feed lh_var xs) W old
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/nested/predicates.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_copy_data (k:num->A->bool) sys c X P <=>
   ?D E prefix rank. lh_catalogue k E c prefix D /\
     (!q. q IN P ==> c (FST q) /\ SND q IN D (FST q)) /\
     lh_prior_blocks sys c D X P prefix rank
\end{verbatim}
\endgroup
\subsection{The resulting table}
\par\medskip\noindent\path{proofs/history/written_postulates.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_wr_table (k:num->A->bool) raw l =
    lh_prefix_table k raw (lh_concrete_handler k) (MAP lh_wr_record l)
lh_wr_tests (k:num->A->bool) raw l <=>
    !xs a ys. l = APPEND xs (CONS a ys) ==>
      lh_wr_test k (lh_wr_table k raw xs) raw a
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/history/fold.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_live (k:num->A->bool) e w <=>
   lh_prepared e /\ (!m r cap. lh_realization k w e m r cap)
\end{verbatim}
\endgroup
\par\medskip\noindent\path{proofs/history/separation.ml}\par\nopagebreak
\begingroup\fontsize{7.7}{9.3}\selectfont\begin{verbatim}
lh_interpretation (k:num->A->bool) e w <=>
    lh_live k e w /\ lh_separation_laws k /\
    (!m r cap g x y t d. lh_derives e m r cap (lh_eq g x y t) /\ lh_fits k w r g d
       ==> lh_eval k w r d x = lh_eval k w r d y /\
           lh_eval k w r d x IN lh_el k (lh_eval k w r d t)) /\
    (!m r cap g i j t d.
       lh_derives e m r cap (lh_eq g (lh_sort_tm i) (lh_sort_tm j) t) /\ lh_fits k w r g d
       ==> lh_leval r i = lh_leval r j) /\
    (!u c i a r s. let q = lh_app k (u (lh_global c [i]) []) a in
       lh_agrees (lh_vocab e) w u /\ MEM (lh_roleof lh_r_quot c) e /\ MEM (lh_checked c [i]) e
      /\
       0 < i /\ a IN lh_class k i /\ r IN lh_el k (lh_reltype k a) /\ s IN lh_el k (lh_reltype
      k a)
       ==> (lh_app k q r = lh_app k q s <=> r = s) /\
           (~(r = s) ==> DISJOINT (lh_el k (lh_app k q r)) (lh_el k (lh_app k q s))))
\end{verbatim}
\endgroup

\clearpage
\phantomsection
\par\bigskip
\begin{samepage}
\section*{AI use statement}
\addcontentsline{toc}{section}{AI use statement}
The documentation includes this preprint. HOL Light checks the
formal inferences from the stated axioms. The correspondence with
the prose and the comparison with Lean require separate review.
Chat GPT-6.3 Astra 6.3 generated the code and documentation with prompting from Thomas Hales.
\end{samepage}
\end{document}